\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1.24in,top=.96in,bottom=1in,footskip=28.2pt]{geometry}
\usepackage{times,amsmath,amscd,amssymb,amsthm,mathrsfs,mathtools,graphicx,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{color}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktoc=all]{hyperref}
\hypersetup{pdftitle={The mixed equation with framed matching and the Atiyah--Floer conjecture},
  pdfauthor={Aliakbar Daemi and Kenji Fukaya}}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{definition}[equation]{Definition}
\newtheorem{lemma}[equation]{Lemma}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{theorem}[equation]{Theorem}

\newtheorem{remark}[equation]{Remark}

\newtheorem{corollary}[equation]{Corollary}
\newtheorem{example}[equation]{Example}

\providecommand{\widecheck}[1]{\mathord{\mathpalette\AFwidecheck{#1}}}
\newcommand{\AFwidecheck}[2]{%
  \begingroup
  \sbox0{$\mathsurround=0pt#1#2$}%
  \sbox2{$\mathsurround=0pt#1\widehat{\phantom{#2}}$}%
  \rlap{\ifdim\wd0<1em\kern.06em\fi\raisebox{\dimexpr\ht0+\ht2+.37ex\relax}[\ht2][0pt]{%
    \scalebox{1}[-1]{\usebox2}}}%
  \usebox0%
  \endgroup}

\theoremstyle{plain}
\newtheorem{introtheorem}{Theorem}
\newtheorem{introconjecture}[introtheorem]{Conjecture}
\newtheorem{introproposition}{Proposition}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheoremstyle{introremarkstyle}{.5\topsep}{.5\topsep}
  {\normalfont}{}{\normalfont}{.}{.5em}{\textit{\thmname{#1}}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{introremarkstyle}
\newtheorem{introremarkbody}{Remark}
\newenvironment{introremark}
  {\begin{introremarkbody}\pushQED{\qed}}
  {\popQED\end{introremarkbody}}
\theoremstyle{plain}

\theoremstyle{definition}

\newcommand{\mN}{\mathcal N(\Sigma)}
\newcommand{\mS}{\mathfrak q_{\mathrm s}}
\newcommand{\mA}{\mathscr A}

\newcommand{\mZ}{\mathcal Z}
\newcommand{\mQ}{\mathcal Q}
\newcommand{\mT}{\widetilde C}
\newcommand{\mSU}{\mathrm{SU}(2)}
\newcommand{\mSO}{\mathrm{SO}(3)}
\newcommand{\mR}{\mathbb R}
\newcommand{\mZz}{\mathbb Z}
\newcommand{\mHol}{\operatorname{Hol}}
\newcommand{\mAd}{\operatorname{Ad}}
\newcommand{\mU}{U_\partial}
\newcommand{\mK}{\widetilde k}
\newcommand{\mg}{\mathfrak g}
\newcommand{\mD}{\mathfrak D}

\newcommand{\mG}{\mathcal G}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\NN}{\mathcal N}
\newcommand{\ind}{\operatorname{ind}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cA}{\mathcal A}
\newcommand{\cH}{\mathcal H}
\newcommand{\g}{\mathfrak{su}(2)}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ii}{\mathrm i}
\newcommand{\R}{\mathbb R}
\newcommand{\cP}{\mathcal P}
\newcommand{\cV}{\mathcal V}
\newcommand{\Dlin}{\mathfrak d}
\newcommand{\Hess}{\operatorname{Hess}}
\newcommand{\Tan}{\mathrm{tan}}
\newcommand{\per}{\mathfrak p}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbb C}
\newcommand{\HH}{\mathbb H}
\newcommand{\J}{\mathcal J}
\newcommand{\HHH}{\mathcal H}
\newcommand{\m}{m}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cT}{\mathcal T}
\newcommand{\PP}{\mathcal P}
\newcommand{\vphi}{\varphi}
\newcommand{\aux}{\mathrm{fill}}
\newcommand{\fix}{\mathrm{fix}}
\newcommand{\Aug}{\mathrm{aug}}
\newcommand{\Fill}{\mathrm{fill}}
\newcommand{\loss}{\mathcal D}
\newcommand{\work}{\mathcal W}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\gs}{\mathfrak g}
\newcommand{\cN}{\mathcal N}
\newcommand{\cL}{\mathcal L}
\newcommand{\Dcal}{\mathcal D}
\newcommand{\Ubar}{\bar u}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\mix}{\mathrm{mix}}
\newcommand{\av}{\operatorname{av}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\cC}{\mathcal C}
\newcommand{\wN}{\widehat N}

\newcommand{\tocdots}{\unskip\nobreak\hspace{3pt}\leaders\hbox to 5.8pt{\hss.\hss}\hfill\hspace{4pt}}
\makeatletter
\newcommand{\AFcontents}{%
  \begingroup
  \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \fontsize{10}{10.8}\selectfont
  \def\l@section##1##2{%
    \AFgap\gdef\AFgap{\vspace{2.5pt}}%
    {\bfseries\def\numberline####1{\hspace*{0bp}\makebox[17bp][l]{####1}}%
      ##1\hfill ##2\par}}%
  \def\AFgap{}%
  \def\l@subsection##1##2{{%
    \def\numberline####1{\hspace*{16bp}\makebox[26bp][l]{####1}}%
    ##1\tocdots ##2\par}}%
  \def\l@subsubsection##1##2{}%
  \@starttoc{toc}%
  \endgroup}
\makeatother

\newcommand{\AFpenalty}{0}
\newcommand{\AFblock}[4]{%
  \par\penalty\AFpenalty\nointerlineskip
  \hbox to \textwidth{%
    \rlap{\kern-89.28bp\includegraphics[page=#1]{AF-flow.pdf}}%
    \setlength{\unitlength}{1bp}%
    \begin{picture}(0,0)(89.28,-#3)%
      #4%
    \end{picture}\hss}%
  \ignorespaces}
\newcommand{\AFjoin}[1]{\par\penalty0\vskip#1bp plus 1pt minus 1pt\relax}
\makeatletter
\newcommand{\AForigin}[1]{%
  \phantomsection
  \edef\@currentlabel{\ifnum\value{subsubsection}>0 \thesubsubsection\else\thesubsection\fi}%
  \label{original:#1}}
\makeatother
\newcommand{\AFheading}[3]{%
  \refstepcounter{#1}\label{original:sec:#2}%
  \addcontentsline{toc}{#1}{\protect\numberline{#2}#3}}
\newcommand{\AFinsert}[2]{%
  \put(89.28,-#1){\parbox[t]{\textwidth}{\normalsize\setlength{\parindent}{15pt}#2\par}}}
\newcommand{\AFbox}[5]{%
  \put(#1,-#2){\hyperlink{#5}{\phantom{\rule{#3bp}{#4bp}}}}}
\newcommand{\AFstripglue}{\hyperlink{equation.2.30a}{2.30a}}
\newcommand{\AFdetglue}{\hyperlink{equation.2.61a}{2.61a}}
\newcommand{\AFanchor}[2]{\put(89.28,-#1){\hypertarget{#2}{}}}

\begin{document}
\begingroup
\centering
\vspace*{.105\textheight}
{\LARGE\bfseries The mixed equation with framed matching\\[4pt]
and the Atiyah--Floer conjecture\par}
\vspace{1.6em}
{\large Aliakbar Daemi and Kenji Fukaya\par}
\vspace{3.4em}
\begin{minipage}{.88\textwidth}
\setlength{\parindent}{15pt}
{\centering\bfseries Abstract\par}
\vspace{.8em}
\noindent
\lefthyphenmin=3 \righthyphenmin=3
For an oriented integer homology sphere $Y$ equipped with a pointed
Heegaard splitting, we construct a differential graded module over the
standard cellular chain dg-algebra
$C_*^{\mathrm{cell}}(\mathrm{SO}(3);\mathbb{Z})$. We define its
differential by counting holomorphic strips in the extended moduli space
of flat connections on the Heegaard surface, with Lagrangian boundary
conditions determined by the two handlebodies.

We propose and prove a dg-module version of the Atiyah--Floer conjecture
asserting that this dg-module and its gauge theoretic counterpart are
chain homotopy equivalent. The corresponding gauge theoretic dg-module is
an integral lift of the dg-module determined by Fr{\o}yshov's mod-two
instanton operations. For suitably matched regular auxiliary data, we
prove that the gauge theoretic and symplectic dg-modules are isomorphic.
Keeping the symplectic data fixed, we deduce by continuation that the two
dg-modules are chain homotopy equivalent for any regular choice of
auxiliary data. In particular, the symplectic instanton homology group
$SI(Y)$, defined using Lagrangian Floer homology, is isomorphic to
Floer's instanton homology $I(Y)$. This gives a formulation and proof of
the original Atiyah--Floer conjecture.

Our proof follows the approach of our joint work with Maksim Lipyanskiy
on the Atiyah--Floer conjecture for admissible $\mathrm{SO}(3)$-bundles.
We couple the anti-self-duality equation to the pseudo-holomorphic curve
equation by a framed matching condition. We call the resulting system the
\emph{mixed equation}. Counting its solutions gives the dg-module
isomorphism. We also show that this isomorphism identifies the
Chern--Simons filtrations on the two dg-modules.
\end{minipage}\par
\endgroup
\clearpage

\noindent{\Large\bfseries Contents\par}
\vspace{.65em}
\AFcontents
\clearpage
\setlength{\abovedisplayskip}{8.9pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8.9pt plus 2pt minus 3pt}


\begingroup
\lefthyphenmin=3 \righthyphenmin=3
\clubpenalty=7500 \widowpenalty=7500
\section{Introduction}\label{intro}

Floer introduced instanton homology~\cite{Fl} and Lagrangian intersection
homology~\cite{Fl1} by adapting the methods of Morse theory to two
infinite-dimensional settings. In the former case, he applied these
methods to the Chern--Simons functional to associate to any
integer homology sphere $Y$ an invariant $I(Y)$, called the instanton
homology of $Y$. In the latter case, he applied them to the symplectic
action functional to associate, under suitable assumptions, a homology
group to a pair of Lagrangian submanifolds of a symplectic manifold.
This homology group is invariant under Hamiltonian isotopies of either
of the Lagrangians.

Atiyah~\cite{At} speculated that these two theories are related to each
other. To describe his proposal, fix a Heegaard splitting
$Y=H\cup_\Sigma H'$ of an integer homology sphere $Y$ and a basepoint
$y\in\Sigma$. Holonomy identifies the moduli space of flat
$\SU$-connections on $\Sigma$ with the character variety
\[
 \mathcal M(\Sigma)=\operatorname{Hom}\bigl(\pi_1(\Sigma,y),\SU\bigr)/\SU,
\]
where $\SU$ acts by conjugation. The handlebodies $H$ and $H'$ determine
Lagrangians $L(H)$ and $L(H')$ in $\mathcal M(\Sigma)$ consisting of
the conjugacy classes of representations that extend over $H$ and $H'$,
respectively. Thus the intersection
points of $L(H)$ and $L(H')$ are naturally identified with the
critical points of the Chern--Simons functional on $Y$ modulo gauge.

\begin{introconjecture}[Atiyah--Floer]\label{conj:AF}
There is a topological invariant $SI(Y)$ of $Y$, defined as the
Lagrangian Floer homology of $L(H)$ and $L(H')$ in
$\mathcal M(\Sigma)$, which is isomorphic to the instanton homology
of $Y$. That is,
\[
 SI(Y)\cong I(Y).
\]
\end{introconjecture}

We refer to $SI(Y)$ as the \emph{symplectic instanton homology}
of $Y$. The first difficulty in addressing the Atiyah--Floer
conjecture is to give a precise definition of this group. Indeed, both the moduli space $\mathcal M(\Sigma)$ and
the Lagrangians $L(H)$ and $L(H')$ are in general singular.
For splittings of sufficiently large genus, the gauge equivalence
class of the trivial connection belongs to the singular locus of
all three spaces and lies in the intersection of the two Lagrangians.

One way to circumvent the difficulty arising from the singularities
of $\mathcal M(\Sigma)$ is to work with the extended moduli space
of flat connections, introduced independently by Jeffrey~\cite{Je} and
Huebschmann~\cite{Hu}. Choose a closed disc $D\subset\Sigma$ with
$y\in\partial D$ and set $\Sigma^\circ=\Sigma\setminus\operatorname{int}D$.
Let $\gamma$ be the loop based at $y$ that traverses $\partial\Sigma^\circ$
once in its boundary orientation. The open symplectic part of the
extended moduli space is
\[
 \mathcal N(\Sigma)=
 \bigl\{\phi\in\operatorname{Hom}\bigl(\pi_1(\Sigma^\circ,y),\SU\bigr)
       \mid \phi(\gamma)\ne -1\bigr\}.
\]
Each $\phi\in\mathcal N(\Sigma)$ is the based holonomy of a flat
$\SU$-connection on $\Sigma^\circ$ equal to $\log(\phi(\gamma))\,d\tau$
on a collar of $\partial D$, where $\tau\in\R/\Z$ increases in the
boundary orientation of $D$. (Note that the principal branch
$\log\colon\SU\setminus\{-1\}\to\mathfrak{su}(2)$ is well defined.)
Such a connection is unique up to gauge
transformations that are the identity on this collar.
The group $G=\SU/\{\pm1\}\cong\SO$ acts on this smooth symplectic
manifold by conjugation. In the conventions of Subsection~\ref{original:sec:2.1},
this Hamiltonian action and its moment map are given by
\[
 ([h]\cdot \phi)(\alpha)=h\,\phi(\alpha)\,h^{-1},\qquad
 \mu(\phi)=\log\bigl(\phi(\gamma)\bigr)\in\mathfrak{su}(2),
\]
where $h\in\SU$ and $\alpha\in\pi_1(\Sigma^\circ,y)$.
Thus $\mu(\phi)=0$ precisely when $\phi$ factors through $\pi_1(\Sigma,y)$,
so the symplectic quotient is
\[
 \mathcal M(\Sigma)=\mu^{-1}(0)/G.
\]
The representations in $\mu^{-1}(0)$ extending over $H$ form a smooth
$G$-invariant Lagrangian $\Lambda_0(H)$ in $\mathcal N(\Sigma)$.
Define $\Lambda_0(H')$ similarly. Their quotients by $G$ are
$L(H)$ and $L(H')$, respectively.
\par\pagebreak[3]

Motivated by the Atiyah--Floer conjecture, Manolescu and
Woodward~\cite{MW} used the symplectic cut of $\mathcal N(\Sigma)$
and the Lagrangians $\Lambda_0(H)$ and $\Lambda_0(H')$ to define a version
$HSI(Y)$ of symplectic instanton homology and conjectured that
it is isomorphic over $\mathbb Q$ to a version of instanton
homology defined by Donaldson (see Remark~\ref{intro:HSI} below).
They perturb the Lagrangians to intersect transversely and use the
individual intersection points as generators. For a fixed Heegaard
splitting, Cazassus~\cite{Caz} constructed an $\SU$-equivariant
version with $\Z/2$ coefficients. (See also~\cite{DF} for a different
approach to equivariant symplectic instanton homology.) One expects
these equivariant theories to correspond to equivariant versions
of instanton homology. In general, neither $HSI(Y)$ nor its
equivariant refinements are expected to agree with $I(Y)$.

In the first part of
\cite[Conjecture~5.9]{DF}, we proposed a precise formulation of the
Atiyah--Floer conjecture, and our first theorem proves this
formulation.

\begin{introtheorem}\label{intro:AF}
Let $Y$ be an oriented integer homology sphere with a Heegaard
splitting
\[
 Y=H\cup_\Sigma H'.
\]
There is a $\Z/8$-graded abelian
group $SI(Y)$ defined by counting holomorphic strips in
$\mathcal N(\Sigma)$ with boundary on $G$-invariant perturbations
of $\Lambda_0(H)$ and $\Lambda_0(H')$. The generators are the free
intersection orbits and the differential counts rigid strips modulo
translation and the diagonal $G$-action. Furthermore, there is an
isomorphism of graded abelian groups
\[
 SI(Y)\cong I(Y).
\]
\end{introtheorem}

Since $I(Y)$ is an invariant of the oriented homeomorphism type
of $Y$, the isomorphism class of $SI(Y)$ is independent of the
splitting and the auxiliary data. The boundary of each strip lies
in $\mu^{-1}(0)$, but its interior need not. Thus a comparison with
a Floer theory defined directly on the singular quotient
$\mathcal M(\Sigma)$, as in Conjecture~\ref{conj:AF}, would require
a separate argument.

\subsection*{A dg-module refinement and the Chern--Simons filtration}\label{intro:algebra}

Soon after Floer introduced instanton homology, it was realized that
$I(Y)$ captures only part of the information that instanton
theory associates to an integer homology sphere $Y$. The additional
structure arises from the $\SO$-action given by changing a framing
at a point of $Y$. For instance, the connected sum formula for
instanton homology involves a point operator and maps counting
instantons to and from the trivial connection~\cite{Fu}. These
operations also play an important role in the study of Donaldson
invariants of closed $4$-manifolds cut along $Y$~\cite{AB,Don,Fr1}.

One can organize this information into a dg-module over the
cellular chain dg-algebra
\[
 \mA:=C_*^{\mathrm{cell}}(\SO;\Z).
\]
We use the standard cell decomposition of $\SO\cong\mathbb{RP}^3$
with one cell in each dimension from zero to three. The one-skeleton
consists of the rotations about a fixed axis, and the two-skeleton
consists of the rotations about axes in a fixed plane containing
this axis. Denote the oriented cells by $1,\chi_1,\chi_2,\chi_3$,
where $1$ is the identity and $|\chi_i|=i$. Group multiplication
induces the product on $\mA$. With appropriate orientations,
\[
  \partial_{\mA}\chi_2=2\chi_1,\qquad
  \chi_1\chi_2=-\chi_2\chi_1=\chi_3.
\]
The remaining cellular boundaries and all other products of
positive-dimensional cells vanish.

Floer's instanton homology group $I(Y)$ is the homology of a $\Z/8$-graded chain complex
$(C(Y),d_1)$ generated by the irreducible critical points of a
(suitably perturbed) Chern--Simons functional modulo gauge.
We write $|x|\in\Z/8$ for the grading of a homogeneous element
$x\in C(Y)$. Keeping
a framing at $y\in Y$ replaces each such critical point by a free
$\SO$-orbit, where the $\SO$-action is given by changing the framing.
Furthermore, the trivial connection $\theta$ provides a fixed point
of this action.
Taking cellular chains of these orbits gives the graded left
$\mA$-module
\[
 \begin{aligned}
 \widetilde C(Y)
   &= (\mA\otimes_{\Z} C(Y))\oplus\Z\theta\\
   &= C(Y)\oplus\chi_1 C(Y)\oplus\chi_2 C(Y)
        \oplus\chi_3 C(Y)\oplus\Z\theta .
 \end{aligned}
\]
Here $\mA$ acts by left multiplication on the first factor of the
tensor product and by the augmentation on $\Z\theta$. In particular,
$\chi_i\theta=0$ for $i>0$. We set $|\theta|=0$ and
$|\chi_i x|=|x|+i$.

To define the differential on $\widetilde C(Y)$, we use $d_1$
together with five additional homomorphisms (see~\cite{Fr,DMES}).
We denote these six maps by
\[
 d_i:C_j(Y)\longrightarrow C_{j-i}(Y)\quad (1\leq i\leq 4),
 \qquad
 \delta_1:C_1(Y)\longrightarrow\Z,\qquad
 \delta_4:\Z\longrightarrow C_4(Y),
\]
where $\delta_1$ is extended by zero in the other degrees.
We place $\Z$ in degree zero and use the subscript $i$ to indicate
that the corresponding map has degree $-i$ modulo eight.
With respect to the above decomposition
of $\widetilde C(Y)$, the differential of degree $-1$ is given by
\[
 \widetilde d =
 \begin{pmatrix}
 d_1      & 0    & 0             & 0    & 0\\
 d_2      & -d_1 & 2\,\mathrm{id}& 0    & 0\\
 d_3      & 0    & d_1           & 0    & 0\\
 d_4      & -d_3 & -d_2          & -d_1 & \delta_4\\
 \delta_1 & 0    & 0             & 0    & 0
 \end{pmatrix}.
\]
For homogeneous $a$ the differential satisfies the Leibniz relation
\[
 \widetilde d(a\xi)=(\partial_{\mA}a)\xi
                    +(-1)^{|a|}a\,\widetilde d\xi .
\]
In particular, the entry $2\,\mathrm{id}$ comes from the degree-two attaching
map of the two-cell of $\SO$.

The maps $d_1$, $\delta_1$ and $\delta_4$ are defined by signed
counts of isolated perturbed instantons on $\R\times Y$ modulo translation.
For $d_1$ both limits are irreducible. For $\delta_1$ the outgoing
limit is $\theta$, and for $\delta_4$ the incoming limit is $\theta$.
The three-dimensional stabilizer of $\theta$
accounts for the degree of $\delta_4(1)$.
To define $d_i$ for $i=2,3,4$, we impose additional constraints
to cut down higher-dimensional moduli spaces of instantons with
irreducible limits.
These signed counts give an integral lift of Fr{\o}yshov's
mod-two construction~\cite[Section~6]{Fr}. With compatible choices,
$d_2$, $d_3$ and $d_4$ reduce modulo two to his operations $v_2$,
$v_3$ and $\phi$, respectively (Lemma~\ref{so:mod-two}).
Proposition~\ref{so:gauge-square} gives $\widetilde d^2=0$.

We refer the reader to~\cite{DMES} for a systematic treatment of
instanton dg-modules and their behavior under connected sums.

The notation $(\widetilde C(Y),\widetilde d)$ suppresses the
dependence of the gauge theoretic dg-module on auxiliary data.
We choose a Riemannian metric on $Y$, a basepoint $y\in Y$ and a
sufficiently small regular perturbation of the Chern--Simons
functional. We also choose a framing of each irreducible critical
point and a generator of the orientation line at each critical
point. The constraints defining $d_2,d_3$ and $d_4$ involve two
sections of the rank-three bundle associated to the basepoint
fibration. For $d_4$ we also choose how to interpolate between the
constraints as the two marked points move apart. The following
proposition is a consequence of Theorem~\hyperlink{equation.2.73}{2.73}.

\begin{introproposition}\label{intro:gauge}
The $\Z/8$-graded $\mA$-linear chain homotopy type of
$(\widetilde C(Y),\widetilde d)$ is an invariant of the oriented
integer homology sphere $Y$.
\end{introproposition}
\noindent
More precisely, let $(M_0,D_0)$ and $(M_1,D_1)$ be the dg-modules
obtained from two choices of auxiliary data as in Definition~\ref{so:gauge-module}.
There are degree-zero $\mA$-linear chain maps $f\colon M_0\to M_1$
and $g\colon M_1\to M_0$ and degree-one maps $K_i\colon M_i\to M_i$
such that
\[
 gf-\mathrm{id}_{M_0}=D_0K_0+K_0D_0,\qquad
 fg-\mathrm{id}_{M_1}=D_1K_1+K_1D_1.
\]
The homotopies are graded $\mA$-linear, that is,
$K_i(ax)=(-1)^{|a|}aK_i(x)$ for homogeneous $a\in\mA$.
Writing $\theta$ for the trivial connection in both modules, we
can choose $f$ and $g$ so that $\theta$ has coefficient $1$ in both
$f(\theta)$ and $g(\theta)$.

For the symplectic analogue, fix a pointed Heegaard splitting
$\mathfrak H=(\Sigma,y;H,H')$. Choose small cylinder perturbations
$h$ and $h'$ on the two handlebodies as in Proposition~\ref{handle:regular}.
The resulting $G$\nobreakdash-invariant Lagrangians $\Lambda_h(H)$ and
$\Lambda_{h'}(H')$ intersect cleanly in finitely many free
$G$-orbits and the fixed point $\theta$. Let $C_S(\mathfrak H)$
be the free abelian group generated by the free orbits.

Replacing instantons by holomorphic strips in $\mathcal N(\Sigma)$
in the six counts above gives a dg-module
$(\widetilde C_S(\mathfrak H),\widetilde d^S)$ over $\mA$.
The auxiliary data include the pointed Heegaard splitting
$\mathfrak H$, the perturbations $h$ and $h'$, a regular path of $G$-invariant
compatible almost complex structures as in Subsection~\ref{original:sec:2.3},
representatives of the free orbits and generators of the orientation
lines. As on the gauge theoretic side, we choose two sections and
an interpolation for the marked-point constraints. Of these choices,
only $\mathfrak H$ appears in the notation.
We denote the components of $\widetilde d^S$ by
$d_i^S$ for $1\leq i\leq 4$ and $\delta_i^S$ for $i=1,4$.
By Proposition~\ref{strip:square}, $(\widetilde d^S)^2=0$. The homology of
$(C_S(\mathfrak H),d_1^S)$ is $SI(Y)$.

We formulate a generalization of the Atiyah--Floer conjecture as the
assertion that
these two dg-modules are $\mA$-linearly chain homotopy equivalent.
To compare the two dg-modules, we perturb the Chern--Simons
functional on $Y$ by the sum of the two handlebody perturbations.
Restriction to $\Sigma$ identifies the framed critical points with
$\Lambda_h(H)\cap\Lambda_{h'}(H')$ by~(\ref{gauge:restriction}). Proposition~\ref{gauge:regular}
allows us to achieve regularity for the instanton counts without
changing this intersection. We prove the following stronger statement.

\begin{introtheorem}\label{intro:main}
Let $\mathfrak H$ be a pointed Heegaard splitting of an oriented
integer homology sphere $Y$. For matched regular data as in Theorem~\ref{cmp:comparison},
there is an isomorphism of $\Z/8$-graded left dg-modules over $\mA$
\[
 F:(\widetilde C(Y),\widetilde d)\longrightarrow
   (\widetilde C_S(\mathfrak H),\widetilde d^S).
\]
The coefficient of $\theta$ in $F(\theta)$ is $1$.
In particular, for such data the $\Z/8$-graded $\mA$-linear chain
homotopy type of $(\widetilde C_S(\mathfrak H),\widetilde d^S)$
depends only on the oriented homeomorphism type of $Y$.
\end{introtheorem}

In proving Theorem~\ref{intro:main}, we use the mixed equation and the
orientations of the instanton moduli spaces to orient the moduli spaces
of holomorphic strips. With these induced orientations, Theorem~\ref{cmp:comparison}
gives the isomorphism $F$. In Subsections~\ref{gl:period} and~\ref{gl:insertion} we compare these
orientations with those chosen independently on the symplectic side
(see Corollary~\ref{gl:integral}). Only this comparison requires the computation
of the period sign in Proposition~\ref{gl:positive-period}. By Corollary~\ref{gl:irreducible},
Theorem~\ref{intro:AF} holds for either sign.

To deduce Theorem~\ref{intro:AF} from Theorem~\ref{intro:main}, observe that
\[
 \chi_3\widetilde C(Y)=\chi_3 C(Y),\qquad
 \widetilde d(\chi_3x)=-\chi_3d_1x.
\]
Thus the image of multiplication by $\chi_3$ is isomorphic to
$(C(Y),d_1)$ with the grading shifted up by three and the sign
of the differential reversed. The same observation applies to
$(C_S(\mathfrak H),d_1^S)$ on the symplectic side. Since $F$ is
$\mA$-linear, it identifies these two subcomplexes. Removing the
common grading shift and taking homology gives an isomorphism
$I(Y)\to SI(Y)$, also denoted by $F$.

As explained in Subsection~\ref{original:sec:2.5}, tensoring $F$ over $\mA$ with
a semifree resolution of the trivial right $\mA$-module $\Z$
identifies the two equivariant homology groups as modules over
$H^*(B\SO;\Z)$. Over $\mathbb Q$ we can also compare the three
versions of equivariant instanton homology used by the first author
to define the homology cobordism invariant $\Gamma_Y$~\cite{Dae}.
Two of them, $\widehat I_*(Y)$ and $\widecheck I_*(Y)$, are
essentially Donaldson's equivariant theories~\cite[Section~7.3.4]{Don}.

Following~\cite[Section~4.2]{DS1}, let
$M=\widetilde C(Y)\otimes_{\Z}\mathbb Q$, $R=\mathbb Q[x]$ and
$L=\mathbb Q((x^{-1}))$. Since $|\chi_3|=3$, we set $|x|=-4$ so that
$\partial=x\chi_3-\widetilde d$ has degree $-1$. The complexes for
$\widehat I_*(Y)$ ($I$-from), $\widecheck I_*(Y)$ ($I$-to)
and $\overline I_*(Y)$ ($I$-bar) are
\[
 \widehat C=(R\otimes_{\mathbb Q} M,\partial),\qquad
 \widecheck C=((L/R)\otimes_{\mathbb Q} M,-\partial),\qquad
 \overline C=(L\otimes_{\mathbb Q} M,\partial).
\]
The grading sign $\xi\mapsto(-1)^{|\xi|}\xi$ identifies the quotient
$\overline C/\widehat C$ with $\widecheck C$. The resulting exact
triangle is displayed below, with the maps labeled as
in~\cite[Subsection~2.3]{Dae}.

To relate these complexes to those of~\cite{Dae}, put
$C=C(Y)\otimes_{\Z}\mathbb Q$. Cancelling
$2\,\mathrm{id}\colon\chi_2 C\to\chi_1 C$ in $M$ leaves
$C\oplus\chi_3 C\oplus\mathbb Q\theta$ with differential
\[
 (a,b,r)\longmapsto (d_1a,Ua-d_1b+\delta_4(r),\delta_1(a)),
 \qquad U=d_4+\tfrac12 d_2^2 .
\]
Indeed, the first summand embeds by $a\mapsto a-\tfrac12\chi_2d_2a$,
and the cancellation commutes with multiplication by $\chi_3$.
In particular $d_1U-Ud_1=\delta_4\delta_1$. With $U$ in place of $v$,
the chain homotopy equivalences of~\cite[Section~4.3]{DS1} identify
this triangle with the one given by the small complexes
of~\cite[Subsection~2.3]{Dae} with $D_1=\delta_1$ and $D_2=\delta_4$.
Here we use the identification of $U$ with the point class operator,
as it is explained in~\cite{DMES}. On the symplectic side we use the same
constructions with $\widetilde d^S$ in place of $\widetilde d$.
Since $F$ commutes with $\chi_3$, it intertwines the differentials
and the maps in the exact triangles.

The following can be regarded as an equivariant version of the
Atiyah--Floer conjecture (cf.\ the second part of~\cite[Conjecture~5.9]{DF}).

\begin{introcorollary}\label{intro:equivariant}
For any oriented integer homology sphere $Y$,
the map $F$ of Theorem~\ref{intro:main} induces an isomorphism
of exact triangles of $\mathbb Q[x]$-modules
\[
\begin{CD}
\widecheck I_*(Y) @>{j_*}>> \widehat I_*(Y) @>{p_*}>> \overline I_*(Y) @>{i_*}>> \widecheck I_*(Y)\\
@V{\cong}VV @V{\cong}VV @V{\cong}VV @V{\cong}VV \\
\widecheck{SI}_*(Y) @>{j_*^S}>> \widehat{SI}_*(Y) @>{p_*^S}>> \overline{SI}_*(Y) @>{i_*^S}>> \widecheck{SI}_*(Y).
\end{CD}
\]
\end{introcorollary}

\begin{introremark}\label{intro:HSI}
We expect that the symplectic instanton homology of Manolescu and
Woodward satisfies
\[
 HSI(Y)\otimes_{\Z}\mathbb Q\cong\mathbb Q
\]
for any integer homology sphere $Y$. Indeed, a further small Hamiltonian
perturbation determined by a Morse function on each free $G$-orbit
should allow us to identify $HSI(Y)\otimes_{\Z}\mathbb Q$ with the
homology of $(\widetilde C_S(\mathfrak H)\otimes_{\Z}\mathbb Q,\widetilde d^S)$.
By Theorem~\ref{intro:main}, this would identify $HSI(Y)\otimes_{\Z}\mathbb Q$
with the version of instanton homology introduced by
Donaldson~\cite[Section~7.3.3]{Don}, as conjectured
in~\cite[Conjecture~1.2]{MW}. To see why this group is one-dimensional,
observe that $\widehat C/x\widehat C=(M,-\widetilde d)$.
In the small complexes, $\operatorname{im}j_*$ is Fr{\o}yshov's
reduced instanton homology up to a grading shift
(see~\cite[Definition~1]{Fr1}). The action of $x$ on this image
is induced by $U$ and is invertible by~\cite[Theorem~10]{Fr1}.
Moreover, $\widehat I_*(Y)/\operatorname{im}j_*\cong\operatorname{im}p_*$
is a finitely generated torsion-free $\mathbb Q[x]$-module of rank
one. Indeed, it lies in $\overline I_*(Y)\cong L$ and $p_*$ becomes
an isomorphism after extending scalars from $R$ to $L$.
Thus multiplication by $x$ on $\widehat I_*(Y)$ is injective with
one-dimensional cokernel. The long exact sequence for multiplication
by $x$ on $\widehat C$ gives $H_*(M,\widetilde d)\cong\mathbb Q$.
More generally, for any rational homology sphere $Y$ we expect
$\dim_{\mathbb Q}(HSI(Y)\otimes_{\Z}\mathbb Q)=|H_1(Y;\Z)|$, and
we expect that a surgery exact triangle argument can be used to prove this.
\end{introremark}

\begingroup
\spaceskip=.25em plus .15em minus .095em\relax
\looseness=-1
The integer-graded lifts of both dg-modules carry real-valued
Chern--Simons filtrations (\emph{CS-filtrations}).
On the gauge theoretic side the level of a generator is a lift of
the Chern--Simons value of the nearby component of the unperturbed
flat moduli space. On the symplectic side we use the normalized area
of a cap at the corresponding component of
$\Lambda_0(H)\cap\Lambda_0(H')$ (Definitions~\ref{cs:gaugedef} and~\ref{cs:areadef}).
The Chern--Simons filtration, especially on the gauge theoretic side,
has had many applications in low dimensional topology. For instance,
Furuta~\cite{Fur} and Fintushel--Stern~\cite{FS} used the Chern--Simons
values of flat connections to show that the Brieskorn spheres
$\Sigma(2,3,6k-1)$, $k\geq 1$, are linearly independent in the homology
cobordism group. The filtration has also been used to obstruct simply
connected homology cobordisms~\cite{Dae}, to exhibit examples of integer
homology spheres not bounding a definite $4$-manifold~\cite{NST}
and to rule out purely cosmetic surgeries with slopes $\pm 1/n$
on nontrivial knots in $S^3$~\cite{DLME}. In Subsections~\ref{cs:filtration} and~\ref{cs:change} we
prove the following refinement of Theorem~\ref{intro:main}.
\par\endgroup

\begin{introtheorem}\label{intro:CS}
For sufficiently small compatible perturbations, the isomorphism $F$
of Theorem~\ref{intro:main} lifts to an isomorphism of integer-graded
dg-modules that identifies the CS-filtrations. In particular, the
isomorphism $SI(Y)\cong I(Y)$ of Theorem~\ref{intro:AF} respects
the induced filtrations on the integer-graded lifts of the two
homology groups.
\end{introtheorem}
\noindent
The common filtered chain homotopy type is an invariant of $Y$
by Theorem~\ref{cs:continuation}. For the comparison with the filtered gauge
theoretic dg-module of~\cite{DMES}, see the beginning of
Subsection~\ref{cs:gaugefirst}.

\subsection*{Mixed equation and an outline of the proof of the main theorem}\label{intro:mixed}

In joint work with Lipyanskiy~\cite[Theorem~2]{DFL2},
we used the \emph{mixed equation} to prove a version of the
Atiyah--Floer conjecture for an admissible $\SO$-bundle $E$ over
a closed oriented $3$-manifold $Y$. We showed that the instanton
homology $I(Y,E)$ is isomorphic to its symplectic counterpart
$SI(Y,E)$. (To define $SI(Y,E)$, we need to fix an admissible splitting
of $(Y,E)$ for which the associated Lagrangians are embedded.)
The differentials defining $I(Y,E)$ and $SI(Y,E)$ count solutions of
the anti-self-duality (ASD) equation and the pseudo-holomorphic
curve equation, respectively. In~\cite{DFL1,DFL2}, we coupled these two
equations in the form of the mixed equation with a matching condition
along a line. By counting isolated solutions of this equation, we
constructed a chain map inducing the isomorphism $I(Y,E)\to SI(Y,E)$.

In the present paper, we again use a version of the mixed equation
to prove Theorems~\ref{intro:AF} and~\ref{intro:main}. Since the
pseudo-holomorphic curves now take values in the extended moduli
space $\mathcal N(\Sigma)$, we need to modify the matching condition
in the mixed equation of~\cite{DFL1,DFL2}.
To describe the local model of the mixed equation,
let $B$ be an open disc centered at the origin in the
$(s,t)$-plane. We call the vertical diameter
$U=B\cap\{s=0\}$ the \emph{matching line} and orient it by increasing
$t$. Let $B_-=B\cap\{s\leq 0\}$ and $B_+=B\cap\{s\geq 0\}$
be the left and right half-discs. We give $B_-\times\Sigma$ the
product metric and orientation.
Fix a $G$-invariant almost complex structure $J$ on
$\mathcal N(\Sigma)$ compatible with its symplectic form.
We are interested in pairs of a connection $A$ on the trivial
$\SU$-bundle over $B_-\times\Sigma$ and a map
$u\colon B_+\to\mathcal N(\Sigma)$ that~satisfy
\begin{equation}\label{intro:local-equation}
 F_A^+=0\quad\text{on }B_-\times\Sigma,\qquad
 \partial_su+J(u)\partial_t u=0\quad\text{on }B_+ .
\end{equation}
For a solution of the mixed equation in~\cite{DFL2}, the restriction
of $A$ to each slice
$\{(0,t)\}\times\Sigma$ is flat and $u(0,t)$
is its gauge equivalence class. Here $\phi=u(0,t)$ lies
in the extended moduli space and $\mu(\phi)$ need not vanish.

For the disc $D\subset\Sigma$ chosen above, a \emph{matching
frame} $k$ trivializes the bundle over $U\times D$. On each slice
we require $A$ to be flat on $\Sigma\setminus\operatorname{int}D$
and its holonomies based at $y$, computed in the frame $k$, to
agree with those of $\phi$. In this frame we impose
\begin{equation}\label{intro:matching-frame}
 A|_{U\times D}=\mu(\phi)\rho+\Phi_D\,dt,\qquad
 \int_D\Phi_D(t,\cdot)\,d\rho=0,
\end{equation}
where $\rho=f(r)d\tau$ in polar coordinates $re^{2\pi i\tau}$ on
$D$, with $f$ smooth and nondecreasing, zero near the center and one near the boundary.
Thus the curvature on each disc is $\mu(\phi)\,d\rho$.

We prove our main theorems by counting solutions of a global version of
the mixed equation. To show that these counts define
chain maps, we prove that the linearization is Fredholm, establish
regularity and compactness for the moduli spaces, and study removal
of singularities along the matching line.

To state our first result about the properties of the solutions of
the mixed equation, define the energy of a solution $(A,u,k)$ on
the disc $B$ by
\[
 E(A,u)=\int_{B_-\times\Sigma}|F_A|^2+\int_{B_+}|du|^2.
\]
The following theorem gives a local compactness result about the
solutions of the mixed equation.
\begin{introtheorem}\label{intro:localcompact}
Let $(A_n,u_n,k_n)$ be a sequence of smooth solutions of the local
mixed equation with uniformly bounded energy. Suppose that the images
of the maps $u_n$ lie in a fixed compact subset of $\mathcal N(\Sigma)$.
Then there is a finite set $Z\subset B$ such that a subsequence
converges smoothly modulo gauge on compact subsets over $B\setminus Z$,
including up to the matching line. The limit satisfies the same
framed matching condition on $U\setminus Z$.
\end{introtheorem}
\noindent
This is Theorem~\ref{loc:thm:local}, which relies on the local energy quantization
result of Theorem~\ref{loc:quantization}.

Consider now a solution over $B\setminus\{0\}$. On the gauge
theoretic side we omit the entire fiber $\{0\}\times\Sigma$.
Even if $A$ and $u$ extend smoothly across the puncture, the matching
frame may have a jump there. To measure this jump, let $P_r(z)$
denote parallel transport by $A$ along the semicircle of radius $r$
in $B_-\times\{z\}$ from $(0,r,z)$ to $(0,-r,z)$. Expressing this
transport in the matching frames at the endpoints gives the
gauge-invariant map
\[
 H_r(z)=k(-r,z)P_r(z)k(r,z)^{-1},\qquad z\in D.
\]
\begin{introtheorem}\label{intro:removal}
Let $(A,u,k)$ be a smooth finite-energy solution over
$B\setminus\{0\}$ with $u$ taking values in a compact subset of
$\mathcal N(\Sigma)$. As $r\to0$, the maps $H_r$ converge in
$L^2_1(D)$ to a constant $H_0\in\SU$. The triple extends smoothly
across the puncture modulo gauge if and only if $H_0=1$.
If $H_0=-1$, changing the sign of $k$ on one component of
$U\setminus\{0\}$ gives a triple that extends smoothly modulo gauge.
\end{introtheorem}
\noindent
The convergence statement follows from Proposition~\ref{loc:prop:jump} and the
removal criterion is Theorem~\ref{loc:thm:removal}. For example, let $A$ be the
trivial connection and $u$ the constant
map whose value is the trivial representation in $\mathcal N(\Sigma)$.
Let $k$ be $1$ for $t>0$
and a fixed $g\in\SU$ for $t<0$. This solution has zero energy,
yet $H_r(z)=g$ for every $r$ and $z$. Thus the triple extends
smoothly modulo gauge only when $g=1$.

For generators $\alpha$ of $C(Y)$ and $\beta$ of $C_S(\mathfrak H)$,
we define a global version of the mixed equation in Subsection~\ref{cmp:quintuple}
and we write $\mathbf{M}(\alpha,\beta)_j$ for the space of solutions
of this equation with expected dimension $j$.
In applying Theorem~\ref{intro:localcompact} to this global problem, we
must therefore rule out nonremovable singularities on the matching
line. If the matching frame of the limit has a jump, at least one
period of energy concentrates at that point (Proposition~\ref{loc:prop:period}).
We compute the index of the linearized mixed equation allowing a
noncentral jump and its location to vary (Theorem~\ref{lin:jumpthm}). Even with
these parameters, the index drops by at least eight at each jump
(Proposition~\ref{gc:budget}). Transversality then excludes such jumps in
dimensions zero and one (Lemma~\ref{gc:numeric}).

\begin{introtheorem}\label{intro:globalcompact}
The moduli spaces $\mathbf{M}(\alpha,\beta)_j$ satisfy the following properties.
\makeatletter\@beginparpenalty=10000\relax\makeatother
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\setlength{\itemsep}{2pt}
\setlength{\parskip}{0pt}
\item At any smooth representative of a point of $\mathbf{M}(\alpha,\beta)_j$,
the linearized mixed equation with the linearized matching condition
is Fredholm of index $j$ modulo infinitesimal gauge transformations
and the infinitesimal action of $G$ by simultaneous rotation.
\item We can choose arbitrarily small perturbations so that, for every
$j\leq 4$, the space $\mathbf{M}(\alpha,\beta)_j$ is cut out transversely
and hence admits a smooth manifold structure of dimension $j$. In parts \textup{(iii)--(v)}
we assume that such perturbations have been fixed.
\item For $j=0,1$, the images of the maps $u$ lie in a common compact
subset of $\mathcal N(\Sigma)$.
\item The space $\mathbf{M}(\alpha,\beta)_0$ is finite.
\item The space $\mathbf{M}(\alpha,\beta)_1$ compactifies to an oriented
one-manifold $\mathbf{M}^{+}(\alpha,\beta)_1$ with boundary
\[
\begin{aligned}
 \partial\mathbf{M}^{+}(\alpha,\beta)_1
  ={}&\coprod_{\gamma\in\mathfrak C^*}
         \breve M_G(\alpha,\gamma)_0\times \mathbf{M}(\gamma,\beta)_0\\
 &{}\sqcup\coprod_{\gamma\in\mathfrak C^*}
       -\big(\mathbf{M}(\alpha,\gamma)_0\times\breve M_S(\gamma,\beta)_0\big).
\end{aligned}
\]
Here $\mathfrak C^*$ is the common set of irreducible generators.
The spaces $\breve M_G(\alpha,\beta)_j$ and $\breve M_S(\alpha,\beta)_j$
are the moduli spaces of unframed instantons and of strips modulo
$G$, respectively. In both cases we also divide by translation, and
$j$ is the expected dimension of the quotient.
Each pair occurs with multiplicity one.
\end{enumerate}
\end{introtheorem}
\noindent
A more precise version of (i) is given in Theorem~\ref{cmp:fred}, with the
end conditions of Subsection~\ref{cmp:spaces} (see also~(\ref{cmp:reduced})). We prove (i) in \S\S\ref{sec:slice}--\ref{sec:global}
and (ii) in \S\ref{tr:choice} (Proposition~\ref{gc:reg}). Lemma~\ref{gc:confine} and
Theorem~\ref{gc:ordinary} in \S\ref{gc:unmarked} give (iii) and (iv). For (v) we also use
Proposition~\ref{cmp:unmarked}, proved in \S\ref{gl:free}.

Define $f_0\colon C(Y)\to C_S(\mathfrak H)$ by the signed count
\[
 \langle f_0\alpha,\beta\rangle=\#\mathbf{M}(\alpha,\beta)_0.
\]
Counting the two types of boundary points gives $f_0d_1=d_1^Sf_0$.
By Propositions~\ref{cmp:index} and~\ref{cmp:filtration}, there is a real-valued function $\ell$
on the common generators such that $\ell(\alpha)>\ell(\beta)$ for
every nonempty $\mathbf{M}(\alpha,\beta)_0$ unless $\alpha=\beta$,
in which case the constant mixed solution gives the unique point.
Thus $f_0$ is triangular with diagonal entries $\pm1$, proving
Theorem~\ref{intro:AF}. To complete $f_0$ to the dg-module isomorphism
$F$ of Theorem~\ref{intro:main}, we count mixed solutions with one
trivial end and cut down higher-dimensional moduli spaces by constraints
at one or two moving marked points (Theorem~\ref{cmp:comparison} in \S\ref{cmp:modules}).

\subsection*{Previous work and related constructions}

Taubes's work on the Casson invariant~\cite{Ta1} can be regarded
as the first step toward the Atiyah--Floer conjecture. He proved
a decategorified version of Conjecture~\ref{conj:AF} by identifying
the Euler characteristic of $I(Y)$ with the signed count of
irreducible intersection points of $L(H)$ and $L(H')$ after
perturbation. Both are equal to twice the Casson invariant of $Y$.

Shrinking the $\Sigma$ factor in $\R\times[0,1]\times\Sigma$
formally reduces the ASD equation to the Cauchy--Riemann equation
for maps to the smooth locus of the moduli space of flat connections
on $\Sigma$. This limiting picture was one of the motivations for
Conjecture~\ref{conj:AF}, proposed by Atiyah~\cite[Section~5]{At}.
Atiyah described
the limit by stretching the neck of $Y$ along the Heegaard surface.
For mapping tori and $\SO$-bundles nontrivial on the fiber,
Dostoglou and Salamon~\cite{DoS} used the adiabatic limit to identify
instanton Floer homology with the fixed point Floer homology of the
symplectomorphism induced by the monodromy.

Yoshida~\cite{Yo} and Lee and Li~\cite{LL} studied the original
conjecture for homology spheres. Wehrheim~\cite{We} proposed an intermediate
theory, instanton Floer homology with Lagrangian boundary conditions,
which was later developed in their joint work with Salamon~\cite{SW}. Building~on~work~of
Wehrheim and Woodward~\cite{WW}, Duncan~\cite{Du} studied a quilted
version of the conjecture. For admissible bundles, the second author~\cite{Fu1}
proposed studying the ASD equation for a degenerate metric.

Lipyanskiy~\cite{Lip} introduced the mixed equation, whose analytical
properties were studied further in~\cite{DFL1}. In~\cite{DFL2},
the authors and Lipyanskiy used the mixed equation to prove the
Atiyah--Floer conjecture for admissible $\SO$-bundles, assuming
that the Lagrangians associated to the chosen admissible splitting
are embedded. This generalizes the mapping torus result of Dostoglou
and Salamon~\cite{DoS} (see~\cite[Corollary~2]{DFL2}).

The philosophy behind the Atiyah--Floer conjecture has proved useful
in other contexts. Applied to the Seiberg--Witten equations, it
motivated Ozsv\'ath and Szab\'o's definition of Heegaard Floer
homology~\cite{OS} (see~\cite{Lee} for the heuristic argument).
Kutluhan, Lee and Taubes~\cite{KLT} later proved the equivalence
with monopole Floer homology (see also~\cite{CGH,Ta}).
Heegaard Floer homology is a version of Lagrangian Floer homology
for a pair of Lagrangian tori in a symmetric product of the Heegaard
surface, and such symmetric products also play a central role in
Perutz's construction of Lagrangian matching invariants for broken
fibrations on $4$-manifolds~\cite{Pe}.
Perutz conjectured that these invariants agree with the
Seiberg--Witten invariants.
Motivated by the Atiyah--Floer conjecture,
Hedden, Herald and Kirk~\cite{HHK} studied a model for singular
instanton knot homology using immersed curves in the pillowcase,
the traceless $\SU$ character variety of the four-punctured sphere.
Inspired by the same conjecture, Abouzaid and Manolescu~\cite{AM}
defined a model for
$\mathrm{SL}(2,\mathbb C)$ Floer homology using a perverse sheaf
on the intersection of the complex Lagrangians associated to a
Heegaard splitting.

The Atiyah--Floer conjecture has also influenced developments in
higher-dimensional gauge theory.
In S\'a~Earp and Walpuski's construction of $G_2$-instantons on
twisted connected sums~\cite{SEW}, a K3 surface plays the role of
the Heegaard surface.
For a Calabi--Yau threefold degenerating into two Fano threefolds
meeting along a K3 surface, Bousseau~\cite[Conjecture~2.15]{Bo},
following a suggestion of Richard Thomas, formulated a categorical
analogue of the Atiyah--Floer conjecture relating holomorphic
Chern--Simons theory on the threefold to holomorphic Floer theory
for the two Lagrangians obtained by restriction to the K3 surface.

\vspace{-5.5pt}
\subsection*{Outline}

In \S\ref{original:5} we construct the symplectic and gauge theoretic dg-modules,
prove Proposition~\ref{intro:gauge} and define the two Chern--Simons
filtrations. In \S\ref{cmp:section} we introduce the mixed equation with framed
matching and prove Theorems~\ref{intro:AF}, \ref{intro:main}
and~\ref{intro:CS}, using the analytical results of the remaining
sections. In \S\ref{lin:section} we establish the Fredholm property, compute the relative index
and prove regularity at the constant solutions. Theorems~\ref{intro:localcompact}
and~\ref{intro:removal} on local compactness and removability of
singularities are proved in \S\ref{original:120}, where we also establish compactness
for the mixed moduli
spaces with and without marked points.
In \S\ref{tr:section} we construct perturbations and prove transversality.
Finally, in \S\ref{gl:section} we prove the gluing results, including the boundary
formula in Theorem~\ref{intro:globalcompact}, and compare orientations.

\vspace{-5.5pt}
\subsection*{Acknowledgements}

We thank Tom Mrowka for helpful conversations. The first author was
partially supported by NSF Grants DMS-2609113 and DMS-2208181
and by a Simons Fellowship in Mathematics.
The second author was partially supported by the Simons Collaboration on
Homological Mirror Symmetry and the National Recruitment Program
for High-level Overseas Talents of the People's Republic of China.
The first author is grateful to the Simons Foundation for arranging access to the
ChatGPT for Academic Researchers program.

\vspace{-5.5pt}
\subsection*{AI disclosure}
\begingroup\linespread{0.972}\selectfont

After completing our joint work with Lipyanskiy~\cite{DFL1,DFL2},
we worked on the original version of the Atiyah--Floer conjecture
on and off, and we believed that the methods of those papers
would still be useful in making progress toward it.
In fact, we already had in mind a generalization of the Atiyah--Floer
conjecture in terms of dg-modules with rational coefficients.
Once the theory in~\cite{DMES} was developed, we decided that it
would be even more natural to formulate this generalization over
the integers. Of the general strategies we tried, two seemed
more promising.

Our first approach was to modify the mixed equation. One~version
we considered consisted of the equations in~\eqref{intro:local-equation}
with the matching condition described above, except that we omitted
the second equation in~\eqref{intro:matching-frame}. We set this
version aside because it did not satisfy some of the basic analytical
properties we needed.

Our second approach was inspired by a talk by Tom Mrowka at the Simons
Foundation. He described how one might define instanton Floer
homology for arbitrary $\SO$-bundles over arbitrary $3$-manifolds
in terms of instanton Floer homology for admissible bundles.
Inspired by his talk, we sought to deduce the original Atiyah--Floer
conjecture from variations of the Atiyah--Floer conjecture for
admissible bundles, which we believe can be established by closely
following the proofs in~\cite{DFL1,DFL2}. In this approach we need to work over $\mathbb Q$
and collapse the $\Z/8$-grading to a $\Z/2$-grading. We had been
making gradual progress and were fairly confident that this approach
would lead to a proof. Up to this point we had used no AI in the
project.

In the fall of 2026 we revisited the first
approach. With the help of GPT~Astra~6 and GPT~Astra~6.3, we realized that we could remedy the
difficulty by imposing the second equation in~\eqref{intro:matching-frame},
namely
\[
                    \int_D\Phi_D(t,\cdot)\,d\rho=0,
\]
which, in retrospect, is a natural condition to impose.
At this point our plan was to go through the proofs in~\cite{DFL1,DFL2} step by
step, without AI assistance at least in the first round, and see
to what extent the methods of these papers could be adapted to the
present setup. Even if this did not
lead to a proof, we expected to gain a better understanding of this version of the
mixed equation and to find new questions and conjectures worth
pursuing.

In December of 2026 we received some signals that people working
their way through lists of well-known conjectures and open problems
to produce AI-generated proofs were, perhaps not surprisingly, working on the Atiyah--Floer conjecture. This prompted us to reevaluate
how much we want to use AI assistance for the rest of the project,
in particular in checking whether
the proofs in~\cite{DFL1,DFL2} could be adapted to our setting.
As we considered how each step of the proofs in~\cite{DFL1,DFL2}
should be adapted to the setup of the present paper, we sought AI
assistance to determine whether the argument carried over or
new analytical difficulties arose. We suggested ways to overcome some of these
difficulties and relied on AI to help us resolve others.

We also used GPT Astra~6 and GPT Astra~6.3 for the writing of this paper. For the
introduction we used AI as an editorial assistant and to search the literature
for work in higher-dimensional gauge theory related to the Atiyah--Floer
conjecture. The rest of the paper is AI generated.
The overall strategy of the proof follows~\cite{DFL1,DFL2} closely
and seems sound to us. At the time of writing, however, we have
not yet carefully checked some of the details of the analytical
arguments. We used Claude Opus~5.5 for an adversarial reading of the paper.
We hope to go over the paper carefully in the near future
and rewrite it to make a more understandable version of the paper available.
We will post files and updates related to the Atiyah--Floer conjecture
in our \href{https://github.com/aliadaemi/CH}{\textcolor[RGB]{17,80,157}{GitHub repository}}.
\par\endgroup
\par
\endgroup


\section{The two instanton dg-modules}\label{original:5}
\subsection{The extended moduli space}\label{original:sec:2.1}\hypertarget{af.5.3}{}
We use the pointed surface $(\Sigma,y)$, the disc $D$ and the
boundary loop $\gamma$ of the introduction. Equip $\Sigma$ with
a complex structure and a compatible metric $g_\Sigma$. Take a
conformal coordinate $re^{2\pi i\tau}$ on $D$ with $0\le r\le1$.
Write $\mg=\mathfrak{su}(2)$ for the Lie algebra of $G=\SO$.

\paragraph{Normalizations.}
For $\phi\in\mN$ choose a flat representative $\alpha_\phi$ on
$\Sigma^\circ$ in the collar gauge of the introduction. Thus near
$\partial D$,
\begin{equation}\label{ext:collar}
 \alpha_\phi=\mu(\phi)\,d\tau,\qquad
 \mu(\phi)=k_0\begin{pmatrix}i\lambda&0\\0&-i\lambda\end{pmatrix}k_0^{-1},
 \quad k_0\in\SU,\quad 0\le\lambda<\pi .
\end{equation}
The orientations of $\gamma$ and $\partial D$ are opposite, so
$\phi(\gamma)=\exp\mu(\phi)$. Put $\nu(\phi)=\lambda/(2\pi)$.
In the angular coordinate of period $2\pi$ used in
\cite[Section~3]{MW}, the coefficient is $\mu(\phi)/(2\pi)$.
Our moment map convention incorporates the corresponding rescaling
of the identification with $\mg^*$.

Choose generators based at $y$ so that the boundary word is the
product of commutators. In holonomy coordinates,
\begin{equation}\label{ext:coordinates}
 \mN\cong\left\{(A_1,B_1,\ldots,A_g,B_g)\in\SU^{2g}
       \ \middle|\ \prod_{j=1}^g[A_j,B_j]\ne-1\right\}.
\end{equation}
In particular $\dim_\R\mN=6g$. The action of $G$ is simultaneous
conjugation. A tangent vector at $\phi$ is represented by a
$d_{\alpha_\phi}$-closed one-form equal to $\xi\,d\tau$ near
$\partial D$, modulo $d_{\alpha_\phi}$ of compactly supported
functions. The differential of $\mu$ takes this vector to $\xi$.
The two spaces at level zero are
\begin{equation}\label{ext:quotient}
 \mu^{-1}(0)=\operatorname{Hom}(\pi_1(\Sigma,y),\SU),\qquad
 \mu^{-1}(0)/G=\mathcal M(\Sigma).
\end{equation}
The integral pairing of one-forms on $\Sigma^\circ$ induces the
symplectic form $\omega$ on $\mN$~\cite[Theorem~3.3]{MW}. In the
normalization of~\cite[Theorems~3.3--3.4 and Lemma~3.5]{MW}, its
class is integral and equals $\tfrac14 c_1(T\mN)$. Thus the Chern
numbers of spheres in $\mN$ are divisible by four. In the energy
units of Subsection~\ref{cs:filtration}, the corresponding identity
on spheres is $\int_B\omega=\kappa_S c_1(B)/4$ for $g\ge1$.

\paragraph{The cut.}
Cutting at $\nu=1/2$ gives the compactification
$\mathcal N^c(\Sigma)=\mN\sqcup R$. In the notation of
\cite[Propositions~4.10 and~4.12]{MW}, the closed form $\omega_0$
extends $\omega$, is monotone and degenerates along $R$. There is a
symplectic form $\omega_\epsilon$ for which $R$ is symplectic. The
forms are cohomologous on $\mN$ and agree on $W=\{\nu<1/4\}$.
The kernel of $\omega_0$ along $R$ is tangent to the
$\mathbb P^1$-fibers of $R$, each of which has intersection
number $-2$ with $R$~\cite[Lemma~4.11]{MW}.
\par
\AFjoin{5}
\AFblock{2}{70.233}{129.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{6}}}%
  \AFanchor{65}{equation.2.3a}%
  \AFinsert{80.05}{\noindent
\textbf{Lemma 2.3a} (Invariant almost complex structures)\textbf{.}\enspace
\emph{We may choose $\omega_\epsilon$ to be $G$-invariant.
There is a $G$-invariant almost complex structure $\widetilde J$ on
$\mathcal N^c(\Sigma)$ preserving $TR$, compatible with $\omega_\epsilon$
on $\mathcal N^c(\Sigma)$ and with $\omega_0$ on $\mathcal N(\Sigma)$.
Every nonconstant $\widetilde J$-holomorphic sphere of index zero covers
a fiber of $R$ and has intersection number $-2m$ with $R$, where $m$ is
the degree of the cover.}}%
}
\AFblock{3}{129.0}{161.167}{%
  \AFbox{190.28}{144.36}{21.99}{9.41}{cite.MW}%
}
\AFblock{4}{161.167}{187.667}{}
\AFblock{5}{187.667}{207.0}{}
\AFblock{6}{207.0}{231.333}{}
\AFblock{7}{231.333}{250.667}{}
\AFblock{8}{250.667}{303.0}{}
\AFblock{9}{303.0}{332.0}{}
\AFblock{10}{332.0}{351.167}{}
\AFblock{11}{351.167}{376.0}{}
\AFblock{12}{376.0}{423.833}{}
\AFblock{13}{423.833}{474.167}{}
\AFblock{14}{474.167}{550.333}{}
\AFblock{15}{550.333}{574.5}{}
\AFblock{16}{574.5}{594.167}{}
\AFblock{17}{594.167}{638.0}{%
  \AFbox{115.85}{631.70}{21.99}{9.41}{cite.MW}%
}
\AFblock{18}{638.0}{671.833}{}
\AFblock{19}{671.833}{698.433}{}
\AFjoin{7}
\AFblock{20}{70.233}{115.333}{%
  \put(89.28,-71.23){\vbox{\AForigin{7}}}%
}
\AFblock{21}{115.333}{162.5}{%
  \AFbox{130.24}{141.87}{21.99}{9.41}{cite.MW}%
}
\AFblock{22}{162.5}{212.833}{%
  \AFanchor{160.27}{equation.2.4}%
}
\AFblock{23}{212.833}{249.167}{}
\AFblock{24}{249.167}{280.833}{%
  \AFbox{139.17}{263.88}{21.99}{9.41}{cite.MW}%
  \AFbox{394.76}{279.24}{15.63}{11.37}{equation.2.2}%
}
\AFblock{25}{280.833}{307.667}{%
  \AFbox{346.60}{304.53}{21.99}{9.40}{cite.MW}%
}
\AFblock{26}{307.667}{353.167}{%
  \AFbox{424.48}{331.63}{21.99}{9.40}{cite.MW}%
  \AFbox{351.36}{345.18}{21.99}{9.40}{cite.MW}%
}
\AFblock{27}{353.167}{378.167}{}
\AFblock{28}{378.167}{397.5}{}
\AFblock{29}{397.5}{438.833}{%
  \AFbox{286.75}{434.84}{21.99}{9.40}{cite.MW}%
}
\AFblock{30}{438.833}{482.0}{%
  \AFbox{481.13}{448.39}{21.99}{9.41}{cite.MW}%
}
\AFblock{31}{482.0}{510.833}{}
\AFblock{32}{510.833}{575.767}{}
\setcounter{equation}{4}
\subsection{Handlebody Lagrangians}\label{original:sec:2.2}\label{original:8}\hypertarget{af.8.4}{}
Fix the pointed Heegaard splitting $\mathfrak H=(\Sigma,y;H,H')$ of
$Y$, with $\partial H=-\Sigma$ and $\partial H'=\Sigma$. The
surjection $\pi_1(\Sigma,y)\to\pi_1(H,y)$ gives the embedding
\begin{equation}\label{handle:inclusion}
 \Lambda_0(H)=\operatorname{Hom}(\pi_1(H,y),\SU)
 \hookrightarrow\operatorname{Hom}(\pi_1(\Sigma,y),\SU)=\mu^{-1}(0)\subset\mN .
\end{equation}
We identify $\Lambda_0(H)$ with its image. Choose the generators
in \eqref{ext:coordinates} so that the curves with holonomies
$B_1,\ldots,B_g$ bound a complete system of meridian discs in $H$.
Then
\[
 \Lambda_0(H)=\{(A_1,1,\ldots,A_g,1)\mid A_i\in\SU\}\cong\SU^g.
\]
Using meridians of $H'$ gives the analogous description of
$\Lambda_0(H')$. Both are compact, simply connected, spin
Lagrangians~\cite[Lemma~5.1]{MW}. Indeed, Stokes' theorem gives zero
for the symplectic pairing of two infinitesimal flat deformations
extending over a handlebody, and $3g=\tfrac12\dim\mN$.
For $g\ge1$, Lemma~\hyperlink{equation.2.4}{2.4} gives monotonicity
and minimal Maslov number eight. These properties persist under
the Hamiltonian deformations below.

By van Kampen's theorem,
$\Lambda_0(H)\cap\Lambda_0(H')=\operatorname{Hom}(\pi_1(Y,y),\SU)$.
Since $H_1(Y;\Z)=0$, the only reducible point is the trivial
representation $\theta$. At $\theta$ the two tangent spaces intersect
in $H^1(Y;\mg)=0$. At an irreducible point they both contain the
tangent space to the free $G$-orbit.

\paragraph{Perturbations.}
Give the handlebodies product metrics $dq^2+g_\Sigma$ near the
boundary. We use the cylinder functions of~\cite[Subsection~6.1]{DFL2}.
For immersions $\gamma_i:S^1\times D^2\to\operatorname{int}(H)$
disjoint from the collar, put
\[
 \tau_{\gamma_i}(B)=\int_{D^2}\tr\big(\mHol_{\gamma_i(\cdot,z)}(B)\big)\eta(z),
 \qquad h_{\gamma,f}(B)=f\big(\tau_{\gamma_1}(B),\ldots,\tau_{\gamma_n}(B)\big).
\]
Here $\eta$ is a nonnegative two-form of integral one supported in
$\operatorname{int}(D^2)$, $f:\R^n\to\R$ is smooth and the trace
in the defining representation is independent of the basepoint on
the loop. Choose small perturbations $h,h'$ on $H,H'$. On $H$ use
\begin{equation}\label{handle:flat}
 *_H F_B+\nabla_B h=0 ,
\end{equation}
with the $L^2$-gradient, and similarly on $H'$. Take the quotient by
gauge transformations fixing the frame at $y$. Flatness on the
collar puts the boundary holonomy in $\mu^{-1}(0)$. Write
$\Lambda=\Lambda_h(H)$ and $\Lambda'=\Lambda_{h'}(H')$ for the
restriction images.

\begin{proposition}\label{handle:regular}
There are arbitrarily small cylinder perturbations $h,h'$ for which
both framed solution spaces are regular and restriction embeds them
as $G$-invariant Lagrangians in $\mN$ contained in $\mu^{-1}(0)$.
They are equivariantly Hamiltonian isotopic to the unperturbed
Lagrangians. Their intersection consists of $\theta$ and finitely
many free $G$-orbits, and
\begin{equation}\label{handle:clean}
 T_\phi\Lambda\cap T_\phi\Lambda'=T_\phi(G\cdot\phi)
 \qquad(\phi\in\Lambda\cap\Lambda').
\end{equation}
One may take $h'=0$ and $h$ a finite linear combination of trace
cylinder functions.
\end{proposition}
\par
\AFjoin{5}
\AFblock{33}{70.233}{97.333}{%
  \put(89.28,-71.23){\vbox{\AForigin{9}}}%
  \AFbox{229.88}{81.23}{15.93}{9.59}{cite.DS}%
}
\AFblock{34}{97.333}{126.5}{}
\AFblock{35}{126.5}{155.167}{}
\AFblock{36}{155.167}{186.833}{}
\AFblock{37}{186.833}{212.667}{}
\AFblock{38}{212.667}{244.333}{}
\AFblock{39}{244.333}{263.667}{}
\AFblock{40}{263.667}{288.5}{}
\AFblock{41}{288.5}{311.5}{}
\AFblock{42}{311.5}{349.667}{}
\AFblock{43}{349.667}{401.0}{}
\AFblock{44}{401.0}{443.833}{}
\AFblock{45}{443.833}{471.0}{}
\AFblock{46}{471.0}{498.167}{}
\AFblock{47}{498.167}{581.667}{}
\AFblock{48}{581.667}{643.833}{%
  \AFbox{353.41}{611.74}{15.63}{11.37}{equation.2.6}%
}
\AFblock{49}{643.833}{690.1}{}
\AFjoin{7}
\AFblock{50}{69.567}{97.333}{%
  \put(89.28,-70.57){\vbox{\AForigin{10}}}%
}
\AFblock{51}{97.333}{123.833}{}
\AFblock{52}{123.833}{170.667}{}
\AFblock{53}{170.667}{215.833}{}
\AFblock{54}{215.833}{247.667}{}
\AFblock{55}{247.667}{274.667}{}
\AFblock{56}{274.667}{301.833}{}
\AFblock{57}{301.833}{329.0}{}
\AFblock{58}{329.0}{355.667}{}
\AFblock{59}{355.667}{399.667}{}
\AFblock{60}{399.667}{420.167}{}
\AFblock{61}{420.167}{466.167}{}
\AFblock{62}{466.167}{492.833}{}
\AFblock{63}{492.833}{516.333}{}
\AFblock{64}{516.333}{541.333}{}
\AFblock{65}{541.333}{560.333}{}
\AFblock{66}{560.333}{600.333}{}
\AFblock{67}{600.333}{640.833}{}
\AFblock{68}{640.833}{668.667}{}
\AFblock{69}{668.667}{696.433}{}
\AFjoin{7}
\AFblock{70}{68.567}{103.5}{%
  \put(89.28,-69.57){\vbox{\AForigin{11}}}%
}
\AFblock{71}{103.5}{128.833}{}
\AFblock{72}{128.833}{160.833}{}
\AFblock{73}{160.833}{203.5}{%
  \AFbox{287.34}{172.68}{15.63}{11.37}{equation.2.2}%
}
\AFblock{74}{203.5}{298.667}{}
\AFblock{75}{298.667}{330.5}{}
\AFblock{76}{330.5}{371.5}{}
\AFblock{77}{371.5}{402.667}{}
\AFblock{78}{402.667}{428.333}{}
\AFblock{79}{428.333}{462.833}{%
  \AFbox{506.36}{444.11}{15.93}{9.58}{cite.DS}%
}
\AFblock{80}{462.833}{490.833}{}
\AFblock{81}{490.833}{523.167}{}
\AFblock{82}{523.167}{547.833}{}
\AFblock{83}{547.833}{567.167}{}
\AFblock{84}{567.167}{606.0}{}
\AFblock{85}{606.0}{634.833}{}
\AFblock{86}{634.833}{676.333}{%
  \AFbox{128.42}{646.94}{15.63}{11.37}{equation.2.8}%
}
\AFblock{87}{676.333}{711.767}{}
\setcounter{equation}{8}
\subsection{The symplectic instanton dg-module}\label{original:sec:2.3}\label{original:12}\hypertarget{af.12.1}{}
For a fixed splitting write $C_S=C_S(\mathfrak H)$. Each free
intersection orbit in Proposition~\ref{handle:regular} contributes
one generator to $C_S$. The differential $d_1^S$ counts rigid strips
modulo translation and simultaneous rotation, as in
Theorem~\ref{intro:AF}. To define $\mT_S(\mathfrak H)$ we retain
the cellular chains of each orbit and adjoin the fixed point $\theta$.
We use the target and divisor of~\cite[Subsections~2.3 and~5.2]{MW}
throughout.

\paragraph{Holomorphic strips.}
Choose a smooth path $J_\vartheta\in\mathcal J^G$, $-1\le\vartheta\le1$,
as in Subsection~\ref{original:sec:2.1}. Each $J_\vartheta$ is compatible
with $\omega_\epsilon$ on the cut and with $\omega$ on $\mN$, and
equals $\widetilde J$ off $W$. Consider nonconstant maps
$v:\R\times[-1,1]\to\mN$ satisfying
\begin{equation}\label{strip:equation}
\begin{gathered}
 \partial_sv+J_\vartheta(v)\partial_\vartheta v=0,\qquad
 v(s,1)\in\Lambda,\quad v(s,-1)\in\Lambda',\\
 \lim_{s\to-\infty}v(s,\vartheta)=\phi_-\in O_\alpha,\qquad
 \lim_{s\to+\infty}v(s,\vartheta)=\phi_+\in O_\beta .
\end{gathered}
\end{equation}
We require $E(v)=\int_{\R\times[-1,1]}v^*\omega_\epsilon<\infty$.
Equivalently, in the cut we take strips of intersection number zero
with $R$. Positivity of intersections and the boundary conditions
then imply that the strips miss $R$.

\paragraph{Equivariant gradings.}
If $g=0$, the only generator of the dg-module is $\theta$, in
degree zero. Suppose $g\ge1$ and write $n=3g$. Let
$\operatorname{Lag}(T\mN)$ be the bundle of Lagrangian planes.
Following~\cite[Section~2]{Sei}, consider the eightfold Maslov covering
\[
 \operatorname{Lag}^{8}(T\mN)\longrightarrow \operatorname{Lag}(T\mN).
\]
On each fiber this is the connected covering classified by the Maslov
class modulo eight. The complement of $\mN$ in $\SU^{2g}$ is the smooth
codimension-three level $Z_-$ of Lemma~\hyperlink{equation.2.4}{2.4}.
By general position every loop in $\mN$ bounds a disc in $\SU^{2g}$
disjoint from $Z_-$. Thus $\mN$ is simply connected.
The divisibility of the spherical Chern numbers by four, the Hurewicz
theorem and the universal coefficient theorem give
$2c_1(T\mN)=0$ in $H^2(\mN;\Z/8)$. Hence the covering exists and is
unique up to isomorphism~\cite[Lemma~2.2]{Sei}.

To lift the $G$-action, lift the isotopy induced by a path from the
identity, starting at the identity on the covering. For a loop the
endpoint is a deck transformation. The plane $T_\theta\Lambda$ is
fixed by $G$, so its lifts stay fixed throughout the isotopy. Since
the covering is connected, the deck transformation is the identity.
The lift is independent of the path. Uniqueness of path lifting
gives the group law and commutation with deck transformations.

A $G$-equivariant $\Z/8$-grading of an invariant Lagrangian $L$ is
an equivariant lift of its Gauss map $\phi\mapsto T_\phi L$ to this
covering. The handlebody Lagrangians are simply connected, so both
Gauss maps admit lifts. Any lift $\widetilde s_L$ is equivariant.
Indeed, for a path $a_t$ in $G$ starting at the identity, the paths
$\widetilde s_L(a_t\phi)$ and $a_t\widetilde s_L(\phi)$ lift the
same path with the same initial point. Thus the gradings of each
Lagrangian form a torsor for $\Z/8$.
\par
\AFjoin{7}
\AFblock{88}{69.233}{97.667}{%
  \put(89.28,-70.23){\vbox{\AForigin{13}}}%
  \AFbox{183.21}{96.56}{15.63}{11.37}{equation.2.9}%
}
\AFblock{89}{97.667}{171.5}{%
  \AFbox{154.34}{135.42}{15.93}{9.58}{cite.Sei}%
}
\AFblock{90}{171.5}{201.0}{}
\AFblock{91}{201.0}{270.167}{}
\AFblock{92}{270.167}{291.333}{}
\AFblock{93}{291.333}{318.667}{}
\AFblock{94}{318.667}{383.5}{%
  \AFbox{141.71}{342.62}{18.36}{9.58}{cite.Sch}%
}
\AFblock{95}{383.5}{424.833}{%
  \AFbox{107.37}{398.01}{18.36}{9.58}{cite.Sch}%
}
\AFblock{96}{424.833}{481.167}{}
\AFblock{97}{481.167}{519.667}{}
\AFblock{98}{519.667}{540.833}{%
  \AFbox{297.10}{537.55}{28.05}{9.43}{cite.DFL2}%
}
\AFblock{99}{540.833}{583.5}{}
\AFblock{100}{583.5}{615.5}{}
\AFblock{101}{615.5}{638.0}{%
  \AFanchor{613.35}{equation.2.10}%
}
\AFblock{102}{638.0}{681.833}{}
\AFblock{103}{681.833}{721.1}{%
  \AFbox{184.69}{719.71}{23.81}{9.59}{af.20.2}%
}
\setcounter{equation}{10}
\subsubsection{The integral algebra and the strip counts}\label{original:sec:2.3.1}\label{original:14}
We derive the relations needed for both differentials from the
cellular algebra $\mA$ of the introduction. As in
\cite[Section~4.1]{DLM}, take the $z$-axis and the $xz$-plane for
the axis and plane specifying the skeleta. Orient the cells so that
\begin{equation}\label{so:cells}
 \partial_{\mA}\chi_2=2\chi_1,\qquad
 \chi_1\chi_2=-\chi_2\chi_1=\chi_3,\qquad \chi_1^2=\chi_2^2=0 .
\end{equation}
The factor two is the degree of the attaching map of the two-cell
of $\mathbb{RP}^2$. Multiplication of the open one-cell by the
open two-cell parametrizes the open three-cell once. The reversed
order gives the opposite sign since
$0=\partial_{\mA}(\chi_2^2)=2(\chi_1\chi_2+\chi_2\chi_1)$ and
$\mA_3$ is torsion free. The one-skeleton is a subgroup, which gives
$\chi_1^2=0$. The remaining products of positive-dimensional cells vanish
by dimension, and the other cellular boundaries are zero.

\paragraph{The differential on the cells.}
Let $C$ be the free abelian group on the free orbits and let $D$
denote the differential on $\widetilde C$.
Thus $C=C_S(\mathfrak H)$ and $D=\widetilde d^S$ for strips,
while $C=C(Y)$ and $D=\widetilde d$ for instantons. Suppress the
superscript $S$ on the strip counts in this calculation. With
$\chi_0=1$, in degree $j\in\Z/8$ the decomposition of the
introduction reads
\begin{equation}\label{so:cellsgraded}
 \widetilde C_j=\bigoplus_{i=0}^3\chi_i C_{j-i}
    \oplus (\Z\theta)_j,\qquad
 (\Z\theta)_j=\begin{cases}\Z\theta&j=0,\\0&j\ne0.\end{cases}
\end{equation}
The six counts determine $D$ on the generators
\begin{equation}\label{so:generator}
 Dx=\sum_{i=1}^4\chi_{i-1}d_i x+\delta_1(x)\theta
 \quad(x\in C),\qquad D\theta=\chi_3\delta_4(1).
\end{equation}
This prescription is compatible with the augmentation action on
$\Z\theta$ since positive-dimensional cells annihilate $\chi_3$.
Applying the Leibniz rule to the remaining summands gives
\begin{equation}\label{so:columns}
\begin{aligned}
 D(\chi_1x)&=-\chi_1d_1x-\chi_3d_3x,\\
 D(\chi_2x)&=2\chi_1x+\chi_2d_1x-\chi_3d_2x,\\
 D(\chi_3x)&=-\chi_3d_1x .
\end{aligned}
\end{equation}
Together with \eqref{so:generator}, these identities give the matrix
in the introduction. We use the conventions of~\cite[Subsection~2.1]{DLM}.
\par

\phantomsection\label{original:15}%
\setcounter{equation}{14}
\noindent\textbf{The relations.}\quad
The Leibniz rule makes $D^2$ $\mA$-linear. Evaluating it on $C$ and on
$\theta$ shows that $D^2=0$ is equivalent to
\begin{equation}\label{so:relations}
\begin{aligned}
 d_1^2&=0,\qquad \delta_1d_1=0,\qquad d_1\delta_4=0,\\
 d_1d_2-d_2d_1&=2d_3,\\
 d_1d_3+d_3d_1&=0,\\
 d_1d_4-d_4d_1+d_3d_2+d_2d_3&=\delta_4\delta_1.
\end{aligned}
\end{equation}
The third line follows from the first two. Indeed,
\[
 2(d_1d_3+d_3d_1)=d_1^2d_2-d_2d_1^2=0.
\]
Since $C$ is free over $\Z$, we can cancel the factor of two. Thus for both strips
and instantons only the second and fourth lines require a boundary
calculation with marks.

\paragraph{Unmarked trajectories.}
Write $P_k=P_k^S$. For strips we denote the maps in
(\ref{so:generator}) by $d_i^S$ and $\delta_i^S$.
The index formula reads
\begin{equation}\label{so:strip-index}
 k\equiv|\alpha|-|\beta|-\dim G_\alpha\pmod 8,\qquad
 G_\alpha=\operatorname{Stab}_G(\phi_\alpha),\quad \phi_\alpha\in O_\alpha,
\end{equation}
where $O_\alpha$ is the framed orbit. Thus $\dim G_\alpha=0$ for
$\alpha$ irreducible and $G_\theta=G$. For the quotient by translation we write
$\breve M_S(\alpha,\beta)_{k-1}=P_k^S(\alpha,\beta)/\R$. For irreducibles $\alpha,\beta$ put
\begin{equation}\label{so:unmarked}
\begin{aligned}
 \langle d_1^S\alpha,\beta\rangle&=\#\breve M_S(\alpha,\beta)_0,\\
 \delta_1^S(\alpha)&=\#\breve M_S(\alpha,\theta)_0,\\
 \langle\delta_4^S(1),\beta\rangle&=\#\breve M_S(\theta,\beta)_0.
\end{aligned}
\end{equation}
Here $\#$ denotes the signed count for coherent orientations.
The shift by three at the incoming trivial connection in
\eqref{so:strip-index} accounts for the degree of $\delta_4^S(1)$.

\paragraph{One marked point.}
For a parametrized strip $w$, let $w[t]$ be the translated band.
A mark at zero retains the translation parameter. Choose sections
$\sigma_0,\sigma_1$ of (\hyperlink{equation.2.10}{2.10}) independent
at constant irreducible strips.

Fr{\o}yshov's mod-two operations $v_2,v_3$ impose linear dependence
of two sections and vanishing of one section, respectively
[\hyperlink{cite.Fr}{Fr}, Subsection~6.2, Lemma~6.1]. Since the
dependence locus need not be coorientable, we use
$s_\lambda=\cos(\lambda)\sigma_0+\sin(\lambda)\sigma_1$ for
$\lambda\in I=[0,\pi]$. For irreducible ends put
\begin{equation}\label{so:one-mark}
\begin{aligned}
 \langle d_2^S\alpha,\beta\rangle
  &=\#\{(w,\lambda)\in P_2(\alpha,\beta)\times I\mid s_\lambda(w[0])=0\},\\
 \langle d_3^S\alpha,\beta\rangle
  &=\#\{w\in P_3(\alpha,\beta)\mid \sigma_0(w[0])=0\}.
\end{aligned}
\end{equation}
At the ends of $I$ the sections are $\sigma_0$ and $-\sigma_0$.
The boundary orientation of $I$ and the orientation of the rank-three
constraint both reverse. Thus the two faces contribute with the same sign.

\paragraph{Two marked points.}
In [\hyperlink{cite.Fr}{Fr}, Definition~6.2 and Proposition~6.7],
a zero at $-t$ and a dependence condition at $t$, with $t\in\R$,
give a homotopy between the two orders of the constraints, up to
breaking at $\theta$. For the integral counts we order the marks as
$-T,T$, with $T\ge0$. Put $L=\R/\pi\Z$. Choose a smooth family
$a_T,b_T\colon\R\to\R$ satisfying
\[
 (a_T,b_T)(\lambda+\pi)=(a_T,b_T)(\lambda)+(\pi,\pi).
\]
\par

\AFjoin{6}
\AFblock{104}{69.567}{89.667}{%
  \put(89.28,-70.57){\vbox{\AForigin{16}}}%
}
\AFblock{105}{89.667}{114.5}{}
\AFblock{106}{114.5}{207.833}{%
  \AFanchor{165.88}{equation.2.19}%
  \AFanchor{165.89}{af.16.2}%
}
\AFblock{107}{207.833}{239.833}{}
\AFblock{108}{239.833}{287.333}{}
\AFblock{109}{287.333}{310.333}{}
\AFblock{110}{310.333}{407.833}{%
  \AFbox{103.13}{322.17}{21.08}{11.37}{equation.2.18}%
  \put(260.416,-359.020){\makebox[0pt][c]{\normalsize$\breve M_S(\alpha,\beta)_\ell$}}%
}
\AFblock{111}{407.833}{439.0}{}
\AFblock{112}{439.0}{465.333}{}
\AFblock{113}{465.333}{524.0}{}
\AFblock{114}{524.0}{590.1}{%
  \AFanchor{544.30}{equation.2.20}%
  \AFinsert{560.849}{\noindent\makebox[\linewidth][c]{$\displaystyle
 \#\breve M_S(\alpha,\theta)_0\cdot\#\breve M_S(\theta,\beta)_0$}}%
}
\AFjoin{12}
\AFblock{115}{70.233}{118.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{17}}}%
  \AFbox{210.81}{102.11}{21.99}{9.41}{cite.MW}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.2}{Compactness for the symplectic instanton complex}}}%
}
\AFblock{116}{118.833}{149.333}{%
  \AFbox{211.32}{131.45}{15.38}{11.79}{equation.2.7}%
  \AFbox{359.22}{131.45}{15.38}{11.79}{af.5.3}%
  \AFbox{372.19}{144.57}{21.08}{11.37}{equation.2.15}%
}
\AFblock{117}{149.333}{179.833}{%
  \AFanchor{145.61}{equation.2.21}%
  \AFbox{401.91}{165.09}{21.08}{11.37}{equation.2.10}%
  \AFbox{466.48}{178.64}{21.08}{11.37}{equation.2.17}%
  \AFbox{498.24}{178.64}{21.08}{11.37}{equation.2.18}%
}
\AFblock{118}{179.833}{218.667}{%
  \AFbox{91.56}{192.19}{21.08}{11.37}{af.16.2}%
}
\AFblock{119}{218.667}{251.0}{}
\AFblock{120}{251.0}{288.0}{%
  \AFbox{138.89}{278.68}{23.81}{9.60}{af.27.2}%
}
\AFblock{121}{288.0}{311.167}{}
\AFblock{122}{311.167}{388.167}{%
  \AFanchor{357.51}{equation.2.22}%
}
\AFblock{123}{388.167}{418.333}{}
\AFblock{124}{418.333}{496.0}{%
  \AFbox{134.64}{428.68}{21.99}{9.40}{cite.MW}%
  \AFbox{261.58}{428.71}{18.36}{9.58}{cite.Sch}%
}
\AFblock{125}{496.0}{534.667}{}
\AFblock{126}{534.667}{607.333}{%
  \AFbox{202.90}{573.63}{21.99}{9.40}{cite.MW}%
  \put(89.28,-542.2){\vbox{\AFheading{subsubsection}{2.3.3}{Regularity in the presence of the group action}}}%
}
\AFblock{127}{607.333}{677.667}{%
  \AFanchor{603.58}{equation.2.23}%
  \AFanchor{652.80}{equation.2.24}%
  \AFbox{402.06}{623.38}{15.42}{11.76}{af.12.1}%
}
\AFblock{128}{677.667}{723.767}{%
  \AFbox{441.60}{721.49}{15.63}{11.37}{equation.2.3}%
}
\AFjoin{1.4}
\AFblock{129}{69.567}{114.667}{%
  \put(89.28,-70.57){\vbox{\AForigin{18}}}%
  \AFanchor{88.04}{equation.2.25}%
}
\AFblock{130}{114.667}{133.667}{}
\AFblock{131}{133.667}{173.667}{}
\AFblock{132}{173.667}{201.0}{}
\AFblock{133}{201.0}{228.0}{%
  \AFbox{175.98}{226.87}{21.08}{11.37}{equation.2.25}%
}
\AFblock{134}{228.0}{260.833}{%
  \AFbox{198.35}{238.64}{18.36}{9.59}{cite.Sch}%
}
\AFblock{135}{260.833}{285.0}{}
\AFblock{136}{285.0}{304.333}{}
\AFblock{137}{304.333}{348.333}{}
\AFblock{138}{348.333}{393.667}{}
\AFblock{139}{393.667}{420.5}{}
\AFblock{140}{420.5}{448.167}{}
\AFblock{141}{448.167}{488.833}{}
\AFblock{142}{488.833}{532.333}{}
\AFblock{143}{532.333}{565.167}{}
\AFblock{144}{565.167}{592.0}{}
\AFblock{145}{592.0}{637.167}{%
  \AFbox{223.03}{617.81}{21.08}{11.37}{equation.2.24}%
}
\AFblock{146}{637.167}{686.667}{%
  \AFanchor{634.39}{equation.2.26}%
}
\AFblock{147}{686.667}{718.767}{%
  \AFbox{299.24}{701.70}{18.36}{9.59}{cite.Sch}%
  \AFbox{498.13}{703.48}{21.08}{11.37}{equation.2.25}%
}
\AFjoin{0.2}
\AFblock{148}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{19}}}%
  \AFanchor{64.00}{af.19.1}%
  \AFbox{385.80}{96.56}{21.08}{11.37}{equation.2.25}%
}
\AFblock{149}{97.833}{125.167}{%
  \AFbox{216.46}{110.54}{21.46}{11.81}{equation.2.23}%
}
\AFblock{150}{125.167}{152.0}{}
\AFblock{151}{152.0}{178.833}{}
\AFblock{152}{178.833}{211.667}{}
\AFblock{153}{211.667}{236.5}{}
\AFblock{154}{236.5}{269.0}{}
\AFblock{155}{269.0}{295.333}{}
\AFblock{156}{295.333}{323.0}{}
\AFblock{157}{323.0}{363.833}{}
\AFblock{158}{363.833}{390.833}{}
\AFblock{159}{390.833}{417.833}{}
\AFblock{160}{417.833}{445.0}{}
\AFblock{161}{445.0}{478.833}{}
\AFblock{162}{478.833}{501.333}{%
  \AFanchor{480.78}{af.19.0}%
}
\AFblock{163}{501.333}{545.167}{}
\AFblock{164}{545.167}{581.0}{}
\AFblock{165}{581.0}{607.167}{}
\AFblock{166}{607.167}{638.333}{}
\AFblock{167}{638.333}{665.833}{%
  \AFbox{472.70}{650.60}{21.08}{11.37}{equation.2.22}%
}
\AFblock{168}{665.833}{690.767}{}
\AFjoin{12}
\AFblock{169}{70.233}{137.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{20}}}%
  \AFanchor{66.12}{af.20.2}%
  \AFbox{146.92}{103.92}{21.08}{11.37}{equation.2.10}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.4}{Sections on bands and convergence}}}%
}
\AFblock{170}{137.0}{185.333}{%
  \AFanchor{134.06}{equation.2.27}%
}
\AFblock{171}{185.333}{274.167}{%
  \AFanchor{241.27}{equation.2.28}%
}
\AFblock{172}{274.167}{319.667}{}
\AFblock{173}{319.667}{346.333}{}
\AFblock{174}{346.333}{373.833}{}
\AFblock{175}{373.833}{405.5}{}
\AFblock{176}{405.5}{437.0}{}
\AFblock{177}{437.0}{463.333}{}
\AFblock{178}{463.333}{491.333}{%
  \AFbox{316.05}{476.78}{23.38}{13.58}{af.31.1}%
}
\AFblock{179}{491.333}{530.667}{}
\AFblock{180}{530.667}{559.333}{%
  \AFbox{431.86}{558.90}{21.20}{12.62}{equation.2.27}%
}
\AFblock{181}{559.333}{586.0}{}
\AFblock{182}{586.0}{613.167}{}
\AFblock{183}{613.167}{653.833}{%
  \AFbox{125.98}{639.37}{21.47}{11.79}{equation.2.27}%
  \AFbox{176.96}{652.50}{21.08}{11.37}{af.16.2}%
}
\AFblock{184}{653.833}{695.1}{%
  \AFbox{407.92}{680.02}{21.16}{11.79}{equation.2.26}%
}
\AFjoin{12}
\AFblock{185}{70.233}{118.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{21}}}%
  \AFanchor{66.12}{af.21.1}%
  \AFbox{180.34}{104.24}{21.08}{11.71}{equation.2.21}%
  \AFbox{311.11}{102.14}{18.36}{9.58}{cite.Sch}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.5}{Exclusion of bubbles and location of the marks}}}%
}
\AFblock{186}{118.833}{162.5}{}
\AFblock{187}{162.5}{195.167}{}
\AFblock{188}{195.167}{235.5}{%
  \AFbox{185.49}{205.20}{14.72}{9.28}{cite.FZ}%
}
\AFblock{189}{235.5}{262.667}{%
  \AFbox{209.20}{259.55}{18.36}{9.59}{cite.Sch}%
}
\AFblock{190}{262.667}{303.333}{}
\AFblock{191}{303.333}{344.167}{%
  \AFbox{441.66}{329.08}{21.08}{11.37}{equation.2.22}%
}
\AFblock{192}{344.167}{371.0}{}
\AFblock{193}{371.0}{419.333}{%
  \AFinsert{407.422}{\noindent by Lemma~\hyperlink{equation.2.3a}{2.3a}.}%
}
\AFblock{194}{419.333}{459.333}{}
\AFblock{195}{459.333}{504.0}{%
  \AFanchor{466.42}{equation.2.29}%
}
\AFblock{196}{504.0}{536.0}{}
\AFblock{197}{536.0}{576.167}{}
\AFblock{198}{576.167}{674.0}{%
  \AFbox{416.96}{590.02}{20.89}{13.36}{equation.2.26}%
  \AFbox{452.42}{629.42}{21.08}{11.37}{equation.2.29}%
  \AFinsert{599.375}{\noindent
independent of rotation by finite positive energy. For a nonconstant return
at $\theta$, comparison with the constant strip in
(\hyperlink{equation.2.22}{2.22}) gives $I(v_j)\geq 2$ as in
Subsection~\ref{original:sec:2.3.3}.}%
}
\AFblock{199}{674.0}{719.433}{}
\AFjoin{5}
\AFblock{200}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{22}}}%
  \AFbox{499.73}{96.56}{21.08}{11.37}{equation.2.28}%
}
\AFblock{201}{97.833}{137.333}{}
\AFblock{202}{137.333}{171.5}{}
\AFblock{203}{171.5}{255}{}
\AFblock{204}{255}{291.167}{%
  \AFbox{315.92}{276.75}{20.89}{11.79}{equation.2.26}%
}
\AFblock{205}{291.167}{316.167}{}
\AFblock{206}{316.167}{345.333}{}
\AFblock{207}{345.333}{372.5}{}
\AFblock{208}{372.5}{399.667}{}
\AFblock{209}{399.667}{427.0}{}
\AFblock{210}{427.0}{459.0}{%
  \AFbox{499.58}{439.34}{23.38}{11.81}{af.27.2}%
}
\AFblock{211}{459.0}{484.0}{}
\AFblock{212}{484.0}{515.833}{}
\AFblock{213}{515.833}{543.5}{%
  \AFbox{464.60}{528.58}{21.08}{11.37}{af.16.2}%
}
\AFblock{214}{543.5}{590.833}{}
\AFblock{215}{590.833}{613.667}{}
\AFblock{216}{613.667}{640.667}{%
  \AFbox{105.71}{637.57}{21.99}{9.41}{cite.MW}%
}
\AFblock{217}{640.667}{667.833}{}
\AFblock{218}{667.833}{695.433}{%
  \AFbox{254.11}{678.21}{21.99}{9.41}{cite.MW}%
}
\AFjoin{12}
\AFblock{219}{70.233}{118.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{23}}}%
  \AFanchor{66.12}{af.23.1}%
  \AFbox{357.91}{104.35}{20.78}{11.79}{equation.2.21}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.6}{Limits of the cut-down strips}}}%
}
\AFblock{220}{118.833}{177.5}{}
\AFblock{221}{177.5}{213.667}{%
  \AFanchor{174.71}{equation.2.30}%
  \AFbox{505.19}{194.19}{15.63}{11.37}{equation.2.9}%
}
\AFblock{222}{213.667}{239.167}{}
\AFblock{223}{239.167}{276.167}{}
\AFblock{224}{276.167}{307.667}{}
\AFblock{225}{307.667}{334.833}{%
  \AFbox{475.62}{333.46}{21.08}{11.37}{equation.2.29}%
}
\AFblock{226}{334.833}{393.5}{%
  \AFbox{138.88}{360.99}{21.47}{11.79}{equation.2.26}%
}
\AFblock{227}{393.5}{433.167}{}
\AFblock{228}{433.167}{454.5}{}
\AFblock{229}{454.5}{481.167}{%
  \AFbox{180.42}{464.99}{18.36}{9.58}{cite.Sch}%
}
\AFblock{230}{481.167}{507.5}{}
\AFblock{231}{507.5}{535.833}{}
\AFblock{232}{535.833}{563.0}{}
\AFblock{233}{563.0}{590.0}{}
\AFblock{234}{590.0}{617.167}{}
\AFblock{235}{617.167}{684.767}{%
  \AFanchor{635}{strip.period}%
  \AFbox{242.09}{627.59}{18.36}{9.59}{cite.Sch}%
  \AFinsert{655.395}{%
For the identification of two caps differing by insertion of
a sphere in the interior we use the complex orientations of
the sphere operator and of the evaluation space at the node.
We compare this convention with the instanton orientation in
Subsection~\ref{gl:insertion}.}%
}
\AFjoin{7}
\AFblock{236}{70.233}{115.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{24}}}%
  \AFanchor{63.53}{af.24.0}%
  \AFanchor{64.00}{af.24.1}%
  \AFbox{411.41}{81.23}{18.36}{9.59}{cite.Sch}%
}
\AFblock{237}{115.833}{147.333}{%
  \AFanchor{115}{equation.2.30a}%
  \AFinsert{129.664}{\noindent\makebox[\linewidth][s]{%
\textbf{Lemma 2.30a} (Gluing at fixed separation)\textbf{.}\enspace
\emph{Let $v_-,v_+$ be regular nonconstant strips with common}}}%
}
\AFblock{238}{147.333}{174.5}{}
\AFblock{239}{174.5}{201.5}{}
\AFblock{240}{201.5}{242.167}{}
\AFblock{241}{242.167}{269.167}{}
\AFblock{242}{269.167}{314.333}{}
\AFblock{243}{314.333}{360.833}{}
\AFblock{244}{360.833}{389.833}{}
\AFblock{245}{389.833}{416.833}{}
\AFblock{246}{416.833}{444.167}{}
\AFblock{247}{444.167}{484.833}{%
  \AFbox{189.28}{454.43}{18.36}{9.58}{cite.Sch}%
}
\AFblock{248}{484.833}{515.833}{}
\AFblock{249}{515.833}{541.833}{}
\AFblock{250}{541.833}{574.333}{}
\AFblock{251}{574.333}{601.0}{}
\AFblock{252}{601.0}{642.0}{}
\AFblock{253}{642.0}{669.767}{}
\AFjoin{7}
\AFblock{254}{70.233}{98.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{25}}}%
  \AFbox{206.32}{96.56}{15.63}{11.37}{equation.2.9}%
}
\AFblock{255}{98.0}{143.667}{}
\AFblock{256}{143.667}{168.333}{}
\AFblock{257}{168.333}{187.333}{}
\AFblock{258}{187.333}{228.167}{}
\AFblock{259}{228.167}{271.833}{}
\AFblock{260}{271.833}{318.0}{}
\AFblock{261}{318.0}{345.167}{}
\AFblock{262}{345.167}{375.333}{}
\AFblock{263}{375.333}{405.833}{}
\AFblock{264}{405.833}{432.667}{}
\AFblock{265}{432.667}{459.833}{%
  \AFbox{385.60}{443.17}{18.36}{9.58}{cite.Sch}%
}
\AFblock{266}{459.833}{488.5}{%
  \AFanchor{483}{strip.nonlinear}%
}
\AFblock{267}{488.5}{507.5}{}
\AFblock{268}{507.5}{533.667}{}
\AFblock{269}{533.667}{565.167}{}
\AFblock{270}{565.167}{593.167}{}
\AFblock{271}{593.167}{634.433}{}
\AFjoin{7}
\AFblock{272}{70.233}{102.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{26}}}%
}
\AFblock{273}{102.667}{127.5}{}
\AFblock{274}{127.5}{146.5}{}
\AFblock{275}{146.5}{174.0}{}
\AFblock{276}{174.0}{201.0}{}
\AFblock{277}{201.0}{228.167}{%
  \AFanchor{220}{strip.exhaustion}%
}
\AFblock{278}{228.167}{255.333}{}
\AFblock{279}{255.333}{282.333}{%
  \AFbox{107.80}{279.29}{18.36}{9.59}{cite.Sch}%
}
\AFblock{280}{282.333}{309.667}{}
\AFblock{281}{309.667}{336.5}{}
\AFblock{282}{336.5}{363.667}{}
\AFblock{283}{363.667}{404.333}{}
\AFblock{284}{404.333}{430.167}{}
\AFblock{285}{430.167}{458.667}{}
\AFblock{286}{458.667}{487.167}{%
  \AFanchor{483}{strip.orientation}%
  \AFbox{255.39}{482.52}{18.36}{9.58}{cite.Sch}%
}
\AFblock{287}{487.167}{515.667}{}
\AFblock{288}{515.667}{556.5}{%
  \AFbox{296.17}{527.94}{21.08}{11.37}{equation.2.31}%
  \AFbox{503.94}{526.16}{18.36}{9.59}{cite.Sch}%
}
\AFblock{289}{556.5}{583.5}{%
  \AFbox{334.28}{566.81}{18.36}{9.58}{cite.Sch}%
}
\AFblock{290}{583.5}{622.433}{}
\AFjoin{12}
\AFblock{291}{70.233}{118.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{27}}}%
  \AFanchor{66.12}{af.27.2}%
  \AFbox{452.16}{103.92}{21.08}{11.37}{equation.2.15}%
  \AFbox{510.66}{101.99}{11.69}{9.28}{cite.Fr}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.7}{Gluing at the trivial connection}}}%
}
\AFblock{292}{118.0}{152.167}{%
  \AFbox{167.07}{131.02}{21.08}{11.37}{af.16.2}%
}
\AFblock{293}{152.167}{175.5}{}
\AFblock{294}{175.5}{202.5}{}
\AFblock{295}{202.5}{246.167}{%
  \AFanchor{219.75}{equation.2.31}%
}
\AFblock{296}{246.167}{319.5}{%
  \AFbox{287.79}{275.51}{18.36}{9.59}{cite.Sch}%
}
\AFblock{297}{319.5}{346.333}{}
\AFblock{298}{346.333}{378.0}{}
\AFblock{299}{378.0}{439.667}{%
  \AFanchor{375.17}{equation.2.32}%
  \AFbox{198.05}{394.65}{21.08}{11.37}{equation.2.31}%
  \AFinsert{429.774}{\noindent\makebox[\linewidth][c]{$\displaystyle
 ([v_-],[v_+])\in\breve M_S(\alpha,\theta)_0\times\breve M_S(\theta,\beta)_0$}}%
}
\AFblock{300}{439.667}{480.167}{}
\AFblock{301}{480.167}{501.667}{%
  \AFbox{450.78}{501.52}{24.25}{12.70}{af.20.2}%
}
\AFblock{302}{501.667}{545.667}{%
  \AFinsert{537.982}{\noindent\makebox[\linewidth][c]{$\displaystyle
 g\colon\breve M_S(\alpha,\beta)_4\longrightarrow G.$}}%
}
\AFblock{303}{545.667}{575.833}{%
  \AFbox{196.93}{562.33}{21.06}{12.77}{equation.2.32}%
}
\AFblock{304}{575.833}{615.5}{}
\AFblock{305}{615.5}{643.667}{}
\AFblock{306}{643.667}{671.1}{}
\AFjoin{7}
\AFblock{307}{70.233}{98.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{28}}}%
  \AFinsert{80.05}{\noindent\makebox[\linewidth][s]{%
\emph{A collar with prescribed exterior values.} Apply Lemma~\AFstripglue\
with the two slices centered at}}%
}
\AFblock{308}{98.667}{125.0}{}
\AFblock{309}{125.0}{152.0}{}
\AFblock{310}{152.0}{176.667}{}
\AFblock{311}{176.667}{206.333}{%
  \AFinsert{188.473}{\noindent\hspace*{16.364bp}\parfillskip=0pt
\spaceskip=2.3pt plus 1pt minus .6pt
These strips give a collar $(r_0,\infty)\times G$ in $\breve M_S(\alpha,\beta)_4$.
To see exhaustion, let a sequence converge to}%
}
\AFblock{312}{206.333}{247.833}{}
\AFblock{313}{247.833}{274.0}{}
\AFblock{314}{274.0}{301.167}{}
\AFblock{315}{301.167}{348.833}{}
\AFblock{316}{348.833}{372.167}{}
\AFblock{317}{372.167}{425.167}{%
  \AFbox{131.86}{397.47}{20.70}{11.79}{equation.2.30}%
}
\AFblock{318}{425.167}{452.333}{}
\AFblock{319}{452.333}{484.833}{%
  \AFbox{205.57}{478.34}{21.08}{11.37}{equation.2.10}%
}
\AFblock{320}{484.833}{525.5}{%
  \AFanchor{491.32}{equation.2.33}%
}
\AFblock{321}{525.5}{569.1}{%
  \AFbox{346.32}{542.52}{21.08}{11.37}{af.16.2}%
}
\AFjoin{7}
\AFblock{322}{70.233}{115.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{29}}}%
  \AFanchor{88.04}{equation.2.34}%
}
\AFblock{323}{115.0}{152.833}{}
\AFblock{324}{152.833}{190.5}{}
\AFblock{325}{190.5}{212.667}{}
\AFblock{326}{212.667}{238.333}{}
\AFblock{327}{238.333}{262.333}{}
\AFblock{328}{262.333}{287.333}{%
  \AFanchor{260.95}{af.29.2}%
  \AFanchor{260.96}{equation.2.35}%
}
\AFblock{329}{287.333}{338.0}{}
\AFblock{330}{338.0}{364.333}{}
\AFblock{331}{364.333}{386.5}{%
  \AFbox{168.45}{381.06}{21.08}{11.37}{equation.2.34}%
  \AFbox{208.14}{381.06}{21.08}{11.37}{af.29.2}%
}
\AFblock{332}{386.5}{478.5}{}
\AFblock{333}{478.5}{518.167}{}
\AFblock{334}{518.167}{539.833}{}
\AFblock{335}{539.833}{567.167}{%
  \AFbox{91.56}{552.24}{21.08}{11.37}{equation.2.33}%
}
\AFblock{336}{567.167}{608.1}{}
\AFjoin{3.6}
\AFblock{337}{69.567}{97.833}{%
  \put(89.28,-70.57){\vbox{\AForigin{30}}}%
}
\AFblock{338}{97.833}{125.167}{}
\AFblock{339}{125.167}{152.0}{}
\AFblock{340}{152.0}{188.167}{%
  \AFbox{180.34}{187.14}{21.08}{11.71}{equation.2.32}%
}
\AFblock{341}{188.167}{228.833}{%
  \AFbox{240.68}{213.92}{21.08}{11.37}{af.29.2}%
}
\AFblock{342}{228.833}{272.5}{}
\AFblock{343}{272.5}{305.167}{}
\AFblock{344}{305.167}{331.667}{}
\AFblock{345}{331.667}{386.167}{}
\AFblock{346}{386.167}{413.667}{}
\AFblock{347}{413.667}{445.5}{%
  \AFbox{474.33}{439.08}{21.08}{11.37}{af.16.2}%
}
\AFblock{348}{445.5}{470.5}{}
\AFblock{349}{470.5}{507.5}{}
\AFblock{350}{507.5}{539.433}{}
\AFjoin{12}
\AFblock{351}{70.233}{118.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{31}}}%
  \AFanchor{66.12}{af.31.1}%
  \AFinsert{114.512}{\noindent\makebox[\linewidth][s]{%
Subsection~\ref{original:sec:2.3.6}. We argue at fixed separation.
We apply Lemma~\AFstripglue\ to the pair of strips,}}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{2.3.8}{Gluing with section constraints at a free orbit}}}%
}
\AFblock{352}{118.833}{172.333}{%
  \AFanchor{134.06}{equation.2.36}%
}
\AFblock{353}{172.333}{223.167}{}
\AFblock{354}{223.167}{248.333}{}
\AFblock{355}{248.333}{267.5}{}
\AFblock{356}{267.5}{299.667}{}
\AFblock{357}{299.667}{325.0}{}
\AFblock{358}{325.0}{358.167}{}
\AFblock{359}{358.167}{386.833}{}
\AFblock{360}{386.833}{413.167}{}
\AFblock{361}{413.167}{454.5}{}
\AFblock{362}{454.5}{481.667}{}
\AFblock{363}{481.667}{520.433}{}
\AFjoin{3.6}
\AFblock{364}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{32}}}%
}
\AFblock{365}{97.833}{123.833}{%
  \AFbox{161.27}{110.11}{21.08}{11.37}{af.16.2}%
  \AFbox{222.97}{121.88}{23.81}{9.58}{af.21.1}%
}
\AFblock{366}{123.833}{157.833}{}
\AFblock{367}{157.833}{261.833}{}
\AFblock{368}{261.833}{294.167}{}
\AFblock{369}{294.167}{320.333}{}
\AFblock{370}{320.333}{348.333}{}
\AFblock{371}{348.333}{375.333}{}
\AFblock{372}{375.333}{404.0}{}
\AFblock{373}{404.0}{432.667}{}
\AFblock{374}{432.667}{476.333}{}
\AFblock{375}{476.333}{508.667}{}
\AFblock{376}{508.667}{535.833}{}
\AFblock{377}{535.833}{574.767}{}
\AFjoin{7}
\AFblock{378}{69.567}{115.5}{%
  \put(89.28,-70.57){\vbox{\AForigin{33}}}%
  \AFbox{464.75}{96.56}{21.08}{11.37}{equation.2.28}%
}
\AFblock{379}{115.5}{154.167}{}
\AFblock{380}{154.167}{186.167}{}
\AFblock{381}{186.167}{213.333}{%
  \AFbox{249.21}{212.37}{24.25}{11.79}{af.20.2}%
}
\AFblock{382}{213.333}{240.333}{}
\AFblock{383}{240.333}{267.5}{}
\AFblock{384}{267.5}{294.667}{}
\AFblock{385}{294.667}{324.667}{}
\AFblock{386}{324.667}{351.833}{}
\AFblock{387}{351.833}{391.167}{}
\AFblock{388}{391.167}{419.5}{}
\AFblock{389}{419.5}{461.667}{}
\AFblock{390}{461.667}{490.167}{}
\AFblock{391}{490.167}{517.333}{}
\AFblock{392}{517.333}{544.5}{}
\AFblock{393}{544.5}{572.1}{}

\subsubsection{Boundary signs at the free orbits}\label{original:sec:2.3.9}\label{original:34}
\hypertarget{af.34.0}{}%
We use the determinant identification of \cite[Lemma~7.16]{Sch} with the fiber product
convention (\hyperlink{equation.2.31}{2.31}). At a free intermediate orbit $O$ split off
the orbit directions on each parametrized level, using complements with zero evaluation
at the matched end. Lift the difference of the evaluations by the negative orbit
directions on the second factor. Passing these three directions across the $k_+$
remaining directions and reversing them gives $(-1)^{3k_++3}$. Moving $o(O)^\vee$
to the middle in (\hyperlink{equation.2.31}{2.31}) contributes $(-1)^{3(3+k_+)}$.
These signs cancel. Removing diagonal rotation leaves the order $o(P_-)o(P_+)$.
The convention for an incoming $\theta$ affects the first factor and the composite equally.

For two unmarked rigid levels the remaining directions are $t_-,t_+$. In this order
the outward direction and common translation are represented by $(1,-1)$ and $(1,1)$
up to positive factors. Removing common translation first therefore gives the same
sign for every pair in each of the three sums $(d_1^S)^2$, $\delta_1^S d_1^S$ and $d_1^S\delta_4^S$.

By the observation following (\ref{so:relations}), it suffices to compute
the marked boundary sums for $Q_2^1$ and $Q_4^1$. We write $\widetilde Q_4^1$ for
the deformation in Proposition~\hyperlink{equation.2.32}{2.32}. In
Proposition~\hyperlink{equation.2.36}{2.36} the constraint derivative at a glued zero
is a small perturbation of the split isomorphism at the broken pair. Its determinant
therefore has the limiting sign. Increasing separation points outward.

Suppose all marks stay on the level of index $i$, where $i=2$ or $4$. If the unmarked
level comes first, its positive translation increases the separation and gives $+d_i^S d_1^S$.
If it comes second, the outward direction is negative translation on that level.
Moving it past the $i$ directions of the marked trajectory gives no further sign since
$i$ is even. These ends thus contribute $d_i^S d_1^S-d_1^S d_i^S$.

For $Q_2^1$ the face $\lambda=0$ has outward normal $-\partial_\lambda$, which crosses
the three directions of $P_3$. At $\lambda=\pi$ both the normal and the orientation of
the three-dimensional target reverse. The two faces therefore contribute $+2d_3^S$.

For separated marks in $\widetilde Q_4^1$ use the translations of the two levels relative
to their marks. Moving the outward direction $\partial_T$ past the five trajectory
directions gives a minus sign. On the first segment in
(\hyperlink{equation.2.19}{2.19}) the first constraint is $\sigma_0=0$ and the second
has the variable angle, giving $-d_2^S d_3^S$. On the second segment the angle passes
the three directions of the second level. The resulting sign cancels the sign of
$-\sigma_0$ on that level, giving $-d_3^S d_2^S$.

Including the contribution at $\theta$ from
Proposition~\hyperlink{equation.2.32}{2.32}, we obtain in each matrix coefficient
\[
\begin{aligned}
 \#\partial Q_2^1 &= d_2^S d_1^S-d_1^S d_2^S+2d_3^S,\\[2pt]
 \#\partial \widetilde Q_4^1 &= d_4^S d_1^S-d_1^S d_4^S-d_2^S d_3^S-d_3^S d_2^S+\delta_4^S\delta_1^S .
\end{aligned}
\]
In particular, both sums use the same rigid count $d_3^S$ of $Q_3^0$.
\par
\subsubsection{The differential and its square}\label{original:sec:2.3.10}\label{original:35}
\setcounter{equation}{36}%
Fix the pointed splitting and a pair of handlebody Lagrangians as in
Proposition~\ref{handle:regular}. Choose a regular invariant path $J_\vartheta$
as in Lemmas~\hyperlink{equation.2.23}{2.23} and \hyperlink{equation.2.26}{2.26}.
Fix the orbit representatives and orientation generators, and choose the sections of
Subsection~\hyperlink{af.20.2}{2.3.4} with their prescribed values on the constant bands.
All strip counts below use this fixed pair of Lagrangians.

\begin{proposition}\label{strip:boundary}
\emph{The one-dimensional strip spaces used in the boundary calculation compactify to oriented one-manifolds, using the deformation of $Q_4^1$ at $\theta$. Each broken configuration described in Subsection~\hyperlink{af.23.1}{2.3.6} contributes one boundary point. The remaining
boundary points are the interval faces of $Q_2^1$. For the unmarked spaces, $Q_2^1$
and $\widetilde Q_4^1$, the signs are those of Subsection~\ref{original:sec:2.3.9}.}
\end{proposition}
\begin{proof}
Proposition~\hyperlink{equation.2.21}{2.21} and Corollary~\hyperlink{equation.2.30}{2.30}
give convergence without loss of energy, including on the support of the deformation.
The transition is compact. The possible broken pairs are finite by compactness in
dimension zero. Propositions~\hyperlink{equation.2.32}{2.32} and
\hyperlink{equation.2.36}{2.36} give an interval at each pair, exhausted by the
separation coordinate. Adjoin its endpoint using $1/r$ as coordinate. The intervals
can be taken disjoint by uniqueness of the limiting levels and marks. What remains
after deleting their open tails is compact by the same convergence argument. The
parameter faces are transverse, and the determinant comparison in Lemma~\AFstripglue{}
gives the stated orientations.
\end{proof}

\begin{definition}\label{strip:definition}
The \emph{symplectic instanton dg-module} of the pointed Heegaard
splitting $\mathfrak H$ is the left dg-module
\begin{equation}\label{strip:complex}
  (\mT_S(\mathfrak H),\widetilde d^S)=
  \big((\mA\otimes_{\Z} C_S(\mathfrak H))\oplus\Z\theta,\widetilde d^S\big).
\end{equation}
The components $d_i^S$ and $\delta_i^S$ in (\ref{so:generator}) are the signed counts
(\ref{so:unmarked}), (\ref{so:one-mark}) and
(\hyperlink{equation.2.19}{2.19}) for $(P_k^S,E_S)$.
\end{definition}

More explicitly, for an irreducible orbit $\alpha$, the coefficient of $\chi_2\beta$
in $\widetilde d^S\alpha$ counts strips in $P_3^S(\alpha,\beta)$ on which $\sigma_0$ vanishes
at the band centered at zero. The coefficient of $\chi_3\beta$ counts the strips with
two marks in $Q_4^0(\alpha,\beta)$. The auxiliary change of constraints at $\theta$
is used only for the one-dimensional relation.

\begin{proposition}\label{strip:square}
\emph{The counts are finite and $(\widetilde d^S)^2=0$.}
\end{proposition}
\begin{proof}
The index bounds in the proof of Proposition~\hyperlink{equation.2.21}{2.21}
leave no broken configuration in dimension zero. Transversality and compactness
therefore give finite counts. By Proposition~\ref{strip:boundary} the boundary
sums of Subsection~\ref{original:sec:2.3.9} vanish. They imply all of
(\ref{so:relations}) by the algebraic observation following that
display. Substituting in (\ref{so:columns}) proves the assertion.
\end{proof}

We can now define the group in Theorem~\ref{intro:AF} by
$SI(Y)=H_*(C_S(\mathfrak H),d_1^S)$. Its independence of the
choices follows from Theorem~\ref{cmp:ordinary}.
\par

\setcounter{equation}{40}
\subsection{The gauge theoretic instanton dg-module}\label{original:sec:2.4}\label{original:36}\hypertarget{af.36.4}{}
We now give the gauge theoretic counts, using sections of the
three-plane bundle associated to the basepoint fibration as
in~\cite[Section~6]{Fr}. We first choose instanton data matched
to the strip problem. Theorem~\hyperlink{equation.2.73}{2.73}
allows us to change the instanton data independently within
the class of Definition~\ref{so:gauge-module}.

\paragraph{Critical points.}
For the perturbations of Proposition~\ref{handle:regular} put
\begin{equation}\label{gauge:perturbation}
 \mathcal H(B)=h(B|_H)+h'(B|_{H'}).
\end{equation}
Restriction identifies the critical set of $\operatorname{CS}+\mathcal H$
modulo gauge transformations fixing the frame at $y$ with the
perturbed intersection,
\begin{equation}\label{gauge:restriction}
 \mathcal M_y(Y;\mathcal H)\cong\Lambda_h(H)\cap\Lambda_{h'}(H').
\end{equation}
Indeed, equal based holonomies identify the flat boundary connections
by a unique gauge transformation fixing the frame at $y$. In temporal
gauge on the collars the two connections then glue. The embeddings
of Proposition~\ref{handle:regular} give uniqueness up to based gauge.
The same argument identifies the linearized kernel modulo based
gauge with $T_\phi\Lambda\cap T_\phi\Lambda'$. By
\eqref{handle:clean} the kernel modulo full gauge is zero, including
at $\theta$.

Let $\mathfrak C_G^*$ be the irreducible critical points modulo full
gauge. The identification \eqref{gauge:restriction} gives a bijection
$\mathfrak C_G^*\cong\mathfrak C_S^*$. Denote the common set by
$\mathfrak C^*$. Give $C(Y)=\bigoplus_{\alpha\in\mathfrak C^*}\Z\alpha$
the homological spectral flow grading modulo eight. Extend it to
$\widetilde C(Y)$ by $|\theta|=0$ and $|\chi_i\alpha|=|\alpha|+i$.

\paragraph{Instantons.}
Write $P_k=P^G_k(\alpha,\beta)$ for the nonconstant finite-energy
instantons on $\R\times Y$ from $\alpha$ to $\beta$ modulo gauge
transformations preserving the asymptotic classes. Here $k$ is the
expected dimension before dividing by translation. With
$B_s=A|_{\{s\}\times Y}$ the equation is
\begin{equation}\label{gauge:asd}
 (F_A+*_Y\nabla_{B_s}\mathcal H)^+=0 .
\end{equation}
In temporal gauge this reads
$\partial_s B_s+*_Y F_{B_s}+\nabla_{B_s}\mathcal H=0$, with
$\int_\R\|\partial_s B_s\|_{L^2(Y)}^2\,ds<\infty$.
As for strips, put $\breve M_G(\alpha,\beta)_{k-1}=P_k^G(\alpha,\beta)/\R$.

\paragraph{The basepoint fibration.}
Set $P=[-1,1]\times Y$, $p=(0,y)$, and let $\mG_p(P)$ consist of
gauge transformations equal to the identity at $p$. On the irreducible
locus the projection
$\mathcal A^*(P)/\mG_p(P)\to\mathcal B^*(P)=\mathcal A^*(P)/\mG(P)$
is a principal $G$-bundle. Its fiber consists of adjoint frames at $p$,
since the stabilizer in $\SU$ is the center. The associated bundle is
\begin{equation}\label{gauge:bundle}
 \mathbb E_G=\big(\mathcal A^*(P)\times\mg\big)/\mG(P)
               \longrightarrow\mathcal B^*(P),
\end{equation}
where the action on $\mg$ is the adjoint action at $p$.
\par
\AFjoin{7}
\AFblock{394}{69.567}{98.0}{%
  \put(89.28,-70.57){\vbox{\AForigin{37}}}%
  \AFanchor{64.00}{af.37.1}%
}
\AFblock{395}{98.0}{125.0}{%
  \AFbox{320.83}{121.72}{11.69}{9.28}{cite.Fr}%
  \AFbox{498.17}{123.66}{21.08}{11.37}{equation.2.41}%
}
\AFblock{396}{125.0}{165.667}{}
\AFblock{397}{165.667}{222.667}{}
\AFblock{398}{222.667}{275.333}{%
  \AFbox{374.29}{252.08}{21.08}{11.37}{equation.2.44}%
}
\AFblock{399}{275.333}{296.333}{%
  \AFanchor{275.65}{af.37.0}%
  \AFbox{471.98}{293.20}{26.23}{9.28}{cite.DME}%
}
\AFblock{400}{296.333}{441.167}{%
  \AFanchor{430}{equation.2.44a}%
  \AFbox{140.22}{322.65}{24.25}{11.81}{af.27.2}%
  \AFinsert{347.809}{\noindent
translation $A(s)\mapsto A(s+t)$ first in
$o(P_k)=o(\R)o(\breve M_G(\alpha,\beta)_{k-1})$.
Thus a point of sign $\epsilon$ in $\breve M_G(\theta,\beta)_0$
gives the framed orientation $\epsilon\,o(\R)o(G)$, with outgoing rotation last.}%
  \AFinsert{374.907}{\noindent\hspace*{16.364bp}%
The signed counts of $\breve M_G(\alpha,\beta)_0$,
$\breve M_G(\alpha,\theta)_0$ and $\breve M_G(\theta,\beta)_0$
define $d_1,\delta_1,\delta_4$, respectively, as in
(\ref{so:unmarked}).
Reversing the orientation choice at $\theta$ reverses both $\delta_1$ and $\delta_4$.}%
}
\AFblock{401}{441.167}{520.5}{%
  \AFinsert{492.84}{\noindent\hfill(2.44a)}%
}
\AFblock{402}{520.5}{570.833}{%
  \AFbox{279.99}{537.78}{21.08}{11.37}{af.16.2}%
}
\AFblock{403}{570.833}{630.433}{%
  \AFanchor{568}{gauge.period}%
  \AFinsert{584.951}{%
\noindent\textbf{The orientation of the period.}\quad
For the identification of orientation sets under addition
of a charge-one instanton [\hyperlink{cite.Mil}{Mil}, Lemma 5.10] we use the
normalization of [\hyperlink{cite.Kro}{Kro}, p.~20]. On a closed K\"ahler surface
this identification preserves the complex orientations of
the deformation operators. We compare the two periods in
Subsection~\ref{gl:insertion}.}%
}
\phantomsection\label{original:38}
\noindent\textbf{Orienting the marked constraints.}\quad
Use \eqref{so:generator} with $C=C(Y)$ and $D=\widetilde d$.
The angle in $Q_2^\ell$ resolves an orientation issue for the
dependence condition defining Fr{\o}yshov's $v_2$~\cite[Lemma~6.1]{Fr}.
At a rank-one linear map $f:\R^2\to\R^3$, the normal space to the
rank-one locus is $\operatorname{Hom}(\ker f,\operatorname{coker} f)$.
The kernel and image sequences give $w_1(N)=w_1(\ker f)$ for this
normal bundle. Equivalently, on the projective circle $s_\lambda$
takes values in the three-plane twisted by the tautological line.

Cutting the circle at $[1:0]$ gives the interval of
\eqref{so:one-mark}. At its ends the normal and the orientation
of the three-dimensional target both reverse. We check the resulting
sign of $2d_3$ in \eqref{so:relations} below. For $Q_4^\ell$ the
change $\lambda\mapsto\lambda+\pi$ negates both three-plane factors,
so the product orientation descends to $L$.
Lemma~\ref{so:mod-two} compares the three section counts modulo two.

\paragraph{Choice of sections.}
Assume for now that the trajectory spaces are regular. Use the
$L^p_1$ completion on the band, with $p>4$ even, as
in~\cite[Section~2]{Fr}. Pull the sections back to the higher Sobolev
completions. Start with smooth sections having the prescribed values
at constant irreducible bands. We describe variations vanishing there.

Choose a countable locally finite trivializing cover with a smooth
subordinate partition of unity. In each chart use bumps on a countable
basis of balls avoiding the prescribed points. Multiply these by the
fiber basis vectors and also by linear functions from a countable
separating family. One can use cutoffs of the $p$-th power of the
Sobolev norm. Rescale the $j$-th variation in a chart to bound its
derivatives through order $j$ by $2^{-j}$ there. Use one $\ell^1$
space for all coefficients. Multiply the local sums by the partition
functions and add over the charts. Evaluation is smooth in the band
and the coefficients. At distinct nonconstant bands we can vary
values independently, and also first derivatives in any one
nonzero direction at each band.

Temporal uniqueness separates distinct marks. Thus for $T>0$ the
two equations are jointly transverse in the universal family.
Impose transversality for the one-mark problems, their interval
faces and the constraints on the individual levels of broken
trajectories, including levels with one trivial end. At $T=0$
impose transversality of $(\sigma_0,\sigma_1)$ to zero on $P_k$
itself. Its rank is six, so for $k\le5$ there are no such zeros,
even after adjoining $\lambda$.

On each compact part of a finite-dimensional source, finitely
many variations suffice by openness and a finite cover. Sard's
theorem gives density there and transversality on the compact set
is open. Apply Baire's theorem in the coefficient space to countable
compact exhaustions. This also allows the first jet conditions and
the countable family of interpolations in Lemma~\ref{so:mod-two}.
\par
\phantomsection\label{original:39}
\setcounter{equation}{44}
\noindent\textbf{Perturbations and regularity.}\quad
The largest index needed for the counts and the proof that
$\widetilde d^2=0$ is five, for $Q_4^1$. By
Lemma~\hyperlink{equation.2.63}{2.63} each broken limit in
dimension one has two nonconstant levels. The modification at
$\theta$ affects only $Q_4^1$. We use $Q_4^0$ for $d_4$.

\begin{proposition}\label{gauge:regular}
Use the perturbations of Proposition~\ref{handle:regular} and choose
the product metric on a collar of $\Sigma$ with $g_\Sigma$ real
analytic. There are arbitrarily small additions to $h,h'$ by
finitely many cylinder functions on the respective interiors,
vanishing near the entire solution spaces of the two
three-dimensional equations, with the following properties.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item The two handlebody solution spaces, their restriction maps
and the critical data of \eqref{gauge:restriction} are unchanged.
\item For $k\le5$ and at least one irreducible end, the trajectory
spaces of \eqref{gauge:asd} are regular. Modulo translation the
framed spaces are compact up to breaking, with smooth convergence
on compact bands, no loss of energy and continuous outer evaluations.
\item Near each two-level break occurring in the one-dimensional
counts there is an equivariant gluing collar, smooth for finite
length and exhausting the end. Relative to the framed fiber product
the boundary sign is $(-1)^{\widetilde i_-+\dim O_\alpha}$,
where $\widetilde i_-$ is the fiber index of the first level and
$\alpha$ is the incoming orbit.
\end{enumerate}
\end{proposition}

We use finite sums of the functions of Subsection~\ref{original:sec:2.2},
shrinking the unperturbed collar finitely many times. Retain the
notation $h,h'$ and $\mathcal H$ and put
\[
 \mathcal F=\operatorname{CS}+\mathcal H,\qquad V(B)=\nabla_B\mathcal H,
 \qquad X(B)=*_Y F_B+V(B).
\]
In temporal gauge set
$\mathcal E_I(A)=\int_I\|\partial_s B_s\|_{L^2(Y)}^2\,ds$
and $\mathcal E=\mathcal E_\R$.

\paragraph{Action and index.}
Let $\kappa>0$ be one period of $\operatorname{CS}$ in the gradient
normalization above. For a path class $z:\alpha\to\beta$ let $e(z)$
be the drop of a lift of $\mathcal F$ and put
$\widetilde i(z)=k(z)+\dim G_\alpha$, with $G_\alpha$ as in
\eqref{so:strip-index}. Both quantities add under concatenation.
Choosing the positive generator by the action drop gives
\begin{equation}\label{gauge:period}
 e(z+n)=e(z)+n\kappa,\qquad \widetilde i(z+n)=\widetilde i(z)+8n .
\end{equation}
Indeed $\mathcal H$ is single-valued. For the index use excision
and the index formula on $S^1\times Y$ as in
\cite[Definition~3.10 and Remark~3.11]{DME} and~\cite[Section~4.3]{Mil}.
The holonomy Hessian has order zero and leaves this loop index
unchanged. The extended Hessian at a critical point has kernel
the Lie algebra of its stabilizer. The incoming stabilizer
correction counts these zero modes with the same spectral flow
convention on the two sides of a break. In particular the constant
path has $\widetilde i=0$, even at $\theta$.

In the notation of~\cite{DME}, $i=k$ and $\widetilde i$ is the
index of the fiber of $e_-$. This gives \eqref{so:strip-index} by
taking the relative grading from $\theta$. Along a solution,
$\mathcal E=e(z)$. Thus $k,\alpha,\beta$ fix the energy $E_0$.
We order the regularity argument by these energies.
\par
\AFjoin{7}
\AFblock{404}{70.233}{134.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{40}}}%
  \AFanchor{86.05}{equation.2.47}%
}
\AFblock{405}{134.167}{179.0}{}
\AFblock{406}{179.0}{223.667}{%
  \AFanchor{186.16}{equation.2.48}%
}
\AFblock{407}{223.667}{260.0}{}
\AFblock{408}{260.0}{291.667}{%
  \AFbox{310.92}{277.28}{20.70}{11.81}{equation.2.47}%
}
\AFblock{409}{291.667}{318.833}{}
\AFblock{410}{318.833}{353.833}{}
\AFblock{411}{353.833}{375.333}{%
  \AFbox{398.39}{372.17}{17.76}{9.43}{cite.Mil}%
}
\AFblock{412}{375.333}{419.333}{}
\AFblock{413}{419.333}{452.333}{%
  \AFanchor{417.79}{equation.2.49}%
}
\AFblock{414}{452.333}{483.5}{}
\AFblock{415}{483.5}{533.667}{%
  \AFbox{271.20}{498.65}{18.36}{9.59}{cite.SW}%
  \AFbox{461.92}{498.49}{19.57}{9.28}{cite.KM}%
  \AFbox{91.92}{525.59}{28.05}{9.43}{cite.DFL2}%
  \AFbox{218.58}{525.59}{17.76}{9.43}{cite.Mil}%
}
\AFblock{416}{533.667}{559.667}{%
  \AFanchor{532.56}{equation.2.50}%
}
\AFblock{417}{559.667}{591.0}{%
  \AFbox{329.48}{590.09}{21.08}{11.37}{equation.2.50}%
}
\AFblock{418}{591.0}{617.833}{}
\AFblock{419}{617.833}{646.1}{}
\AFjoin{3.6}
\AFblock{420}{68.233}{98.0}{%
  \put(89.28,-69.23){\vbox{\AForigin{41}}}%
}
\AFblock{421}{98.0}{156.667}{%
  \AFbox{264.34}{108.33}{18.36}{9.59}{cite.SW}%
}
\AFblock{422}{156.667}{182.0}{}
\AFblock{423}{182.0}{214.667}{}
\AFblock{424}{214.667}{242.5}{}
\AFblock{425}{242.5}{268.0}{}
\AFblock{426}{268.0}{296.0}{}
\AFblock{427}{296.0}{323.333}{}
\AFblock{428}{323.333}{350.167}{}
\AFblock{429}{350.167}{376.667}{%
  \AFbox{172.04}{375.91}{21.08}{11.37}{equation.2.50}%
  \AFbox{447.89}{374.10}{18.96}{9.40}{cite.Kro}%
}
\AFblock{430}{376.667}{404.667}{}
\AFblock{431}{404.667}{431.5}{%
  \AFbox{244.16}{414.78}{18.36}{9.59}{cite.SW}%
}
\AFblock{432}{431.5}{475.333}{}
\AFblock{433}{475.333}{508.167}{}
\AFblock{434}{508.167}{556.833}{}
\AFblock{435}{556.833}{578.333}{%
  \AFbox{261.93}{576.97}{21.08}{11.37}{equation.2.50}%
}
\AFblock{436}{578.333}{610.5}{%
  \AFbox{103.00}{588.59}{11.69}{9.28}{cite.Fr}%
}
\AFblock{437}{610.5}{636.167}{}
\AFblock{438}{636.167}{682.1}{}
\AFjoin{7}
\AFblock{439}{70.233}{102.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{42}}}%
  \AFbox{418.25}{81.08}{28.05}{9.43}{cite.DFL2}%
}
\AFblock{440}{102.167}{196.833}{%
  \AFanchor{99.59}{af.42.3}%
  \AFanchor{99.60}{equation.2.51}%
  \AFanchor{160.64}{equation.2.52}%
  \AFbox{91.56}{132.63}{21.08}{11.37}{equation.2.43}%
}
\AFblock{441}{196.833}{219.0}{}
\AFblock{442}{219.0}{255.833}{}
\AFblock{443}{255.833}{282.167}{}
\AFblock{444}{282.167}{315.5}{%
  \AFbox{91.56}{313.91}{21.08}{11.37}{equation.2.50}%
}
\AFblock{445}{315.5}{373.667}{}
\AFblock{446}{373.667}{401.833}{%
  \AFanchor{373.13}{equation.2.53}%
}
\AFblock{447}{401.833}{433.333}{}
\AFblock{448}{433.333}{460.333}{%
  \AFbox{502.48}{445.91}{21.24}{11.79}{equation.2.49}%
}
\AFblock{449}{460.333}{505.333}{%
  \AFbox{499.73}{486.14}{21.08}{11.37}{equation.2.53}%
}
\AFblock{450}{505.333}{531.167}{}
\AFblock{451}{531.167}{550.167}{}
\AFblock{452}{550.167}{590.667}{%
  \AFbox{262.44}{575.80}{21.08}{11.37}{equation.2.53}%
}
\AFblock{453}{590.667}{660.433}{%
  \AFbox{125.42}{618.26}{21.47}{14.84}{equation.2.49}%
}
\AFjoin{7}
\AFblock{454}{70.233}{131.333}{%
  \put(89.28,-71.23){\vbox{\AForigin{43}}}%
  \AFbox{180.34}{102.85}{21.08}{11.71}{equation.2.47}%
  \AFbox{275.30}{116.51}{20.74}{11.81}{af.42.3}%
}
\AFblock{455}{131.333}{159.333}{}
\AFblock{456}{159.333}{188.333}{}
\AFblock{457}{188.333}{228.833}{%
  \AFbox{125.81}{200.80}{21.47}{11.79}{af.42.3}%
}
\AFblock{458}{228.833}{283.0}{%
  \AFbox{270.37}{268.54}{21.46}{14.93}{equation.2.49}%
  \AFbox{475.94}{282.09}{21.46}{11.80}{af.42.3}%
}
\AFblock{459}{283.0}{310.0}{}
\AFblock{460}{310.0}{338.667}{}
\AFblock{461}{338.667}{367.167}{%
  \AFbox{358.60}{350.62}{18.36}{9.59}{cite.SW}%
}
\AFblock{462}{367.167}{398.5}{%
  \AFbox{237.21}{393.05}{21.08}{11.37}{equation.2.46}%
}
\AFblock{463}{398.5}{437.333}{%
  \AFanchor{407.29}{equation.2.54}%
}
\AFblock{464}{437.333}{468.5}{%
  \AFbox{389.54}{467.62}{21.05}{11.79}{equation.2.49}%
}
\AFblock{465}{468.5}{495.667}{}
\AFblock{466}{495.667}{523.0}{}
\AFblock{467}{523.0}{579.833}{%
  \AFanchor{542.06}{equation.2.55}%
  \AFbox{359.42}{534.95}{21.08}{11.37}{equation.2.54}%
}
\AFblock{468}{579.833}{611.667}{}
\AFblock{469}{611.667}{639.433}{%
  \AFbox{91.56}{623.90}{21.08}{11.37}{equation.2.48}%
}
\AFjoin{7}
\AFblock{470}{67.233}{97.833}{%
  \put(89.28,-68.23){\vbox{\AForigin{44}}}%
}
\AFblock{471}{97.833}{153.667}{}
\AFblock{472}{153.667}{190.167}{}
\AFblock{473}{190.167}{229.833}{}
\AFblock{474}{229.833}{261.167}{}
\AFblock{475}{261.167}{288.333}{}
\AFblock{476}{288.333}{315.333}{}
\AFblock{477}{315.333}{362.833}{}
\AFblock{478}{362.833}{399.0}{}
\AFblock{479}{399.0}{430.833}{}
\AFblock{480}{430.833}{469.5}{%
  \AFanchor{436.30}{equation.2.56}%
}
\AFblock{481}{469.5}{501.333}{}
\AFblock{482}{501.333}{528.167}{}
\AFblock{483}{528.167}{555.767}{%
  \AFbox{499.73}{540.34}{21.08}{11.37}{equation.2.16}%
  \AFbox{274.85}{551.95}{17.76}{9.43}{cite.Mil}%
  \AFbox{373.63}{551.95}{26.23}{9.28}{cite.DME}%
}
\AFjoin{7}
\AFblock{484}{68.567}{102.333}{%
  \put(89.28,-69.57){\vbox{\AForigin{45}}}%
}
\AFblock{485}{102.333}{128.667}{}
\AFblock{486}{128.667}{178.333}{}
\AFblock{487}{178.333}{204.0}{}
\AFblock{488}{204.0}{223.167}{}
\AFblock{489}{223.167}{262.833}{}
\AFblock{490}{262.833}{321.333}{}
\AFblock{491}{321.333}{367.0}{}
\AFblock{492}{367.0}{394.833}{}
\AFblock{493}{394.833}{421.0}{}
\AFblock{494}{421.0}{464.5}{}
\AFblock{495}{464.5}{484.0}{}
\AFblock{496}{484.0}{509.333}{}
\AFblock{497}{509.333}{568.5}{%
  \AFanchor{541.54}{equation.2.57}%
}
\AFblock{498}{568.5}{600.333}{%
  \AFbox{264.74}{599.08}{21.08}{11.37}{equation.2.57}%
}
\AFblock{499}{600.333}{628.1}{%
  \AFbox{424.25}{624.39}{18.36}{9.58}{cite.SW}%
}
\AFjoin{7}
\AFblock{500}{69.567}{97.5}{%
  \put(89.28,-70.57){\vbox{\AForigin{46}}}%
  \AFbox{503.22}{96.99}{21.31}{11.79}{af.42.3}%
}
\AFblock{501}{97.5}{129.5}{}
\AFblock{502}{129.5}{154.167}{}
\AFblock{503}{154.167}{173.667}{}
\AFblock{504}{173.667}{221.333}{%
  \AFbox{402.88}{186.22}{21.08}{11.37}{equation.2.57}%
}
\AFblock{505}{221.333}{246.5}{%
  \AFanchor{219.80}{equation.2.58}%
}
\AFblock{506}{246.5}{278.667}{}
\AFblock{507}{278.667}{305.667}{%
  \AFbox{104.56}{304.44}{21.08}{11.37}{equation.2.57}%
}
\AFblock{508}{305.667}{354.333}{}
\AFblock{509}{354.333}{376.0}{}
\AFblock{510}{376.0}{403.0}{%
  \AFbox{448.28}{388.14}{21.08}{11.37}{equation.2.46}%
  \AFbox{286.23}{401.68}{21.08}{11.37}{equation.2.42}%
}
\AFblock{511}{403.0}{447.5}{}
\AFblock{512}{447.5}{477.333}{%
  \AFbox{498.36}{474.10}{20.78}{9.40}{cite.Mor}%
}
\AFblock{513}{477.333}{504.333}{}
\AFblock{514}{504.333}{544.833}{}
\AFblock{515}{544.833}{572.333}{}
\AFblock{516}{572.333}{610.767}{}
\AFjoin{7}
\AFblock{517}{70.233}{115.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{47}}}%
  \AFbox{147.60}{94.62}{28.05}{9.43}{cite.DFL2}%
}
\AFblock{518}{115.833}{151.5}{%
  \AFanchor{113.14}{equation.2.59}%
}
\AFblock{519}{151.5}{188.0}{%
  \AFanchor{155.75}{equation.2.60}%
}
\AFblock{520}{188.0}{223.167}{}
\AFblock{521}{223.167}{255.5}{}
\AFblock{522}{255.5}{282.833}{}
\AFblock{523}{282.833}{314.333}{}
\AFblock{524}{314.333}{339.0}{}
\AFblock{525}{339.0}{358.167}{}
\AFblock{526}{358.167}{385.833}{}
\AFblock{527}{385.833}{412.833}{%
  \AFbox{91.56}{398.02}{21.08}{11.37}{equation.2.57}%
  \AFbox{337.37}{398.02}{21.08}{11.37}{equation.2.58}%
}
\AFblock{528}{412.833}{440.0}{}
\AFblock{529}{440.0}{467.0}{%
  \AFbox{200.76}{452.64}{15.36}{11.79}{equation.2.7}%
}
\AFblock{530}{467.0}{494.167}{}
\AFblock{531}{494.167}{521.333}{%
  \AFbox{234.49}{504.63}{18.36}{9.59}{cite.SW}%
}
\AFblock{532}{521.333}{562.167}{}
\AFblock{533}{562.167}{588.667}{}
\AFblock{534}{588.667}{616.767}{%
  \AFbox{363.09}{614.81}{21.08}{11.37}{equation.2.60}%
}
\AFjoin{7}
\AFblock{535}{70.233}{98.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{48}}}%
}
\AFblock{536}{98.167}{124.667}{}
\AFblock{537}{124.667}{165.667}{%
  \AFbox{203.17}{164.31}{21.08}{11.37}{equation.2.60}%
}
\AFblock{538}{165.667}{192.833}{%
  \AFbox{498.13}{191.41}{21.08}{11.37}{equation.2.50}%
}
\AFblock{539}{192.833}{219.833}{}
\AFblock{540}{219.833}{268.167}{}
\AFblock{541}{268.167}{289.833}{}
\AFblock{542}{289.833}{330.667}{%
  \AFbox{303.35}{302.20}{21.08}{11.37}{equation.2.46}%
}
\AFblock{543}{330.667}{357.667}{}
\AFblock{544}{357.667}{384.833}{%
  \AFbox{91.56}{369.95}{21.08}{11.37}{equation.2.54}%
}
\AFblock{545}{384.833}{412.0}{%
  \AFbox{321.80}{410.60}{21.08}{11.37}{equation.2.55}%
}
\AFblock{546}{412.0}{454.0}{}
\AFblock{547}{454.0}{482.667}{}
\AFblock{548}{482.667}{509.667}{%
  \AFbox{221.31}{508.43}{21.08}{11.37}{equation.2.52}%
}
\AFblock{549}{509.667}{536.833}{%
  \AFbox{142.38}{522.41}{21.46}{11.79}{equation.2.47}%
}
\AFblock{550}{536.833}{579.0}{}
\renewcommand{\AFpenalty}{9000}
\AFblock{551}{579.0}{607.667}{%
  \AFbox{379.33}{592.71}{21.08}{11.37}{equation.2.57}%
}
\renewcommand{\AFpenalty}{0}
\AFblock{552}{607.667}{634.667}{%
  \AFbox{123.93}{620.24}{20.85}{11.79}{equation.2.59}%
}
\AFblock{553}{634.667}{661.833}{}
\AFblock{554}{661.833}{702.767}{%
  \AFbox{446.13}{701.53}{20.70}{11.79}{equation.2.45}%
}
\AFjoin{7}
\AFblock{555}{70.233}{142.0}{%
  \put(89.28,-71.23){\vbox{\AForigin{49}}}%
  \AFanchor{65}{gauge.collar}%
  \AFbox{364.08}{83.44}{20.89}{11.87}{equation.2.45}%
}
\AFblock{556}{142.0}{173.167}{}
\AFblock{557}{173.167}{201.167}{}
\AFblock{558}{201.167}{244.833}{%
  \AFanchor{218.35}{equation.2.61}%
  \AFbox{139.07}{211.39}{17.76}{9.43}{cite.Mil}%
}
\AFblock{559}{244.833}{278.333}{}
\AFblock{560}{278.333}{307.0}{%
  \AFanchor{275}{gauge.parallel}%
  \AFbox{410.83}{305.98}{21.08}{11.37}{equation.2.52}%
}
\AFblock{561}{307.0}{326.833}{}
\AFblock{562}{326.833}{365.0}{}
\AFblock{563}{365.0}{396.167}{}
\AFblock{564}{396.167}{436.833}{}
\AFblock{565}{436.833}{477.333}{}
\AFblock{566}{477.333}{505.0}{}
\AFblock{567}{505.0}{533.167}{%
  \AFanchor{528}{gauge.inverse}%
}
\AFblock{568}{533.167}{609.0}{}
\AFblock{569}{609.0}{647.833}{}
\AFblock{570}{647.833}{668.167}{}
\AFblock{571}{668.167}{709.433}{}
\AFjoin{1.4}
\AFblock{572}{68.567}{111.5}{%
  \put(89.28,-69.57){\vbox{\AForigin{50}}}%
}
\AFblock{573}{111.5}{164.5}{%
  \AFbox{249.07}{148.82}{17.76}{9.43}{cite.Mil}%
}
\AFblock{574}{164.5}{192.667}{}
\AFblock{575}{192.667}{219.833}{}
\AFblock{576}{219.833}{247.0}{}
\AFblock{577}{247.0}{274.0}{}
\AFblock{578}{274.0}{301.167}{}
\AFblock{579}{301.167}{329.667}{}
\AFblock{580}{329.667}{358.333}{%
  \AFbox{258.80}{356.98}{21.08}{11.37}{equation.2.61}%
}
\AFblock{581}{358.333}{384.667}{}
\AFblock{582}{384.667}{429.833}{}
\AFblock{583}{429.833}{515.167}{}
\AFblock{584}{515.167}{546.667}{}
\AFblock{585}{546.667}{574.433}{}
\AFjoin{3.6}
\AFblock{586}{70.233}{98.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{51}}}%
}
\AFblock{587}{98.167}{141.333}{}
\AFblock{588}{141.333}{174.833}{}
\AFblock{589}{174.833}{248.833}{}
\AFblock{590}{248.833}{275.667}{}
\AFblock{591}{275.667}{303.167}{}
\AFblock{592}{303.167}{363.5}{}
\AFblock{593}{363.5}{394.0}{}
\AFblock{594}{394.0}{420.667}{}
\AFblock{595}{420.667}{462.667}{}
\AFblock{596}{462.667}{490.1}{}
\AFjoin{7}
\AFblock{597}{68.567}{97.833}{%
  \put(89.28,-69.57){\vbox{\AForigin{52}}}%
}
\AFblock{598}{97.833}{137.333}{}
\AFblock{599}{137.333}{156.5}{}
\AFblock{600}{156.5}{184.5}{}
\AFblock{601}{184.5}{203.833}{}
\AFblock{602}{203.833}{231.0}{}
\AFblock{603}{231.0}{258.0}{}
\AFblock{604}{258.0}{298.667}{}
\AFblock{605}{298.667}{326.0}{}
\AFblock{606}{326.0}{352.833}{}
\AFblock{607}{352.833}{381.5}{%
  \AFanchor{374}{gauge.reassembly}%
}
\AFblock{608}{381.5}{410.0}{%
  \AFbox{373.65}{406.82}{17.76}{9.43}{cite.Mil}%
}
\AFblock{609}{410.0}{437.167}{}
\AFblock{610}{437.167}{464.333}{}
\AFblock{611}{464.333}{490.5}{}
\AFblock{612}{490.5}{517.667}{%
  \AFbox{338.17}{517.15}{21.08}{11.37}{equation.2.43}%
}
\AFblock{613}{517.667}{557.433}{}
\AFjoin{7}
\AFblock{614}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{53}}}%
}
\AFblock{615}{97.833}{124.167}{}
\AFblock{616}{124.167}{154.667}{}
\AFblock{617}{154.667}{181.5}{}
\AFblock{618}{181.5}{208.667}{}
\AFblock{619}{208.667}{234.5}{}
\AFblock{620}{234.5}{262.5}{}
\AFblock{621}{262.5}{289.833}{}
\AFblock{622}{289.833}{318.5}{}
\AFblock{623}{318.5}{347.0}{}
\AFblock{624}{347.0}{391.833}{}
\AFblock{625}{391.833}{417.833}{}
\AFblock{626}{417.833}{450.333}{}
\AFblock{627}{450.333}{491.433}{}
\AFjoin{7}
\AFblock{628}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{54}}}%
  \AFanchor{65}{gauge.exhaustion}%
}
\AFblock{629}{97.833}{125.0}{}
\AFblock{630}{125.0}{152.0}{}
\AFblock{631}{152.0}{179.167}{}
\AFblock{632}{179.167}{218.667}{%
  \AFbox{395.68}{191.41}{21.08}{11.37}{equation.2.52}%
}
\AFblock{633}{218.667}{247.0}{}
\AFblock{634}{247.0}{274.0}{%
  \AFbox{220.52}{273.13}{21.46}{11.79}{af.42.3}%
}
\AFblock{635}{274.0}{301.333}{}
\AFblock{636}{301.333}{327.0}{%
  \AFbox{279.71}{313.35}{21.08}{11.37}{equation.2.52}%
}
\AFblock{637}{327.0}{355.333}{}
\AFblock{638}{355.333}{395.833}{}
\AFblock{639}{395.833}{423.0}{}
\AFblock{640}{423.0}{450.167}{}
\AFblock{641}{450.167}{477.333}{}
\AFblock{642}{477.333}{504.333}{%
  \AFbox{177.91}{489.49}{21.08}{11.37}{equation.2.61}%
}
\AFblock{643}{504.333}{531.5}{}
\AFblock{644}{531.5}{559.1}{}
\AFjoin{7}
\AFblock{645}{70.233}{98.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{55}}}%
}
\AFblock{646}{98.167}{125.0}{}
\AFblock{647}{125.0}{160.0}{%
  \AFbox{289.86}{151.18}{21.08}{11.79}{af.61.3}%
}
\AFblock{648}{160.0}{181.667}{%
  \AFbox{330.62}{180.26}{21.08}{11.37}{equation.2.61}%
}
\AFblock{649}{181.667}{208.667}{}
\AFblock{650}{208.667}{241.333}{}
\AFblock{651}{241.333}{265.333}{}
\AFblock{652}{265.333}{290.0}{}
\AFblock{653}{290.0}{314.667}{}
\AFblock{654}{314.667}{334.0}{}
\AFblock{655}{334.0}{361.0}{}
\AFblock{656}{361.0}{417.167}{%
  \AFbox{302.72}{371.20}{17.76}{9.43}{cite.Mil}%
  \AFbox{410.84}{371.20}{26.23}{9.28}{cite.DME}%
}
\AFblock{657}{417.167}{443.333}{}
\AFblock{658}{443.333}{475.0}{}
\AFblock{659}{475.0}{542.667}{%
  \AFanchor{474}{equation.2.61a}%
  \AFbox{443.45}{525.81}{17.76}{9.43}{cite.Mil}%
  \AFinsert{488.735}{\noindent\textbf{Lemma 2.61a.}\enspace
\emph{With these conventions the gluing identification of the parametrized
framed tangent spaces preserves the orientation prescribed by the determinant lines.}}%
}
\AFblock{660}{542.667}{570.1}{}
\AFjoin{7}
\AFblock{661}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{56}}}%
  \AFanchor{65}{gauge.trace}%
}
\AFblock{662}{97.833}{124.667}{}
\AFblock{663}{124.667}{143.833}{}
\AFblock{664}{143.833}{168.667}{}
\AFblock{665}{168.667}{200.833}{}
\AFblock{666}{200.833}{227.667}{}
\AFblock{667}{227.667}{259.833}{}
\AFblock{668}{259.833}{285.5}{}
\AFblock{669}{285.5}{332.833}{%
  \AFbox{237.05}{328.15}{17.76}{9.43}{cite.Mil}%
}
\AFblock{670}{332.833}{375.333}{%
  \AFanchor{329}{gauge.scalar}%
  \AFbox{504.62}{344.69}{17.76}{9.43}{cite.Mil}%
  \AFbox{238.71}{360.17}{21.08}{11.37}{equation.2.56}%
}
\AFblock{671}{375.333}{402.167}{}
\AFblock{672}{402.167}{429.5}{}
\AFblock{673}{429.5}{461.5}{}
\AFblock{674}{461.5}{486.5}{}
\AFblock{675}{486.5}{522.0}{}
\AFblock{676}{522.0}{553.1}{}
\AFjoin{3.6}
\AFblock{677}{68.233}{98.167}{%
  \put(89.28,-69.23){\vbox{\AForigin{57}}}%
}
\AFblock{678}{98.167}{125.0}{}
\AFblock{679}{125.0}{165.667}{}
\AFblock{680}{165.667}{192.667}{}
\AFblock{681}{192.667}{219.833}{}
\AFblock{682}{219.833}{260.333}{%
  \AFanchor{225}{gauge.scalar-row}%
  \AFbox{103.09}{259.15}{21.08}{11.37}{equation.2.56}%
}
\AFblock{683}{260.333}{287.833}{}
\AFblock{684}{287.833}{314.667}{}
\AFblock{685}{314.667}{341.833}{}
\AFblock{686}{341.833}{368.833}{}
\AFblock{687}{368.833}{396.0}{}
\AFblock{688}{396.0}{422.667}{}
\AFblock{689}{422.667}{449.833}{}
\AFblock{690}{449.833}{532.833}{%
  \AFbox{340.74}{474.00}{17.76}{9.43}{cite.Mil}%
}
\AFblock{691}{532.833}{570.167}{%
  \AFbox{429.52}{547.85}{17.76}{9.43}{cite.Mil}%
}
\AFblock{692}{570.167}{595.0}{}
\AFblock{693}{595.0}{640.833}{%
  \AFbox{220.87}{637.51}{17.76}{9.43}{cite.Mil}%
}
\AFblock{694}{640.833}{667.833}{}
\AFblock{695}{667.833}{706.767}{}
\AFjoin{7}
\AFblock{696}{70.233}{102.5}{%
  \put(89.28,-71.23){\vbox{\AForigin{58}}}%
  \AFanchor{65}{gauge.projection}%
}
\AFblock{697}{102.5}{127.5}{}
\AFblock{698}{127.5}{146.833}{}
\AFblock{699}{146.833}{205.5}{}
\AFblock{700}{205.5}{243.0}{}
\AFblock{701}{243.0}{268.0}{}
\AFblock{702}{268.0}{300.333}{}
\AFblock{703}{300.333}{327.5}{}
\AFblock{704}{327.5}{354.5}{}
\AFblock{705}{354.5}{381.667}{}
\AFblock{706}{381.667}{437.667}{}
\AFblock{707}{437.667}{464.333}{}
\AFblock{708}{464.333}{508.333}{}
\AFblock{709}{508.333}{540.833}{}
\AFblock{710}{540.833}{567.0}{}
\AFblock{711}{567.0}{595.0}{}
\AFblock{712}{595.0}{649.0}{}
\AFblock{713}{649.0}{676.767}{}
\AFjoin{3.6}
\AFblock{714}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{59}}}%
}
\AFblock{715}{97.833}{125.0}{}
\AFblock{716}{125.0}{152.0}{}
\AFblock{717}{152.0}{192.667}{}
\AFblock{718}{192.667}{232.167}{}
\AFblock{719}{232.167}{274.333}{}
\AFblock{720}{274.333}{302.667}{%
  \AFbox{307.72}{297.86}{17.76}{9.43}{cite.Mil}%
}
\AFblock{721}{302.667}{330.5}{}
\AFblock{722}{330.5}{358.0}{}
\AFblock{723}{358.0}{389.5}{}
\AFblock{724}{389.5}{427.167}{}
\AFblock{725}{427.167}{458.5}{}
\AFblock{726}{458.5}{485.5}{}
\AFblock{727}{485.5}{530.833}{}
\AFblock{728}{530.833}{556.333}{}
\AFblock{729}{556.333}{590.0}{}
\AFblock{730}{590.0}{611.5}{}
\AFblock{731}{611.5}{642.5}{}
\AFblock{732}{642.5}{689.767}{%
  \AFanchor{643.99}{equation.2.62}%
  \AFbox{114.94}{686.04}{26.23}{9.28}{cite.DME}%
  \AFbox{343.46}{688.41}{21.08}{11.79}{equation.2.45}%
}
\AFjoin{7}
\AFblock{733}{68.233}{133.0}{%
  \put(89.28,-69.23){\vbox{\AForigin{60}}}%
  \AFanchor{99.59}{af.60.1}%
  \AFanchor{99.60}{equation.2.63}%
  \AFinsert{80.05}{\noindent\textbf{The possible limits.}\quad
We use the constraints in (\hyperlink{equation.2.44a}{2.44a}).
In $Q_i^\ell$ the expected dimension after imposing the constraints
is $\ell$. The unmarked spaces are divided by translation.}%
}
\AFblock{734}{133.0}{165.333}{}
\AFblock{735}{165.333}{203.0}{%
  \AFbox{201.10}{183.49}{20.70}{12.76}{equation.2.47}%
  \AFbox{368.79}{183.49}{20.70}{12.76}{equation.2.45}%
}
\AFblock{736}{203.0}{240.833}{}
\AFblock{737}{240.833}{273.0}{%
  \AFbox{201.30}{271.38}{21.08}{11.37}{equation.2.46}%
}
\AFblock{738}{273.0}{298.667}{}
\AFblock{739}{298.667}{327.0}{}
\AFblock{740}{327.0}{354.0}{}
\AFblock{741}{354.0}{381.0}{}
\renewcommand{\AFpenalty}{9000}
\AFblock{742}{381.0}{408.167}{}
\renewcommand{\AFpenalty}{0}
\AFblock{743}{408.167}{435.333}{}
\AFblock{744}{435.333}{466.833}{}
\AFblock{745}{466.833}{512.433}{}
\AFjoin{7}
\AFblock{746}{70.233}{100.5}{%
  \put(89.28,-71.23){\vbox{\AForigin{61}}}%
  \AFbox{422.77}{81.08}{11.69}{9.28}{cite.Fr}%
}
\AFblock{747}{100.5}{161.667}{%
  \AFanchor{97.48}{af.61.3}%
  \AFanchor{97.49}{equation.2.64}%
  \AFinsert{154.682}{\noindent\makebox[\linewidth][c]{$\displaystyle
 (a_-,a_+)\in\breve M_G(\alpha,\theta)_0\times\breve M_G(\theta,\beta)_0$}}%
}
\AFblock{748}{161.667}{194.5}{}
\AFblock{749}{194.5}{225.167}{}
\AFblock{750}{225.167}{278.667}{%
  \AFbox{346.04}{238.82}{21.18}{12.76}{equation.2.45}%
}
\AFblock{751}{278.667}{309.5}{}
\AFblock{752}{309.5}{359.667}{%
  \AFanchor{329.64}{equation.2.65}%
}
\AFblock{753}{359.667}{391.5}{}
\AFblock{754}{391.5}{419.167}{}
\AFblock{755}{419.167}{447.0}{%
  \AFbox{205.49}{445.72}{21.08}{11.37}{equation.2.43}%
}
\AFblock{756}{447.0}{487.333}{}
\AFblock{757}{487.333}{517.167}{}
\AFblock{758}{517.167}{584.333}{}
\AFblock{759}{584.333}{616.0}{}
\AFblock{760}{616.0}{683.667}{%
  \AFanchor{658.06}{equation.2.66}%
  \AFbox{338.94}{628.47}{21.08}{11.37}{equation.2.33}%
  \AFbox{151.05}{642.02}{21.08}{11.37}{equation.2.65}%
}
\AFblock{761}{683.667}{724.767}{}
\AFjoin{1.4}
\AFblock{762}{70.233}{97.5}{%
  \put(89.28,-71.23){\vbox{\AForigin{62}}}%
}
\AFblock{763}{97.5}{126.667}{%
  \AFbox{195.27}{110.11}{21.08}{11.37}{equation.2.34}%
  \AFbox{294.66}{110.11}{21.08}{11.37}{af.29.2}%
}
\AFblock{764}{126.667}{171.667}{}
\AFblock{765}{171.667}{202.333}{}
\AFblock{766}{202.333}{242.5}{}
\AFblock{767}{242.5}{270.0}{}
\AFblock{768}{270.0}{295.833}{}
\AFblock{769}{295.833}{342.667}{%
  \AFbox{499.73}{309.26}{21.08}{11.37}{equation.2.62}%
}
\AFblock{770}{342.667}{373.167}{}
\AFblock{771}{373.167}{405.333}{}
\AFblock{772}{405.333}{430.333}{}
\AFblock{773}{430.333}{454.5}{}
\AFblock{774}{454.5}{479.5}{%
  \AFanchor{452.98}{equation.2.67}%
}
\AFblock{775}{479.5}{512.0}{%
  \AFbox{409.94}{495.04}{17.15}{9.43}{cite.Fr1}%
}
\AFblock{776}{512.0}{537.5}{}
\AFblock{777}{537.5}{566.167}{%
  \AFbox{191.60}{551.17}{21.08}{11.37}{equation.2.67}%
  \AFbox{380.65}{551.17}{21.08}{11.37}{af.29.2}%
}
\AFblock{778}{566.167}{609.667}{}
\AFblock{779}{609.667}{647.5}{%
  \AFbox{156.83}{627.88}{21.08}{11.37}{equation.2.66}%
  \AFbox{476.16}{627.88}{21.08}{11.37}{equation.2.65}%
}
\AFblock{780}{647.5}{681.1}{}
\AFjoin{7}
\AFblock{781}{70.233}{179.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{63}}}%
  \AFanchor{64.00}{af.63.2}%
  \AFbox{461.78}{96.56}{21.08}{11.37}{equation.2.61}%
  \AFinsert{120.727}{\noindent\hspace*{16.364bp}%
Let $X_-=\breve M_G(\alpha,\gamma)_{k_- -1}$ and
$X_+=\breve M_G(\gamma,\beta)_{k_+ -1}$ be the two unframed levels,
reduced by translation. A free intermediate orbit admits a unique
relative rotation matching the two representatives. The boundary
of the translation quotient of the framed space has sign}%
}
\AFblock{782}{179.167}{209.667}{}
\AFblock{783}{209.667}{290.5}{%
  \AFanchor{264.50}{equation.2.68}%
}
\AFblock{784}{290.5}{322.5}{%
  \AFanchor{290.86}{af.63.1}%
}
\AFblock{785}{322.5}{374.5}{}
\AFblock{786}{374.5}{405.5}{%
  \AFbox{344.18}{404.19}{21.08}{11.37}{af.16.2}%
}
\AFblock{787}{405.5}{432.667}{}
\AFblock{788}{432.667}{459.667}{}
\AFblock{789}{459.667}{486.833}{}
\AFblock{790}{486.833}{514.0}{}
\AFblock{791}{514.0}{541.0}{}
\AFblock{792}{541.0}{568.0}{%
  \AFbox{157.16}{553.66}{21.47}{11.79}{af.60.1}%
}
\AFblock{793}{568.0}{595.167}{%
  \AFbox{441.86}{594.30}{21.08}{11.79}{af.61.3}%
}
\AFblock{794}{595.167}{624.333}{}
\AFblock{795}{624.333}{678.167}{%
  \AFbox{117.60}{636.96}{21.08}{11.37}{equation.2.11}%
}
\AFblock{796}{678.167}{723.433}{}

\phantomsection\label{original:64}%
\setcounter{equation}{68}
\noindent\textbf{The signed sums.}\quad
For two unmarked rigid levels the boundary sign on the translation
quotient is $(-1)^{k_-}=-1$. We obtain
$d_1^2=\delta_1d_1=d_1\delta_4=0$. By the calculation following
\eqref{so:relations}, it remains to count the boundaries of $Q_2^1$
and the modified space $\widetilde Q_4^1$.

When an unmarked rigid level comes first,
(\hyperlink{equation.2.68}{2.68}) gives sign $+1$. When it comes
second the sign is $(-1)^{i+1}=-1$ for $i=2,4$. At $\lambda=0$ in
$Q_2^1$ the outward normal $-\partial_\lambda$ crosses the three
directions of $P_3$. At $\pi$ both the normal and the target
orientation reverse. The two faces therefore contribute $+2d_3$, accounting for the
coefficient two in $\partial_{\mA}\chi_2=2\chi_1$.

For separated marks the change from $(h,T)$ to $(b_-,b_+)$ has
determinant two. Move $T$ past the three directions of $X_-\times X_+$,
then $b_+$ past $k_--1$ directions. Including
(\hyperlink{equation.2.68}{2.68}) gives
\[
 (-1)^{k_-+1+3+k_--1}=-1
\]
in the order $(R,P_{k_-},P_{k_+},\lambda)$. On the second segment
the sign from passing $\lambda$ across three directions cancels that
from the fixed section $-\sigma_0$. Including the contribution at
$\theta$, the two boundary sums give
\[
\begin{aligned}
 d_2d_1-d_1d_2+2d_3&=0,\\
 d_4d_1-d_1d_4-d_2d_3-d_3d_2+\delta_4\delta_1&=0.
\end{aligned}
\]

\begin{definition}\label{so:gauge-module}
For the data of Proposition~\ref{gauge:regular} and
generic sections $\sigma_0,\sigma_1$ of
(\ref{gauge:bundle}) as above, the
\emph{gauge theoretic instanton dg-module} of $Y$ is
the left dg-module over $\mA$
\begin{equation}\label{so:gauge-module-equation}
 (\widetilde C(Y),\widetilde d)=\big((\mA\otimes_{\Z} C(Y))\oplus\Z\theta,\widetilde d\big),
\end{equation}
with $\widetilde d$ given by (\ref{so:generator}) using the
signed counts of unmarked instantons and of $Q_2^0,Q_3^0,Q_4^0$.
\end{definition}

\begin{proposition}\label{so:gauge-square}
The counts in Definition~\ref{so:gauge-module} are finite and $\widetilde d^2=0$.
\end{proposition}
\begin{proof}
Finiteness follows from Lemma~\hyperlink{equation.2.63}{2.63}. The signed
sums give \eqref{so:relations}, hence $\widetilde d^2=0$.
\end{proof}

\paragraph{Reduction modulo two.}
We describe compatible choices for comparison with
[\hyperlink{cite.Fr}{Fr}, Lemma~6.1 and Definition~6.2].
For $d_2$ a rank-one pair determines a unique projective relation.
The interval endpoints are absent in index two, so reduction gives
$v_2$. For $d_4$ there is a point to check at coincident marks.
Fr{\o}yshov imposes a zero of a section $\varsigma_1$ at $-t$ and
dependence of two sections $\varsigma_2,\varsigma_3$ at $t$, where
$t\in\R$. Taking $\varsigma_1=\varsigma_2$ would make the second
condition automatic at $t=0$ on the zero locus of the first.

\begin{lemma}\label{so:mod-two}
For a suitable choice of the interpolation in
(\hyperlink{equation.2.19}{2.19}) and of the three sections in
[\hyperlink{cite.Fr}{Fr}, Section~6], the reductions of $d_2,d_3,d_4$
are $v_2,v_3,\phi$, respectively, with the grading convention of this paper.
\end{lemma}

\noindent\emph{Proof.}\enspace
Consider the bands $q=A[0]$ with $\sigma_0(q)=0$ on trajectories of
index at most four between irreducibles. They form a compact set.
Indeed, a limit is a band on a possibly lower index level by the proof
of Lemma~\hyperlink{equation.2.63}{2.63}. At such a band let
\[
 w(q)=\left.\frac{d}{dt}\right|_{t=0}\sigma_0(A[t]).
\]
\par

\AFjoin{6}
\AFblock{797}{70.233}{97.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{65}}}%
}
\AFblock{798}{97.667}{138.5}{}
\AFblock{799}{138.5}{165.667}{}
\AFblock{800}{165.667}{197.833}{}
\AFblock{801}{197.833}{222.833}{}
\AFblock{802}{222.833}{255.0}{%
  \AFbox{285.34}{252.03}{11.69}{9.28}{cite.Fr}%
}
\AFblock{803}{255.0}{287.5}{}
\AFblock{804}{287.5}{312.5}{}
\AFblock{805}{312.5}{358.333}{%
  \AFbox{310.26}{357.18}{21.08}{11.37}{equation.2.66}%
  \AFbox{498.13}{357.18}{21.08}{11.37}{equation.2.33}%
}
\AFblock{806}{358.333}{385.333}{}
\AFblock{807}{385.333}{412.667}{}
\AFblock{808}{412.667}{456.333}{}
\AFblock{809}{456.333}{500.667}{}
\AFblock{810}{500.667}{527.5}{}
\AFblock{811}{527.5}{554.667}{}
\AFblock{812}{554.667}{581.667}{}
\AFblock{813}{581.667}{622.767}{}
\AFjoin{7}
\AFblock{814}{70.233}{115.5}{%
  \put(89.28,-71.23){\vbox{\AForigin{66}}}%
  \AFbox{501.44}{83.44}{21.41}{11.87}{equation.2.69}%
  \AFbox{268.13}{96.99}{20.70}{11.79}{equation.2.45}%
}
\AFblock{815}{115.5}{147.667}{%
  \AFanchor{113.14}{equation.2.73}%
  \AFbox{461.33}{133.42}{20.97}{12.90}{equation.2.69}%
}
\AFblock{816}{147.667}{192.5}{}
\AFblock{817}{192.5}{224.167}{}
\AFblock{818}{224.167}{251.167}{}
\AFblock{819}{251.167}{282.667}{}
\AFblock{820}{282.667}{323.5}{%
  \AFanchor{289.69}{equation.2.74}%
}
\AFblock{821}{323.5}{356.667}{}
\AFblock{822}{356.667}{401.333}{}
\par\penalty10000\nointerlineskip
\noindent\hypertarget{equation.2.75}{\textbf{Lemma 2.75.}}\
Let $F$ be a degree-zero $\mA$-linear map of the form
\hyperlink{equation.2.74}{\textup{(2.74)}}, so in particular
$F\theta=\theta'+\chi_3 b$. If $FD=D'F$ and
$f_0:(C,d_1)\to(C',d'_1)$ is a quasi-isomorphism, then $F$ is a
graded $\mA$-linear chain homotopy equivalence.
\par\nobreak\vskip 4pt
\AFblock{824}{436.167}{482.833}{%
  \AFbox{240.95}{454.61}{21.08}{11.37}{equation.2.11}%
}
\AFblock{825}{482.833}{526.667}{}
\AFblock{826}{526.667}{559.333}{}
\AFblock{827}{559.333}{605.0}{}
\AFblock{828}{605.0}{629.167}{}
\AFblock{829}{629.167}{662.767}{}
\AFjoin{7}
\AFblock{830}{68.567}{115.667}{%
  \put(89.28,-69.57){\vbox{\AForigin{67}}}%
}
\AFblock{831}{115.667}{139.0}{%
  \AFanchor{113.56}{equation.2.76}%
}
\AFblock{832}{139.0}{158.333}{}
\AFblock{833}{158.333}{199.0}{%
  \AFbox{301.19}{169.52}{21.08}{11.37}{equation.2.46}%
  \AFbox{355.38}{169.52}{21.08}{11.37}{equation.2.16}%
  \AFbox{339.47}{183.49}{20.99}{11.81}{equation.2.45}%
  \AFbox{498.20}{183.07}{21.08}{11.37}{equation.2.41}%
  \AFbox{134.64}{194.68}{26.23}{9.28}{cite.DME}%
}
\AFblock{834}{199.0}{258.667}{}
\AFblock{835}{258.667}{286.833}{%
  \AFbox{107.49}{272.77}{21.08}{11.37}{equation.2.50}%
}
\AFblock{836}{286.833}{365.333}{}
\AFblock{837}{365.333}{397.333}{}
\AFblock{838}{397.333}{441.5}{}
\AFblock{839}{441.5}{472.333}{}
\AFblock{840}{472.333}{528.0}{%
  \AFanchor{501.60}{equation.2.77}%
}
\AFblock{841}{528.0}{572.333}{}
\AFblock{842}{572.333}{638.0}{}
\AFblock{843}{638.0}{668.667}{%
  \AFbox{308.91}{667.30}{21.08}{11.37}{equation.2.76}%
}
\AFblock{844}{668.667}{695.667}{%
  \AFbox{104.60}{694.40}{21.08}{11.37}{equation.2.77}%
}
\AFblock{845}{695.667}{723.433}{}
\AFjoin{7}
\AFblock{846}{70.233}{102.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{68}}}%
}
\AFblock{847}{102.667}{128.167}{}
\AFblock{848}{128.167}{159.667}{%
  \AFbox{271.99}{145.58}{21.08}{11.37}{equation.2.50}%
}
\AFblock{849}{159.667}{180.167}{}
\AFblock{850}{180.167}{205.833}{}
\AFblock{851}{205.833}{238.167}{}
\AFblock{852}{238.167}{265.0}{}
\AFblock{853}{265.0}{292.333}{%
  \AFbox{235.50}{277.45}{21.08}{11.37}{equation.2.57}%
  \AFbox{339.80}{291.42}{20.99}{11.79}{equation.2.59}%
}
\AFblock{854}{292.333}{320.833}{}
\AFblock{855}{320.833}{353.833}{}
\AFblock{856}{353.833}{390.167}{}
\AFblock{857}{390.167}{435.167}{%
  \AFbox{470.52}{420.72}{20.74}{11.79}{equation.2.49}%
}
\AFblock{858}{435.167}{462.333}{%
  \AFbox{221.43}{447.81}{21.46}{11.79}{equation.2.47}%
  \AFbox{165.68}{461.36}{21.47}{11.81}{equation.2.49}%
}
\AFblock{859}{462.333}{517.0}{%
  \AFbox{261.66}{474.49}{21.08}{11.37}{equation.2.54}%
}
\AFblock{860}{517.0}{562.333}{%
  \AFbox{386.14}{547.94}{21.39}{11.93}{equation.2.45}%
  \AFbox{124.03}{561.07}{21.08}{11.37}{equation.2.46}%
}
\AFblock{861}{562.333}{589.5}{%
  \AFbox{499.73}{574.61}{21.08}{11.37}{equation.2.46}%
}
\AFblock{862}{589.5}{616.667}{}
\AFblock{863}{616.667}{642.5}{%
  \AFbox{91.56}{628.81}{21.08}{11.37}{equation.2.77}%
}
\AFblock{864}{642.5}{670.833}{%
  \AFbox{301.40}{656.34}{20.78}{11.79}{equation.2.45}%
}
\AFblock{865}{670.833}{711.767}{%
  \AFbox{380.58}{696.56}{21.08}{11.37}{equation.2.77}%
}
\AFjoin{7}
\AFblock{866}{70.233}{116.167}{%
  \put(89.28,-71.23){\vbox{\AForigin{69}}}%
  \AFbox{371.84}{81.08}{26.23}{9.28}{cite.DME}%
}
\AFjoin{3.2}
\AFblock{867}{116.167}{141.333}{}
\AFjoin{3.2}
\AFblock{868}{141.333}{174.0}{%
  \AFbox{358.74}{159.13}{21.08}{11.37}{equation.2.74}%
}
\AFblock{869}{174.0}{201.0}{%
  \AFbox{416.61}{200.20}{20.70}{11.79}{equation.2.45}%
}
\AFblock{870}{201.0}{228.167}{}
\AFblock{871}{228.167}{271.833}{%
  \AFanchor{245.45}{equation.2.78}%
}
\AFjoin{3.2}
\AFblock{872}{271.833}{334.333}{%
  \AFbox{496.17}{301.05}{26.23}{9.28}{cite.DME}%
}
\AFblock{873}{334.333}{361.5}{}
\AFblock{874}{361.5}{388.667}{}
\AFblock{875}{388.667}{415.667}{%
  \AFbox{140.51}{401.25}{20.78}{11.79}{equation.2.45}%
  \AFbox{274.67}{400.82}{21.08}{11.37}{equation.2.77}%
}
\AFblock{876}{415.667}{442.833}{}
\AFblock{877}{442.833}{469.833}{%
  \AFbox{330.66}{468.57}{21.08}{11.37}{equation.2.77}%
}
\AFblock{878}{469.833}{497.0}{}
\AFblock{879}{497.0}{523.5}{%
  \AFbox{362.20}{509.21}{21.08}{11.37}{equation.2.77}%
}
\AFblock{880}{523.5}{555.667}{}
\AFjoin{3.2}
\AFblock{881}{555.667}{613.0}{%
  \AFanchor{570.74}{equation.2.79}%
}
\AFjoin{3.2}
\AFblock{882}{613.0}{659.1}{}
\AFjoin{7}
\AFblock{883}{70.233}{128.333}{%
  \put(89.28,-71.23){\vbox{\AForigin{70}}}%
  \AFbox{451.83}{83.01}{21.08}{11.37}{equation.2.44}%
}
\AFblock{884}{128.333}{149.167}{}
\AFblock{885}{149.167}{248.167}{}
\AFblock{886}{248.167}{279.5}{%
  \AFbox{426.63}{264.56}{21.08}{11.37}{af.16.2}%
}
\AFblock{887}{279.5}{306.5}{}
\AFblock{888}{306.5}{333.667}{}
\AFblock{889}{333.667}{360.667}{}
\AFblock{890}{360.667}{387.833}{}
\AFblock{891}{387.833}{415.0}{}
\AFblock{892}{415.0}{446.0}{}
\AFblock{893}{446.0}{473.833}{}
\AFblock{894}{473.833}{526.833}{}
\AFblock{895}{526.833}{558.333}{}
\AFblock{896}{558.333}{597.833}{}
\AFblock{897}{597.833}{625.167}{}
\AFblock{898}{625.167}{657.667}{}
\AFblock{899}{657.667}{678.767}{%
  \AFanchor{656.86}{equation.2.80}%
}

\phantomsection\label{original:71}%
\noindent\textbf{The boundary of the marked continuation spaces.}\quad
We count the ends of $Z_1^1$ and $Z_3^1$. The rigid points of $Z_2^0$ occur
on the interval faces of $Z_1^1$ and in the broken configurations of $Z_3^1$.

\smallskip\noindent\emph{Breaks at the trivial connection.}\enspace
These occur only for $Z_3^1$. The two possibilities are
\[
 \breve M_G(\alpha,\theta)_0\times N_0(\theta,\beta),\qquad
 N_0(\alpha,\theta')\times\breve M'_G(\theta',\beta)_0.
\]
Each pair consists of a rigid end trajectory and a rigid continuation. Neither
can carry a mark. The unframed collar has parameters $R,u$ as in
Proposition~\hyperlink{af.61.3}{2.64}, with $u$ the outgoing rotation in the incoming frame.

Only the ordinary level recedes. Let $m_R$ be the midpoint of its crossing
time and a fixed time on the continuation core. Set $h_0=h-m_R$. This change
preserves orientation. In the incoming parallel frame apply
(\hyperlink{equation.2.66}{2.66}) to the columns at time $m_R+z$ for $z=h_0\pm T$,
taking the transition of $\tau$ short enough for the common small-$T$ formula.
By the transport estimate in (\hyperlink{equation.2.65}{2.65}) the outer rotation
converges uniformly to $u$. On the compact transition in $R$ the columns
remain uniformly independent at both time ends, so both values of $z$ are
bounded on the zero set. At $T=0$ simultaneous vanishing imposes six
conditions on the five variables $(R,u,z)$. The relative perturbation of
Proposition~\hyperlink{af.61.3}{2.64} thus applies. Far out we obtain exactly
the ray (\hyperlink{af.29.2}{2.35}) in the centered variables.

In the first case the incoming translation precedes the outgoing rotation of
the continuation. Up to the signs of the two points, the orientation is
$(R,u,h_0,T,\lambda)$. Moving $h_0$ past $u$ gives a minus sign, and the
determinant in $(h_0,u,T,\lambda)$ is positive. In the second case the outgoing
translation still precedes rotation but points inward. The contributions before
the normalization (\hyperlink{equation.2.80}{2.80}) are therefore $-b\delta_1$
and $+\delta'_4a$, respectively.

\smallskip\noindent\emph{Free breaks.}\enspace
Use the local degree argument following (\hyperlink{equation.2.68}{2.68}).
Subtract the crossing time from each position on the ordinary level and
retain the positions on the continuation. In oriented trivializations the
constraint maps on long slices converge uniformly on a small closed ball
about each broken zero, by convergence on recentered bands and the prescribed
limits of the sections. The limiting zero is transverse. On the boundary of
the ball the straight-line homotopy avoids zero for all large lengths. Each
large regular slice thus contributes the local degree. Truncate in disjoint
neighborhoods of the finitely many broken zeros. The description of limits
excludes escape elsewhere.

For $j=1,3$, an unmarked rigid end gives $R_jd_1$ or $(-1)^{j+1}d'_1R_j$
by (\hyperlink{equation.2.78}{2.78}). When all marks lie on the ordinary level,
moving the center past its $j$ reduced directions restores positive translation
first and gives $(-1)^j(f_0d_{j+1}-d'_{j+1}f_0)$. The two interval faces of
$Z_1^1$ give $+2R_2$. At zero the negative normal crosses the three directions
of $N_2\times\R$. At $\pi$ both the normal and the target orientation reverse.

For separated marks the change $(h,T)\mapsto(h-T,h+T)$ has determinant two.
The center escapes toward the ordinary end. Use the varying angle on each
open segment as positive coordinate. Before normalization we obtain
\[
\begin{array}{r|cc}
 &\text{first segment}&\text{second segment}\\ \hline
 \text{negative end}&-R_1d_3&-R_2d_2\\
 \text{positive end}&-d'_2R_2&+d'_3R_1 .
\end{array}
\]
On the negative end the first position crosses three directions to restore
translation first. On the positive end both positions cross the reduced
ordinary factor, leaving $(-1)^{m+1}$ from (\hyperlink{equation.2.78}{2.78})
with $m=2,1$, respectively. On the second segment moving $\lambda$ past
the three directions of the fixed constraint cancels the sign of $-\sigma_0$.
\par
\phantomsection\label{original:72}%
\noindent
Multiplying the two boundary sums by $-1$ and using
(\hyperlink{equation.2.80}{2.80}) gives the first and third rows of
\setcounter{equation}{80}
\begin{equation}\label{cont:marked}
\begin{aligned}
 0&= f_1d_1+d'_1f_1+f_0d_2-d'_2f_0-2f_2,\\
 0&= f_2d_1-d'_1f_2+f_0d_3-d'_3f_0,\\
 0&= f_3d_1+d'_1f_3+f_0d_4-d'_4f_0\\
  &\qquad + f_2d_2-f_1d_3+d'_3f_1+d'_2f_2+b\delta_1-\delta'_4a .
\end{aligned}
\end{equation}
Write $E_1,E_2$ for the first two right-hand sides.
Since $d'_1f_0=f_0d_1$ by (\hyperlink{equation.2.79}{2.79}), the relations
(\ref{so:relations}) give
\[
\begin{aligned}
 d'_1E_1-E_1d_1
 &=f_0(d_1d_2-d_2d_1)-(d'_1d'_2-d'_2d'_1)f_0
       +2(f_2d_1-d'_1f_2)\\
 &=2E_2 .
\end{aligned}
\]
Thus $E_1=0$ implies $E_2=0$ since the chain groups are free abelian.
This proves the second row without counting the ends of $Z_2^1$.
By (\ref{so:cells}) and (\ref{so:generator}),
(\hyperlink{equation.2.79}{2.79}) and \eqref{cont:marked} are precisely the
coefficients of $FD-D'F=0$. The deformations at the trivial connections
enter only the proof of this identity.

\medskip\noindent\emph{Proof of Theorem~\hyperlink{equation.2.73}{2.73}.}\enspace
By Lemma~\hyperlink{equation.2.75}{2.75} it remains to prove the usual
continuation assertion for $f_0$. We recall the argument to specify the
range of indices involved. Choose a regular reverse continuation with
unmarked map $g_0$. Separate the two continuation regions by a long product
cylinder. For index zero and free outer ends, a broken limit as the length
tends to infinity consists of two index-zero continuations matched at a
free orbit. Indeed, every ordinary level costs at least one index and a
trivial junction between noncentral continuations costs three. A central
continuation must meet a nonconstant level on its outer side and its
index $-3$ is offset by the adjacent trivial junction. The same defect
formula, now with two compactly supported correction integrals, excludes
energy loss.

The unmarked gluing argument at a free orbit applies with both cores fixed
and no crossing equations. Fixing the incoming frame gives an invertible
matching derivative at each pair. These charts exhaust the solutions by
compactness. The framed product orientation gives the product of the two
signs. Thus at sufficiently large finite length the index-zero count is
$g_0f_0$.

The same argument excludes negative indices for large lengths except for
a possible central pair. Near such a pair every slice is close to $\theta$
modulo gauge by neck decay. In the local Coulomb slice
$\|B_s\|_{2,s}\le(c_s+o(1))\|F_{B_s}\|_{2,s}$ by absorption of the quadratic
term. Thus $\mathrm{CS}$ decreases strictly unless the solution is flat,
which excludes a noncentral solution in the trivial class.

\smallskip\noindent\emph{The one-parameter problem.}\enspace
Join the product equation to this finite concatenation, keeping the
cylindrical ends fixed. Scale down the perturbations where the metrics
vary and then restore them, preserving the strict bound used in
(\hyperlink{equation.2.77}{2.77}). Denote the equation by $\mathcal F_t(A)=0$,
$0\le t\le1$. For fixed asymptotic representatives the linearization
on a noncentral core is
\[
 (\tau,v)\longmapsto D_{A,t}v+\tau\,\partial_t\mathcal F_t(A).
\]
The last term is supported in a fixed compact cylinder. Use variations
of the perturbation supported also in the interior of the parameter
interval. The endpoints are regular in the required range by the preceding
gluing and by regularity for the product.
\par

\AFjoin{6}
\AFblock{900}{70.233}{97.833}{%
  \put(89.28,-71.23){\vbox{\AForigin{73}}}%
}
\AFblock{901}{97.833}{125.0}{}
\AFblock{902}{125.0}{152.0}{%
  \AFbox{294.17}{150.76}{21.08}{11.37}{equation.2.77}%
}
\AFblock{903}{152.0}{192.667}{}
\AFblock{904}{192.667}{233.333}{}
\AFblock{905}{233.333}{260.5}{}
\AFblock{906}{260.5}{287.667}{%
  \AFbox{222.99}{273.13}{21.29}{11.79}{equation.2.45}%
}
\AFblock{907}{287.667}{314.667}{}
\AFblock{908}{314.667}{341.667}{}
\AFblock{909}{341.667}{374.333}{%
  \AFbox{91.92}{365.61}{26.23}{9.28}{cite.DME}%
}
\AFblock{910}{374.333}{398.5}{}
\AFblock{911}{398.5}{432.833}{%
  \AFbox{359.05}{416.99}{21.22}{11.99}{equation.2.75}%
}
\AFblock{912}{432.833}{461.5}{}
\AFblock{913}{461.5}{487.833}{}
\AFblock{914}{487.833}{529.767}{}
\setcounter{equation}{81}
\subsection{Continuation and equivariant homology}\label{original:sec:2.5}\label{original:74}
Theorem~\hyperlink{equation.2.73}{2.73} proves
Proposition~\ref{intro:gauge}. In the notation of the introduction,
take the continuation map in
\hyperlink{equation.2.74}{\textup{(2.74)}}. Its coefficient at
$\theta$ is one. Apply the contraction in
Lemma~\hyperlink{equation.2.75}{2.75} to obtain a graded
$\mA$-linear homotopy inverse and homotopies. The inverse
also has coefficient one at $\theta$. Indeed, for
$J=(\chi_1,\chi_2,\chi_3)$ and either module $M$, we have
\[
 \operatorname{Ann}_J M=\Z\theta\oplus\chi_3 C,\qquad
 J^2 M=\chi_3 C .
\]
The quotient $\operatorname{Ann}_J M/J^2 M$ has zero differential
by \eqref{so:generator}--\eqref{so:columns}. The maps and homotopies
descend to this quotient, where the two induced maps must be
mutual inverses.

Applying continuation on the gauge theoretic side of
Theorem~\ref{intro:main} gives the following comparison for
independent instanton data.

\begin{corollary}\label{so:comparison}
Fix the symplectic data of Theorem~\ref{cmp:comparison}. For any regular
instanton data as in Definition~\ref{so:gauge-module}, there is a
grading-preserving chain homotopy equivalence of left dg-modules over
$\mA=C_*^{\mathrm{cell}}(\SO;\Z)$,
\[
                \mT(Y)\simeq_{\mA}\mT_S(\mathfrak H).
\]
Both maps are $\mA$-linear. The homotopies have degree one and
satisfy $K(ax)=(-1)^{|a|}aK(x)$ for homogeneous $a\in\mA$.
\end{corollary}
\begin{proof}
For matched data, Theorem~\ref{cmp:comparison} gives the isomorphism
of Theorem~\ref{intro:main}, with Corollary~\ref{gl:integral} accounting
for the period conventions of Subsection~\ref{gl:insertion}. For other
instanton data, precompose this isomorphism with the continuation
equivalence of Theorem~\hyperlink{equation.2.73}{2.73}.
\end{proof}

The argument with $\chi_3$ following Theorem~\ref{intro:main}
also applies to the homotopies. Indeed, for a graded $\mA$-linear
map $K$ of degree one, $K(\chi_3x)=-\chi_3K(x)$.
Thus the induced equivalence on the irreducible complexes is
compatible with changes of instanton data.

\medskip\noindent\textbf{The equivariant comparison.}\quad
Use the augmentation $\mA\to\Z$ and choose a semifree resolution
$P\to\Z$ of the trivial right dg-module, for example the normalized
bar resolution. For a left dg-module $M$ put
\[
 H_*^G(M)=H_*(P\otimes_{\mA}M),\qquad
 d(p\otimes x)=\partial_Pp\otimes x+(-1)^{|p|}p\otimes Dx .
\]
We use direct sums in the total complex, with degrees reduced modulo
eight. Tensoring the equivalence of Corollary~\ref{so:comparison} with $P$ gives
\[
                 H_*^G(\mT(Y))\cong H_*^G(\mT_S(\mathfrak H)).
\]
Indeed, a homotopy $H$ induces the homotopy
$p\otimes x\mapsto(-1)^{|p|}p\otimes Hx$. The isomorphism commutes with the action of
$H_*(\operatorname{End}_{\mA}P)$ on the resolution factor. This is the algebraic Borel
construction. For the coefficient action we use the integral grading on
the resolution before reducing the total grading modulo eight.
\par
\phantomsection\label{original:75}
\noindent\textbf{The coefficient action.}\quad
We give an explicit resolution to compute the $H^*(BG;\Z)$-action.
In integral degrees take the free graded right $\mA$-module $P$
on $u_{ij}$, $i,j\ge0$, in degree $2i+3j$. Put $u_{ij}=0$ if either
index is negative. For $\epsilon_i=1$ when $i$ is even and $0$
when $i$ is odd, set
\[
 \partial_P u_{ij}=u_{i-1,j}\chi_1+u_{i,j-1}\chi_2
                   +2(-1)^j\epsilon_i u_{i+1,j-1}.
\]
Extend by the right Leibniz rule and augment by $u_{00}\mapsto1$,
sending the other generators to zero. In $\partial_P^2$ the mixed
products cancel by \eqref{so:cells}, the terms involving
$\partial_{\mA}\chi_2$ cancel since $\epsilon_i+\epsilon_{i-1}=1$,
and the term with two successive scalar coefficients vanishes.
The basis degree strictly decreases, so $P$ is semifree.

Filter by $j$. On the associated graded at $j$, the subcomplex
spanned over $\Z$ by $u_{ij}$ and $u_{ij}\chi_1$ has only the
homology generator $u_{0j}$, since $u_{ij}$ maps to
$u_{i-1,j}\chi_1$ for $i>0$. The quotient has the same calculation
with a factor of $\chi_2$ on the right. Its generator lifts to the
cycle $w_j=u_{0j}\chi_2-2(-1)^ju_{1j}$ in the associated graded.
Thus the first page has basis $u_{0j},w_j$. For $j>0$ the next
differential takes $u_{0j}$ to $w_{j-1}$. Only $u_{00}$ survives.
The filtration is finite in each degree, proving exactness of the
augmented complex before reducing degrees modulo eight.

For right module maps we use $T(ua)=T(u)a$ in every degree.
Define operators of degrees $-4,-3,-2$ by
\[
 U_Pu_{ij}=u_{i-2,j},\quad
 V_Pu_{ij}=(-1)^{i+j}u_{i,j-1},\quad H_Pu_{ij}=-u_{i-1,j}.
\]
The subscript distinguishes $U_P$ on the resolution from the point
class operator $U$ on the rational complex in the introduction.
Substitution gives
\[
 \partial_P U_P=U_P\partial_P,\quad
 \partial_P V_P=-V_P\partial_P,\quad
 U_PV_P=V_PU_P,\quad 2V_P=\partial_P H_P-H_P\partial_P .
\]
On the first factor of $P\otimes_{\mA}M$ these maps induce the action
\[
 H^*(B\SO;\Z)=\Z[p_1,e]/(2e),\qquad p_1\mapsto U_P,\quad e\mapsto V_P .
\]
Here $e$ is the Euler class of the universal oriented three-plane.
For $\pi:B\mathrm{SO}(2)\to B\SO$ and the universal two-plane Euler
class $x$, one has $\pi^*p_1=x^2$ and $\pi_!x=2$ by restriction
to the fiber $S^2$. Hence $\pi_!x^{2i}=0$ and
$\pi_!x^{2i+1}=2p_1^i$. The Gysin sequence gives
$\ker\pi^*=(e)$ and $\ker(e\cdot)=2\Z[p_1]$. Induction on degree
gives the presentation above.

Since $P$ is semifree, the augmentation induces a quasi-isomorphism
of complexes of right module maps
$\operatorname{End}_{\mA}(P)\to\operatorname{Hom}_{\mA}(P,\Z)$. The only nonzero
differentials on the right send $u^\vee_{2i+1,j}$ to
$\pm2u^\vee_{2i,j+1}$. The augmentation composed with $U_P^iV_P^j$
is $\pm u^\vee_{2i,j}$. This accounts for the full endomorphism
ring in integral degrees. The comparison maps act on the second
factor, so the equivariant isomorphism respects this action.

\paragraph{The rational triangle.}
To prove Corollary~\ref{intro:equivariant}, rationalize the matched
isomorphism $F$. Since $F\chi_3=\chi_3 F$ and $FD=D'F$, we have
\[
 (x\chi_3-D')(1\otimes F)=(1\otimes F)(x\chi_3-D)
\]
over both $R=\mathbb Q[x]$ and $L=\mathbb Q((x^{-1}))$.
These isomorphisms commute with inclusion and induce an isomorphism
on the quotient. The grading sign identifying the quotient with
$\widecheck C$ commutes with $F$ since $F$ has degree zero.
Naturality of the connecting map gives the full triangle.
The identification with the point class in the geometric description
of~\cite{Dae} uses the comparison in~\cite{DMES}. The algebraic relation
for $U$ follows directly from~\eqref{so:relations}, since
\[
 \tfrac12(d_1d_2^2-d_2^2d_1)=d_3d_2+d_2d_3,\qquad
 d_1U-Ud_1=\delta_4\delta_1 .
\]
\par


\setcounter{equation}{82}
\subsection{The Chern--Simons filtration on the gauge-theoretic complex}\label{cs:gaugefirst}

We follow~\cite{DMES} in assigning a common Chern--Simons level
to compatible lifts of critical points arising from the same
unperturbed component. Even a nonconstant instanton can preserve
this level. The proof of Theorem~\ref{intro:CS} below compares the
two filtrations defined in this paper directly. It does not use the
filtered chain homotopy equivalence with the model of~\cite{DMES}. For the irreducible complex see also
\cite[proof of Proposition~3.26]{Dae} and~\cite[Section~3]{DLME}.

\paragraph{The critical values.}
Normalize $\operatorname{CS}(\theta)=0$. Let $\mathcal M(Y)$ be the space of
flat connections modulo gauge and let $K$ range over its connected components.
On each $K$ the function $\operatorname{CS}/\kappa$ has a single value
$c_K\in\R/\Z$. Indeed the representation space is compact and real algebraic.
It has finitely many components, and any two points in one component
can be joined by a piecewise smooth semialgebraic path. Along a smooth arc
the associated flat bundles can be trivialized in the parameter direction.
The derivative of Chern--Simons then vanishes by flatness. Now use
continuity and pass to the quotient. Put
\[
 \mathcal S_Y=\{s\in\R:s\bmod\Z=c_K\text{ for some }K\},\qquad
 \sigma=\min\{|s-t|:s,t\in\mathcal S_Y,\ s\ne t\}>0 .
\]
Distinct components can have the same value. The component of $\theta$
contributes all the integers.

Choose disjoint $L^2$ neighborhoods of the compact components modulo gauge.
Here the $L^2$ distance separates flat orbits. Indeed, if $u_j^*B$ converges
to $A$ in $L^2$, the gauge transformation equation bounds $u_j$ in $W^{1,2}$.
The $L^2$ limit of a subsequence takes $B$ to $A$ and is smooth by that equation.
For $\nabla \mathcal H$ uniformly small in $L^2$, each critical point $\alpha$ of
$\operatorname{CS}+\mathcal H$ lies in one of these neighborhoods, say that of
$K(\alpha)$. Moreover,
\[
  \operatorname{dist}_{\R/\Z}\big(\operatorname{CS}(\alpha)/\kappa,
                                c_{K(\alpha)}\big)<\sigma/16 .
\]
Indeed, if either assertion fails along a sequence with gradients tending
uniformly to zero, the critical point equation gives $\|F_{B_j}\|_2\to0$.
Uhlenbeck compactness in dimension three gives a subsequence converging
modulo gauge weakly in $W^{1,2}$ to a flat connection $B$. Convergence
is strong in $L^2$ and $L^3$, so the classes eventually lie in the
neighborhood of the component of $B$. The quadratic term in Chern--Simons
converges by weak convergence of the derivatives and strong $L^2$ convergence,
and the cubic term by strong $L^3$ convergence. This proves the estimate
modulo periods.

\paragraph{Lifts and sublevels.}
Put $\mathcal H^\circ=\mathcal H-\mathcal H(\theta)$. Represent a lift $\bar\alpha$ by a path $z$ from $\alpha$ to $\theta$, identifying
paths with the same action drop. By (\ref{gauge:period}) the
degree $|\bar\alpha|=\widetilde i(z)$ and the perturbed action
$\mathfrak a_G(\bar\alpha)=e(z)/\kappa$ increase by eight and one under
the positive change of lift $T$. The constant path gives $\bar\theta$.

\begin{definition}\label{cs:gaugedef}
For $\mathcal H$ as above with $\|\mathcal H^\circ\|_\infty<\kappa\sigma/16$, assign to
$\bar\alpha$ the unique real lift
$\mathfrak a^0_G(\bar\alpha)$ of $c_{K(\alpha)}$ satisfying
\[
     |\mathfrak a^0_G(\bar\alpha)-\mathfrak a_G(\bar\alpha)|<\sigma/8 .
\]
Give $\chi_i\bar\alpha$ this same level for $0\le i\le3$, where $\chi_0=1$.
Set $\mathfrak a^0_G(T^n\bar\theta)=n$. In the CS-filtration, $\mathcal F_0^s$ is spanned by
generators of level at most $s$.
\end{definition}

Indeed $\mathfrak a_G$ lifts $(\operatorname{CS}+\mathcal H^\circ)/\kappa$, so the two
errors above add to less than $\sigma/8$. Thus $\mathfrak a^0_G$ is the nearest
element of $\mathcal S_Y$ to $\mathfrak a_G$, independently of the neighborhoods.
Each sublevel is an $\mA$-submodule and $T\mathcal F_0^s=\mathcal F_0^{s+1}$.
\par

\noindent\textbf{Invariance.}\quad
Put $\mathbb T=\Z[T,T^{-1}]$ with $|T|=8$ and $\mA_{\mathbb T}=\mathbb T\otimes_\Z\mA$.
Let $\overline C(Y)$ be freely generated over $\Z$ by the irreducible lifts. Set
\[
 X=\overline{\widetilde C}(Y)
   =(\mA\otimes_\Z\overline C(Y))\oplus \mathbb T\bar\theta ,
 \qquad |\chi_i\bar\alpha|=|\bar\alpha|+i .
\]
Each orbit has a unique lift in each allowed degree. This lifts the differential,
continuation maps and homotopies to degrees $-1$, $0$ and $1$, respectively.

\begin{theorem}\label{cs:gaugeinv}
For sufficiently small regular perturbations the differential preserves
$\mathcal F_0$. The continuation maps can be chosen to be filtered chain
homotopy equivalences. Thus the filtered chain homotopy type of $X$ over
$\mA_{\mathbb T}$ is an invariant of the oriented integer homology sphere $Y$.
\end{theorem}
\begin{proof}
If an output has a higher Chern--Simons level than its input, its perturbed
action exceeds that of the input by at least $\sigma-2\sigma/8=3\sigma/4$.
For an instanton the action drops by its energy divided by $\kappa$.
The cellular differential leaves the action unchanged. This proves the
first assertion.

For a continuation as in (\hyperlink{equation.2.76}{2.76}),
integration along a solution gives
\begin{equation}\label{cs:level}
 \mathfrak a_+(\bar\beta)-\mathfrak a_-(\bar\alpha)=
 \frac1\kappa\int_\R\big((\partial_s \mathcal H_s^\circ)(B_s)-
       \|\partial_s B_s\|_{2,g_s}^2\big)\,ds
 \le \frac1\kappa\int_\R\sup_B|\partial_s \mathcal H_s^\circ(B)|\,ds .
\end{equation}
Here $\partial_s$ holds $B$ fixed. If the right side of \eqref{cs:level} is less than $3\sigma/4$, the map preserves $\mathcal F_0$.

To check the lifts, append a path from
$\beta$ to $\theta$ and return along the constant central continuation.
The latter has corrected index and action zero by (\hyperlink{equation.2.77}{2.77}).
Additivity gives the drop $k+\dim G_\alpha$ in orbit degree for an
index $k$ solution with a free end. For an input of cell degree zero
and output of cell degree $i$ the drop is $i+1$ for the differential
and $i$ for continuation, also for input $\bar\theta$. An unmarked
index $-1$ core raises the degree by one.

Choose $P:X\to X'$ and $Q:X'\to X$ with action increase at most
$\lambda=\kappa^{-1}(\|\mathcal H_-^\circ\|_\infty+\|\mathcal H_+^\circ\|_\infty)+\epsilon$,
for any $\epsilon>0$. Scale the first perturbation monotonically to zero,
vary the metric there and scale the second up. For the unmarked homotopies
of Theorem~\hyperlink{equation.2.73}{2.73} the bound is $2\lambda$.
Indeed, on a round trip with disjoint transitions, scale down the middle
perturbation, contract the metric path where the perturbation vanishes,
then contract the outer transitions at fixed metric. The variation in
\eqref{cs:level} stays bounded by the sum for the two paths. The finitely
many regularizing terms can be made arbitrarily small in this bound,
uniformly in the parameter. Turn off the endpoint corrections by a parameter
cutoff before the contraction. This preserves the strict bound at $\theta$
in Theorem~\hyperlink{equation.2.73}{2.73}. Choose the data and $\epsilon$ so that $2\lambda<3\sigma/4$.

Write $D$ for the lifted differential on either module and put $W_X=QP-1$, $W_{X'}=PQ-1$. On each side let $h$ extend the unmarked
homotopy $l$ by graded $\mA_{\mathbb T}$-linearity with $h\bar\theta=0$.
The bound is unchanged since the cells over an orbit have equal level.
The Leibniz rule makes $N=W-Dh-hD$ an $\mA_{\mathbb T}$-linear chain map. On $X$ its free component in cell degree zero is
$qp-1-d_1l-ld_1=0$ for the unmarked maps $p,q$, and similarly on $X'$.
Also $N\bar\theta\in\chi_3X$ by (\hyperlink{equation.2.74}{2.74}).
Since $J=(\chi_1,\chi_2,\chi_3)$ kills $\bar\theta$ and $J^2=(\chi_3)$, we get
\[
 N(X)\subset JX+\mathbb T\bar\theta,\qquad N^2(X)\subset\chi_3 X,\qquad N^3=0 .
\]
As $W_X Q=QW_{X'}$, the map
$Q_l=(1-W_X+W_X^2)Q=Q(1-W_{X'}+W_{X'}^2)$ satisfies
$Q_l P-1=W_X^3$ and $P Q_l-1=W_{X'}^3$. On either side set
$K=W^2h+WhN+hN^2$. Since $W$ and $N$ commute with the differential,
\[
 DK+KD=W^2(W-N)+W(W-N)N+(W-N)N^2=W^3-N^3=W^3.
\]
All the maps in these formulas preserve $\mathcal F_0$. For the perturbed
actions the bounds for $P,Q_l$ and the two homotopies are respectively
$\lambda,5\lambda,6\lambda,6\lambda$, since $W,N,h$ each have bound $2\lambda$.
\end{proof}
\par


\subsection{The Chern--Simons filtration on the symplectic complex}\label{cs:area}

To define the CS-filtration on the symplectic complex we use the
connected components of
\[
                  Z_0=\Lambda_0(H)\cap\Lambda_0(H').
\]
These play the role of the components of the flat moduli space in
Definition~\ref{cs:gaugedef}. We define the level of a generator using
the area of a cap at the nearby component of $Z_0$. This construction
uses only the pair of Lagrangians in $\mN$.

For $g=0$ both Lagrangians consist of $\theta$. The differential
vanishes and the formal translates $T^n\bar\theta$ have degree $8n$
and action and level $n$. In this case put $\mathcal S_{\mathfrak H}=\Z$
and $\sigma_S=1$. In the rest of this subsection suppose $g\geq1$.

\paragraph{Caps and periods.}
Let $\kappa_S$ be the positive generator of the
group of symplectic areas of spheres in $\mN$. By
Lemma~\hyperlink{equation.2.4}{2.4}, $\kappa_S$ is the area of a sphere
of Chern number four. For a sphere class $B$ we have
\[
            \frac{1}{\kappa_S}\int_B\omega=\frac{c_1(B)}4 .
\]
For $\phi\in Z_0$ choose a smooth strip $v$ from $\phi$ to $\theta$,
constant near its ends, with lower boundary on $\Lambda_0(H')$
and upper boundary on $\Lambda_0(H)$. We call $v$ a cap at $\phi$.
The direction is opposite to that used for the orientation caps in
Subsection~\ref{original:sec:2.3}. Such a cap exists since we can join
$\phi$ to $\theta$ in each Lagrangian and fill the resulting loop in
the simply connected space $\mN$.

\begin{lemma}\label{cs:component}
The value
\[
           c_S(\phi)=\frac1{\kappa_S}\int v^*\omega\pmod{\Z}
\]
is independent of the cap and constant on each connected component
of $Z_0$.
\end{lemma}
\begin{proof}
Given two caps at $\phi$, reverse the second and concatenate. The two
boundary loops bound discs in the respective Lagrangians by simple
connectivity. These discs have zero symplectic area, so the difference
of the cap areas is a sphere period.

By Subsection~\ref{original:sec:2.2}, $Z_0=\operatorname{Hom}(\pi_1(Y,y),\SU)$
is a compact real algebraic set. It has finitely many connected components.
Any two points $\phi,\phi'$ of one component can be joined by a piecewise
smooth semialgebraic path $\gamma$ in $Z_0$. Prepend to a cap
at $\phi'$ the strip $(s,\vartheta)\mapsto\gamma(s)$ from $\phi$ to $\phi'$.
It satisfies both boundary conditions and has zero area. One can
reparametrize the smooth pieces to be constant near their endpoints.
This proves the claim even if the path passes through singular points.
\end{proof}

Write $c_S(K)$ for this value on a component $K$. Put
\[
 \mathcal S_{\mathfrak H}=
 \{t\in\R:t\bmod\Z=c_S(K)\text{ for some }K\},\qquad
 \sigma_S=\min\{|t-t'|:t,t'\in\mathcal S_{\mathfrak H},\ t\ne t'\}.
\]
The set $\mathcal S_{\mathfrak H}$ is a finite union of translates of $\Z$,
so $\sigma_S>0$. Different components may have the same value.
The component of $\theta$ has value zero.

\paragraph{Small perturbations.}
Choose pairwise disjoint $G$-invariant neighborhoods $U_K$ of the components
in $\mN$. This is possible since $G$ is connected and the components
are compact. For the perturbations of Proposition~\ref{handle:regular}
the two Lagrangians $\Lambda,\Lambda'$ are images of the unperturbed
pair by embeddings fixing $\theta$ and converging in $C^1$ to the inclusions.
This follows directly from the Hamiltonian flows in the proof of
that proposition. Use the same convention for caps on the perturbed pair.
\par

\begin{lemma}\label{cs:nearby}
For sufficiently small perturbations each orbit $O_\alpha\subset
\Lambda\cap\Lambda'$ lies in a unique $U_{K(\alpha)}$. For any cap $v$
from $\phi_\alpha\in O_\alpha$ to $\theta$ we have
\[
 \operatorname{dist}_{\R/\Z}\left(\frac1{\kappa_S}\int v^*\omega,
                      c_S(K(\alpha))\right)<\frac{\sigma_S}{8}.
\]
The left hand side tends to zero uniformly as the perturbations tend to zero.
\end{lemma}
\begin{proof}
Consider a sequence of intersections $\phi_j$ for perturbations tending to
zero. By compactness a subsequence converges to $\phi\in Z_0$. If $\phi\in K$,
then $\phi_j\in U_K$ for large $j$, and the entire orbit lies there by
invariance.

Fix a cap at $\phi$. The preimages of $\phi_j$ under the two embeddings
converge to $\phi$ in the respective unperturbed Lagrangians. In a chart of
each Lagrangian move the initial point of the corresponding boundary
path to this preimage, using a cutoff near the initial end. Push the two
paths forward by the embeddings. They run from $\phi_j$ to $\theta$ and
converge in $C^1$ to the original paths, using a fixed compact interval
and paths constant near the ends.

Join the original boundary loop to the new loop by short geodesics
in $\mN$. The derivative along the loops is bounded and the derivative
across the annulus tends uniformly to zero. Thus its area tends to zero.
Attaching this annulus to the fixed cap gives a cap at $\phi_j$ whose area
converges to that of the fixed cap. All caps at $\phi_j$ agree modulo
$\kappa_S$ by the same filling argument as in Lemma~\ref{cs:component}.
The subsequence argument proves both assertions.
\end{proof}

\paragraph{The lifted complex.}
For the regular perturbed pair, a lift $\bar\alpha$ is represented by
a cap $v$ at $\phi_\alpha$, identifying caps of the same area. Set
\[
 \mathfrak a_S(\bar\alpha)=\frac1{\kappa_S}\int v^*\omega,
 \qquad |\bar\alpha|=I(v)-d_\alpha,\qquad d_\alpha=\dim O_\alpha .
\]
Here $I(v)$ is the parametrized strip index with both orbit limits free.
Rotation preserves the area and index. Changing the cap by a sphere $B$
changes the index by $2c_1(B)$, so the grading is well defined and
$T$ increases degree and action by $(8,1)$. Let $\overline C_S(\mathfrak H)$ be
the free abelian group on the irreducible lifts. As in
Subsection~\ref{cs:gaugefirst}, put
\[
 \overline{\widetilde C}_S(\mathfrak H)=
 (\mA\otimes_{\Z}\overline C_S(\mathfrak H))\oplus \mathbb T\bar\theta,
 \qquad |\chi_i\bar\alpha|=|\bar\alpha|+i .
\]

\begin{definition}\label{cs:areadef}
Give $\bar\alpha$ the unique real lift $\mathfrak a_S^0(\bar\alpha)$ of
$c_S(K(\alpha))$ within $\sigma_S/8$ of $\mathfrak a_S(\bar\alpha)$.
Use this level on all four cells $\chi_i\bar\alpha$ of a free orbit
and give $T^n\bar\theta$ level $n$. In the CS-filtration, $\mathcal F_0^s$ is spanned by
generators of level at most $s$.
\end{definition}

\begin{proposition}\label{cs:areadiff}
The levels are independent of the neighborhoods $U_K$. Each $\mathcal F_0^s$
is an $\mA$-subcomplex, and $T\mathcal F_0^s=\mathcal F_0^{s+1}$.
\end{proposition}
\begin{proof}
The assigned level is the nearest element of $\mathcal S_{\mathfrak H}$ to
the cap action. For a strip $w$ from $\alpha$ to $\beta$ append a cap $v$
at its outgoing end. Since $I(w\#v)=I(w)+I(v)-d_\beta$, the drop in
orbit degree is $I(w)-d_\alpha$. This is $r$ for $\chi_{r-1}d_r^S$,
one for $\delta_1^S$ and four for $\chi_3\delta_4^S$, as required for
the degree $-1$ lift. The action drops by $\int w^*\omega/\kappa_S>0$,
and the cellular boundary preserves it. An increase of level would
require an action increase of at least $3\sigma_S/4$. This proves the
filtration assertion. All cells over an orbit have the same level, and translation by $T$ raises it by one.
\end{proof}
\par


\section{Proof of the comparison theorems}\label{cmp:section}

Restriction in \eqref{gauge:restriction} identifies the free orbits,
but does not by itself compare the differentials. We use the mixed
equation to construct the isomorphism $F$ of Theorem~\ref{intro:main}.
Its component $f_0$ already proves Theorem~\ref{intro:AF} and uses
only the unmarked moduli spaces of Theorem~\ref{intro:globalcompact}.
The other components require moving marked points and gluing at
the trivial orbit. Subsections~\ref{cs:filtration} and~\ref{cs:change}
then prove Theorem~\ref{intro:CS}.

\subsection{The mixed equation and the matching condition}\label{cmp:matching}

A quintuple $(X,V,S,\mN,\mathcal L)$ consists of an oriented
Riemannian four-manifold $X$, an $\mSU$-bundle $V$ over $X$, a
Riemann surface $S$, the target $\mN$ and Lagrangian boundary
conditions $\mathcal L$. Along a matching line $\mU\subset\partial S$
we identify a portion of $\partial X$ with $\mU\times\Sigma$.
The equations for a connection $A$ on $V$ and a map $u:S\to\mN$ are
\begin{equation}\label{cmp:mixed}
             (F_A+p(A))^+=0,\qquad \bar\partial_{J_{s,\vartheta}}u=0 .
\end{equation}
On the remaining boundary arcs of $S$ we impose the conditions in
$\mathcal L$. Near the matching line the perturbation $p$ vanishes
and the almost complex structure is independent of the domain point.

\paragraph{Local coordinates.}
Use the local model of \eqref{intro:local-equation} and
\eqref{intro:matching-frame}. For a disc $B$ of radius $r_0$ we
write $D^\pm(r_0)=B_\pm$. Its diameter $U$ is the local part of
the global matching line $\mU$. We write $t=\vartheta$ along this
line, so the complex coordinate is $s+i\vartheta$. Locally
$X=D^-(r_0)\times\Sigma$, $V=X\times\SU$ and $S=D^+(r_0)$.
The circular arcs carry no boundary conditions.

Extend $d\rho$ by zero from the surface disc $D$ to $\Sigma$.
This nonnegative two-form has integral one. For $\xi:D\to\mg$ put
\begin{equation}\label{cmp:mean}
 m(\xi)=\int_D\xi\,d\rho .
\end{equation}
For a function on $\Sigma$ we apply $m$ to its restriction to $D$.
We now express the matching condition in an arbitrary product
trivialization. This makes the gauge action and its linearization
explicit.

\begin{definition}\label{cmp:def}
A smooth local solution is a triple $(A,u,k)$ with $(A,u)$
satisfying \eqref{intro:local-equation} and matching frame
$k:\mU\times D\to\SU$. Write
\begin{equation}\label{cmp:local}
 \phi_\vartheta=u(0,\vartheta),\qquad
 \beta_\vartheta=A|_{\{(0,\vartheta)\}\times\Sigma}.
\end{equation}
We require the following conditions along $\mU$.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\setlength{\itemsep}{1pt}
\item The restriction of $\beta_\vartheta$ to $\Sigma^\circ$ is flat.
\item For every loop $\gamma$ in $\Sigma^\circ$ based at $y$,
\[
 k(\vartheta,y)\mHol_{\beta_\vartheta}(\gamma)k(\vartheta,y)^{-1}
                                  =\phi_\vartheta(\gamma).
\]
\item For a smooth $\Phi_D:\mU\times D\to\mg$, condition \eqref{intro:matching-frame} reads
\begin{equation}\label{cmp:cap}
 A|_{\mU\times D}=k^*\big(\mu(\phi_\vartheta)\rho+\Phi_D\,d\vartheta\big),
                 \qquad m(\Phi_D(\vartheta,\cdot))=0.
\end{equation}
\end{enumerate}
\end{definition}

The gauge group $\mG(V)$ acts on the right by
\[
 (A,u,k)\cdot a=(a^*A,u,k\,a|_{\mU\times D}),\qquad
                          a^*A=a^{-1}Aa+a^{-1}da.
\]
Write $A=\beta+\varphi\,ds+\psi\,d\vartheta$ and $k_\vartheta=k(\vartheta,\cdot)$.
In components \eqref{cmp:cap} reads
\[
 \begin{aligned}
 \beta(0,\vartheta)|_D&=k_\vartheta^*(\mu(\phi_\vartheta)\rho),\\
 \psi(0,\vartheta)|_D&=k_\vartheta^{-1}\Phi_D(\vartheta,\cdot)k_\vartheta
                             +k_\vartheta^{-1}\partial_\vartheta k_\vartheta .
 \end{aligned}
\]
The second equation determines $\Phi_D$ from $A$ and $k$.

\paragraph{The choice of matching frame.}
Fix $A$ and $u$. If $k,k'$ are two matching frames, write
$k'_\vartheta=g_\vartheta^{-1}k_\vartheta$. Then $g_\vartheta$ preserves
$\mu(\phi_\vartheta)\rho$. This connection has no radial component, so
$g_\vartheta$ is constant along radii and hence constant on $D$ by
continuity at the center. Writing this value as $g(\vartheta)$, we obtain
\[
             m(\Phi'_D)=g^{-1}m(\Phi_D)g+g^{-1}\partial_\vartheta g .
\]
Both averages vanish. Thus $g$ is constant and belongs to the common
stabilizer of the representations $\phi_\vartheta$ by (ii). Conversely, any such element
commutes with $\mu(\phi_\vartheta)$ by equivariance and gives a matching
frame $g^{-1}k$. If one slice is irreducible, only $k$ and $-k$
occur, related by the central gauge transformation $-1$. If
$\phi$ is constant at the trivial representation $\theta$, the full group $\mSU$ remains before taking the
gauge quotient.

\paragraph{Local representatives on the closed surface.}
Choose smooth representatives $\alpha_\phi$ on a small chart in $\mN$
by trivializing the family of flat bundles relative to the collar. Set
\begin{equation}\label{cmp:representative}
 B(\phi)|_{\Sigma^\circ}=\alpha_\phi,\qquad B(\phi)|_D=\mu(\phi)\rho .
\end{equation}
Both expressions equal $\mu(\phi)d\tau$ near $\partial D$.

\begin{lemma}\label{cmp:extension}
Let $I\subset\mU$ be an interval with $\phi(I)$ in the chosen chart.
Conditions (i)--(iii) of Definition~\ref{cmp:def} on $I$ hold if
and only if $k$ and $\Phi_D$ admit smooth extensions $\mK$ and
$\Phi$ to $I\times\Sigma$ satisfying
\begin{equation}\label{cmp:extended}
 A|_{I\times\Sigma}=\mK^*\big(B(\phi_\vartheta)+\Phi\,d\vartheta\big),
                         \qquad m(\Phi(\vartheta,\cdot))=0 .
\end{equation}
For fixed representatives these extensions are unique.
\end{lemma}
\begin{proof}
For $z\in\Sigma^\circ$ choose a path $c$ from $y$ to $z$ in
$\Sigma^\circ$. Denoting parallel transport by $P$, set
\[
       \mK_\vartheta(z)=P_{\alpha_{\phi_\vartheta}}(c)\,k_\vartheta(y)\,
                                             P_{\beta_\vartheta}(c)^{-1}.
\]
By (i) and (ii) this is independent of $c$ and is smooth in $(\vartheta,z)$
by taking locally smooth families of paths. It is the unique map with
value $k_\vartheta(y)$ at $y$ satisfying
$\mK_\vartheta^*\alpha_{\phi_\vartheta}=\beta_\vartheta|_{\Sigma^\circ}$.
For $z\in\partial D$ take $c$ in the circle. Then \eqref{cmp:cap}
gives $\mK_\vartheta(z)=k_\vartheta(z)$. Put $\mK_\vartheta=k_\vartheta$ on $D$.
On either side of $\partial D$ we have
\[
 \partial_r\mK_\vartheta=\mK_\vartheta(\beta_\vartheta)_r-B(\phi_\vartheta)_r\mK_\vartheta .
\]
Uniqueness and smooth dependence for this equation give smoothness
across the circle. Now set
$\Phi=\mK\psi(0,\vartheta)\mK^{-1}-(\partial_\vartheta\mK)\mK^{-1}$.
This is forced by \eqref{cmp:extended} and restricts to $\Phi_D$ by
\eqref{cmp:cap}. Conversely, \eqref{cmp:extended} gives (iii) on $D$
and identifies $\beta_\vartheta|_{\Sigma^\circ}$ with $\alpha_{\phi_\vartheta}$
in the prescribed frame at $y$, giving (i) and (ii).
\end{proof}

If $B'=\ell^*B$ with $\ell|_D=1$, the extensions become
$\ell^{-1}\mK$ and $\ell^{-1}\Phi\ell+\ell^{-1}\partial_\vartheta\ell$.
Their restrictions to $D$ are unchanged.
Write $T_\phi=d_\phi B$ and $\Omega(a,b)=\int_\Sigma\langle a\wedge b\rangle$,
with the invariant inner product used for $\omega$. We have
\begin{equation}\label{cmp:identities}
 \begin{gathered}
 F_{B(\phi)}=\mu(\phi)\,d\rho,\qquad
 d_{B(\phi)}(T_\phi v)=d\mu_\phi(v)\,d\rho,\\
 \Omega(T_\phi v,T_\phi v')=\omega_\phi(v,v').
 \end{gathered}
\end{equation}
The second identity follows by differentiating the first. For the last
identity use the integral formula for $\omega$ on $\Sigma^\circ$
\cite[Theorem~3.3]{MW}. The cap contributes zero since $\rho\wedge\rho=0$.

Integration by parts gives
\[
 \Omega(T_\phi v,d_{B(\phi)}\Phi)=\int_\Sigma\langle d_{B(\phi)}(T_\phi v),\Phi\rangle
                        =\langle d\mu_\phi(v),m(\Phi)\rangle .
\]
Thus in the extended frame, with $\dot\phi=\partial_\vartheta \phi$,
\[
 F_{\vartheta\Sigma}:=(\iota_{\partial_\vartheta}F_A)|_{\{\vartheta\}\times\Sigma}
     =T_\phi\dot\phi-d_{B(\phi)}\Phi,\qquad
 \Omega(T_\phi v,F_{\vartheta\Sigma})=\omega_\phi(v,\dot\phi).
\]
Moreover, uniformly on compact subsets of the chart,
\[
 \|\Phi\|_{L^2_1(\Sigma)}\le C\|d_{B(\phi)}\Phi\|_{L^2(\Sigma)}
               \le C'\big(\|F_{\vartheta\Sigma}\|_{L^2(\Sigma)}+|\dot\phi|\big).
\]
Indeed, failure of the first inequality gives by compactness a
nonzero parallel section of mean zero. On $D$ this section is
constant by radial transport. It vanishes on $D$ by the mean condition
and hence everywhere. This also applies at reducible connections.

\paragraph{Linearization.}
Choose a gauge in which $\mK=1$ for the given solution. Write
$B_\vartheta=B(\phi_\vartheta)$, $T_\vartheta=T_{\phi_\vartheta}$ and
$\Phi_\vartheta=\Phi(\vartheta,\cdot)$. For variations
$a+b\,ds+c\,d\vartheta,v,\xi$ of $A,u,\mK$, respectively, the
linearization of \eqref{cmp:extended} is
\begin{equation}\label{cmp:linear}
 \begin{aligned}
 a(0,\vartheta)&=T_\vartheta v(0,\vartheta)+d_{B_\vartheta}\xi_\vartheta,\\
 \partial_\vartheta m(\xi_\vartheta)&=m\big(c(0,\vartheta)-[\Phi_\vartheta,\xi_\vartheta]\big),
                    \qquad \xi_\vartheta=\xi(\vartheta,\cdot).
 \end{aligned}
\end{equation}
Here $\xi_\vartheta|_D$ is the variation of $k_\vartheta$. Indeed,
$c(0,\vartheta)=\delta\Phi_\vartheta+\partial_\vartheta\xi_\vartheta+
[\Phi_\vartheta,\xi_\vartheta]$ and $m(\delta\Phi_\vartheta)=0$.
The normal component $b$ does not occur in \eqref{cmp:linear}.

\paragraph{Variation along the matching line.}
For a family satisfying \eqref{cmp:extended} and fixed near the
endpoints of $I$, the boundary term in the variation of Chern--Simons
satisfies
\begin{equation}\label{cmp:variation}
             \int_{I\times\Sigma}\langle\delta A\wedge F_A\rangle
                    =-\int_I\omega(\delta \phi,\dot\phi)\,d\vartheta .
\end{equation}
Indeed, the variation of $\mK$ contributes an exact form by the
Bianchi identity. In the extended frame
$F_A|_{I\times\Sigma}=\mu(\phi)d\rho+d\vartheta\wedge F_{\vartheta\Sigma}$.
Integration over $\Sigma$ gives
\[
 -\Omega(T_\phi\delta \phi,F_{\vartheta\Sigma})+\langle\mu(\phi),m(\delta\Phi)\rangle
             =-\omega_\phi(\delta \phi,\dot\phi)+\delta\langle\mu(\phi),m(\Phi)\rangle .
\]
The last term vanishes by \eqref{cmp:extended}.

\subsection{The special quintuple and the mixed equation}\label{cmp:quintuple}

We use the Heegaard splitting and the perturbations of Subsection \ref{original:sec:2.2}.
The two oriented three-manifolds in the convention of \cite[Subsection~2.1]{DFL2} are $H$ and $-H'$. We equip the four-manifold of
\cite[Subsection~3.1]{DFL2} with the trivial $\mSU$-bundle and impose
the framed matching condition along its boundary.

\paragraph{The four-manifold and the Riemann surface.}
Inserting a collar along the splitting surface, write
\begin{equation}\label{cmp:splitting}
 Y=H'_0\cup_{\{-1\}\times\Sigma}([-1,1]\times\Sigma)
                         \cup_{\{1\}\times\Sigma}H_0 .
\end{equation}
Here $H_0$ and $H'_0$ are obtained from $H$ and $H'$ by removing
open collars. We identify $H$ with $H_0$ enlarged by the full collar
in \eqref{cmp:splitting}, and similarly for $H'$ and $H'_0$.
Write $q$ for the collar coordinate. The metrics on the collars are
$dq^2+g_\Sigma$. Choose the collars disjoint from the supports of
the cylinder functions, so that the holonomies entering $h$ and $h'$
can be computed in $H_0$ and $H'_0$, respectively.

Let $U$ be the domain in $\mathbb C$, with coordinate $s+i\vartheta$,
indicated in Figure~\ref{cmp:fig}. Its four ends are the strips
\[
 \begin{array}{cc}
 (-\infty,-3]\times[-1,1],&[3,\infty)\times[-1,1],\\
 {}[-2,2]\times[2,\infty),&[-2,2]\times(-\infty,-2].
 \end{array}
\]
Put $U_\pm=U\cap\{\pm s\ge0\}$ and
$\mU=U_-\cap U_+=\{0\}\times\mR$. Orient $\mU$ by increasing
$\vartheta$. Denote the upper and lower components of $\partial U$
contained in $U_\pm$ by $\eta_\pm$ and $\eta'_\pm$, respectively.
Choose parametrizations $\gamma:\mR\to\eta_-$ and
$\gamma':\mR\to\eta'_-$ with $t=s$ on the left end,
$t=\vartheta$ on the upper end and $t=-\vartheta$ on the lower end.
Form the oriented four-manifold
\begin{equation}\label{cmp:domain}
 X=(\mR\times H_0)\cup_{\eta_-\times\Sigma}(U_-\times\Sigma)
                            \cup_{\eta'_-\times\Sigma}(\mR\times H'_0).
\end{equation}
The attaching maps send $(t,z)$ to $(\gamma(t),z)$ and
$(\gamma'(t),z)$ using the boundary identifications in
\eqref{cmp:splitting}. Give $U_-$ a metric which is a product in
collars of $\eta_-$ and $\eta'_-$ and Euclidean on the three strip
ends of $U_-$ and on $[-1,0]\times\mR$. The product metrics in
\eqref{cmp:domain} then determine a metric on $X$.
Put $V=X\times\mSU$ and $S=U_+$ with its standard complex structure.
With the boundary orientations,
\begin{equation}\label{cmp:orient}
             \partial X=\mU\times\Sigma,\qquad
             \partial S=(-\mU)\sqcup\eta_+\sqcup\eta'_+ .
\end{equation}
In particular the metric near $\partial X$ is
$ds^2+d\vartheta^2+g_\Sigma$, with $s\le0$ on the gauge theoretic side.

\begin{figure}[tbp]
 \centering
 \includegraphics[page=1,width=.765\linewidth]{AF-flow.pdf}
 \caption{The four ends of $U$. The labels on the left indicate the
 pieces attached to $U_-\times\Sigma$ and those on the right specify
 the Lagrangian boundary conditions on $U_+$.}
 \label{cmp:fig}
\end{figure}

\begin{definition}\label{cmp:special}
The \emph{special quintuple} associated to \eqref{cmp:splitting}
and the above data is
\[
       \mS=(X,V,U_+,\mN,\mathcal L),\qquad
               \mathcal L=(\Lambda,\Lambda').
\]
We attach $\Lambda=\Lambda_h(H)$ to $\eta_+$ and
$\Lambda'=\Lambda_{h'}(H')$ to $\eta'_+$. Along $\mU$ we use
the framed matching condition of Definition~\ref{cmp:def}.
\end{definition}

\paragraph{The four ends.}
Denote the cylindrical regions of $X$ by $Z_\#,Z,Z'$ as follows.
\[
\begin{array}{lll}
\text{End}& X & U_+\\ \midrule
\text{Gauge theoretic}& Z_\#=(-\infty,-3]\times Y &\\
\text{Symplectic}&& [3,\infty)\times[-1,1]\\
\text{Mixed, associated to }H & Z=[2,\infty)\times H &[0,2]\times[2,\infty)\\
\text{Mixed, associated to }H'& Z'=[2,\infty)\times H' &[0,2]\times(-\infty,-2]
\end{array}
\]
On $Z_\#$ the collar coordinate $q$ in \eqref{cmp:splitting} is $\vartheta$.
On the collars in $Z$ and $Z'$ we have
\[
             (t,q)=(\vartheta,-1-s),\qquad (t,q)=(-\vartheta,1+s),
\]
respectively. Thus in the $\vartheta$ coordinate the oriented manifold
$Z'$ is $(-\infty,-2]\times(-H')$. Write $\pi_\#,\pi,\pi'$ for
the projections onto $Y,H,H'$.

\paragraph{The equation.}
For $P=H,H'$ put $h_H=h$, $h_{H'}=h'$ and define on
$\mR\times P_0$ in \eqref{cmp:domain}
\[
            p_P(A)=*_P\nabla_{A_t}h_P,\qquad
                   A_t=A|_{\{t\}\times P_0}.
\]
Extend these forms by zero and put $p(A)=p_H(A)+p_{H'}(A)$.
This form vanishes near $\partial X$ and agrees with
$*_Y\nabla_{B_s}\mathcal H$ on $Z_\#$, where $B_s=A|_{\{s\}\times Y}$.
Choose a smooth family $J_{s,\vartheta}$ of $G$-invariant almost
complex structures, constant near $\mU$ and independent of $\vartheta$
on each mixed end. On the symplectic end take $J_{s,\vartheta}=J_\vartheta$
as in (\ref{strip:equation}).

The mixed equation on $\mS$ is
\begin{equation}\label{cmp:specialeq}
 \begin{cases}
     (F_A+p(A))^+=0 &\text{on }X,\\
     \partial_su+J_{s,\vartheta}(u)\partial_\vartheta u=0 &\text{on }U_+,\\
     u(\eta_+)\subset\Lambda,\quad u(\eta'_+)\subset\Lambda'.
 \end{cases}
\end{equation}
The matching frame $k$ trivializes $V$ over $\mU\times D$.
We impose (i)--(iii) of Definition~\ref{cmp:def}, and use the gauge
action of Subsection~\ref{cmp:matching}. Restriction to $Z_\#$ gives
(\ref{gauge:asd}), and restriction to the positive strip gives (\ref{strip:equation}). Each mixed
end contains one ray of the matching line. Its opposite strip edge
has boundary on the Lagrangian associated to that end.

\paragraph{Energy near the matching line.}
Fix $z=(0,\vartheta_0)\in\mU$. For small $r$ the half-discs
$D_r^\pm(z)$ give the local model by translation in $\vartheta$.
The energy of the resulting local solution is
\begin{equation}\label{cmp:localE}
 E_r(z)=\int_{D_r^-(z)\times\Sigma}|F_A|^2+
                                \int_{D_r^+(z)}|du|^2 .
\end{equation}
The collar and radius bound can be chosen uniformly on the two mixed
ends. The perturbations introduced below leave this local model unchanged.

\paragraph{Choice of auxiliary data.}
Throughout the paper we take the profile $f$ in
\eqref{intro:matching-frame} to satisfy
$\int_{-\infty}^0 f(e^\ell)(1-f(e^\ell))\,d\ell<1$.
It suffices to confine the transition to an interval of log radius
of length less than four. This choice gives \eqref{loc:width} in
the proof of Theorem~\ref{intro:removal}. The strict bound also
enters the equality case in Lemma~\ref{loc:strict}. Take $J_{s,\vartheta}$ in the class $\mathcal J^G$
of Subsection \ref{original:sec:2.1}, compatible with $\omega_\epsilon$ on the cut and
with $\omega$ on $\mN$, and equal to $\widetilde J$ off $W$.

\subsection{Mixed moduli spaces and their expected dimensions}\label{cmp:spaces}

Adjoin the trivial orbit to the common set of generators in
\eqref{gauge:restriction}, writing $\mathfrak C=\mathfrak C^*\sqcup\{\theta\}$.
We denote the
orbit corresponding to $\alpha$ by $O_\alpha$, choose
$\phi_\alpha\in O_\alpha$, and write
\[
 G_\alpha=\operatorname{Stab}_G(\phi_\alpha),\qquad
 d_\alpha=\dim O_\alpha=3-\dim G_\alpha.
\]
Thus $d_\theta=0$ and $d_\alpha=3$ for $\alpha\in\mathfrak C^*$.
We use $\alpha$ also for the corresponding gauge class on $Y$.

\paragraph{End conditions.}
Let $\alpha,\beta\in\mathfrak C$. On $Z_\#$ we require $A$ to
converge modulo gauge to a representative of $\alpha$. On the
symplectic end the limit of $u$ is a constant strip with value
in $O_\beta$. To describe the other two conditions, let $P=H$
or $H'$ and let $\Lambda_P=\Lambda$ or $\Lambda'$, respectively.
For $\phi\in\Lambda_P$ let $B_{P,\phi}$ denote a representative of
the framed $h_P$-flat connection with restriction $\phi$.
This connection is unique up to based gauge by Proposition \ref{handle:regular}.
In the product collar we can arrange that it is pulled back from
$B(\phi)$ of \eqref{cmp:representative}. Here $\mu(\phi)=0$.

On the end associated to $P$ the triple is required to converge
in a gauge to the pullback of $B_{P,\phi}$, the constant map with
value $\phi$, and the time-independent frame of this representative.
The two values
\[
                       \phi_+\in\Lambda,\qquad \phi_-\in\Lambda'
\]
are allowed to vary independently. We use exponential convergence
with all derivatives on bands in these conditions. In a weighted
description the variations of the limiting data are included as
separate finite-dimensional parameters. For a smooth finite-energy
solution the asserted decay on the mixed ends follows from
Theorem \ref{loc:enddecay} in Subsection \ref{loc:ends}.

\paragraph{Secondary perturbations.}
Let $\mathbf v=(A,u,k)$ and write $\mathcal F_A=F_A+p(A)$.
For the comparison we allow a secondary perturbation
$\eta=(P_\eta,Y_\eta)$ of \eqref{cmp:specialeq}, with equations
\begin{equation}\label{cmp:pert}
        \mathcal F_A^+=P_\eta(\mathbf v),\qquad
        \partial_su+J_{s,\vartheta}(u)\partial_\vartheta u=Y_\eta(\mathbf v).
\end{equation}
The first term of the perturbation is an adjoint-valued
self-dual form on $X$ and the second is a section of
$u^*T\mN$. Both may depend on the triple. Their supports lie
in fixed compact subsets of the interiors, away from a fixed
collar of the matching line and from the ends. The boundary
conditions and the equations for $k$ are unchanged. We require
equivariance for gauge transformations and simultaneous rotations.
The second term extends to the cut with all jets zero along
the divisor $R$. The vanishing of both terms and their first derivatives at
the constant mixed solutions follows from Lemma~\ref{cmp:work}.
We use perturbations of class $C^1$ on the local completions of
Subsection~\ref{sec:global}, with compact differential there and $C^5$ dependence in the norms of
\eqref{tr:norm}.
For the energy estimate we further specify their size below.
All comparison spaces use a single choice of perturbations.

\paragraph{The two quotients.}
Denote by $\widehat{\mathbf{M}}_\eta(\alpha,\beta)$ the finite-energy
solutions of \eqref{cmp:pert} with the above conditions, modulo
the gauge group of Subsection~\ref{cmp:matching} respecting
the end conditions. The maps in this space have image in $\mN$.
The compact cut will be used to study their limits.
A lift $g\in\mSU$ of a rotation acts by
\[
                         [A,u,k]\longmapsto[A,g\cdot u,gk].
\]
Changing the lift amounts to the gauge transformation $-1$.
In particular this gives an action of $G=\mSO$.
There is an equivariant evaluation at each of the two ordinary
ends with values in $O_\alpha$ and $O_\beta$. At the gauge end
one uses the frame transported from the matching line to the
basepoint of the limiting connection. More explicitly, fix a
path from a point of $\mU\times D$ to the basepoint of a fixed
slice of $Z_\#$, and continue along the cylinder. In temporal
gauge the latter transport is constant. A change of gauge cancels
at the initial point against the action on $k$ and at the terminal
point against the change of the limiting representative.
Consequently the rotation action is free if either orbit is free.

Write $I(\mathbf v)$ for the index of the linearization on the
gauge quotient, before dividing by $G$. This is the \emph{framed
index}. The linearized matching condition includes both equations
in \eqref{cmp:linear}. In particular, the mean of the infinitesimal
change of frame is governed by a differential equation along
the matching line. For at least one free end the reduced index is $j=I(\mathbf v)-3$. We put
\begin{equation}\label{cmp:reduced}
 \mathbf{M}(\alpha,\beta)_j=
 \{[\mathbf v]\in\widehat{\mathbf{M}}_\eta(\alpha,\beta)
                              \mid I(\mathbf v)=j+3\}/G .
\end{equation}
We suppress $\eta$ from the notation on the left. The domain
$\mS$ is fixed. There is no translation to divide out in
\eqref{cmp:reduced}.

\begin{theorem}\label{cmp:fred}
At a smooth solution with exponentially convergent ends as above,
the linearization of \eqref{cmp:pert} with \eqref{cmp:linear}
on the gauge quotient is Fredholm for all sufficiently small
positive weights. The augmented index extends to smooth configurations
with these end conditions and is locally constant in families
with fixed end dimensions. At a regular solution with a free
end, the local dimension of \eqref{cmp:reduced} is $j$.
When two ordinary ends are joined at $O_\gamma$, the framed
index is the sum of the two framed indices less $d_\gamma$.
With both outer orbits free the mixed determinant line is
orientable for configurations with image in $\mN$.
\end{theorem}

We prove the Fredholm assertion in Subsections~\ref{sec:slice}--\ref{sec:global}
and the gluing and orientability assertions in
Subsection~\ref{sec:glue}. We specify the
orientation conventions for the boundary formulas with
the corresponding compactifications.

For instance, if two pieces have framed indices $I_1,I_2$, set
$j_i=I_i-3$ formally, even for a fixed point of the action.
The index rule reads
\begin{equation}\label{cmp:glue}
                  j=j_1+j_2+\dim G_\gamma .
\end{equation}
The index of an ordinary level here includes its translation.
At a free junction the reduced indices simply add. At a trivial
junction the correction is three. This same correction occurs in
the two-mark calculation in Subsection~\ref{cmp:modules}.

\subsection{Constant mixed solutions and the energy filtration}\label{cmp:energy}

Let $\phi\in O_\alpha$. Take the pullbacks of $B_{H,\phi}$ and
$B_{H',\phi}$ on the two product pieces of \eqref{cmp:domain}
and the pullback of the common surface connection $B(\phi)$
on $U_-\times\Sigma$. They agree in the collars. Denote the
resulting connection by $A_\phi$ and let $u_\phi$ be the constant
map to $\phi$. In these representatives the matching frame is $1$.

\begin{definition}\label{cmp:constant}
The class $\mathbf v_\phi=[A_\phi,u_\phi,1]\in
\widehat{\mathbf{M}}_\eta(\alpha,\alpha)$ is the \emph{constant mixed
solution} associated to $\phi$.
\end{definition}

The definition is independent of the chosen representatives.
Indeed, one first identifies their common surface connections by
the based gauge transformation and then uses the uniqueness of
the restrictions in Proposition \ref{handle:regular} on the two pieces. We have
$\mathcal F_{A_\phi}=0$ and $du_\phi=0$. Conversely, these two
equalities characterize the constant mixed solutions. To see
this, write $u\equiv \phi$, so $\phi\in\Lambda\cap\Lambda'$. On
$U_-\times\Sigma$ parallel transport in the contractible base
identifies the connection with the pullback of its restriction
to one surface. In the representative at $\phi$ we have
$d_{B(\phi)}\Phi=0$ and $m(\Phi)=0$, hence $\Phi=0$.
On each product piece take temporal gauge relative to this
collar. Since $p(A)$ is spatial there, the time derivative
of the spatial connection vanishes. The assertion now follows
from the framed restriction on each handlebody.

\paragraph{Energy conventions.}
Use the invariant pairing $\langle a,b\rangle=-c\operatorname{tr}(ab)$
of \eqref{cmp:identities} and write $\mathfrak p=8\pi^2c$ for
one full Chern--Weil period. In the normalization of (\ref{gauge:period}),
$\mathfrak p=2\kappa$. With $|\,\cdot\,|_0$ computed from
$\omega$ and $J_{s,\vartheta}$ on the open target, put
\begin{equation}\label{cmp:action}
 \begin{aligned}
 E(\mathbf v)&=\int_X|\mathcal F_A|^2+
                               \int_{U_+}|du|_0^2,\\
 \mQ(\mathbf v)&=-\int_X\langle\mathcal F_A\wedge\mathcal F_A\rangle
                                +2\int_{U_+}u^*\omega .
 \end{aligned}
\end{equation}
Thus \eqref{cmp:localE} is the local contribution to $E$.
The two orthogonal decompositions on the gauge and map sides give
\begin{equation}\label{cmp:squares}
 E-\mQ=2\|\mathcal F_A^+\|_2^2+
               \|\partial_su+J_{s,\vartheta}(u)\partial_\vartheta u\|_{2,0}^2 .
\end{equation}
In fact if $a=\partial_su$ and $b=\partial_\vartheta u$, then
$|a+Jb|_0^2=|a|_0^2+|b|_0^2-2\omega(a,b)$.

We recall the reason for the mean condition in this calculation.
In a variation of $\mQ$ fixed outside a compact set the gauge term
at the matching line is $-2\int_{\mU\times\Sigma}
\langle\delta A\wedge F_A\rangle$. By \eqref{cmp:variation} this
is $2\int_{\mU}\omega(\delta \phi,\dot\phi)\,d\vartheta$. The variation
of twice the area gives its negative since the orientation of
the matching edge of $U_+$ is $-\mU$. The other two edges make
no contribution by the Lagrangian condition. On each product piece
the term involving $p(A)$ is an endpoint term. Indeed
$p(A)\wedge p(A)=0$, and in temporal gauge the integral of
$\langle F_A\wedge p(A)\rangle$ there is the integral of
$\partial_t h_P(A_t)$. Gauge invariance gives the same formula in
any gauge. Thus $\mQ$ is unchanged under such variations. At a
moving mixed limit the corresponding slice variation pairs with
the perturbed curvature and the derivative of a constant path,
both zero. This explains why the two side limits may be left free.

\begin{proposition}\label{cmp:index}
The framed linearization at the constant mixed solution $\mathbf v_\phi$,
$\phi\in O_\alpha$, satisfies
\[
 \ker\mD_{\mathbf v_\phi}=T_\phi O_\alpha,\qquad
                       \operatorname{coker}\mD_{\mathbf v_\phi}=0 .
\]
The identification of the kernel is given by simultaneous rotation.
For every smooth configuration with image in $\mN$ satisfying the
matching and end conditions from $\alpha$ to $\beta$, there is a
gauge path class $z:\alpha\to\beta$ for which
\[
           I=\widetilde i(z)+d_\alpha,\qquad \mQ=2e(z).
\]
For a strip appended to $\mathbf v_{\phi_\alpha}$, $I$ equals the
framed strip index.
\end{proposition}

The proof of the first assertion is given in
Subsection~\ref{sec:diagonal}. We prove the two assertions about
relative classes in Subsection~\ref{sec:glue}. It is important for
the comparison of actions that the same path class occurs in both equalities.

\paragraph{Size of the secondary perturbation.}
For a pair $H=(P,Y)$ put $\|H\|_*^2=2\|P\|_2^2+\|Y\|_{2,0}^2$.
Use sums $\eta=\sum_i c_i \sigma_i H_i$ with $\|H_i(\mathbf v)\|_*\le1$
and $\sigma_i=q_i/(1+q_i)$. We use invariant scalar functions
$q_i$ of either of the following forms.
\begin{enumerate}
\item Take the squared norm of a linear test of $\mathcal F_A$
of operator norm at most one on $L^2$. The test may depend smoothly
on the configuration, provided the bound is uniform. For smooth configurations one can, for example, average
isometric transports to a fixed fiber and integrate against a
compactly supported two-form of $L^2$ norm at most one.
\item On a fixed relatively compact disc $B\subset U_+^\circ$ take
the variance of $\psi(u)$, averaged over rotations. More precisely put
\[
 q_i=\int_G\int_B
  \left|\psi(gu(z))-\frac{1}{|B|}\int_B\psi(gu(w))\,dw\right|^2\,dz\,dg ,
\]
where $dg$ has total mass one. Use smooth functions $\psi$ compactly
supported in $\mN$, normalized so the norm of their differential
for the open metric on $B$ is at most one.
\end{enumerate}
Compact support permits the normalization even near the divisor.
These test functions separate distinct points of the open target.
Use series converging with derivatives in these charts. We construct the common regular perturbations in Section~\ref{tr:section}.

\begin{lemma}\label{cmp:work}
For $\sum_i|c_i|$ sufficiently small there is an $\epsilon_0<1$
such that
\begin{equation}\label{cmp:workest}
       2\|P_\eta(\mathbf v)\|_2^2+\|Y_\eta(\mathbf v)\|_{2,0}^2
                                          \le\epsilon_0 E(\mathbf v).
\end{equation}
Both the perturbation and its derivative vanish at every constant
mixed solution.
\end{lemma}
\begin{proof}
In the first case $q_i\le\|\mathcal F_A\|_2^2$. In the second,
Poincar\'e's inequality on $B$ and invariance of the metric give
$q_i\le C_B\|du\|_{2,0}^2$. Since $\sigma_i^2\le q_i$, the triangle
inequality gives \eqref{cmp:workest} with
$\epsilon_0=\max(1,C_B)(\sum_i|c_i|)^2$. Each $q_i$ is nonnegative,
smooth and zero at a constant mixed solution, so its derivative
vanishes there as well.
\end{proof}

\begin{proposition}\label{cmp:filtration}
Use the small perturbations of Lemma~\ref{cmp:work}.
The two absolute gradings on $\mathfrak C$ agree modulo eight.
There is a function $\ell:\mathfrak C\to\mR$, normalized by
$\ell(\theta)=0$, such that
\begin{equation}\label{cmp:fil}
 \frac{\mQ(\mathbf v)}{\mathfrak p}
          =\ell(\alpha)-\ell(\beta)+\frac{I(\mathbf v)-d_\alpha}{8},
 \qquad
 I(\mathbf v)-d_\alpha\equiv|\alpha|-|\beta|\pmod 8 .
\end{equation}
For a solution with a free end, $j\equiv|\alpha|-|\beta|-\dim
G_\alpha\pmod 8$. If both ends are free and $j=0$, either the
solution is constant or $\ell(\alpha)>\ell(\beta)$.
\end{proposition}
\begin{proof}
For a gauge path $z$ from $\alpha$ to $\beta$ set
\[
            \ell(\alpha)-\ell(\beta)
                     =\frac{e(z)}{\kappa}-\frac{\widetilde i(z)}8 .
\]
By (\ref{gauge:period}) this expression is independent of the path and is
additive under concatenation. Taking paths to $\theta$ gives
the normalized function. By Theorem~\ref{cmp:fred}, gluing at $O_\beta$ subtracts $d_\beta$,
which cancels the index of the constant mixed solution there.
Proposition~\ref{cmp:index} gives $I=\widetilde i(z)+d_\alpha$ and $\mQ=2e(z)$ for
the path with the prescribed relative class. This proves the
real equality in \eqref{cmp:fil} and the congruence for the gauge
grading.

Attach a strip class to the constant mixed solution at $\phi_\alpha$
instead. Its framed strip index is the resulting mixed index
since the two occurrences of $d_\alpha$ cancel. By the clean
intersection grading formula preceding (\hyperlink{equation.2.10}{2.10}), subtracting
$d_\alpha$ from this index gives the difference of the symplectic
gradings modulo eight. For any two generators such a class can
be chosen by connectedness of the Lagrangians and simple
connectivity of $\mN$. Taking one generator to be $\theta$
identifies the absolute gradings, since $|\theta|=0$ on both sides.

Finally, \eqref{cmp:squares} and \eqref{cmp:workest} imply
\begin{equation}\label{cmp:coercive}
           (1-\epsilon_0)E(\mathbf v)\le\mQ(\mathbf v)\le E(\mathbf v).
\end{equation}
For free ends $I-d_\alpha=j$. When $j=0$ and $\ell(\alpha)=\ell(\beta)$,
we obtain $E=0$, and we have identified these solutions above.
\end{proof}

In particular, fixing the index and the two outer orbits gives
an energy bound. The constant mixed solution over $\theta$ has
framed index zero. Its formal reduced index is $-3$, but its
rotation quotient consists of a point. We will use both facts.

\subsection{The comparison of the irreducible complexes}\label{cmp:irred}

Write $C=C(Y)$ and $C'=C_S(\mathfrak H)$, with differentials
$d_1$ and $d_1^S$. We use the induced strip orientations of
Subsection~\ref{gl:strip}. By Theorem~\ref{gc:ordinary} a
one-dimensional unmarked space with a free exterior orbit can
lose compactness only by a single ordinary break. We first treat
two free ends.

\begin{proposition}[Unmarked gluing]\label{cmp:unmarked}
For the data of Proposition~\ref{gc:reg} and the determinant order
\eqref{lin:det}, the gluing collars give the boundary in
Theorem~\ref{intro:globalcompact}\textup{(v)}. Each pair has a
unique collar, with boundary sign relative to the product orientation
given by
\begin{equation}\label{cmp:boundary}
 \epsilon_{\rm in}=+1,\qquad \epsilon_{\rm out}=-1 .
\end{equation}
\end{proposition}
We prove the proposition in Subsection~\ref{gl:free}.
At a free intermediate orbit $O_\gamma$ the two evaluations
determine a unique relative rotation, since the $G$-action is
simply transitive. Only the ordinary trajectory is translated.
Its translation points outwards at the incoming end and inwards
at the outgoing end.

The signed count defining $f_0$ in the introduction is finite by
Theorem~\ref{gc:ordinary}. With $o(\mathbf v)\in\{1,-1\}$ the
orientation sign of an isolated point, its extension by linearity is
\begin{equation}\label{cmp:f}
 f_0:C(Y)\longrightarrow C_S(\mathfrak H),\qquad
 \alpha\longmapsto\sum_{\beta\in\mathfrak C^*}
       \left(\sum_{\mathbf v\in\mathbf{M}(\alpha,\beta)_0}
                    o(\mathbf v)\right)\beta .
\end{equation}

\begin{theorem}[Irreducible comparison]\label{cmp:ordinary}
The map in \eqref{cmp:f} is an isomorphism of
$\mZz/8$-graded chain complexes. In particular it induces an isomorphism
\[
                            I(Y)\cong SI(Y).
\]
\end{theorem}
\begin{proof}
Proposition~\ref{cmp:filtration} gives the grading assertion.
Counting the boundary in Proposition~\ref{cmp:unmarked} gives
\[
                         f_0d_1-d_1^S f_0=0 .
\]
Order the common generators by decreasing $\ell$, extending this
to any total order on the generators with equal values. If a mixed
solution contributes to \eqref{cmp:f} and $\ell(\alpha)=\ell(\beta)$,
the solution is constant by Proposition~\ref{cmp:filtration}.
Its two limits give the same orbit. Conversely, over every free
orbit the constant mixed solutions form one copy of that orbit
before taking the quotient. By Proposition~\ref{cmp:index} their
quotient consists of one regular point. Its sign is a unit in
$\mZz$. Thus $f_0$ is lower triangular with diagonal entries $\pm1$.
There are finitely many generators, so $f_0$ is invertible
over $\Z$. For other coherent strip orientations use
Corollary~\ref{gl:irreducible}.
\end{proof}

This proves Theorem~\ref{intro:AF} without using marked moduli
spaces. In the next subsection we extend $f_0$ to a map $F$ whose
restriction to $\chi_3 C$ sends $\chi_3 x$ to $\chi_3 f_0x$.

\subsection{The comparison of the dg-modules}\label{cmp:modules}

We now construct the remaining components of a map of the form
(\hyperlink{equation.2.74}{2.74}). Put
$\mT=\mT(Y)$ and $\mT'=\mT_S(\mathfrak H)$.
In the formulas for $F$ we distinguish the two copies of $\theta$
by writing $\theta'$ in the target. We shall use the same perturbation in all
the counts, including \eqref{cmp:f}.

\paragraph{A trivial end.}
For $\alpha,\beta\in\mathfrak C^*$ put
\begin{equation}\label{cmp:ab}
 a(\alpha)=\#\mathbf{M}(\alpha,\theta)_0,\qquad
                 \langle b,\beta\rangle=\#\mathbf{M}(\theta,\beta)_0.
\end{equation}
Here and below the end label $\theta$ specifies the trivial orbit
on the side in question. By \eqref{cmp:fil}, $a$ is supported in
degree zero and $b\in C'_5$. In the latter case the incoming
stabilizer has dimension three, so $0\equiv-|\beta|-3\pmod8$.
The coefficient of $\theta'$ in the image of $\theta$ will be
$+1$, with the orientation at the trivial constant mixed solution
fixed accordingly.

\begin{proposition}[Gluing at one trivial end]\label{cmp:trivial}
For the same regular data, the one-dimensional spaces with
one trivial end have one gluing collar for each rigid pair. The
following table records the oriented products, using composition
to denote the count of a product. The first two columns have a
free junction. The last has the constant mixed solution over
the trivial orbit.
\[
\begin{array}{c|ccc}
 &\text{incoming break}&\text{outgoing break}&\text{trivial junction}\\ \midrule
 \alpha\longrightarrow\theta & a d_1&-\delta_1^S f_0&+\delta_1\\
 \theta\longrightarrow\beta & f_0\delta_4&+d_1^S b&-\delta_4^S
\end{array}
\]
\end{proposition}

The proof is in Subsection~\ref{gl:free}.
For the last column, \eqref{cmp:glue} gives $1-3+3=1$.
The constant mixed solution has no rotation parameter. At a free
incoming orbit put the rotation directions first. For a mixed
solution from $\theta$ put the outgoing rotation last as in
Subsection \ref{original:sec:2.4}. In the second row, moving the outgoing translation
across these three directions cancels the change of its outward
normal sign at the free junction. The constant mixed solution at $\theta$ is oriented
by the positive line of its invertible operator. Counting the two boundaries yields
\begin{equation}\label{cmp:abrel}
              \delta_1^S f_0=a d_1+\delta_1,\qquad
              \delta_4^S=f_0\delta_4+d_1^S b .
\end{equation}
In formulas for vectors we evaluate $\delta_4$ and $\delta_4^S$
on $1$.

\paragraph{Moving a mark between the two ends.}
Suppose both outer orbits are free. Use the oriented three-plane
bundle
\[
 \mathbb E_j=
 \widehat{\mathbf{M}}_\eta(\alpha,\beta)_{j+3}\times_G\mg
                   \longrightarrow \mathbf{M}(\alpha,\beta)_j,
\]
where the additional subscript on the framed space denotes its
index. A section is given by an equivariant $\mg$-valued function.
The marked parameter $h\in\mR$ interpolates between the band on
the gauge end and the band on the strip end. Here $h$ used as
a real parameter is independent of the fixed cylinder function.

We describe how the two types of sections in (\ref{gauge:bundle}) and (\hyperlink{equation.2.10}{2.10})
enter a single formula. On the positive end the columns
$\sigma_i^S(u[h])$, $i=0,1$, already take values in the framed
three-space. On the negative end $\sigma_i^G(A[h])$ takes values
in the adjoint fiber at the center of the band. Transport to a
point $z$ of $\mU\times D$ and apply $\mAd_{k(z)}$. The change
of gauge at the terminal point cancels. A rotation acts on the
result by the adjoint representation.

For compactness it is useful to average the last part of this
transport. For $h$ sufficiently negative, let $P_{\mathbf v,h}$
be transport from the center of the gauge band to
$(-b_0,-h,y_0)$ in the product collar, where $b_0>0$ is small
and $y_0\in\operatorname{int}D$. Use the cylinder to a fixed slice,
a fixed path to $(-b_0,0,y_0)$, and the line at $y_0$.
Write $L_{\mathbf v,h}(t,y')$ for transport from $(-b_0,-h,y_0)$
along the collar to $(-b_0,t,y')$ and then normally to
$(0,t,y')$. All transports are on adjoint fibers. Choose a smooth
probability density $\rho_0$ supported in $(-1,1)$ times a small
disc about $y_0$. Put
\[
 T_{\mathbf v,h}=
 \left(\int \rho_0(t+h,y')\,\mAd_{k(t,y')}\,
                 L_{\mathbf v,h}(t,y')\,dt\,dy'\right)P_{\mathbf v,h}.
\]
The integral has norm at most one. Its invertibility at a finite
mark is unnecessary. Its behavior when a mark escapes is part of
the compactness assertion below.

With cutoffs $\eta_-,\eta_+$ supported on the two ordinary ends
of the parameter line and equal to one near their respective
infinities, use the columns
\begin{equation}\label{cmp:columns}
 \begin{aligned}
 s_i(\mathbf v,h)&=\eta_-(h)T_{\mathbf v,h}\sigma_i^G(A[h])
                +\eta_+(h)\sigma_i^S(u[h])+B_i(\mathbf v,h),\\
 S_\lambda(\mathbf v,h)&=\cos(\lambda)s_0(\mathbf v,h)
                                    +\sin(\lambda)s_1(\mathbf v,h).
 \end{aligned}
\end{equation}
Each end expression is used only on the support of its cutoff.
The $B_i$ are equivariant variations which tend to zero at both
ends. At distinct finite times we allow independent variations.
For the data of Proposition~\ref{gc:inc}, a mark escaping
along an ordinary level gives the prescribed ordinary constraint
in the limit by Lemma~\ref{gc:marks}. In particular the averaged factor tends to the set of
orientation-preserving isometries at the negative end, in the
convergence relevant to these counts.

\paragraph{The three marked spaces.}
Retain the angular convention of (\hyperlink{equation.2.19}{2.19}) and put
$L=\mR/\pi\mZz$. Let $a_T^h,b_T^h$ be the lifts of the two
angles interpolating between the prescribed end data as in the
construction of (\hyperlink{equation.2.80}{2.80}). Near $T=0$ the pair is
$(\lambda,\lambda+\pi/2)$, independently of $h$. For large $T$
it traverses in order the segments
\[
                (0,0)\longrightarrow(0,\pi)
                           \longrightarrow(\pi,\pi).
\]
For $e=0,1$ let $\mathcal Z_j^e=\mathcal Z_j^e(\alpha,\beta)$ be
the zero sets given by the following table, where we write
$S_\lambda(h)$ for $S_\lambda(\mathbf v,h)$.
\begin{equation}\label{cmp:marks}
\begin{array}{c|l|l}
 &\text{Space before imposing the constraints}&\text{Constraints}\\ \midrule
 \mathcal Z_1^e&\mathbf{M}(\alpha,\beta)_{1+e}\times\mR\times[0,\pi]&S_\lambda(h)=0\\[2pt]
 \mathcal Z_2^e&\mathbf{M}(\alpha,\beta)_{2+e}\times\mR&s_0(h)=0\\[2pt]
 \mathcal Z_3^e&\mathbf{M}(\alpha,\beta)_{3+e}\times\mR\times[0,\infty)\times L&
       \begin{aligned}
        S_{a_T^h(\lambda)}(h-T)&=0,\\
        S_{b_T^h(\lambda)}(h+T)&=0 .
       \end{aligned}
\end{array}
\end{equation}
The parameter order is the displayed order, with $h,T,\lambda$
in the last row. Orient the zero set by placing its tangent space
before the constraint space. In the last row both columns change
sign on changing the lift by $\pi$, so the product of the two
constraint spaces is oriented. The dimensions in the three rows
are respectively
\[
               (1+e)+2-3,\qquad (2+e)+1-3,\qquad (3+e)+3-6.
\]
Each is $e$. At $T=0$ the two conditions require $s_0=s_1=0$
on a space of dimension at most five. This locus is empty by
Proposition~\ref{gc:inc}. At $\lambda=0,\pi$
the first row for $e=1$ gives two copies of the second row for
$e=0$. It is important to use the same $s_0$ in these counts.

By Theorem~\ref{gc:cutdown}, the zero-dimensional counts are finite.
In dimension one we must account for the interval faces and the
single breaks classified in Subsection~\ref{gc:marked}. The next
proposition gives the gluing collars and their orientations.

\begin{proposition}[Marked gluing]\label{cmp:marked}
Use the columns and angles of Proposition~\ref{gc:inc}. At a free break each rigid
pair gives one collar with the gluing orientation of (\hyperlink{equation.2.78}{2.78})
and the displayed parameter and constraint orders.
At the trivial orbit the two products to consider are
\begin{equation}\label{cmp:exception}
 \breve M_G(\alpha,\theta)_0\times \mathbf{M}(\theta,\beta)_0,
       \qquad
 \mathbf{M}(\alpha,\theta)_0\times\breve M_S(\theta,\beta)_0.
\end{equation}
After a relative deformation of the constraints near these
products, preserving the zero-dimensional counts, each such
pair contributes one end, of sign $-$ for the first
product and $+$ for the second, relative to the signs of the
factors. These collars and the interval faces compactify the
one-dimensional spaces as oriented one-manifolds.
\end{proposition}
See Lemma~\ref{gl:freeinc} and Subsection~\ref{gl:theta} for the proof.

\begin{remark}\label{cmp:range}
The dimension restriction in Theorem~\ref{gc:cutdown} applies
\emph{after} cutting down. A contact costs at least two units of
index by Proposition~\ref{gc:budget}, even allowing its parameters
to vary. Lemma~\ref{gc:marks} permits imposing the limiting
incidences, which require at least $j$ further units. The sum
exceeds the available $j+1$.

The pairs in \eqref{cmp:exception} illustrate another feature of
the dimension count. By \eqref{cmp:glue} their total index is
$1+0+3=4$. At fixed neck length the relative rotation contributes
three parameters. Together with $h,T,\lambda$ these are precisely
the six variables for the two section conditions. Omitting that
rotation would omit both of the trivial-junction terms below.
\end{remark}

Define $R_j:C\to C'$ by the signed count of $\mathcal Z_j^0$
in each matrix coefficient. Following (\hyperlink{equation.2.80}{2.80}), put
\begin{equation}\label{cmp:R}
                   f_j=(-1)^jR_j,\qquad 1\le j\le3 .
\end{equation}
By \eqref{cmp:fil}, $f_j$ has degree $-j$. We record the boundary
calculation to specify the signs required of the mixed gluing maps.

\begin{proposition}\label{cmp:relations}
The marked counts satisfy
\begin{equation}\label{cmp:relationsdisplay}
 \begin{aligned}
 0={}& f_1d_1+d_1^S f_1+f_0d_2-d_2^S f_0-2f_2,\\
 0={}& f_2d_1-d_1^S f_2+f_0d_3-d_3^S f_0,\\
 0={}& f_3d_1+d_1^S f_3+f_0d_4-d_4^S f_0\\
     &\quad+f_2d_2-f_1d_3+d_3^S f_1+d_2^S f_2+b\delta_1-\delta_4^S a .
 \end{aligned}
\end{equation}
\end{proposition}
\begin{proof}
It suffices to count the boundary of $\mathcal Z_j^1$ for $j=1,3$.
Indeed, $f_0$ is a chain map by Theorem~\ref{cmp:ordinary}, so the
calculation following \eqref{cont:marked} gives the second row from
the first. The count of $\mathcal Z_2^0$ is still needed in both
boundary sums.

Use Proposition~\ref{cmp:marked} before the normalization \eqref{cmp:R}.
When all marks remain on the mixed component, the two terms are
$R_jd_1+d_1^S R_j$. The outgoing translation crosses $j$ mixed
directions and points inward, so its sign is $(-1)^{j+1}=1$.
When all marks escape to the ordinary level, recenter them there.
Moving the center past the $j$ reduced directions to restore positive
translation first gives $-f_0d_{j+1}+d_{j+1}^S f_0$.

For $j=1$ the two interval faces contribute $2R_2$. At zero the
negative outward normal crosses the three directions preceding the
angle. At $\pi$ both the normal and the orientation of the rank-three
constraint reverse. Applying \eqref{cmp:R} gives the first row.

For $j=3$, set $z_-=h-T$ and $z_+=h+T$. The change of variables
$(h,T)\mapsto(z_-,z_+)$ has positive determinant two. With one
mark on each level the additional free breaks are
\[
 \begin{array}{c|cc}
 & (0,0)\longrightarrow(0,\pi)&(0,\pi)\longrightarrow(\pi,\pi)\\ \midrule
 \text{incoming gauge trajectory}&-R_1d_3&-R_2d_2\\
 \text{outgoing strip}&-d_2^S R_2&+d_3^S R_1 .
 \end{array}
\]
For the incoming break the outward direction is $-z_-$ and
crosses four directions. For the outgoing break $z_+$ crosses
five directions, including $z_-$. Moving $z_-$ next to the
mixed factor then crosses the ordinary factor of dimension
two or three. On the second segment moving the angle across
the three directions of the second constraint cancels the
sign of its fixed column $-s_0$. These are the signs for the
ordered zero sets in \eqref{cmp:marks}. The relative deformation
at \eqref{cmp:exception} contributes $-b\delta_1+\delta_4^S a$.
Adding all terms, multiplying by $-1$ and applying \eqref{cmp:R}
gives the last equation.
\end{proof}

\begin{theorem}[Comparison for the special quintuple]\label{cmp:comparison}
For the common regular data and the induced strip
orientations the formula
\begin{equation}\label{cmp:F}
 \begin{aligned}
 F(x)&= f_0x+\chi_1 f_1x+\chi_2 f_2x+\chi_3 f_3x+a(x)\theta',
                                                   &&x\in C,\\
 F(\theta)&=\theta'+\chi_3 b
 \end{aligned}
\end{equation}
defines a grading-preserving isomorphism of left dg-modules
\[
                  F:\mT(Y)\longrightarrow\mT_S(\mathfrak H)
\]
for the matched data of Section~2. By Corollary~\ref{gl:integral},
a diagonal change of generators gives the same conclusion for the
period conventions of Subsection~\ref{gl:insertion}.
\end{theorem}
\begin{proof}
Extend \eqref{cmp:F} by $\mA$-linearity. This is well defined
since every positive-dimensional cell annihilates $\theta'$ and
$\chi_3$. The degrees follow from \eqref{cmp:fil}, including
$|\chi_3 b|=3+5\equiv0\pmod 8$.

The difference $F\widetilde d-\widetilde d^S F$ is graded $\mA$-linear by the Leibniz
rule. On $x\in C$ its component in $C'$ is
$(f_0d_1-d_1^S f_0)x$ and its coefficient of $\theta'$ is
$(a d_1+\delta_1-\delta_1^S f_0)x$. These vanish by
Theorem~\ref{cmp:ordinary} and \eqref{cmp:abrel}. Its three
positive-cell components are the three rows of
\eqref{cmp:relationsdisplay}. For example,
$\partial_{\mA}\chi_2=2\chi_1$ accounts for $-2f_2$ in the first
row. In the last row $\chi_1\chi_2=-\chi_2\chi_1=\chi_3$
gives $f_2d_2-f_1d_3$ from $F\widetilde d$, and the two terms passing
through the trivial summand give $b\delta_1-\delta_4^S a$.
Finally,
\[
       (F\widetilde d-\widetilde d^S F)(\theta)=\chi_3(f_0\delta_4+d_1^S b-\delta_4^S)=0
\]
by \eqref{cmp:abrel}. This proves the chain map identity.

\par
For the invertibility argument interchange the last two summands
in the decomposition of the introduction. Since $F(\theta)=\theta'+\chi_3b$,
we use the order
\[
              C,\quad\chi_1 C,\quad\chi_2 C,\quad
                        \mZz\theta,\quad\chi_3 C
\]
on the source and the corresponding order on the target.
Then $F$ is block lower triangular with diagonal $f_0,f_0,f_0,1,f_0$.
Each diagonal block is an isomorphism by Theorem~\ref{cmp:ordinary}.
Thus $F$ is invertible, and its inverse commutes with the
differential and the action of $\mA$. Together with
Proposition~\ref{intro:gauge} and Corollary~\ref{gl:integral},
this proves Theorem~\ref{intro:main}.
\end{proof}

\begin{remark}
By Lemma~\hyperlink{equation.2.75}{2.75}, a quasi-isomorphism $f_0$
would suffice for the chain homotopy equivalence of Corollary~\ref{so:comparison}. The triangular form gives an isomorphism
for the common regular data. The two differentials used here
are those of Section 2 with the indicated orientation choice.
\end{remark}

\paragraph{The role of the last relation.}
One can state the part of the comparison preceding the two-mark
calculation intrinsically. Put $J=(\chi_1,\chi_2,\chi_3)\subset\mA$.
Then $J^2=(\chi_3)$ and $J^3=0$. Suppose we have the preceding
unmarked and one-mark assertions, including \eqref{cmp:abrel},
and put $F_{\le2}$ equal to \eqref{cmp:F} with $f_3=0$.
The first row of \eqref{cmp:relationsdisplay} and its algebraic consequence,
the second row, give
\[
  (F_{\le2}\widetilde d-\widetilde d^S F_{\le2})(C)\subset\chi_3 C',\qquad
  (F_{\le2}\widetilde d-\widetilde d^S F_{\le2})(\theta)=0 .
\]
It follows that $F_{\le2}$ induces isomorphisms of complexes on
$\mT/J^2\mT$ and $J\mT+\mZz\theta$ with their primed counterparts.
For the second assertion use $J\chi_3=0$. In each case invertibility
follows from the same triangular form.

More precisely, denote the coefficient of $\chi_3$ in this difference
on $C$ by $B:C\to C'$. Thus
\[
 B=f_0d_4-d_4^S f_0+f_2d_2-f_1d_3+d_3^S f_1+d_2^S f_2
                              +b\delta_1-\delta_4^S a .
\]
Since $\widetilde d^2=(\widetilde d^S)^2=0$, applying $\widetilde d^S$ on the left and $\widetilde d$ on
the right to the difference and adding gives $d_1^S B=Bd_1$.
For fixed lower coefficients the remaining problem is therefore
to exhibit a null-homotopy of this degree $-4$ map. The last
row of \eqref{cmp:relationsdisplay} says precisely that
$B=d_1^S(-f_3)+(-f_3)d_1$. Only this step uses the compactification
of the two-mark comparison space of reduced index four.


\subsection{Comparison of the perturbed actions}\label{cs:filtration}

For matched data we first compare the actions of the perturbed generators,
following \cite[Subsection~7.1]{DFL2}. In this subsection and the next,
$\mathcal F^s$ denotes a sublevel of the normalized perturbed action. The perturbed action filtrations
$\mathcal F$ refine the CS-filtrations $\mathcal F_0$ of
Subsections~\ref{cs:gaugefirst} and~\ref{cs:area}. We compare the
CS-filtrations in Subsection~\ref{cs:change}.

\paragraph{The two actions.}
Recall that a path $z$ from $\alpha$ to $\theta$ determines a lift with
\begin{equation}\label{cs:gauge}
   \mathfrak a_G(\bar\alpha)=\frac{e(z)}{\kappa},\qquad
   |\bar\alpha|=\widetilde i(z).
\end{equation}
This action lifts $(\operatorname{CS}+\mathcal H^\circ)/\kappa$.
For $g\geq1$ the sphere period $\kappa_S$ of
Subsection~\ref{cs:area} equals $\kappa$. Indeed, insert a sphere of Chern
number four in an interior disc on the map side of a constant mixed
configuration. By interior excision the index increases by eight, while
$\mQ$ increases by twice the sphere area. Subtracting \eqref{cmp:fil} for
the two configurations gives $2\kappa_S=\mathfrak p=2\kappa$.

Thus a cap $v$ from $\phi_\alpha$ to $\theta$ for the perturbed pair gives
\begin{equation}\label{cs:strip}
  \mathfrak a_S(\bar\alpha)=\frac{1}{\kappa}\int v^*\omega,\qquad
                |\bar\alpha|=I(v)-d_\alpha .
\end{equation}
On both sides $T$ raises degree and action by $(8,1)$ and the constant
lift $\bar\theta$ has bidegree $(0,0)$. In genus zero these conventions
determine the comparison on all translates of the sole generator.

\begin{lemma}\label{cs:identify}
The identification (\ref{gauge:restriction}) has a unique lift preserving the integer
grading. It intertwines the two actions. More precisely, write
$\alpha_m$ for the lift of degree $m\equiv|\alpha|\pmod 8$. Then
\begin{equation}\label{cs:value}
 \mathfrak a_G(\alpha_m)=\mathfrak a_S(\alpha_m)
          =\ell(\alpha)+\frac m8 .
\end{equation}
\end{lemma}
\begin{proof}
The assertion on the gauge side is the definition of $\ell$ in the
proof of Proposition~\ref{cmp:filtration}. Append $v$ to the constant mixed
solution over $\phi_\alpha$. Its index $d_\alpha$ cancels the dimension
of the intermediate orbit, and its topological energy is zero. Thus
the resulting configuration has index $I(v)$ and topological energy
$2\int v^*\omega$. Apply \eqref{cmp:fil}, using $\ell(\theta)=0$
and $\mathfrak p=2\kappa$. This gives \eqref{cs:value} and identifies
the grading residues. On each side every permitted integer occurs
exactly once over $\alpha$.
\end{proof}

In particular the real function $\ell$ used for the triangularity
argument in Subsection~\ref{cmp:irred} is the difference between the
action of a lift and one eighth of its degree. For terms of the
differential we must retain the degree term.

\paragraph{The lifted complexes.}
Use the integer-graded lifts over $\mA_{\mathbb T}$ of
Subsections~\ref{cs:gaugefirst} and~\ref{cs:area}. In formulas
valid on both sides, $\widetilde C_\bullet$ stands for
$\widetilde C(Y)$ or $\widetilde C_S(\mathfrak H)$, and $D$ stands
for the corresponding differential $\widetilde d$ or $\widetilde d^S$.
Give each generator the following degree and filtration value,
using the action on the indicated side,
\begin{equation}\label{cs:cell}
 \begin{aligned}
  |\chi_i\alpha_m|&=m+i,&
  \mathfrak a(\chi_i\alpha_m)&=\mathfrak a(\alpha_m),\\
  |T^n\bar\theta|&=8n,&
  \mathfrak a(T^n\bar\theta)&=n .
 \end{aligned}
\end{equation}
Define $\mathcal F^s\overline{\widetilde C}_\bullet$ to be the abelian
subgroup spanned by the generators of value at most $s$. It is
preserved by $\mA$ and $T\mathcal F^s=\mathcal F^{s+1}$.

A homogeneous map of degree $q$ modulo eight has a unique lift
of prescribed integer degree $q$ commuting with $T$. Indeed the
forgetful map in any one degree $n$ identifies the lifted group
with the original group of degree $n\bmod 8$. For a coefficient
from $\alpha_m$ to $\chi_i\beta$, the lifted output is
$\chi_i\beta_{m+q-i}$. Use the same rule for the trivial summand
with cell degree zero. This construction respects compositions,
sums of maps of the same degree and graded $\mA$-linearity.
Consequently the lifts $\overline{\widetilde d},\overline{\widetilde d}^{S}$ of degree $-1$
and $\overline F$ of degree zero satisfy
\[
 (\overline{\widetilde d})^2=(\overline{\widetilde d}^{S})^2=0,\qquad
          \overline F\,\overline{\widetilde d}=\overline{\widetilde d}^{S}\,\overline F .
\]
The Leibniz rule lifts since the cellular differential has integer
degree $-1$. Specializing $T=1$ and reducing the grading modulo eight
recovers the original dg-modules and map.

\begin{theorem}[Filtered comparison]\label{cs:main}
For the matched data of Theorem~\ref{cmp:comparison}, the two lifted
differentials preserve the perturbed action filtration $\mathcal F$. For every
$s\in\R$ one has
\begin{equation}\label{cs:strict}
 \overline F\big(\mathcal F^s\overline{\widetilde C}(Y)\big)
           =\mathcal F^s\overline{\widetilde C}_S(\mathfrak H).
\end{equation}
In particular $\overline F$ is a filtered isomorphism of
integer-graded dg-modules over $\mA_{\mathbb T}$. For $\mathcal F$ the associated graded
differential is the cellular differential on each free orbit and
zero on the trivial summand. The associated graded map is the
identification of corresponding lifts up to the choices of
orientation generators.
\end{theorem}

\begin{proof}
For an instanton, a strip or a mixed configuration from $\alpha$ to
$\beta$, write $i$ for its framed index less $d_\alpha$. For the
instanton this is $\widetilde i$ of (\ref{gauge:period}). At a free end the
quotient by simultaneous rotation subtracts three from the framed
index, so $i=k+\dim G_\alpha$ whenever at least one end is free.
In the following table the last column is the drop in the degree
of the underlying orbit lift, before adding the output cell.
\[
\begin{array}{lccc}
\toprule
\text{term}& k & \dim G_\alpha & m_{\rm in}-m_{\rm out}\\
\midrule
 \chi_{r-1}d_r \ (1\le r\le4) &r&0&r\\
 \delta_1(\cdot)\theta         &1&0&1\\
 \chi_3\delta_4(1)            &1&3&4\\
 \chi_j f_j \ (0\le j\le3)   &j&0&j\\
 a(\cdot)\theta'              &0&0&0\\
 \chi_3 b                    &0&3&3\\
\bottomrule
\end{array}
\]
Thus the drop is precisely $i$ in every case. For example the
irreducible outputs of $\overline D\bar\theta$ and of
$\overline F\bar\theta$ have underlying degrees $-4$ and $-3$,
respectively. This accounts for both stabilizer corrections.

By \eqref{cs:value} the drop in filtration for a contribution to
any of these coefficients is
\begin{equation}\label{cs:drops}
 \ell(\alpha)-\ell(\beta)+\frac{i}{8}
  =\begin{cases}
     e(z)/\kappa &\text{for an instanton},\\
     \displaystyle\frac1\kappa\int v^*\omega &\text{for a strip},\\
     \mQ(\mathbf v)/\mathfrak p &\text{for a mixed solution}.
   \end{cases}
\end{equation}
For the strip use concatenation with a cap at its outgoing end
and cancellation of the intermediate orbit dimension. The area
is positive on a nonconstant strip since $J_\vartheta$ is compatible
with $\omega$ on the open target.
For the mixed solution use \eqref{cmp:fil}. The marks impose
conditions on the underlying solutions and leave these identities
unchanged. The first two drops are positive for every trajectory
counted by the differential. For the third, \eqref{cmp:coercive}
gives the lower bound $(1-\epsilon_0)E(\mathbf v)/\mathfrak p$.
Only a constant mixed solution can preserve the perturbed action.
It contributes to $f_0$ on the same free orbit or to the coefficient
of $\bar\theta'$ in $\overline F\bar\theta$. In the differential the cellular term
$2\chi_1\alpha_m$ in $\overline D(\chi_2\alpha_m)$ preserves
the value. These observations give both associated graded assertions.

Let $P$ be the signed identification given by the constant mixed
solutions. The endomorphism $N=P^{-1}\overline F-1$ strictly lowers
the perturbed action on every nonzero coefficient. The
Chern--Simons level can remain unchanged when two generators come
from the same unperturbed component. In each integer degree
there are only finitely many generators and their number is bounded
independently of the degree by periodicity. Thus $N^l=0$ for a
common $l$, and
\[
         \overline F^{-1}=\sum_{j=0}^{l-1}(-N)^jP^{-1}
\]
preserves the filtration. This proves \eqref{cs:strict} over $\Z$
without completing $\mathbb T$. The diagonal changes of orientation generators
in Corollary~\ref{gl:integral} also preserve the filtration.
\end{proof}

We spell out the interpretation on the original $\Z/8$-graded
complexes. For $n\in\Z$ let $\mathcal F_n^s\widetilde C_\bullet$
be the image of the degree $n$ part of $\mathcal F^s$ in
$(\widetilde C_\bullet)_{[n]}$. Thus for a free orbit the rule is
\[
 \chi_i\alpha\in\mathcal F_n^s\widetilde C_\bullet
 \quad\Longleftrightarrow\quad
 |\alpha|+i\equiv n\pmod 8
 \quad\text{and}\quad \ell(\alpha)+\frac{n-i}{8}\le s .
\]
For $\theta$ the conditions are $8\mid n$ and $n/8\le s$.
Theorem~\ref{cs:main} gives
\[
 \mathcal F_{n+8}^{s+1}=\mathcal F_n^s,\qquad
 D\mathcal F_n^s\subset\mathcal F_{n-1}^s,\qquad
 F(\mathcal F_n^s\widetilde C(Y))=\mathcal F_n^s\widetilde C_S(\mathfrak H) .
\]
It is important to fix $n$ here. Taking the image of an entire
sublevel under $T=1$ would give the whole complex, since every
generator has translates of arbitrarily small action.

\begin{corollary}\label{cs:windows}
The comparison identifies the complexes on every action interval
$(s,t]$, defined by $\mathcal F^t/\mathcal F^s$, compatibly with
the maps of sublevels and periodicity. The same holds on the
irreducible complexes and for the algebraic Borel construction of
Subsection~\ref{original:sec:2.5}.
\end{corollary}
\begin{proof}
Restrict the two inverse maps to $\chi_3\overline{\widetilde C}$ and remove
the common degree shift. For the Borel construction give the
semifree resolution generators filtration zero and tensor the two
maps with the identity. Both constructions preserve the sublevels
and their quotients. The operators $U_P,V_P$ and the homotopy $H_P$ of
Subsection~\ref{original:sec:2.5} act on the resolution factor and preserve each
sublevel. Thus on every interval the equivariant comparison on
homology respects the $H^*(B\mathrm{SO}(3);\Z)$-action.
\end{proof}
\par


\subsection{Comparison of the Chern--Simons filtrations}\label{cs:change}

We now compare the CS-filtrations of Definitions~\ref{cs:gaugedef}
and~\ref{cs:areadef}. Restriction identifies $Z_0$ with the framed
flat moduli space. Its quotient by $G$ is $\mathcal M(Y)$.
Since $G$ is connected, it preserves every component of $Z_0$.
The images of the finitely many components are disjoint, compact
and connected, so they are precisely the components of $\mathcal M(Y)$.
We first compare their values.

\begin{lemma}\label{cs:unperturbed}
If $\phi$ is the restriction of a flat connection $B_\phi$ on $Y$ and
$v$ is a cap from $\phi$ to $\theta$ for the unperturbed pair, then
\[
           \frac1\kappa\int v^*\omega
               \equiv\frac{\operatorname{CS}(B_\phi)}{\kappa}
                    \pmod{\Z}.
\]
\end{lemma}
\begin{proof}
Use the collar of \eqref{cmp:splitting}, with coordinates $(s,q)$
on the cap pointing from $\phi$ to $\theta$ and from $H'_0$ to $H_0$,
respectively. Make $v$ constant in the normal direction near each
Lagrangian edge by reparametrization. Over this rectangle choose
the family $B(s,q)$ of surface representatives of
\eqref{cmp:representative}. For example, choose representatives along
$q=-1$ constant near the ends and lift the paths in $q$ horizontally
in the bundle of representatives with fixed frame on $D$. A connection
on this bundle over the rectangle is obtained from the local sections
by a partition of unity. The lift is constant along each constant
segment in $q$, so it has product form at the edges and ends.
Regard $B(s,q)$ as a connection with zero $ds$ and
$dq$ components. On each edge the moment map is zero, so the
connection extends over the corresponding handlebody by a family
of flat connections in temporal gauge. To see this, lift the path
in the handlebody representation space to flat connections. Match
the two boundary representatives by their based gauge transformation.
At one parameter value it extends over the handlebody since
$\pi_1(\SU)=\pi_2(\SU)=0$, and it extends along the path by homotopy
extension. Use a product collar for this extension.

Denote the resulting connection on $\R\times Y$ by $A$. On each
handlebody piece we have $F_A=ds\wedge\partial_s A_s$ for the
spatial family $A_s$, so its square is zero there. On the middle piece
$F_{sq}=0$, so even the term $F_{B(s,q)}=\mu(v)d\rho$ makes no
contribution to the square. Thus
\[
 -\frac12\int_{\R\times Y}\langle F_A\wedge F_A\rangle
   =\int_{\R\times[-1,1]}
       \Omega(\partial_sB,\partial_qB)\,ds\,dq
   =\int v^*\omega .
\]
For the last equality use \eqref{cmp:identities}. Changes of the
local representatives add $d_B$ of functions zero on $D$ and hence
do not change the pairing, by integration by parts. The left hand
side is the Chern--Simons drop for a path from $B_\phi$ to $\theta$.
Changing the end trivializations changes this drop by a multiple
of $\kappa$.
\end{proof}

Consequently $c_S(K)=c_{K/G}$ in $\R/\Z$ for every component $K$ of
$Z_0$. In particular
\[
              \mathcal S_{\mathfrak H}=\mathcal S_Y,\qquad
              \sigma_S=\sigma .
\]
For genus zero both spectra consist of the integers. This comparison
of the unperturbed values uses no regularity of the intersection.

\par
\begin{proposition}\label{cs:flat}
For sufficiently small perturbations the level $\mathfrak a^0$ on either
complex is the nearest element of $\mathcal S_Y$ to its action
in \eqref{cs:cell}. In particular the identification of lifts in
Lemma~\ref{cs:identify} preserves the Chern--Simons levels. For consecutive
elements $c<c'$ of $\mathcal S_Y$ and $c\le s<c'$ one has
\[
                    \mathcal F_0^s=\mathcal F^{(c+c')/2}.
\]
\end{proposition}
\begin{proof}
On the gauge side Definition~\ref{cs:gaugedef} gives
$|\mathfrak a_G-\mathfrak a_G^0|<\sigma/8$. On the symplectic side
Lemma~\ref{cs:nearby} and Definition~\ref{cs:areadef} give
$|\mathfrak a_S-\mathfrak a_S^0|<\sigma_S/8$. Since the spectra agree,
both levels are uniquely determined by the nearest value rule.
For matched data the two actions agree by Lemma~\ref{cs:identify}.
Finally, the action of a generator with level at most $c$ lies below
$(c+c')/2$, whereas one with level at least $c'$ lies above it.
\end{proof}

At a fixed $s\notin\mathcal S_Y$ one has $\mathcal F_0^s=\mathcal F^s$
for all sufficiently small perturbations. Indeed, in the two approximation
arguments one may take the error smaller than
$\operatorname{dist}(s,\mathcal S_Y)$. At $s\in\mathcal S_Y$ the sublevel
$\mathcal F_0^s$ includes all generators assigned to $s$. A nonconstant
trajectory can preserve this level. The description of the associated
graded differential in Theorem~\ref{cs:main} concerns the finer
perturbed action filtration $\mathcal F$.

\begin{theorem}\label{cs:continuation}
Fix the symplectic data of Theorem~\ref{cmp:comparison}
and allow an independent choice of sufficiently small regular instanton
data as in Corollary~\ref{so:comparison}. The two lifted complexes with
the CS-filtrations $\mathcal F_0$ are filtered chain homotopy equivalent
over $\mA_{\mathbb T}$. The maps and both homotopies preserve every sublevel.
Their common filtered chain homotopy type is independent of the
auxiliary data and the pointed Heegaard splitting. For the perturbed action filtrations
$\mathcal F$ the same comparison can be made with filtration shifts
tending to zero as the perturbations tend to zero.
\end{theorem}

\begin{proof}
For matched data, Theorem~\ref{cs:main} identifies the two sublevels
at each midpoint in Proposition~\ref{cs:flat}. Thus for every $s$,
\[
 \overline F\big(\mathcal F_0^s\overline{\widetilde C}(Y)\big)
       =\mathcal F_0^s\overline{\widetilde C}_S(\mathfrak H).
\]
This proves the first assertion of Theorem~\ref{intro:CS}.
Multiplication by $\chi_3$ preserves the level and shifts both
gradings by three. Restricting the isomorphism to its image and
undoing this shift proves the assertion for $I(Y)$ and $SI(Y)$.

For two sets of instanton data take
the maps $P$ and $Q_l$ of Theorem~\ref{cs:gaugeinv}. Both maps and
their homotopies preserve $\mathcal F_0$, with bounds tending to zero
for the perturbed actions by the proof of that theorem.

For example, let $\overline F_-$ and $\overline F_+$ be the matched
isomorphisms for two pointed Heegaard splittings of $Y$. On the
symplectic complexes the two maps are
\[
      \overline F_+ P\,\overline F_-^{-1}
      \qquad\text{and}\qquad
      \overline F_- Q_l\,\overline F_+^{-1}.
\]
Conjugating the two homotopies by $\overline F_-$ and $\overline F_+$
gives the required homotopies. By Theorem~\ref{cs:main} these
compositions add no filtration shift.
\end{proof}

In particular, the homology groups of the sublevels
$\mathcal F_0^s$, together with the maps for $s\le t$ and the
periodicity isomorphisms induced by $T$, agree on the two sides.
The same argument applies to the subquotients
$\mathcal F_0^t/\mathcal F_0^s$ for $s<t$.
\par


\section{Linear analysis}\label{lin:section}

The Fredholm assertion in Theorem~\ref{intro:globalcompact}\textup{(i)}
is the free-end case of Theorem~\ref{cmp:fred} after quotienting
by simultaneous rotation. We prove Theorem~\ref{cmp:fred} and
Proposition~\ref{cmp:index} here. The time derivative in the second
equation of \eqref{cmp:linear} leads to an extra copy of $\mg$ in
the operator on a mixed end. The resulting operator is in general
not self-adjoint. We compare it with a self-adjoint operator and
use a quadratic form to identify the solutions of purely imaginary
frequency. At a constant mixed solution the dual of the same equation
determines the curvature on the cap in the construction of a primitive.
We follow \cite[Section~4]{DFL2}. In
Subsection~\ref{lin:jump} we also calculate the index change
when the matching frame has a prescribed jump.

\subsection{The linearized equations and gauge fixing}\label{sec:slice}

Use the end coordinates of Subsection~\ref{cmp:quintuple}.
Along the matching line write $t=\vartheta$. On the two mixed
ends the four-dimensional orientation is $dt\wedge\mathrm{vol}_P$,
with $P=H$ for $t>0$ and $P=-H'$ for $t<0$. In particular
$\partial P=-\Sigma$ and $\mathrm{vol}_P=-ds\wedge\mathrm{vol}_\Sigma$
in the collar. The end associated to $H'$ is incoming in this
coordinate. Write $\Lambda_P$ for the Lagrangian at $s=2$.
Relative to Subsection~\ref{cmp:quintuple}, passing from $H'$ to
$-H'$ changes the signs of both the Hodge star and the functional
$h'$. Thus the spatial Hessian changes sign and the perturbing
two-form is unchanged.

We fix the data of Propositions \ref{handle:regular} and \ref{gauge:regular} and first consider
a smooth configuration with the prescribed end behavior. In fixed
end gauges assume convergence with all derivatives at rate $\nu>0$.
Take the weight $e^{\delta l}$ at distance $l$ out an end,
where $0<2\delta<\nu$. We further decrease $\delta$ below the
spectral gaps obtained below. An end parameter is represented
by a cutoff limiting field in addition to the decaying fields.
We use local sections of the family of limiting triples at the
two mixed ends. After fixing a representative, gauges there
tend to the identity. At the gauge theoretic end choose a
representative of $\alpha$ and allow gauges to tend to its
stabilizer. The strip limit varies in $O_\beta$.

Use the extended frame of \eqref{cmp:extended}. Denote by $B=B(\phi(t))$ the surface representative,
$T=d_\phi B$, and by $\Phi$ the temporal part in that frame.
Write $a_X$ for a four-dimensional variation, $a$ for its
surface part, $b_N$ for its outward normal part and $c$ for
its $t$ component. Use $v$ for the map variation and $\xi$
for the right logarithmic variation of the extended matching
frame. In this notation put
\[
       m\xi=\int_D\xi\,d\rho,\qquad m^*r=(*_\Sigma d\rho)r,
                  \qquad r=m\xi\in\g .
\]
The adjoint $m^*$ is a smooth function supported in the disc.
On an overlap all formulas on $D$ are read in the given
matching frame. In the physical frame $m^*$ includes the inverse
conjugation. For a smooth linear right inverse $j$ to $m$ we impose
\begin{align}
 a &=Tv+d_B(\zeta+jr),\qquad m\zeta=0, \label{eq:space}\\
 b_N &=-m^*r, \label{eq:normal}\\
 \mathfrak m(a_X,v,r)&=\partial_t r-mc+m[\Phi,\zeta+jr].
                                                   \label{eq:mean}
\end{align}
The first two lines are domain conditions. The third is a row
of the operator, with target $L^p_\delta(\R,\g)$ and $r$ of
class $W^{1,p}_\delta$ on the line. For $\mathbf v=(A,u,k)$ the augmented operator is
\begin{equation}\label{lin:augmented}
 \mD_{\mathbf v}(a_X,v,r)=
 \begin{pmatrix}
 -d_A^*a_X\\
 (d_Aa_X+(dp)_Aa_X)^+\\
 \nabla_s v+J_{s,t}\nabla_t v+(\nabla_vJ_{s,t})\partial_tu\\
 \mathfrak m(a_X,v,r)
 \end{pmatrix}
 -\begin{pmatrix}0\\dP_\eta\\\nabla Y_\eta\\0\end{pmatrix}_{\mathbf v}
                   (a_X,v,r).
\end{equation}
Use a torsion-free connection for the map row. On the outer arcs
$v$ is tangent to the corresponding Lagrangian. The bulk fields
have one derivative in $L^p_\delta$ and the first three rows take
values in $L^p_\delta$, initially with $p=2$. In calculating the
index we omit the compact last summand in \eqref{lin:augmented}.
In the Hilbert problem this convention also applies
when that summand is defined only in the stronger completion.
At constant mixed solutions the omitted term vanishes by
Lemma~\ref{cmp:work}. The surface equation
recovers $\zeta$ uniquely by Lemma \ref{loc:boundparam}. No equation
restricting $c$ pointwise on the disc is imposed.

\paragraph{The normal condition.}

For a gauge parameter $\varphi$ the variations are
$(d_A\varphi,0,\varphi|_\Sigma)$ in the matching frame,
where the last entry denotes $\xi$. The two gauge conditions
change by
\begin{equation}\label{eq:robin}
 G_A\varphi=\left(d_A^*d_A\varphi,\
                \nabla_N^A\varphi+m^*m\varphi\right).
\end{equation}
The boundary correction is positive and of finite rank on
each surface. It is permitted because the matching frame is
a variable. It is essential here that the full gauge group
also changes that frame.

\begin{lemma}\label{lem:robin}
For sufficiently small positive weights \eqref{eq:robin} is
an isomorphism from $W^{2,p}_\delta$ with an additional
cutoff copy of $\ker d_{\alpha}$ on the gauge end to
$L^p_\delta\oplus W^{1-1/p,p}_\delta(\partial X)$, for $p=2$
and $p>2$ close to two. In $\ker d_{\alpha}$ the subscript denotes the limiting connection at the gauge end.
\end{lemma}
\begin{proof}
On a limiting side section the scalar form is
\[
                  \|d_B\varphi\|^2+\|m\varphi\|^2 .
\]
Here $B$ also denotes the limiting connection on $P$.
This form controls $H^1$ by compactness. A zero would be
parallel and constant in the disc frame with zero mean.
In particular no gauge zero modes occur on either side, even
at a reducible critical point. The assertion is uniform on
a compact family by the same argument.

For details of the linear analysis, lift a boundary source by
a normal-derivative trace extension with zero value trace,
which leaves the finite-rank term unchanged. For the homogeneous
boundary problem the spatial scalar operator is the positive
self-adjoint realization of the above form. Its domain is
$H^2$ with the stated boundary condition by ordinary Neumann
regularity with smooth surface datum $-m^*m\varphi$.
Separation of variables on the product line gives inverses
for the weighted problem when $\delta$ is below the positive
square roots of the spatial eigenvalues. On the closed gauge
section avoid zero by the same shift. The standard local
Neumann estimates apply also on finite collars since the
extra boundary term factors through a compact lower trace.
Together with the inverses on the ends they give a parametrix
by cutoff, with compact errors on bounded sets and small
operator norm errors far out. If the boundary frame varies
on a tail, subtract its limiting normal condition by a
zero-value trace lift. This tends to the identity in operator
norm on later tails.

The kernel vanishes by integration by parts, including the
nonnegative boundary term. For the cokernel use the unweighted
pairing on the homogeneous problem. On the sides the dual
solution decays. On the gauge end it is the sum of a decaying
term and $a+l b$ with $a,b\in\ker d_{\alpha}$. This follows
by applying the limiting scalar equation to a cutoff, using
$2\delta<\nu$, and integrating the zero-mode equation
twice. Testing on the extra cutoff constants gives $b=0$.
Integration by parts then kills the dual solution as well.
These tests are needed when $\alpha=\theta$. For $p>2$
use the estimates on unit bands of Subsection~\ref{sec:global}, with
two derivatives and the Neumann estimate. This proves the
lemma.
\end{proof}

At a solution the last three rows of the full linearization
vanish on infinitesimal gauges by equivariance.
Lemma~\ref{lem:robin} first puts any spatially matched variation
in \eqref{eq:normal}, then identifies the scalar row on the
remaining gauge summand with an isomorphism. Thus the index
is the index on the quotient. It also follows that a functional
annihilating the full operator has zero scalar component and
can be tested on arbitrary spatially matched variations,
without imposing \eqref{eq:normal}. On compact seam pieces one
can replace $m^*r$ in \eqref{eq:normal} by $\chi(t)m^*r$,
where $0\le\chi\le1$ and $\chi=1$ on the ends. This follows either from the proof or from
the compact localized lift of $r$. In particular the zero
normal convention in a compact excision patch is compatible
with this global gauge.

\subsection{Elliptic estimates at the matching line}\label{sec:space}

It is useful to specify the local analysis since total reality
at nonzero moment does not imply formal symmetry. On a short
interval trivialize all bulk gauge components in the matching
frame and use complex frames on the map side. Fold the map
across the seam. After separating $r$, the boundary space of
the pair of surface and map fields is the real form
\[
 R_\phi(\zeta,v)=(d_B\zeta+Tv,v),\qquad m\zeta=0,\qquad
                    \cJ=(*_\Sigma,-J).
\]
In a unitary trivialization of $J$ the sum
$\cP_\phi(e,f)=R_\phi e+\cJ R_\phi f$ is an isomorphism by
Proposition \hyperlink{equation.5.7}{5.7}. For clarity, the proof there uses only
\eqref{cmp:identities} and the Fourier expansion on $D$. In
particular it is independent of the estimates in this section.
The function entries of $\cP_\phi^{-1}$ gain one surface derivative by ellipticity of
$d\oplus *d$ and the finite-dimensional mean equations.

\begin{lemma}\label{lem:local}
The smooth operator admits a two-sided local parametrix up to
compact errors on nested compact patches, with the estimate
of one bulk derivative and one derivative of $r$ in terms of
the source and a lower norm on a larger patch. The estimate
holds for $p=2$ and $p>2$ close to two. Higher estimates hold
for smooth data. In the spatial problem at a time-independent limit
the corresponding domain, without time derivatives and with
$r\in\g$, has compact inclusion in the spatial $L^2$ space.
\end{lemma}
\begin{proof}
For a reference real form take the trivial surface connection,
the exact forms together with a fixed Lagrangian half of the
harmonic forms, and an independent real form in the map fiber.
The two finite halves have dimensions $3g$ each. Parametrize
their sum by a single variable of dimension $6g$, so the
reference sum $\cP_0$ has the same source as $\cP_\phi$.
The operator $C=\cP_\phi\cP_0^{-1}$ is complex linear on the folded
block, and $C-1$ gains one surface derivative. Indeed the
differentiated function entries cancel in $\cP_\phi-\cP_0$.
This works on orders $-1,0,1$ and the intervening trace scales
by the surface elliptic parametrix. Surface components of the
finite columns and rows are smooth.

One can extend this change invertibly into a collar and make
it the identity near the inner edge. To see this first use
one frozen parameter. The compact order $-1$ difference can
be approximated in operator norm by smooth finite-rank complex
operators, using spectral cutoffs commuting with the surface
star. The approximation can be made on the finite list of
Sobolev orders in use. Join to a close invertible approximation
by the segment, then use connectedness of the finite-dimensional
complex general linear group on a common finite-dimensional
block. For nearby parameters use the small relative change
first. Smooth cutoff functions in the collar implement these
paths. The same construction works for the purely spatial
problem. For a smooth family of $J$ use complex frames before
making the comparison.

Apply $C$ to the fields and the corresponding two rows. It
commutes with the base principal symbol, including the normal
derivative. Surface derivatives before or after $C-1$ are
bounded of order zero. The differentiated coefficients are
also of order zero. In these assertions the negative surface
order is used for a derivative before $C-1$. All resulting
operators are compact from order one to order zero locally.
The remaining trace terms $d_Bjr$ and $-m^*r$ lift compactly
to the bulk by $W^{1,p}(I)\Subset W^{1-1/p,p}(I)$ on a
bounded interval $I$. Terms in \eqref{eq:mean} other than
$r'$ are compact by the trace theorem and the bounded inverse
on $\ker m$. Thus the mean row locally reduces to an ordinary
one-dimensional derivative. For the spatial problem the
corresponding modifications are finite rank. These compactness
claims are local in time.

Here is an explicit reference parametrix. Write a spatial form
as $a+b_N ds$. In the order $(a,b_N,c)$ the constant collar
part of the gauge operator in time form is $\partial_t$ plus
\[
 \left(
 -*_\Sigma\partial_s a+*_\Sigma d_\Sigma b_N-d_\Sigma c,\
 -*_\Sigma d_\Sigma a-\partial_s c,\
 -d_\Sigma^*a+\partial_s b_N
 \right).
\]
Reflect $b_N$ oddly, $c$ evenly, and $a$ by the involution
which is positive on the chosen exact and harmonic half and
negative on its star. The involution commutes with the
surface terms and anticommutes with the coefficient of
$\partial_s$. Its trace-fixed subspace is precisely the
reference domain. It acts boundedly on the Sobolev spaces
by surface Hodge decomposition. On the map use ordinary
reflection in the real form after folding. Extend the target
with the same parities in time form. The reflected operators
are interior elliptic systems. One can use a doubled normal
circle and an auxiliary time circle with antiperiodic time
condition to obtain an inverse on the reference patches.
Equivalently use an interior parametrix commuting with the
reflection, by averaging. Time and normal cutoffs commute
with all surface projections. Restriction and cutoff give
both parametrix identities, since reflected domain fields
have no jump. In the spatial case omit time and invert off
the finite kernel on the double. The mean derivative is
treated on the auxiliary time circle, or by integration with
one finite-dimensional remainder.

Cutoffs at the matching line are independent of the surface
point, and agree on the two sides. Away from the line use
interior and ordinary Lagrangian boundary parametrices.
Order-zero cylinder Hessians on full bounded slabs are compact
from the bulk domain to the target. Local estimates at higher
orders follow by tangential time differences, surface elliptic
estimates and the normal equation. For the reference reflection
one first commutes time differences and powers of the surface
Hodge Laplacian with the parities, then recovers normal
derivatives. This avoids assuming the reflected higher jets
match. The conjugating operators have smooth coefficients
and order-zero errors at each of these orders. An equivalent
way of treating the mean at higher order is to use the
equation for $r'$ after each trace estimate. The compact
spatial inclusion follows by Rellich. This proves the lemma.
\end{proof}

\subsection{The operator on a mixed end}\label{sec:handle}

\paragraph{The handlebody calculation.}

Write $B$ also for the perturbed-flat connection on $P$,
$\phi\in\Lambda_P$ for its framed boundary value,
$V=T_\phi\mN$, $L=T_\phi\Lambda_P$ and $D=d\mu_\phi$. Use $\ell_B$
for the spatial Hessian $*_P d_B+\Hess_B h_P$ with the time
convention of Subsection~\ref{sec:slice}. It satisfies
$\ell_B d_B=0$. Near the boundary $B$ is pulled back from the
flat surface connection. Writing $\Omega_\Sigma$ for the surface wedge pairing, we have
\begin{equation}\label{eq:cap}
 d_B(Tv)=Dv\,d\rho,\qquad
 \Omega_\Sigma(Tv,Tw)=\omega(v,w),\qquad
 \Omega_\Sigma(Tv,d_B\xi)=\langle Dv,m\xi\rangle .
\end{equation}

We verify that the solutions of $\ell_B b=0$ modulo based
infinitesimal gauge are identified by restriction with $L$.
Here the surface representative is allowed to vary by based gauge.
We use the cylinder perturbations of Proposition \ref{handle:regular}. With the matching frame
fixed the infinitesimal gauges on the boundary vanish. On the
inner unperturbed handlebody based flat deformations have
dimension $3g$, since the handlebody retracts to a bouquet
with the base vertex fixed. Restriction is injective on these
deformations since based surface loops generate the handlebody
group. In temporal gauge on a perturbing cylinder the spatial
equation is flatness on the slices and the evolution of the
annular connection in Subsection \ref{original:sec:2.2}. Its linearization
is the differential of the time-dependent twist flow there.
One can also differentiate the explicit extension
$\alpha-t\chi U_\alpha\beta$. The new angular component
is unchanged, so the linearized angular component is constant
in the cylinder direction and uniquely determines the forcing
of the radial component. Thus passage through successive
cylinders acts by the differential of the corresponding
Hamiltonian diffeomorphisms on based boundary data.
The additional perturbations of Proposition \ref{gauge:regular}
have zero first and second derivatives along these families of limiting triples.

Consequently each $v_0\in L$ has a representative $b$ with
$\ell_B b=0$ and $b_{\Tan}=Tv_0$. A change of boundary
representative is realized by extending its infinitesimal
gauge over a collar. A based deformation restricting to zero
is based gauge, and if its tangential representative is zero
the gauge is parallel on the boundary and zero at the base
point, hence zero there. This proves the required relative
assertion, including at a reducible.

\paragraph{The limiting operator.}

Use the real Hilbert space
\[
 \cH=L^2(P;\Lambda^1\otimes\g)\oplus L^2([0,2];V)
                     \oplus\g\oplus L^2(P;\g).
\]
On the path factor the metric is $\omega(\cdot,J_s\cdot)$.
The common domain $\cV$ consists of $z=(b,v,r,c)$ with
one spatial derivative on the bulk fields, $r\in\g$,
$v(2)\in L$, and
\[
     b_{\Tan}=Tv(0)+d_B\xi,\qquad m\xi=r,\qquad
                           b_N=-m^*r .
\]
There is no boundary restriction on $c$. For $0\le\tau\le1$
define
\begin{equation}\label{eq:B}
 B_\tau z=
  \big(\ell_B b-d_Bc,\ -J_s\partial_s v,\
                  \tau Dv(0)-mc,\ -d_B^*b\big).
\end{equation}
The equation on a mixed end is $\partial_t+B_0$. In particular the
term $Dv(0)$ in $B_1$ is absent from the actual frame
equation. This distinction persists at zero moment since
$D$ need not vanish there.

\begin{lemma}\label{lem:sym}
$B_1$ is self-adjoint with compact resolvent and domain $\cV$.
Every $B_\tau$ is closed, has compact resolvent and satisfies
a uniform estimate for large imaginary parameter,
\begin{equation}\label{eq:high}
   \|z\|_{\cV}+|\lambda|\|z\|_{\cH}
       \le C\|(\ii\lambda+B_\tau)z\|_{\cH},
                     \qquad \lambda\in\R,\quad|\lambda|\gg1 .
\end{equation}
\end{lemma}
\begin{proof}
For $(b,v,r)$ and $(b',v',r')$ the skew pairing of the
first two diagonal entries in \eqref{eq:B} is
\[
 -\Omega_\Sigma(b_{\Tan},b'_{\Tan})+\omega(v(0),v'(0))
     =-\langle Dv(0),r'\rangle+\langle Dv'(0),r\rangle .
\]
Here the integral at $s=2$ vanishes, and flatness removes the
exact-exact term on $\Sigma$. The third diagonal output at
$\tau=1$ cancels the displayed expression. Also
\[
   (d_Bc,b)+(mc,r)=(c,d_B^*b)
\]
by the normal condition. The cylinder Hessian is symmetric.
This proves symmetry of $B_1$.

To check maximality use the spatial comparison in
Lemma~\ref{lem:local}. In the reference problem use the
trivial connection globally, zero normal component, the
exact and harmonic real form on $\Sigma$, separated Lagrangian
conditions for the path, and the zero operator on the independent
finite summand $\g$. The reference operator is self-adjoint.
For the gauge block a weak adjoint field extends by the same
reflection in the collar. Indeed test on the sum of a test
field and its reflection, which has allowed trace. Interior
regularity of the extension gives $H^1$ and the trace condition.
The path block follows by ordinary integration by parts.
The reference resolvent is compact. The comparison changes
the spatial operator by compact terms as a bounded map from
its graph domain, including all terms to or from the finite
summand. Here the trace lifts on the spatial domain form a triangular
change of variables, with the identity on $r$. After composing
on the target with the inverse of the order-zero change, all
terms introduced in $\pm\ii$ are also compact on the domain.
The domain is dense since prescribed smooth traces
can be realized by fields arbitrarily small in bulk $L^2$.
It follows that $B_1\pm\ii$ have Fredholm index zero.
Symmetry gives zero kernels, so both are onto. The spatial
estimate identifies the graph norm with $\|\cdot\|_{\cV}$.

The remaining difference is a finite-dimensional evaluation
with
\[
           |Dv(0)|\le\epsilon\|z\|_{\cV}
                                    +C_\epsilon\|z\|_{\cH}.
\]
Use the spectral theorem for $B_1$ and absorb this estimate
at large $|\lambda|$. The same argument gives invertibility
there by the Neumann series. Closedness follows by the graph
estimate, and the inverse maps into $\cV\Subset\cH$.
\end{proof}

\paragraph{The spectrum on the imaginary axis.}

Define the real quadratic form on spatially matched fields by
\[
 Q(b,v,r)=\frac12\left((\ell_B b,b)+
       \int_0^2\omega(-J_s\partial_s v,J_s v)\,ds
                         +\langle Dv(0),r\rangle\right).
\]
The first three entries of $B_1$ at $c=0$ give its derivative
by the boundary calculation above. For an arbitrary $c$ it
pairs trivially with the infinitesimal gauge $(d_Bc,0,mc)$.
In fact $(\ell_B b,d_Bc)=-\langle Dv(0),mc\rangle$ by
integration by parts and $\ell_B d_Bc=0$. This identity
uses no normal condition on the test gauge. Consequently
along a solution of $(\partial_t+B_\tau)z=0$,
\begin{equation}\label{eq:decrease}
 \frac{dQ}{dt}=
        -\|\ell_B b\|^2-\|\partial_s v\|^2
                                   -\tau|Dv(0)|^2 .
\end{equation}
For the actual end operator $B_0$ the last term vanishes.
The other two terms still control the imaginary modes because
the endpoint condition forces a constant path to lie in $L$,
where $D=d\mu_\phi$ vanishes.

\begin{proposition}\label{prop:gap}
For every $\tau$ the only possible imaginary eigenvalue of
$B_\tau$ is zero. Its kernel is $T_\phi\Lambda_P$ in the
Coulomb representatives of the limiting triples, and zero is semisimple.
There is a uniform strip about the imaginary axis free of
other spectrum on the compact families under consideration.
\end{proposition}
\begin{proof}
Take real and imaginary parts of an imaginary mode. They
are periodic, or constant at frequency zero. Integrate
\eqref{eq:decrease} over a period. It follows that
$\ell_B b=0$, $v(s)=v(2)\in L$, hence $Dv=0$ since
$\mu|_{\Lambda_P}=0$. The remaining equations give
\[
      \dot b=d_Bc,\qquad \dot r=mc,\qquad \dot v=0,\qquad
                                  \dot c=d_B^*b.
\]
Differentiate the last equation and the normal condition to
get $\ddot c=d_B^*d_Bc$ with
$\nabla_N^B c+m^*mc=0$. Integration over a period gives
$\dot c=d_Bc=mc=0$. Thus $c=0$ and all fields are constant
in time.

The quotient of the time-independent solutions maps isomorphically to $L$ by the
handlebody calculation. In more detail, make $\xi=0$ by a
boundary gauge extension, then choose the unique representative
with $d_B^* b=0$ and $b_N+m^*r=0$ by the positive spatial
Robin solve. This identifies the kernel on the enlarged
space, without dividing by any additional constant frame
directions.

Suppose a Jordan chain gives a solution $z(t)=z_1+t z_0$
with $z_0$ time independent. The Hessian of $Q$ annihilates the
spatial part of $z_0$, so $Q$ is constant on this line.
Apply \eqref{eq:decrease} again. The same equations hold,
now with $c$ constant in time as $c_0=0$. The positive Robin
problem gives $c=0$, so $z_0=0$. This rules out all longer
chains as well.

For uniformity use the local domain identifications of
Lemma~\ref{lem:local}. The high-frequency estimate holds on
compact families and for bounded small real shifts. On bounded
spectral sets the resolvents are norm continuous wherever
defined. A small contour about zero has spectral rank $3g$
at a given parameter and therefore nearby. Semisimplicity
and the constant kernel dimension exhaust this rank. A
finite cover gives the uniform gap.
\end{proof}

The averaged frame has two distinct roles in this proof.
Its derivative supplies the third evolution equation. Its
value enters the Robin gauge and makes the scalar spatial
problem positive even when the surface has parallel sections.
Dropping the mean row and using a Neumann scalar problem
would lose the latter property.

\subsection{Fredholm theory on the special quintuple}\label{sec:global}

\paragraph{Inverses on the full cylinders.}

Write $B$ for any of the limiting operators. Besides $B_0$
there are the usual extended gauge Hessian (\hyperlink{equation.2.56}{2.56})
and the strip operator $J_\vartheta\partial_\vartheta$ with
Lagrangian boundary. The latter is self-adjoint in the
compatible metric and its kernel is $T O_{\beta}$.
The former is self-adjoint with kernel $0\oplus\ker d_{\alpha}$.
The signs of the weights are determined by the outward
coordinate. In increasing time they give $\partial_t+B-\delta$
on a positive end and $\partial_t+B+\delta$ on a negative end.
For either sign the Fourier inverses
\[
              (\ii\lambda+B\mp\delta)^{-1}
\]
are uniformly bounded from $\cH$ to $\cV$ and, after multiplication
by $\lambda$, from $\cH$ to itself. At large frequency this
follows from \eqref{eq:high}, and elsewhere from the gap.
Plancherel gives an isomorphism on the whole line from
$H^1_t\cH\cap L^2_t\cV$ to $L^2_t\cH$. This proof does not
require an orthogonal eigenbasis for $B_0$.

We record also a consequence for the unweighted formal adjoint.
On an exact end an adjoint solution allowed the opposite small
weight is a constant in $\ker B^*$ plus a term decaying with a
small positive weight. For example apply a time cutoff and
use the two shifted inverses of $-\partial_t+B^*$ on its
compact source. Their difference is the residue at zero,
a constant since zero is semisimple. This follows by contour
translation for smooth compact sources and then by density
using the inverse estimates. Equivalently split off the Riesz
projection and translate the contour on its complement.
The adjoint high-frequency estimate follows by duality for
the $\cH$ norm and then by the graph equation for $B^*$.
For exponentially converging coefficients one first straightens
the domain and treats the decaying error as a source with the
opposite weight when the corresponding local regularity holds.
Only the exact case is used below for the cokernel at a constant mixed solution.

\paragraph{The four-ended problem.}

First prescribe zero limiting variations on every end. After
conjugating by the weight, use the full-cylinder inverses on
the tails and the compact-patch parametrices of
Lemma~\ref{lem:local} on the remainder. The domain changes
on each end can be made uniformly close to the identity
relative to the limiting field. For the spatial graph use
$\cP_t\cP_\infty^{-1}$, and for changes in the $r$ column
lift the difference of the smooth trace coefficients times
$r$ in a fixed collar. The corresponding changes and their
derivatives tend to zero on translated bands. Use the same
cutoffs in the gauge and map factors at the seam, including
on the mean. At the perturbation supports take end cutoffs
depending only on cylinder time. The errors on bounded
transition bands are compact by Rellich. On tails they have
arbitrarily small operator norms before composition with
the fixed end inverses. Absorption in the two parametrix
identities gives Fredholmness.

Now adjoin cutoff representatives of the kernels on the two
mixed ends and on the strip end. If the domain varies, transport
these representatives by the inverse of the straightening.
Their images decay at rate $\nu$ or are compactly supported.
They are the tangent columns for the moving limits. On the
gauge end no temporal stabilizer mode is added to the fields.
The stabilizer cutoff constants enter the \emph{gauge group}
in Lemma~\ref{lem:robin}. Thus, writing $I_{\rm dec}$ for the
index with decaying fields on all four ends, we have
\begin{equation}\label{eq:release}
          I=I_{\rm dec}+3g+3g+d_{\beta}.
\end{equation}
In particular the frame mean has not supplied three extra
columns on each mixed end. It has already been included in
the spatial kernel calculation.

For smooth families one works in local charts for the moving
limiting representatives, using the Robin horizontal tangent
representatives for the cutoff columns. A different choice of representatives is related by a change of
end gauge. In particular one need only arrange horizontality
at the center of each chart. The
kernels form bundles by the spectral projections, and the
changes above give continuous Fredholm families in fixed
model spaces. This proves index invariance, including for
homotopies through data which do not solve the equations.
For the latter statement we mean the index of the augmented
operator, with the indicated symbol and boundary data.

\paragraph{Changing the exponent at a fixed weight.}

On an infinite cylinder density alone does not compare two
exponents. Here is a useful same-weight argument. Conjugate
by the weight on the decaying variables only. Stabilize the
Hilbert operator to an isomorphism by adjoining finitely many
smooth compactly supported target columns and bounded rows
given by compactly supported tests and the finite parameters.
Such columns span the cokernel by density, and tests detecting
the kernel exist by finite dimensionality. Write $F$ for this
isomorphism.

Decompose the ends into unit bands, keeping a compact central
piece. If $f_j$ is supported in one band, the $H^1$ norm of
the field part of $F^{-1} f_j$ in a band $i$ is at most
\begin{equation}\label{eq:off}
                  C e^{-a\,d(i,j)}\|f_j\|_2
\end{equation}
for a small $a>0$. Here $d$ is the distance in the union of
rays joined at the central piece. The finite parameters are
assigned to the center. Indeed conjugate by $e^{a h}$, where
$h$ is a smoothed truncated distance to $j$, constant on the
compact core and on each cross-section, using the central
value on finite summands. Choose the transition in the product
ends. The derivative commutators have norm $O(a)$. Seam
conditions commute with the common scalar multiplier.
Cylinder Hessians commute with the multiplier on the ends,
and any exponentially decaying endpoint columns change by
$O(a)$ since $|h(l)-h(0)|\le C+l$. The conjugated inverse is
therefore uniformly bounded. Removing the truncation gives
\eqref{eq:off}.

For smooth compact sources on slightly enlarged bands the local
estimate gives
\[
 \|z\|_{W^{1,p}(i)}
 \le C_p\big(\|Fz\|_{L^p(i^+)}
        +\|z\|_{H^1(i^+)}+e^{-a l_i}|z_{\rm fin}|\big),
\]
where $i^+$ uses a fixed enlargement and $l_i$ is distance
from the center. For clarity, $H^1$ controls the $L^p$
remainder in dimension four for $p\le4$. The scalar mean row
first gives $r'$ in $L^p$ by the trace embedding of $H^1$
into $L^p$ on the three-dimensional boundary for $p\le3$,
and by the surface inverse or its mean pairings. Lift $r$,
then use the reflected interior estimate, with the order-zero
errors bounded on $L^p$. These estimates apply to weak
$H^1$ solutions by the same reflection with the errors put
on the right. Thus it suffices to take $2<p<3$ here. The
scalar version for \eqref{eq:robin} uses $H^2$ on the
enlarged band and the ordinary Neumann estimate after lifting
the boundary data. In the homogeneous scalar problem the
boundary correction uses only the averaged trace of the field,
which has higher regularity than the required Neumann datum.
One may work throughout with the homogeneous boundary problem
after the initial lift.

Apply \eqref{eq:off} to each band of the source and sum using
the $\ell^1$ exponential kernel and $\|f_j\|_2\le C\|f_j\|_p$.
The inverse extends boundedly to the $p$ spaces. Both identities
extend by density, using cutoffs in the product ends on the
decaying variables. This proves equality of indices. The same
argument with the local higher estimates compares smooth
higher-order completions. The comparison for additional
compact perturbations as an index statement follows by
scaling their linearizations to zero.

\paragraph{The trace of the matching frame.}

Put $\sigma=1-1/p$, $p>2$. With the spatial trace as in
\eqref{eq:space} use the frame space
\[
 W^{\sigma,p}_t W^{1,p}_\Sigma
          \cap L^p_t W^{1+\sigma,p}_\Sigma .
\]
These are local spaces with the indicated weights after
subtracting the limiting representatives on the ends. For
smooth coefficients the mean-zero part is reconstructed
boundedly in these spaces by the surface inverse, by taking
time differences in \eqref{eq:space} and using the surface
estimate at order $\sigma$. The independent $r$ can initially
be taken in $W^{\sigma,p}_\delta$ with mean row in
$W^{\sigma-1,p}_\delta$. Here fractional spaces are the
Sobolev--Slobodeckij spaces, with the corresponding negative
order spaces defined by duality.

The index is unchanged. To see this on the line, given a weak
mean source $h$, take
\[
                        r_0=(\partial_t+1)^{-1}h .
\]
This inverse is bounded into $W^{\sigma,p}_\delta$ for $\delta<1$.
The unweighted assertion follows from the one-dimensional
first order inverse, or interpolation between orders $-1$
and zero. For the weight conjugate first, using a smooth
weight with small logarithmic derivative, and absorb the
order-zero error. Lift $d_Bjr_0$ and $-m^*r_0$ by ordinary
trace extensions. Subtract the image of this field. The
remaining mean source belongs to $L^p_\delta$, with controlled
norm, as do the other sources. Conversely every weak-domain
preimage of a strong source satisfies $r'\in L^p_\delta$ on
the remainder fields by \eqref{eq:mean}, so is a strong-domain
preimage. This proves equality of kernels and identifies the
two quotient spaces topologically by the bounded subtraction
just described. The same argument works in the presence of
the smooth cutoff columns.

Write $K=\mK$ for the extended frame. For the nonlinear trace
one uses the spatial pullback
$K^* B(u)$ and the distributional equation for
$m((\partial_t K)K^{-1}-K A_t K^{-1})$. In the displayed
frame space these are smooth trace expressions locally.
Indeed $W^{1,p}(\Sigma)$ is an algebra and the one-dimensional
space $W^{\sigma,p}$ embeds in $C^0$ since $\sigma>1/p$.
Multiplication by a $W^{\sigma,p}$ function is bounded on
$W^{-1/p,p}$ by duality. To see this, put $p'=p/(p-1)$. The
one-dimensional fractional product rule gives
$W^{\sigma,p}\cdot W^{1/p,p'}\subset W^{1/p,p'}$.
In the difference term falling on the first factor use
$W^{1/p,p'}\subset L^{p/(p-2)}$ and the unused order
$\sigma-1/p>0$ in the difference integral. On the second
factor use the uniform norm of the first. This proof works with
the corresponding bounded surface pairings as well. On unit bands those estimates have
uniform constants, and products of decaying factors can
be estimated with one factor weighted. The gauge differential
of the slice consisting of the scalar and normal rows is
\eqref{eq:robin} in local charts centered at a solution.
Let $K_*$ denote the frame of the reference
configuration. Use $m\log(KK_*^{-1})$ for the nonlinear
normal correction and subtract the moving limiting representatives before taking decaying norms. For the spatial trace use $u,K$ and the part of the connection
with zero surface trace as coordinates. Lift the prescribed
surface trace by the right inverse of restriction. In the displayed
intersection of trace spaces the two difference estimates, in time
and on the surface, give the required $W^{\sigma,p}$ regularity
of $K^*B(u)$. In a chart of $K$ the derivative in the frame
variable loses just the one surface derivative in this formula.
For the gauge action $W^{2,p}$ in dimension four is an algebra,
and its trace has the required frame regularity.
Applying \eqref{eq:robin} now gives a local
slice by the implicit function theorem.

For completeness, the four-dimensional quadratic term is $C^1$
in these charts by $W^{1,p}\subset L^{2p}$. The same is true for
the cylinder functions. On a holonomy tube, integration along
the circle maps the absolute value of a variation to $W^{1,p}$
in the three transverse variables, by integration of its weak
derivative. Since all transports are unitary, the first variation is bounded
by one such integral and the second variation by a product of two. The embedding
$W^{1,p}\subset L^{2p}$ in these three variables gives continuity
of the first derivative into $L^p$ on a bounded slab. The
estimates sum over slabs with one factor weighted. For the map row
one uses the embedding into $C^0$ in dimension two.

The implicit function theorem now gives a local manifold of
dimension $I$ in the slice at a regular zero.
With a free end the simultaneous action is free, and taking its
quotient subtracts three. This proves the first assertions of
Theorem~\ref{cmp:fred}.

\subsection{Constant mixed solutions}\label{sec:diagonal}

Fix a common critical generator and denote its based surface
point by $\phi$. The constant mixed solution has $u=\phi$ and the two
perturbed-flat extensions on the two handle pieces. The
surface connection on the intervening product has a fixed
representative $B(\phi)$ and the frame may be taken to be one.
Denote the whole connection by $A$. The target tangent space
is the fixed vector space $V=T_\phi\mN$ even though $J$ may
depend on the domain point.

\paragraph{The linear curvature complex.}

On a product piece let $\mathcal K=*_P\Hess_B h_P$ on
spatial one-forms. In the following formulas use the product
time of that piece. For a spatial form $b$ put
$D_P b=d_B b+\mathcal K b$. For $a=b+c\,dt$ and
$\Omega=dt\wedge\gamma+f$ define
\begin{align}
 \Dlin_1 a&=dt\wedge(\partial_t b-d_Bc)+D_P b, \label{eq:D1}\\
 \Dlin_2\Omega&=dt\wedge(\partial_t f-D_P\gamma)+d_B f .
                                                        \label{eq:D2}
\end{align}
On the intervening surface product these are ordinary
covariant derivatives. On the incoming end both product
perturbations are included. Changes of product coordinates
below take place away from their supports. Gauge equivariance
and the perturbed Bianchi identity at a critical point give
$D_P d_B=0$ and $d_B D_P=0$. For the latter differentiate
$d_B(F_B+*_P\nabla h_P)=0$ at a zero. Consequently
\[
              \Dlin_1d_A=0,\qquad \Dlin_2\Dlin_1=0.
\]
Symmetry of the Hessian gives the integrated Green identity
\begin{equation}\label{eq:green}
 \int_X\langle\Dlin_1 a\wedge\Omega\rangle
  =\int_X\langle a\wedge\Dlin_2\Omega\rangle
                         +\int_{\partial X}\langle a\wedge\Omega\rangle ,
\end{equation}
including end faces on truncations by full slices. Indeed the
two perturbation terms pair $\mathcal K b$ with $\gamma$
and $b$ with $\mathcal K\gamma$ on the complete support
slice. The Hessian need not commute with spatial cutoffs.

\paragraph{The kernel.}

In this section $a$ denotes a four-dimensional form. For a
variation satisfying the matching conditions at the diagonal,
write $a_{\Tan}=Tv+d_B\xi$ for the surface trace and
$c=a_t$. Assume $r'=mc$ and $r=m\xi$. The following quadratic
identity holds for fields with the admitted endpoint terms.
\begin{equation}\label{eq:top}
 \int_X\langle\Dlin_1 a\wedge\Dlin_1 a\rangle
                      -\int_S\omega(dv\wedge dv)=0 .
\end{equation}
Here $\omega(dv\wedge dv)(\partial_s,\partial_t)
=2\omega(v_s,v_t)$. To check the boundary terms directly,
use \eqref{eq:green}. The seam trace of $\Dlin_1a$ has
surface part $Dv\,d\rho$ and mixed part
$dt\wedge(T\dot v+d_B(\dot\xi-c))$. By \eqref{eq:cap} the
gauge boundary integrand is
\[
 -\omega(v,\dot v)+2\langle Dv,mc-\dot r\rangle
                                +\partial_t\langle Dv,r\rangle .
\]
The last term has zero integral since $Dv$ vanishes at both
time-independent limits. The first term is the map boundary integral
with the orientation of $S$. All other map edges are
Lagrangian, and the end terms vanish since the limiting fields
are tangents to the limiting family. This proves \eqref{eq:top}. The formula
also holds with no Coulomb or normal condition, a fact used below.

For a kernel vector $\Dlin_1 a$ is anti-self-dual and $v$ is
holomorphic for the domain-dependent linear complex structure.
The signs in \eqref{eq:top} force $\Dlin_1a=0$ and $dv=0$.
The constant $v$ lies in $T_\phi\Lambda\cap T_\phi\Lambda'=T_\phi O_\phi$.
Subtract the infinitesimal simultaneous rotation giving this
value. To verify that what remains is gauge, first integrate
the closed base components on the contractible gauge half of
the cross. The remaining surface variation is constant in the
base. It is exact by the spatial trace with $v=0$. After
removing it, $\xi$ is surface parallel, and its mean is
constant in $t$. The residual value can be removed by the
same parallel gauge, since a parallel section is determined
by its mean. On each handle piece integrate the temporal
component with the already prescribed collar gauge. The
remaining spatial variation is time independent and
perturbed-flat to first order, with zero based restriction.
By Subsection~\ref{sec:handle} it is a gauge vanishing on the
collar after the common collar identification. This proves
global infinitesimal gauge exactness.

For the behavior of the resulting gauge on the ends, the
side limits with $v=0$ in the limiting slice are zero.
Integrating the decaying temporal component gives limiting
gauges, parallel on each spatial limit and with zero mean
on the sides. Hence the side limits vanish and the negative
limit is allowed. The weighted derivative bounds give the
same weighted gauge after subtracting that limit, by integration
from infinity. The scalar and normal conditions now kill
the pure gauge by Lemma~\ref{lem:robin}. Conversely every
simultaneous rotation is realized and can be put in this
slice. We have proved the kernel assertion independently of
the index.

\paragraph{The adjoint equation.}

A functional annihilating the image is represented, after
removing the scalar row by Lemma~\ref{lem:robin}, in the form
\begin{equation}\label{eq:adj}
 \int_X\langle\Dlin_1 a\wedge\Omega\rangle
 -\int_S\omega(dv\wedge\eta)
          +\int_\R\langle\dot r-mc,\lambda\rangle\,dt=0
\end{equation}
for all spatially matched tests. Here $\Omega$ is self-dual,
$\eta=\eta_s ds+\eta_t dt$ satisfies $\eta_s=J\eta_t$,
and $\lambda$ is a Lie algebra valued function on the line.
The normalization absorbs constant factors into the three
representatives. Indeed
$\omega(dv\wedge\eta)=\omega(v_s+Jv_t,\eta_t)\,ds\wedge dt$.
One may use arbitrary compactly supported spatially matched
tests in \eqref{eq:adj}, since their normal values can be
adjusted by a gauge variation preserving all three rows.

\begin{lemma}\label{lem:adj}
These representatives are smooth and decay exponentially
with all derivatives on the four ends. They satisfy
$\Dlin_2\Omega=0$, $d\eta=0$, and $\eta$ on tangents to the
two outer edges takes values in the respective tangent
Lagrangians. On the seam, writing
$\Omega|_{\partial X}=dt\wedge\gamma+f$, one has
\begin{equation}\label{eq:adjtrace}
      f=\lambda\,d\rho,\qquad
      \gamma=T\eta_t+d_B\zeta,\qquad m\zeta=0,\qquad
                  \dot\lambda=D\eta_t .
\end{equation}
\end{lemma}
\begin{proof}
We detail the analytic point about the dual weight. Use
the unweighted pairing and time-form rows in the end
calculation. The dual solution starts in $L^2_{-\delta}$.
At a mixed end the adjoint domain has the same bulk order
as the original spatial domain. In fact the difference from
$B_1$ is the row $-Dv(0)$. Pair it with the dual $r$ entry.
The resulting endpoint functional on $v(0)$ is represented
in the Green form of $B_1$ by a path supported near zero,
with prescribed value there by nondegeneracy of $\omega$.
Subtract this smooth finite-dimensional lift, with the sign
chosen to cancel the functional. The remaining vector belongs
to the domain of $B_1^*=B_1$. This proves the dual graph
estimate, including the finite-dimensional trace change.
The adjoint cutoff argument in Subsection~\ref{sec:global}
therefore leaves only a possible constant in $\ker B_0^*$.
Testing on cutoff tangents to the limiting family pairs this constant
with every element of $\ker B_0$ by integration by parts.
The pairing is nonsingular since zero is semisimple, or
equivalently since $\cH=\ker B_0\oplus\im B_0$. All these
constants vanish. The strip is identical with the orthogonal
zero projection. At the gauge end any constant would be a
scalar stabilizer, and the scalar component is already zero.
Thus the functional decays on every end.

For local regularity at the seam use the time-independent
cylinder model on a collar, extended by zero after cutoff
inside that collar. Take identical time cutoffs for the two
sides and the mean, and normal cutoffs equal to one near the
seam. There the diagonal coefficients agree exactly with
the model. The cutoff commutators have order zero. The weak
adjoint of the model has the local $H^1$ estimate by Fourier
transform, the dual graph estimate above, and the addition
of a bounded-frequency $L^2$ remainder. One precise way to
apply it is to conjugate the cutoff field by a small weight
on its bounded time interval and use the full-line adjoint
inverse. Nested cutoffs and time differences give all time
derivatives in the same norm. Spatial regularity follows by
subtracting the smooth path lift just described and using
the spatial estimates of Lemma~\ref{lem:local} successively.
For this last step the adjoint equation gives the spatial
operator on the lifted field in terms of its time derivative
and the smooth finite-dimensional column. Interior regularity
and ordinary Lagrangian reflection apply off the seam. On
the perturbed pieces use full time slabs and the spatial
Sobolev bounds of the cylinder Hessians. These arguments on
unit bands also give the assertions for derivatives on the
ends.

Now interior and outer-edge tests prove the first equations.
The free temporal trace in \eqref{eq:adj} gives $f=\lambda
d\rho$. For $r=0$ the remaining seam tests yield
\[
           \Omega_\Sigma(Tv+d_B\xi,\gamma)
                          =\omega(v,\eta_t),\quad m\xi=0,
\]
where $\Omega_\Sigma$ denotes the surface wedge pairing.
By \eqref{eq:cap} the real form of Subsection~\ref{sec:space}
is isotropic at $\mu=0$ for $\Omega_\Sigma\oplus(-\omega)$.
Its complementary image under $\cJ$ shows that it is Lagrangian. Thus $(\gamma,\eta_t)$
belongs to this real form. This gives the middle two assertions
of \eqref{eq:adjtrace}. Finally $\partial_t f=d_B\gamma$
on the collar gives the last one, which also follows by testing
the independent $r$ variation.
\end{proof}

\paragraph{A primitive with the prescribed mean.}

The following proposition plays the role of \cite[Lemma~4.57]{DFL2}.
The point requiring a change is that $\gamma$ in
\eqref{eq:adjtrace} need not be a closed surface form.

\begin{proposition}\label{prop:primitive}
For the data of Lemma~\ref{lem:adj} there are $a,v$ with
time-independent limiting variations on the mixed ends, decaying
on the ordinary ends, such that
\[
 \Dlin_1 a=\Omega,\quad dv=\eta,\qquad
 a_{\Tan}=Tv,\quad mc=0\quad\text{on the seam}.
\]
The map primitive takes values in the indicated tangent
Lagrangians on the outer arcs. In this assertion there is
no scalar or normal gauge condition.
\end{proposition}
\begin{proof}
The map domain is simply connected. Integrate $\eta$ and
normalize its primitive $v$ to zero at the outgoing strip
end. The limit exists and is independent of the transverse
coordinate by exponential decay. Each outer boundary arc is
connected to this end, so the tangent Lagrangian condition
holds along its entirety. The other two limits $v_\pm$
exist, are constant across the side intervals, and lie in the
corresponding $L_\pm$. In particular $Dv_\pm=0$. By
\eqref{eq:adjtrace} and decay,
\begin{equation}\label{eq:lambda}
                        \lambda(t)=D v(0,t).
\end{equation}
Define a one-form on the boundary of the gauge piece by
\[
                      a_\partial=Tv-\zeta\,dt .
\]
It has temporal mean zero. Its surface derivative is
$Dv\,d\rho=f$ by \eqref{eq:lambda} and its mixed derivative
is $dt\wedge(T\eta_t+d_B\zeta)=dt\wedge\gamma$. Thus
$d_B a_\partial=\Omega|_{\partial X}$, where in this formula
the derivative includes time. Prescribing the spatial value
alone would leave a cap term in this equality.

On either side end choose a time-independent spatial tangent
$b_\pm$ lifting $v_\pm$ with boundary $Tv_\pm$. Extend
$-\zeta$ from the boundary to a decaying temporal component
$c$ by a fixed spatial collar extension. Write
$\Omega=dt\wedge\gamma_P+f_P$ there. Set
\begin{equation}\label{eq:tailprimitive}
 b(t)=b_\pm+\int_{\pm\infty}^{t}
                      (\gamma_P(\tau)+d_Bc(\tau))\,d\tau .
\end{equation}
The integral converges with derivatives. On the boundary
the integrand is $T\dot v$, so the trace is exactly
$a_\partial$. Since $\partial_t f_P=D_P\gamma_P$,
$D_Pd_B=0$ and $D_P b_\pm=0$, we get $D_P b=f_P$.
Equation \eqref{eq:D1} proves the primitive assertion on
both tails.

Extend these tail primitives and $a_\partial$ to a form $a_0$
on $X$ which is zero far down the gauge end. This is an affine
extension problem since the traces agree. For example cut off
the tail forms first, then extend the remaining compact
boundary discrepancy in a collar. The remainder
$\Omega_0=\Omega-\Dlin_1a_0$ is closed for $\Dlin_2$, is
zero on the distant mixed tails, and has zero pullback to
the seam. On the product collar with surface connection
independent of $s$, the relative homotopy
\[
                  h(s,t)=\int_0^s\iota_{\partial_s}
                                    \Omega_0(\sigma,t)\,d\sigma
\]
has zero trace and $d_Ah=\Omega_0$ there. Add a cutoff
multiple to $a_0$. Now the remainder vanishes in a whole
neighborhood of the seam as well as on the distant sides.

For completeness, truncate the two side ends beyond this
support and round the two corners in the zero region. The
result is a cylinder $(-\infty,T]\times Y$ with top face made
of the two truncated handles and the long surface collar.
The time coordinate can be kept equal to the product time on
both handle supports and on the incoming end. In the intervening
base this just parametrizes the strip between the two attaching
arcs by a strip with a final cross-section. One can take the
given product coordinates in collars of the attaching arcs and
extend across the remaining compact disc. All this interpolation
takes place where the connection is pulled back from the
surface and the perturbations vanish. In these coordinates the
operators \eqref{eq:D1}--\eqref{eq:D2} are the product complex
for the limiting connection on $Y$. No product assertion
about the metric in the rounded region is needed.

Write the new remainder as $d\tau\wedge\gamma_0+f_0$ on
this cylinder. The spatial primitive
$w(\tau)=\int_{-\infty}^\tau\gamma_0(\sigma)\,d\sigma$
has $\Dlin_1w=d\tau\wedge\gamma_0+f_0$ by
\eqref{eq:D2} and decay. It is constant near the final face
and $D_Yw(T)=0$. Nondegeneracy on the closed three-manifold
gives $w(T)=d_{B_Y}\varphi$. This conclusion holds also for
the trivial critical point, with a nonunique $\varphi$.
Subtract $d_A(\chi(\tau)\varphi)$ with $\chi=1$ near the
final face and zero before it. The resulting primitive
vanishes near that face and extends by zero. Add it to the
previously constructed form. This gives the required global
primitive without changing the prescribed trace.
\end{proof}

Apply \eqref{eq:top} to this primitive with $\xi=0$.
Since $\Omega$ is self-dual and $\eta_s=J\eta_t$, we obtain
\[
        0=\int_X|\Omega|^2+2\int_S|\eta_t|_J^2 .
\]
Hence $\Omega=\eta=0$, and $\lambda=0$ by
\eqref{eq:adjtrace}. This proves the first assertion of Proposition~\ref{cmp:index}.
No index normalization has been used in this proof. In
particular the framed index is three at a free diagonal
and zero at the trivial diagonal. At a free diagonal removing
the simultaneous orbit leaves a regular isolated point.

\subsection{Excision and the relative index}\label{sec:glue}

\paragraph{Gluing at an ordinary orbit.}

For an exact ordinary end write $E=\ker B$ for the zero
space of its time operator. Let $i_1,i_2$ be the two indices
with decaying fields at the seam to be joined. All other
end conventions are unchanged. Then
\begin{equation}\label{eq:cutpaste}
              i_{\rm joined}=i_1+i_2+\dim E .
\end{equation}
Here is the sign check. Change the second weight at its
incoming end from decaying to mildly growing. This increases
its index by $\dim E$. Indeed the decaying problem enlarged
by cutoff constants in $E$ has the same index as the growing
one. On the complement of $E$ the shifted inverses cross no
pole. On $E$ integrate the derivative on the incoming ray.
More explicitly, any growing target modulo images can be
cut off to a decaying target by a full-line inverse with
the growing weight. If the target already decays, a growing
preimage equals a cutoff constant plus a decaying preimage
on that end by the two-weight argument in
Subsection~\ref{sec:global}. These statements identify the
kernels and quotient spaces.

Now both weights have the same logarithmic derivative in
the common increasing coordinate. Exchange the two tails
by a cutoff rotation of the two copies on a product interval,
using the same rotation on targets. This gives the joined
operator plus the entire product cylinder with that signed
weight. The cylinder is invertible. Cutoff derivatives are
compact on the bounded interval, and the cylinder Hessians
commute with time cutoffs. This proves \eqref{eq:cutpaste}.
One can first truncate converging coefficients to their
limits by a small deformation far out. The proof is local
on families and works with finite-dimensional endpoint
columns away from the junction.

On the symplectic end $\dim E=d_\gamma$ and each of the
two framed problems has already added $d_\gamma$. Thus the
net correction to their sum is $-d_\gamma$. On the gauge
end $\dim E=3-d_\gamma$ and the mixed problem has added
no column there. For an ordinary gauge cylinder the framed
index is the decaying augmented index plus three. At a free
end this is the usual basepoint framing. In general we use
the same index convention, including for a constant trivial
cylinder whose decaying augmented index is $-3$. One can
also see the shift on the infinitesimal complex by fixing
one adjoint frame and allowing both stabilizer limits in
the gauge group. A global parallel subspace of dimension
$h$ is removed from the gauge stabilizer by the frame, and
$3-h$ actual framing directions are added. The decaying
scalar cokernel corresponding to the parallel space accounts
for the other $h$. In particular the net correction to
the sum of the framed indices on this end is again
$3-d_\gamma-3=-d_\gamma$. Thus if $I_1,I_2$ are the framed
indices and $K_a=I_a-3$, the reduced index of the joined problem is
\[
  I_1+I_2-d_\gamma-3=K_1+K_2+\dim G_\gamma .
\]
Here $G_\gamma$ is the stabilizer of $\gamma$. A free junction
contributes no correction, while a junction at $\theta$ contributes
three. This proves the index assertion of Theorem~\ref{cmp:fred}
and explains the term $3q$ in \eqref{gc:identity}.

\paragraph{Reduction to a gauge path.}
We prove the remaining assertions of Proposition~\ref{cmp:index}.
We keep the full end identifications until the end of the argument.
For a gauge path $z:\alpha\to\beta$ attached to the constant
mixed solution at $\phi_\beta$, the gluing rule just proved gives
\begin{equation}\label{lin:paired}
 I=(\widetilde i(z)+d_\alpha)+d_\beta-d_\beta,\qquad
 \mQ=2e(z).
\end{equation}
Indeed the first parenthesis is the framed index in (\ref{gauge:period}).
For the second equality use temporal gauge on the path. The
integral of $-\langle\mathcal F_A\wedge\mathcal F_A\rangle$
on the cylinder is twice the drop of the perturbed Chern--Simons
functional, and the other piece has zero energy. Similarly, for
a strip appended to the constant mixed solution over $\alpha$,
the two terms $d_\alpha$ cancel, leaving precisely the framed
strip index.

We show that \eqref{lin:paired} accounts for every configuration
in the assertion. We deform configurations satisfying the matching
and boundary conditions. The two interior equations need not hold
during the deformation. We use the augmented index throughout.
It is invariant by Subsection~\ref{sec:global}, and the quantity
$\mQ$ is invariant as well. To verify the latter assertion,
truncate all four ends and use \eqref{cmp:variation}. The two
matching terms cancel. On the remaining gauge faces the boundary
variation pairs the variation of the connection with its perturbed
spatial curvature, which tends to zero. Here the variation of
the cylinder functions combines with the curvature term precisely
as in the calculation after \eqref{cmp:squares}. On the remaining
map faces the variation pairs with a derivative tending to zero.
This proves invariance also when either handlebody limit moves.

First make the representatives exactly constant in the end
coordinates far out. Use interpolation in the end charts of
Subsection~\ref{sec:global}. For the matching condition interpolate
the map and the extended frame, and interpolate the temporal
coefficient in the affine subspace $m\Phi=0$. Extend the resulting
traces in collars, using the same cutoffs on both sides. Thus this
step can be performed within the matching condition. It can also
be performed simultaneously on a compact family.

Truncate the map domain and collapse each of the two mixed cuts to
a point. The result is a disc, with one boundary arc the matching
interval. The complementary closed arc consists of two Lagrangian
paths joined by the outgoing cut with constant value $\phi_\beta$.
Retract the disc onto this closed arc, relative to the arc. Next
shorten the two paths within their Lagrangians towards $\phi_\beta$.
This is allowed because the limiting values at the mixed ends are
free. The deformation takes place in the open target. One can first
make the parametrizations constant in smaller collars of the cut
points and then smooth the deformation relative to the outgoing
cut, using boundary charts on each Lagrangian.

Here are details of the lift on the gauge side. By Proposition \ref{handle:regular}
the moving values at the mixed cuts lift to based perturbed-flat
connections on the respective pieces. These lifts can be taken
smoothly over the parameter interval starting at the given lifts.
Over the matching interval the extended frame identifies the
boundary bundle with the capped bundle of \eqref{cmp:representative}.
There are prescribed identifications on three edges of the
rectangle formed by the interval and the deformation parameter.
They agree at the two initial corners. A rectangle retracts to these
three edges relative to the edges. Trivializing in the retracting
direction extends the identification, with $\Sigma$ as a parameter.
Equivalently one uses the homotopy lifting property for the bundle
of isomorphisms. Smooth the lift relative to the prescribed collars.
The temporal component with prescribed mean extends by affine
interpolation, since the transitions between surface representatives
are the identity on $D$. A collar extension and the affine structure
of the space of connections give the interior deformation.

The terminal map is constant. Deform the remaining mean-zero
temporal part to zero. The two handle pieces and the matching
interval now give an identification of the entire outgoing face
of the truncated gauge cylinder with that of the constant mixed
solution. Here we use the rounding in the proof of
Proposition~\ref{prop:primitive}. At the incoming face fix a
representative of $\alpha$. The obstruction to extending these
boundary identifications is a single integer in
\[
 H^4(X_{\mathrm{tr}},\partial X_{\mathrm{tr}};\mathbb Z)\cong\mathbb Z.
\]
Indeed the fiber of the isomorphism bundle is
$\mSU\cong S^3$, the base has dimension four and the actions on
$\pi_3$ preserve orientation. Changing the clutching map in a
three-ball of the incoming slice by a map of degree one changes
this obstruction by a generator. Starting with any path from
$\alpha$ to $\beta$, choose its integer translate to kill the
obstruction. The two connections then interpolate with common
boundary data. This identifies the given configuration with
a path followed by the constant mixed solution through the
required deformation. By (\ref{gauge:period}) the change of one positive period
changes $(I,\mQ)$ by $(8,2\kappa)$. In particular
\eqref{lin:paired} holds as an equality of real action values.
This proves Proposition~\ref{cmp:index}.

\paragraph{Determinant lines.}
For a Fredholm operator $D$ use the ordered line
$\det D=\det(\ker D)\otimes\det(\operatorname{coker}D)^\vee$,
graded by the index modulo two. The same cutting argument yields
the ordered identification, up to homotopy,
\begin{equation}\label{lin:det}
  \det\mD_{\rm joined}\simeq
  \det\mD_1\otimes(\det T O_\gamma)^\vee\otimes\det\mD_2 .
\end{equation}
To see the factors, stabilize the decaying operators by
finite-dimensional target spaces of compactly supported sections
and take the top exterior powers of the resulting kernel sequences.
Adjoining cutoff columns $E$ adds $\det E$ by the exact sequence
of the inclusion of domains. The exchanged cylinder contributes
the canonical line of an invertible operator. The interpolation
of the compact errors with zero transports this identification.
For strips, contract the two released orbit factors with the
single factor supplied by the weight change. On the gauge side
use the oriented exact sequence
\[
 0\longrightarrow\operatorname{Lie}G_\gamma
    \longrightarrow\mg\longrightarrow T O_\gamma\longrightarrow0
\]
to contract the stabilizer factor against the framing factor.
Order the factors as in \eqref{lin:det} using the graded permutation
rule. Enlarging the stabilizations inserts a determinant and its
dual. For two disjoint cuts use one simultaneous stabilization and
commuting rotations on the two collars. This gives the same
identification in either order, with the prescribed ordering of
the factors.

At a constant mixed solution the first part of
Proposition~\ref{cmp:index} identifies the determinant with
$\det T_\phi O_\alpha$. In particular at $\theta$ it has the canonical
orientation of the zero space. Formula \eqref{lin:det} specifies
the lines in the boundary identifications. We use the order of the evaluation difference in (\hyperlink{equation.2.31}{2.31}).

\begin{lemma}\label{lin:orient}
For free outer orbits the ordinary gauge orientation system of
Subsection \ref{original:sec:2.4} induces orientations on the mixed determinant
lines for open configurations. They are compatible with
prepending a gauge path and induce a coherent orientation
system on strips between free orbits.
\end{lemma}
\begin{proof}
Use the outgoing free evaluation to fix $\phi_\beta$. At separated
configurations, consisting of a gauge path followed by the
constant mixed solution, use the gauge orientation and the orbit
orientation of the constant solution, cancelling the intermediate
orbit line as in \eqref{lin:det}. It suffices to see that transport
along any path between separated configurations preserves these
orientations. This also tests loops, since every configuration
can be joined to a separated one.

Perform the disc contraction above simultaneously along the path.
It fixes constant maps. Local lifts form a bundle with its given
gauge identifications. In particular the action on a limiting triple
has trivial gauge stabilizer, since a parallel automorphism fixing
the frame on the disc is the identity. The central stabilizer at
the gauge end acts trivially on the adjoint fields. The extension
of the matching identification over the rectangle can be made
relative to the endpoints of the path. Indeed, writing $Q$ for
the rectangle and $A$ for its three prescribed sides, the inclusion
\[
 (A\times[0,1])\cup(Q\times\{0,1\})\longrightarrow Q\times[0,1]
\]
is a cofibration and a homotopy equivalence. Apply the same
extension to the bundle of isomorphisms with $\Sigma$ as an
additional parameter. Extend the remaining affine data relative
to the endpoints.

After the contraction the entire final face has its identification
with the constant solution. Deform the connection in a collar to
the constant one and compress the remaining variation into the
incoming cylinder using the product description in the proof of
Proposition~\ref{prop:primitive}. This keeps the bundle of gauge
paths with its end identifications. No trivialization over the
interior of a family is required. The two endpoint deformations
only reparametrize ordinary paths or extend constant collars.
The gauge orientation system is invariant under these operations.
The determinant over the homotopy square therefore gives the
claimed path independence. Connectedness of $G$ gives invariance
under simultaneous rotation.

Prepending a gauge path commutes with the reduction on the mixed
piece. To orient a strip, append it to a constant mixed solution
at its incoming orbit and use \eqref{lin:det} to solve for its
orientation. Deforming a general preceding mixed configuration to
a separated one and interchanging the two disjoint gluings gives
the same rule there. Applying the rule twice proves compatibility
with strip concatenation.
\end{proof}

This completes the proof of Theorem~\ref{cmp:fred}. The orientation
at a trivial end and the signs of the gluing charts are treated
in Subsection~\ref{gl:strip}. For the comparison with preassigned
orientations see Subsection~\ref{gl:period}.

\subsection{Excision at a jump of the matching frame}\label{lin:jump}

We give the local index calculation needed when a sequence converges
away from a point on the matching line. Throughout this subsection
the limiting map value belongs to $\mN$. We use a compact patch in
the interior of the matching line of the four-ended problem.
The letter $h$ in this subsection denotes a group element.

Use $z=s+it$ centered at the exceptional point and write $K=\mK$
in the notation of \eqref{cmp:extended}. On the two punctured rays
we have
\[
 \beta=K^*B(\phi),\qquad
 \psi=K^{-1}\Phi K+K^{-1}\partial_tK,\qquad m(\Phi)=0,
 \qquad \phi(t)=u(0,t).
\]
Assume in one gauge that
\begin{equation}\label{eq:weak}
 A,u\in W^{1,p_0},\quad p_0>2,\qquad
 \|\Phi(t)\|_{H^1(\Sigma)}\le C|t|^{\beta_0-1},\quad 0<\beta_0<1 .
\end{equation}
Here the gauge and map domains have dimensions four and two.
We assume smoothness away from the punctured fiber in local gauges.
The estimates leading to \eqref{eq:weak} are given in
Subsection \ref{loc:sec:period}. Suppose the one-sided frames on $D$ satisfy
$K_-(0)=hK_+(0)$ for a noncentral $h\in\mSU$.
The common map limit $\phi_0$ is fixed by $h$. All its based
holonomies therefore lie in a common torus. Their commutators
are trivial and $\mu(\phi_0)=0$ by the open logarithm convention.

On a smaller patch take the normal gauge condition $b_s=0$,
as allowed after Lemma~\ref{lem:robin}. In a comparison problem
freeze the data at the two limiting values and join the frames
through parallel transformations in the torus containing $h$.
Use the same exterior data in the two problems. We specify the
domain at the point in the proof below.

\begin{theorem}\label{lin:jumpthm}
At fixed location and fixed noncentral jump, the augmented
operator is Fredholm
and its real index relative to this smooth comparison is
\begin{equation}\label{eq:A}
          \ind\mD_h-\ind\mD_{\rm sm}=-2g .
\end{equation}
The formula holds for the energy domain and for bulk exponents
$p>2$ sufficiently close to two. Allowing the jump and its location
to vary adds four to the index. At a central jump with smooth
projected extension the fixed index change is zero.
\end{theorem}

The comparison in \eqref{eq:A} uses the indicated path of parallel
transformations. A separate change of the relative bundle by one
positive period adds eight by \eqref{lin:paired} and (\ref{gauge:period}).
We calculate the index of the completed operator. A half-disc
with no condition on the circular arc has no such Fredholm index.

\paragraph{Normalizing the frame.}
Shrink $p_0$ in \eqref{eq:weak} so there exist numbers
\[
 p_0/2<b<b_0<\min\{2,1/(1-\beta_0)\},\qquad
 \sigma_0=1-1/p_0 .
\]
Here we use only \eqref{eq:weak} and the matching condition.
\begin{lemma}\label{lem:frame}
After a fixed surface change of frame the two endpoint values on the
whole surface are $G_+=1$ and $G_-=G$, where $G$ is $B_0=B(\phi_0)$-parallel
and equals $h$ on $D$. On the two rays put $L=G_\pm^{-1}K$.
Then
\[
 L\in W^{\sigma_0,p_0}(I;W^{1,p_0}(\Sigma)),\qquad L(0)=1.
\]
It admits a local group-valued extension to the gauge half-disc in
$W^{1,p_0}_{s,t}W^{1,p_0}_\Sigma$.
\end{lemma}
\begin{proof}
The trace of the surface part of $A$ belongs to
$W^{\sigma_0,p_0}_tL^{p_0}_\Sigma$ by the scalar trace theorem at
each surface point. It is continuous into $L^{p_0}_\Sigma$.
On either ray
\[
 d_\Sigma K=K\beta-B(\phi)K,\qquad \partial_tK=K\psi-\Phi K .
\]
Consequently $K$ is bounded in $W^{1,p_0}_\Sigma$ and has derivative in
$L^{b_0}_tL^{p_0}_\Sigma$. Its endpoint values solve the first equation
with the same $\beta(0),B_0$. Their quotient is parallel and equals
$h$ on the disc. Normalize by the positive endpoint on the right.
This fixed $W^{1,p_0}_\Sigma$ change is used on the linear fields,
so there is no need to differentiate it twice.

The normalized $L$ is continuous across zero in $L^{p_0}_\Sigma$
and belongs to $W^{1,b_0}_t L^{p_0}_\Sigma$ on the full interval.
Its $L^{p_0}_t$ differences have order $1+1/p_0-1/b_0>\sigma_0$
by Young's inequality. In the surface equation the normalized
representative is $G_\pm^*B(\phi)$, continuous at zero and piecewise
$W^{\sigma_0,p_0}$ in every smooth surface norm. Such pieces glue in
$W^{\sigma_0,p_0}$ since their traces agree. This is the usual fractional
Hardy inequality for a function with zero endpoint value, applied to
the cross term of the difference seminorm. Taking differences in the
surface equation now bounds the missing derivative. In the term
$(L(t)-L(t'))\beta(t')$ use
$\|f\|_\infty\le\epsilon\|f\|_{W^{1,p_0}}+C_\epsilon\|f\|_{p_0}$
on $\Sigma$ and absorb. The normalized physical surface connection
here has the same time regularity because the fixed change is independent
of time. Extend the logarithm near $1$ by the ordinary base trace
extension commuting with surface derivatives, then exponentiate.
\end{proof}

\paragraph{The mean at the exceptional point.}
Use $\eta=\dot K K^{-1}$ for the infinitesimal frame and
$\xi=\Ad_{G_\pm^{-1}}\eta$. Conjugate the physical variations
$(a,b_s,c)$ of the surface, normal and $t$ components by $L$ using
Lemma~\ref{lem:frame}, and use these letters for the conjugated fields.
Let $r=m(\xi)$ and choose a fixed smooth right inverse $j$ of $m$.
With $v$ the map variation, put
\[
 B_t=G_\pm^*B(\phi(t)),\quad T_t=\Ad_{G_\pm^{-1}}T_{\phi(t)},\quad
 \Psi_t=\Ad_{G_\pm^{-1}}\Phi(t).
\]
In a unitary trivialization of the map tangent bundle the equations
defining the domain and the mean row are
\begin{align}
 b_s=0,\quad a&=T_t v+d_{B_t}(\zeta+jr),\qquad m(\zeta)=0,
                                                       \label{eq:domain}\\
 \mathfrak m&=r'-m(c)+m[\Psi_t,\zeta+jr].                \label{eq:row}
\end{align}
These follow by differentiating the pullback, as in \eqref{cmp:linear}.
In particular $G_\pm$ is constant on $D$ and independent of time on
each ray. It is essential to use $L$, which has no jump, on the bulk
fields. A discontinuous bulk conjugation would change the domain.

Take $r\in W^{1,b}(I;\g)$ and $\mathfrak m\in L^b(I;\g)$.
This choice imposes $r_-=r_+$ at a prescribed jump. For variations
with actual endpoint values this is the differential of the prescribed
ratio on $D$ after averaging. We verify the full trace condition below. The remaining frame variable in \eqref{eq:domain} is recovered
uniquely by the zero-mean surface inverse in Lemma \ref{loc:boundparam}.
Precisely, first subtract $d_{B_t}jr$ and require membership of
$(a-d_{B_t}jr,v)$ in the closed range parametrized by $(\zeta,v)$.
Use the norm on the bulk fields and $r$. This defines a closed domain
since trace convergence implies $L^2_tL^2_\Sigma$ convergence and
the inverse is locally uniformly bounded.

\begin{lemma}\label{lem:mean}
The two nondifferential terms in \eqref{eq:row} are compact into
$L^b$ on compact intervals. The $r$ term in \eqref{eq:domain} can be
removed near the tip by a triangular change of bulk fields compact
into $H^1$ in its off-diagonal entry.
\end{lemma}
\begin{proof}
A bounded sequence of bulk traces has a convergent subsequence in
$L^q_t L^2_\Sigma$ for each finite $q$. Indeed it is precompact in
$L^2$ by the full trace theorem and bounded in every finite time
exponent by $H^{1/2}_tL^2_\Sigma$. The surface inverse gives convergence
of $\zeta$ in $L^q_t H^1_\Sigma$ after also passing to a subsequence
for $r$. Use $1/b=1/b_0+1/q$ and $\Psi\in L^{b_0}_tH^1_\Sigma$.
For the lift, $W^{1,b}(I)$ embeds compactly in
$W^{1-1/p,p}(I)$ for $2\le p<2b$. The coefficient $d_{B_t}j$
has $W^{\sigma_0,p_0}$ regularity in every smooth surface norm
across zero. Extend the product into the half-disc by a trace lift
with a cutoff, taking $p<p_0$. This is compact into $W^{1,p}$
and changes only $a$.
\end{proof}

One may change the exponent of the mean row on a compact interval
in the smooth comparison. Cut the interval at its two regular endpoints
and keep the traces there. Split $r$ into its affine interpolant and
a zero-endpoint part. After the trace lift and removal of compact terms
the latter maps by differentiation isomorphically to the mean-zero
functions, leaving the same three-dimensional integral constraint in
every exponent. Lifts on a closed subinterval can be made with zero
extension of the zero-endpoint part. The index is therefore unchanged,
and we can keep the exterior conventions fixed.

\paragraph{Reduction to constant boundary values.}
Fold the map to the gauge half-disc and write
\[
 \cH^s=H^s(\Sigma;\Lambda^1\otimes\g)\oplus V,\quad
 V=T_{\phi_0}\NN(\Sigma),\qquad \cJ=(*,-J_0).
\]
Choose the trivialization above so the complex structure is constant
on $V$. Its derivatives are locally in $L^{p_0}$ on the base.
After the mean lift the boundary space is the range of
\[
 R_t(\zeta,v)=(d_{B_t}\zeta+T_tv,v),\qquad
 P_t(e,f)=R_te+\cJ R_tf .
\]
Here the function entry of $e$ or $f$ has mean zero.
Write $P_\pm$ for the two limits. On each ray these maps are
isomorphisms from two copies of
$(H^{s+1}_\Sigma\cap\ker m)\oplus V$ onto $\cH^s$, for $s=0,1$.
At $s=0$ this is Proposition \hyperlink{equation.5.7}{5.7} after the parallel
conjugation and unitary trivialization. Higher regularity follows
from the ellipticity of $d\oplus *d$ on the two function entries.
In fact for a sufficiently short chart invertibility follows just
from the flat endpoint isomorphisms and continuity.

\begin{lemma}\label{lem:straight}
There is a bounded change of fields and targets which sends the
frozen two-ray domain to the varying one near the tip and intertwines
the bulk operators modulo compact maps to $L^2$. The change can be
made relative to the exterior of the chart, using the same smooth
transition data for both comparisons.
\end{lemma}
\begin{proof}
The key map on the seam is
\begin{equation}\label{eq:intertwine}
 C_t=P_tP_\pm^{-1}=1+(P_t-P_\pm)P_\pm^{-1}.
\end{equation}
It commutes with $\cJ$ because multiplication by $\cJ$ on the range
corresponds to $(e,f)\mapsto(-f,e)$ on both sources. The difference
$P_t-P_\pm$ contains no derivatives of $\zeta$. Thus $C_t-1$ gains
one surface derivative, including the finite-dimensional entries.
We will use both bounds
\[
 \cH^{-1}\longrightarrow\cH^0,\qquad \cH^0\longrightarrow\cH^1 .
\]
For the first, the inverse of $P_\pm$ extends from order $-1$ to
order zero in the function variables by elliptic regularity and
duality. More explicitly, its principal inverse is an order $-1$
parametrix of $d\oplus *d$, with the mean and finite-dimensional
equations giving smooth finite-rank corrections. The inverse has the
same bounds on $W^{s,p}$ scales by the elliptic parametrix.

In both operator norms the difference is piecewise
$W^{\sigma_0,p_0}_t$ with common value zero at the origin. Extend it
into the folded base in $W^{1,p_0}$, preserving commutation with $\cJ$.
For example, the entries before composition with $P_\pm^{-1}$ are
smooth surface coefficients and finite columns. Extend each ray's
differences by zero across the other ray, then use the base trace
extension on these coefficients in a sufficiently high surface
Sobolev norm. This avoids an extension theorem for general spaces
of operators. The extension is continuous, and on a small patch
$C$ and its inverse are bounded on $\cH^0,\cH^1$. Apply $C$ to
$(a,\bar v)$ and the corresponding two equation components, leaving
the normal and temporal variables unchanged.

Here are the operator estimates. In product coordinates the first
order base part in this block is $\partial_s+\cJ\partial_t$.
Its commutator differentiates only $C$, which gives a compact
operator by the $L^{p_0}$ base bound on $dC$ and local compactness
into $L^q_{\rm base}\cH^0$ for every finite $q$. The latter follows
from full Rellich compactness and the two-dimensional Sobolev bound
in the base. The other first order couplings into or out of this
block differentiate on $\Sigma$. A derivative after $C-1$ uses the
second surface bound above, and a derivative before $C-1$ uses the
first. Both are bounded at order zero and hence compact from the
local bulk domain. In particular the argument does not discard
a time derivative multiplied by a small but nonzero coefficient.

The preliminary conjugation by $L$ on all gauge components commutes
with the principal symbols. Its base derivatives are in
$L^{p_0}_{\rm base}L^\infty_\Sigma$ and its surface derivatives in
$L^\infty_{\rm base}L^{p_0}_\Sigma$. Multiplication by either is
compact from $H^1$ to $L^2$, by the preceding argument with the two
factors interchanged when necessary. A fixed surface change has
the same property. The original connection is locally in $L^l$,
$l=4p_0/(4-p_0)>4$, and the map derivative in $L^{p_0}$ in two
dimensions. Their lower-order terms are compact as well.

For a relative construction first choose data identical outside
the patch and frozen on smaller rays, by cutting off $\phi-\phi_0$ in a
chart and the logarithm of $L$. Use $P_t(P_t^{\rm ref})^{-1}$ on the
entire comparison interval. It equals the identity at its outer ends
and has the same estimates, by smooth dependence of elliptic inverses.
Equivalently factor it through $P_\pm$ on each ray and extend the
two factors separately. Cut off the extensions away from the seam,
where their norms remain small. All changes are invertible, and
all errors just estimated have compact support. Only the two frozen
rays now differ from the smoothly interpolated problem.
\end{proof}

\paragraph{Excision in the energy domain.}
We give the remaining calculation to specify exactly which model is used.
At $B_0$ put
\[
 X=d_{B_0}\ker m,\qquad W=(X\oplus *X)^\perp .
\]
The first space is closed by Lemma \ref{loc:boundparam} and isotropic by
flatness. If $l=\dim H^0_{B_0}$, then $X$ has codimension $3-l$
in the exact forms. Surface Hodge theory gives
$\dim W=6g-6+2l+2(3-l)=6g$. The space $W$ is smooth and star invariant.
By \eqref{cmp:identities} the map $S=\pi_WT_{\phi_0}:V\to W$ is symplectic, since $T_{\phi_0}$
has no $*X$ component. It intertwines the stabilizer actions since
the difference between two representing derivatives is a gauge
variation zero on $D$. Write $J_1=S^{-1}*S$, $J_2=J_0$.
The projected equations on $w=S^{-1}\pi_W a$ and $v$ are two ordinary
Cauchy--Riemann equations modulo compact terms. Projected surface
derivatives are of order zero by integration by parts, and derivatives
out of $W$ act on its smooth basis. After Lemma~\ref{lem:mean} the
remaining traces are
\[
 \pi_{*X}a=0,\qquad w=v\quad(t>0),\qquad w=Uv\quad(t<0),
 \qquad U=(h^{-1})_* .
\]
The complementary boundary problem is unchanged during interpolation
by parallel gauges. Indeed they preserve $X$, $*X$ and $W$ and
act by constant conjugation on $D$.

On a two-hemisphere sphere put the graphs of $1,U$ on the two halves
of the equator. In logarithmic cylinder coordinates with the two jumps
at infinity the operator becomes $\partial_\tau+\cA$ with
$\cA=J_i\partial_\varphi$ on the two angular intervals, up to a common
orientation convention. The graphs make $\cA$ self-adjoint for
the two metrics $\omega(\cdot,J_i\cdot)$ by integration by parts,
and it has compact resolvent. Its kernel is the space of compatible
constants $\Fix(U)$. The target is unweighted $L^2$ and the domain
norm is equivalent to
\[
 \|\partial_\tau f\|_2+\|\cA f\|_2+\|(\cosh\tau)^{-1}f\|_2 .
\]
The punctures have zero $H^1$ capacity. On nonzero modes use the
Fourier multiplier $(i\xi+\lambda)^{-1}$, and on the kernel integrate
from zero. The primitive grows at most as $|\tau|^{1/2}$ times the
source norm. The index for the sphere with two jumps is therefore
$\dim\Fix(U)=2g$. In fact the fixed tangent directions are those
of the $2g$ entries in the centralizer circle.
Smoothing by a torus path and its reverse gives index $6g$ by
contraction of the retraced loop through smooth elliptic graphs.

Exchange a neighborhood of one pole between the two spheres,
with the two operators identified on the surrounding annulus.
Use a smoothing supported away from that annulus. On the common annulus a
scalar orthogonal rotation of the two copies, from the identity to
exchange up to sign, intertwines the direct sums modulo a compact
zeroth-order term. This proves Fredholmness and additivity for the
two one-jump spheres. They have equal index. To see this deform $J_2$
to $J_1$ through torus-invariant compatible structures, for which
the same cylinder and exchange proof applies. The complex weights
at $\phi_0$ are $0,2,-2$ each with multiplicity $g$. Indeed the fixed
torus of tuples is connected to the trivial tuple, where the real
representation is $2g$ adjoint copies and an invariant compatible
structure can be taken on the multiplicity space. The space of
torus-invariant compatible structures is contractible. A unitary
interchange of the opposite weight spaces now inverts the torus
action. More explicitly, parametrize the equator so that exchanging
the poles by a half-turn exchanges the two arcs. If the original
graph is $U^a$ with $a$ rising from $0$ to $1$ at the jump and
decreasing smoothly at the other pole, the exchanged graph has
the complementary values on the arcs. Use the smooth transition
obtained by the half-turn at the other pole, with the exponent
replaced by $1-a$. Multiplication by $U^{-1}$ in the first factor
followed by the unitary interchange in both factors acts on graph
exponents by $a\mapsto1-a$. Both changes commute with the two
complex structures after the deformation. This identifies the
two single-jump problems for any lift of the torus angle. Thus the
single replacement has relative index
\[
              (2g-6g)/2=-2g .
\]
Exchange the finite block of a one-jump sphere with the smooth
patch of the completed operator, using the same rotation and leaving
the complement alone. The decoupling into the projected and complementary blocks
is used only where the exchange varies. Its errors there are compact,
as they contain no differentiated base field. This proves
\eqref{eq:A}. If $h=-1$, the
adjoint graph is unchanged. At a central jump one uses
the smooth projected extension from Theorem \ref{loc:thm:removal} and changes the lift on one ray. There is no
requirement of a parallel path from $1$ to $-1$ at an irreducible
surface point.

\paragraph{The stronger domain.}
Let $\lambda_*>0$ be the least absolute nonzero eigenvalue of the
angular operator above. Choose
\begin{equation}\label{eq:p}
 2<p<\min\{2b,\,4p_0/(p_0+2)\},\qquad 1-2/p<\lambda_* .
\end{equation}
Keep the same $W^{1,b}$ mean variable. Use $W^{1,p}$ bulk fields
and $L^p$ targets locally near the jump. The local estimates use the source norm and the $H^1$ norm
of the field on a slightly larger patch. For
an equality of global indices use nested completions as specified below.

\begin{proposition}\label{prop:gain}
An energy-domain solution of the linear equations with bulk right
hand sides locally in $L^p$ is locally $W^{1,p}$ up to the jump, with
an interior estimate on each smaller chart. Consequently for a
completion with the usual smooth $L^p$ regularity elsewhere and dense
stronger targets in the energy targets, the stronger realization has
the same kernel and cokernel dimensions. On noncompact ends one needs
the corresponding global regularity estimate in the chosen weights.
\end{proposition}
\begin{proof}
First, all errors in the straightening, applied to an $H^1$ field,
belong to $L^p$. For the original connection term use
$1/p>1/l+1/4$ with $l$ as in Lemma~\ref{lem:straight}.
For multiplication by a coefficient in
$L^{p_0}_{\rm base}L^\infty_\Sigma$ use
$H^1\subset L^q_{\rm base}L^p_\Sigma$ where
$1/q=1/p-1/p_0$. The sum of the two fractional Sobolev orders
$1-2/q$ and $1-2/p$ is less than one by \eqref{eq:p}.
The embedding follows by applying the two Sobolev embeddings to the
mixed fractional norm, bounded by the full $H^1$ norm by Fourier
transform in charts. Interchange the factors for the other derivative
of $L$. For $dC$ use its gain into $H^1_\Sigma$ and for the surface
commutators use their order-zero $L^p_\Sigma$ bounds. The same
estimates apply to inverse changes. The lift of the mean was already made
in $W^{1,p}$. This leaves the frozen operator.

On the complement of $W$ the gauge equations admit reflection.
In the order $(b_s,c,a)$ the operator, up to constant row conventions,
has the form $\partial_s+\mathcal B$ with
\[
 \mathcal B(b_s,c,a)=
 (\partial_t c-d_{B_0}^*a,\ -\partial_t b_s+*d_{B_0}a,\
 *\partial_t a-d_{B_0}b_s-*d_{B_0}c).
\]
Project its last entry off $W$. The involution
$\mathcal R=(-1,1,\pi_X-\pi_{*X})$ on these variables fixes
the allowed trace and anticommutes with $\mathcal B$ modulo smooth
finite-rank surface terms. Indeed for the full exact and coexact
projections the derivative identities follow from flatness, and
passing to $X,*X$ changes these projections by smooth finite rank.
The time derivative anticommutes exactly. Reflect by $\mathcal R$
and reflect the source by $-\mathcal R$. These projections are
bounded on $L^p$ by the surface Hodge decomposition. There is no
jump distribution, and restoring the missing $W$ equation introduces
only smooth surface projections of zeroth order. Ordinary interior
elliptic regularity proves the assertion on this block.

For the finite block put $\tau=-\log |z|$ and $\gamma=1-2/p$.
Change the sign of $\cA$ if needed. The equation is
$(\partial_\tau+\cA)f=F$ with $e^{\gamma\tau}F\in L^p$ on the
positive half-cylinder. Cut off at its finite end, extending by zero.
The cutoff error lies in $L^p$ on a fixed band by $H^1$ in dimension
two. For $f^\perp$ off the angular kernel the $L^2$ solution is unique.
Integration from the appropriate end on the positive and negative
spectral subspaces gives
\[
 \|f^\perp(\tau)\|_{L^2_\varphi}
 \le\int_{\mathbb R}e^{-\lambda_*|\tau-y|}
                  \|F^\perp(y)\|_{L^2_\varphi}\,dy .
\]
Multiplying by $e^{\gamma\tau}$ leaves an integrable convolution
kernel. On each unit band the $W^{1,p}$ norm is bounded by the
$L^p$ source and the $L^2$ field on an enlarged band. This follows
first from the local $H^1$ estimate and two-dimensional embedding,
then the $L^p$ estimate for the constant totally real graphs
(reflect in a complex basis of the folded real space). Summing
the weighted estimates gives $e^{\gamma\tau}\nabla f^\perp\in L^p$.
On the kernel the derivative is just the projected source and
the angular derivative vanishes. Transforming back gives precisely
the desired gradient norm. The field itself was already in $L^p$.

For the global comparison take weight $\delta$ for $p$ and
$\delta'$ for two, with $0<\delta'<\delta$ in the gap. The
stronger spaces now embed in the weaker ones by H\"older's
inequality. On an end, straighten the domain as in
Subsection~\ref{sec:global} and cut off a weak preimage of a
strong source. The difference of the operator from its limit
maps the decaying $H^1_{\delta'}$ remainder into $L^2_\delta$
by exponential convergence. In fact it maps it also into
$L^2_{\delta''}$ for some $\delta''>\delta$ in the gap, with
$\delta''<\nu$. The cutoff error is compactly supported.
For the limiting inverse split the source into this error and
the $L^p_\delta$ source. The first part gives an $H^1_{\delta''}$
tail, and the second a $W^{1,p}_\delta$ tail by the band estimate
of Subsection~\ref{sec:global}. The inverses agree with the weaker
inverse on their common data by contour shift within the gap,
first on compact sources and then by density. Equivalently these
estimates can be applied on the full cylinder after multiplying
the sources by the cutoff.

To obtain the stronger derivative norm for their sum use the local
$W^{1,p}$ estimate on each band with the original operator. Its
lower $H^1$ remainder, after multiplication by the weight, is
summable in $\ell^p$ by the two tail bounds just obtained. Cutoff
end parameters give exponentially decreasing sources throughout.
Thus the stronger range is the intersection of the weaker range
with the stronger target, and the kernels agree. Density identifies
the finite-dimensional quotients. The Hilbert index itself is
independent of the small positive weight by the same contour argument
or by continuity after conjugation. This proves the index assertion.
\end{proof}

\paragraph{Trace interpretation.}
For $p>2$ the bulk traces are continuous in $t$ into $L^p_\Sigma$
and $V$, respectively. The surface inverse gives one-sided endpoint
values of $\xi$ in $W^{1,p}_\Sigma$. Subtract the equations for $a$
at zero, restricting to $D$. Since $B_0=0$ there, the differential
of $\xi_--\xi_+$ is a constant Lie algebra element times $\rho$.
Applying $d$ shows the coefficient is zero since $\int_Dd\rho=1$.
The difference is constant and hence equals $r_--r_+$ on $D$.
Thus the mean condition enforces the actual differentiated jump
on the disc. The common map variation for a fixed jump is in
$\ker(1-U)$ by the frozen projection. This proves that a hidden
point constraint on the frame has not been dropped. The argument uses $p>2$ for the endpoint values and does
not presuppose a point trace on $H^1$ fields.

\paragraph{Releasing the jump.}
Permit $r$ to be piecewise $W^{1,b}$ with independent endpoints
and write $\delta=r_--r_+$. Its geometric meaning is $h^{-1}\dot h$
in the normalized positive frame. In the frozen model set
$D_0=S^{-1}\pi_W d_{B_0}j$. Its kernel is the means of parallel
sections, since $d_{B_0}j\delta\in X$ exactly for these means.
It is torus-equivariant, independently of $j$. Its image is therefore
in the moving subspace of $U$, including when $D_0=0$ at a central
tuple. Indeed the fixed axis in $\mg$ consists of values of parallel
sections, while its complement has no fixed vectors. Choose $v_0$
in the moving subspace with
\[
                 (1-U)v_0=D_0\delta .
\]
Take $a=Sv_0$, $v=v_0$, $r_+=0$, $r_-=\delta$ times a common
radial cutoff. This lifts the difference in the frozen domain.
For the varying domain apply $C_t$ to the folded fields and correct
the difference between $(d_{B_t}jr,0)$ and
$C_t(d_{B_0}jr,0)$ by a trace lift. This difference vanishes at zero
on each ray, so glues in $W^{1-1/p,p}$ even for broken $r$ in this
construction. The difference map is onto with fixed domain as kernel.
Hence there are three extra columns. Simultaneously moving the two
halves by a cutoff translation supplies one further column for the
location, in pulled-back coordinates. No derivative of a step
function is involved. In particular a rotation of the axis must
not be counted a second time. This finishes the proof of Theorem~\ref{lin:jumpthm}.

\begin{remark}
The exponent in \eqref{eq:p} is local in the jump data. In the model
with equal complex structures a branch $z^\alpha$ of monodromy
$e^{2\pi i\alpha}$, $0<\alpha\le1/2$, has gradient in $L^p$ precisely
when $\alpha>1-2/p$. When the jump approaches the center there
need not be a common $p>2$ in this calculation.
\end{remark}
\par


\section{Compactness}\label{original:120}
We first prove Theorems~\ref{intro:localcompact} and~\ref{intro:removal}
for maps with image in a fixed compact subset of the open target.
For the global problem in Theorem~\ref{intro:globalcompact}, we must
deduce this bound. We pass to the symplectic cut, compute the index
of a limit that meets the divisor, and then exclude such limits in
the dimensions used for the counts. For the marked counts the
incidence conditions enter this last step.
\subsection{Local energy quantization}\label{original:sec:5.1}
We first prove the local estimates needed for
Theorem~\ref{intro:localcompact}. In the model of
Subsection~\ref{cmp:matching}, reflect the map across the matching
line by $\bar u(s,\vartheta)=u(-s,\vartheta)$, as in
\cite[Subsection~4.1]{DFL1}. On the gauge half-disc put
\begin{equation}\label{loc:density}
 e(s,\vartheta)=\int_\Sigma |F_A(s,\vartheta,\cdot)|^2\,d\mathrm{vol}_\Sigma
                    +|d\bar u(s,\vartheta)|^2 .
\end{equation}
Use the metric $g_J=\omega(\cdot,J\cdot)$ on the target.
For $D_r^-(z)=B_r(z)\cap\{s\le0\}$ and its reflection $D_r^+(z)$,
the energy is $E_r(z)=\int_{D_r^-(z)}e$, as in \eqref{cmp:localE}.

\begin{theorem}[Local energy quantization]\label{loc:quantization}
Fix a compact set $C\subset\mN$. For the conformal disc of
Subsection~\ref{original:sec:2.1} and the radial cap in
\eqref{cmp:representative}, there are $\hbar>0$, $\kappa>0$
and $r_*>0$ with the following property. Let $(A,u,k)$ be a smooth
solution of Definition~\ref{cmp:def}. Suppose $z\in D^-(r_0)$,
$0<r\le r_*$, $D_r^-(z)\subset D^-(r_0)$ and $u(D_r^+(z))\subset C$.
Then
\begin{equation}\label{loc:meanvalue}
 E_r(z)<\hbar\quad\Longrightarrow\quad e(z)\le\kappa r^{-2} E_r(z).
\end{equation}
\end{theorem}
The constants may depend on $\Sigma$, the cap, $J$ and $C$. The
estimate controls the surface integral in \eqref{loc:density}. It
need not be uniform as $\nu$ tends to $1/2$.

\paragraph{Outline of the proof.}
We follow~\cite[Theorem~4.2]{DFL1}, using differential inequalities,
a mean value estimate and point selection. The curvature term in
\eqref{cmp:identities} changes the boundary estimate of
\cite[Proposition~4.13]{DFL1}. The relevant tangent space is totally
real, but the symplectic form can have nonzero restriction to it.
We construct an equivalent metric for which the normal flux cancels.
The difference of the two metrics gains two derivatives on $\Sigma$,
so the interior Weitzenb\"ock estimate still holds in divergence form.

\subsubsection{The space of boundary values}\label{original:sec:5.1.1}
For $\phi\in\mN$ set
\[
 \mathcal H_\phi=L^2(\Sigma,\Lambda^1\otimes\mg)\oplus T_\phi\mN,
 \qquad \mathcal J_\phi=(*,-J_\phi),
\]
where $*$ is the Hodge operator on $\Sigma$. Reflection accounts for
the minus sign. Use the direct sum metric, so that
$\langle\mathcal J_\phi\cdot,\cdot\rangle=\Omega\oplus(-\omega)$.
Put
\begin{equation}\label{loc:boundary}
 L_\phi=\{(T_\phi v-d_{B(\phi)}\xi,v)\mid v\in T_\phi\mN,\ 
          \xi\in L^2_1(\Sigma,\mg),\ m(\xi)=0\}.
\end{equation}
In the extended frame of \eqref{cmp:extended},
$(F_{\vartheta\Sigma},\dot\phi)\in L_\phi$ on the matching line.
Here $F_{\vartheta\Sigma}$ is the restriction of
$\iota_{\partial_\vartheta} F_A$ to the surface.

\begin{lemma}\label{loc:boundparam}
Let $R_\phi$ parametrize $L_\phi$ by $(v,\xi)$ as in
\eqref{loc:boundary}. Uniformly on compact subsets of a representative
chart,
\[
 |v|+\|\xi\|_{L^2_1}\le C\|R_\phi(v,\xi)\|_{\mathcal H_\phi}.
\]
In particular $L_\phi$ is closed.
\end{lemma}
\par
\AFjoin{5}
\AFblock{915}{69.567}{99.833}{%
  \put(89.28,-70.57){\vbox{\AForigin{121}}}%
}
\AFblock{916}{99.833}{144.5}{}
\AFblock{917}{144.5}{204.0}{%
  \AFanchor{171.70}{equation.5.6}%
  \AFbox{403.93}{161.65}{15.63}{11.37}{equation.3.9}%
}
\AFblock{918}{204.0}{253.833}{%
  \AFbox{274.32}{234.76}{15.63}{11.37}{equation.5.6}%
}
\AFblock{919}{253.833}{302.167}{%
  \AFanchor{251.34}{equation.5.7}%
  \AFanchor{275.85}{equation.5.8}%
}
\AFblock{920}{302.167}{334.833}{}
\AFblock{921}{334.833}{376.1}{%
  \AFbox{325.24}{360.91}{15.81}{11.81}{equation.5.5}%
  \AFbox{184.96}{374.04}{15.63}{11.37}{equation.5.6}%
}
\AFjoin{7}
\AFblock{922}{69.567}{89.667}{%
  \put(89.28,-70.57){\vbox{\AForigin{122}}}%
  \AFbox{183.24}{83.80}{15.36}{12.90}{equation.5.7}%
}
\AFjoin{3.2}
\AFblock{923}{89.667}{114.667}{}
\AFjoin{3.2}
\AFblock{924}{114.667}{160.667}{%
  \AFanchor{130.75}{equation.5.9}%
  \AFbox{134.04}{132.03}{15.63}{11.37}{equation.5.6}%
}
\AFjoin{3.2}
\AFblock{925}{160.667}{207.0}{}
\AFblock{926}{207.0}{226.333}{}
\AFjoin{3.2}
\AFblock{927}{226.333}{250.5}{}
\AFjoin{3.2}
\AFblock{928}{250.5}{270.0}{}
\AFblock{929}{270.0}{313.667}{%
  \AFanchor{287.14}{equation.5.10}%
  \AFbox{123.87}{282.12}{15.63}{11.37}{equation.2.1}%
}
\AFjoin{3.2}
\AFblock{930}{313.667}{350.167}{}
\AFjoin{3.2}
\AFblock{931}{350.167}{391.5}{%
  \AFanchor{354.37}{equation.5.11}%
}
\AFjoin{3.2}
\AFblock{932}{391.5}{424.5}{}
\AFblock{933}{424.5}{477.833}{%
  \AFbox{332.82}{436.27}{21.08}{11.37}{equation.5.10}%
}
\AFjoin{3.2}
\AFblock{934}{477.833}{515.833}{}
\AFjoin{3.2}
\AFblock{935}{515.833}{560.5}{}
\AFjoin{3.2}
\AFblock{936}{560.5}{591.667}{}
\AFblock{937}{591.667}{618.333}{%
  \AFbox{349.22}{603.95}{15.63}{11.37}{equation.5.9}%
}
\AFblock{938}{618.333}{646.433}{%
  \AFbox{110.40}{644.60}{15.63}{11.37}{equation.5.9}%
  \AFbox{293.73}{645.03}{15.63}{11.80}{equation.5.7}%
}
\AFjoin{12}
\AFblock{939}{70.233}{149.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{123}}}%
  \AFanchor{122.50}{equation.5.12}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{5.1.2}{A metric adapted to the matching condition}}}%
}
\AFjoin{3.2}
\AFblock{940}{149.667}{199.167}{%
  \AFanchor{147.01}{equation.5.13}%
  \AFbox{172.49}{180.04}{15.63}{11.37}{equation.5.8}%
}
\AFjoin{3.2}
\AFblock{941}{199.167}{226.0}{%
  \AFanchor{198.61}{af.123.3}%
  \AFanchor{198.62}{equation.5.14}%
}
\AFjoin{3.2}
\AFblock{942}{226.0}{248.167}{}
\AFjoin{3.2}
\AFblock{943}{248.167}{293.833}{%
  \AFbox{195.80}{279.46}{15.36}{13.82}{equation.5.7}%
}
\AFblock{944}{293.833}{351.0}{%
  \AFbox{150.76}{305.77}{21.08}{11.37}{af.123.3}%
  \AFbox{506.40}{306.53}{15.90}{12.36}{equation.5.5}%
  \AFbox{373.98}{319.32}{15.63}{11.37}{equation.5.4}%
}
\AFjoin{3.2}
\AFblock{945}{351.0}{383.5}{}
\AFblock{946}{383.5}{408.333}{}
\AFjoin{3.2}
\AFblock{947}{408.333}{436.667}{%
  \AFbox{438.96}{422.53}{15.63}{11.37}{equation.5.6}%
}
\AFblock{948}{436.667}{469.667}{}
\AFjoin{3.2}
\AFblock{949}{469.667}{496.333}{}
\AFjoin{3.2}
\AFblock{950}{496.333}{558.333}{}
\AFblock{951}{558.333}{579.0}{}
\AFblock{952}{579.0}{612.167}{}
\AFblock{953}{612.167}{642.1}{%
  \AFbox{338.61}{624.37}{15.63}{11.37}{equation.5.1}%
  \AFbox{475.48}{624.37}{15.63}{11.37}{equation.5.6}%
}
\AFjoin{12}
\AFblock{954}{70.233}{158.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{124}}}%
  \AFanchor{122.50}{equation.5.15}%
  \AFbox{272.32}{101.99}{28.05}{9.43}{cite.DFL1}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{5.1.3}{Differential inequalities}}}%
}
\AFblock{955}{158.667}{210.667}{}
\AFblock{956}{210.667}{233.5}{%
  \AFbox{380.12}{232.96}{15.90}{15.11}{equation.3.7}%
}
\AFblock{957}{233.5}{252.667}{}
\AFblock{958}{252.667}{276.833}{}
\AFblock{959}{276.833}{302.167}{}
\AFblock{960}{302.167}{325.5}{%
  \AFanchor{300.12}{equation.5.16}%
}
\AFblock{961}{325.5}{376.0}{%
  \AFanchor{349.14}{equation.5.17}%
}
\AFblock{962}{376.0}{403.5}{%
  \AFbox{139.80}{398.43}{15.63}{17.57}{equation.5.5}%
  \AFbox{307.17}{394.99}{21.08}{11.37}{equation.5.16}%
}
\AFblock{963}{403.5}{430.0}{%
  \AFanchor{403.49}{equation.5.18}%
}
\AFblock{964}{430.0}{455.333}{}
\AFblock{965}{455.333}{478.167}{}
\AFblock{966}{478.167}{551.5}{%
  \AFanchor{519.35}{equation.5.19}%
  \AFbox{247.55}{490.53}{21.08}{11.37}{equation.5.12}%
}
\AFblock{967}{551.5}{572.0}{}
\AFblock{968}{572.0}{638.5}{%
  \AFanchor{569.19}{equation.5.20}%
  \AFanchor{602.74}{equation.5.21}%
  \AFbox{429.58}{588.67}{21.08}{11.37}{equation.5.15}%
}
\AFblock{969}{638.5}{660.1}{}
\AFjoin{7}
\AFblock{970}{69.567}{103.167}{%
  \put(89.28,-70.57){\vbox{\AForigin{125}}}%
  \AFbox{91.56}{96.56}{21.08}{11.37}{equation.5.16}%
}
\AFblock{971}{103.167}{144.167}{%
  \AFanchor{110.16}{equation.5.22}%
}
\AFblock{972}{144.167}{183.0}{}
\AFblock{973}{183.0}{207.667}{%
  \AFanchor{181.30}{equation.5.23}%
}
\AFblock{974}{207.667}{240.333}{%
  \AFbox{273.29}{238.84}{21.08}{11.37}{equation.5.23}%
}
\AFblock{975}{240.333}{272.0}{}
\AFblock{976}{272.0}{313.0}{%
  \AFanchor{278.54}{equation.5.24}%
}
\AFblock{977}{313.0}{332.167}{}
\AFblock{978}{332.167}{384.333}{%
  \AFbox{197.04}{344.03}{21.08}{11.37}{equation.5.23}%
  \AFbox{316.58}{344.45}{21.46}{11.81}{equation.5.13}%
  \AFbox{362.58}{344.03}{21.08}{11.37}{equation.5.17}%
}
\AFblock{979}{384.333}{482.333}{%
  \AFanchor{451.81}{equation.5.25}%
  \AFbox{105.55}{399.12}{15.63}{11.37}{equation.5.6}%
}
\AFblock{980}{482.333}{535.0}{}
\AFblock{981}{535.0}{592.1}{%
  \AFbox{145.18}{590.17}{21.08}{11.37}{equation.5.25}%
  \AFbox{227.90}{590.59}{15.63}{11.79}{equation.5.5}%
}
\AFjoin{7}
\AFblock{982}{70.233}{97.667}{%
  \put(89.28,-71.23){\vbox{\AForigin{126}}}%
  \AFbox{468.33}{83.44}{21.47}{11.93}{equation.5.13}%
}
\AFblock{983}{97.667}{130.167}{%
  \AFbox{435.67}{123.66}{21.08}{11.37}{af.123.3}%
}
\AFblock{984}{130.167}{157.0}{}
\AFblock{985}{157.0}{190.0}{}
\AFblock{986}{190.0}{222.167}{%
  \AFbox{136.75}{216.61}{21.08}{11.37}{equation.5.19}%
}
\AFblock{987}{222.167}{277.833}{%
  \AFanchor{237.73}{equation.5.26}%
}
\AFblock{988}{277.833}{298.0}{}
\AFblock{989}{298.0}{325.0}{}
\AFblock{990}{325.0}{356.333}{}
\AFblock{991}{356.333}{382.167}{%
  \AFanchor{355.76}{equation.5.27}%
}
\AFblock{992}{382.167}{432.833}{}
\AFblock{993}{432.833}{459.5}{}
\AFblock{994}{459.5}{494.833}{%
  \AFbox{105.69}{475.86}{21.08}{11.37}{equation.5.18}%
  \AFbox{153.44}{475.86}{21.08}{11.37}{equation.5.15}%
}
\AFblock{995}{494.833}{531.5}{}
\AFblock{996}{531.5}{604.1}{%
  \AFbox{115.38}{548.00}{21.08}{11.37}{equation.5.16}%
  \AFbox{183.10}{602.20}{21.08}{11.37}{equation.5.26}%
  \AFbox{293.07}{602.62}{21.08}{13.45}{equation.5.20}%
}
\AFjoin{12}
\AFblock{997}{70.233}{136.5}{%
  \put(89.28,-71.23){\vbox{\AForigin{127}}}%
  \AFbox{234.43}{101.99}{28.05}{9.43}{cite.DFL1}%
  \put(89.28,-70.67){\vbox{\AFheading{subsubsection}{5.1.4}{The mean value estimate and concentration of energy}}}%
}
\AFblock{998}{136.5}{176.5}{%
  \AFanchor{134.06}{equation.5.28}%
  \AFbox{427.35}{167.09}{21.08}{11.37}{equation.5.15}%
}
\AFblock{999}{176.5}{202.833}{%
  \AFanchor{176.38}{equation.5.29}%
}
\AFblock{1000}{202.833}{235.5}{%
  \AFbox{287.95}{234.71}{21.46}{13.49}{equation.5.20}%
}
\AFblock{1001}{235.5}{265.833}{}
\AFblock{1002}{265.833}{292.5}{}
\AFblock{1003}{292.5}{329.833}{}
\AFblock{1004}{329.833}{356.333}{%
  \AFanchor{329.63}{equation.5.30}%
}
\AFblock{1005}{356.333}{394.333}{}
\AFblock{1006}{394.333}{433.0}{}
\AFblock{1007}{433.0}{464.167}{}
\AFblock{1008}{464.167}{491.333}{}
\AFblock{1009}{491.333}{547.667}{%
  \AFbox{200.68}{503.67}{21.08}{11.37}{equation.5.30}%
}
\AFblock{1010}{547.667}{580.5}{%
  \AFbox{451.58}{577.80}{21.08}{11.37}{equation.5.29}%
}
\AFblock{1011}{580.5}{634.1}{%
  \AFbox{193.11}{618.44}{21.08}{11.37}{equation.5.26}%
}
\AFjoin{7}
\AFblock{1012}{69.567}{104.667}{%
  \put(89.28,-70.57){\vbox{\AForigin{128}}}%
  \AFbox{167.69}{83.33}{15.63}{11.71}{equation.5.2}%
}
\AFblock{1013}{104.667}{128.667}{}
\AFblock{1014}{128.667}{188.167}{%
  \AFanchor{153.75}{equation.5.31}%
}
\AFblock{1015}{188.167}{234.167}{%
  \AFbox{249.88}{203.38}{20.82}{11.93}{equation.5.28}%
  \AFbox{293.33}{202.95}{21.08}{11.37}{equation.5.31}%
}
\AFblock{1016}{234.167}{279.5}{%
  \AFanchor{254.20}{equation.5.32}%
}
\AFblock{1017}{279.5}{299.167}{}
\AFblock{1018}{299.167}{341.667}{}
\AFblock{1019}{341.667}{364.333}{%
  \AFbox{145.18}{358.96}{15.63}{11.37}{equation.5.3}%
}
\AFblock{1020}{364.333}{396.5}{%
  \AFanchor{361.89}{equation.5.33}%
}
\AFblock{1021}{396.5}{428.333}{}
\AFblock{1022}{428.333}{452.333}{}
\AFblock{1023}{452.333}{474.667}{}
\AFblock{1024}{474.667}{527.767}{%
  \AFanchor{584.42}{af.128.3}%
  \AFbox{222.10}{526.64}{15.63}{17.35}{equation.5.2}%
}

\setcounter{equation}{33}
\begingroup
\setlength{\emergencystretch}{2em}
\setlength{\abovedisplayskip}{11pt plus 3pt minus 6pt}
\setlength{\belowdisplayskip}{11pt plus 3pt minus 6pt}

\subsection{Convergence away from concentration points}\label{loc:sec:local}
We prove Theorem~\ref{intro:localcompact} with the following gauge
choice. Subsection~\ref{loc:sec:cut} treats the case without a fixed compact image.
\begin{theorem}\label{loc:thm:local}
Let $(A_n,u_n,k_n)$ be smooth local solutions as in Corollary \hyperlink{equation.5.33}{5.33}.
Let $Z$ consist of the atoms of $\gamma$ of mass at least $\hbar$
from Theorem \ref{loc:quantization}. Away from the circular arc and $Z$, a subsequence
converges smoothly on compact sets modulo gauge, including along
the matching line. The limit satisfies the framed matching condition.
Near each point of the diameter outside $Z$ one can take the
extended frames equal to $1$ and $A_n(\partial_s)=0$. In particular
$|F_{A_n}|$ is uniformly bounded on smaller such neighborhoods
times $\Sigma$.
\end{theorem}
\par
We use the local coordinates of Definition~\ref{cmp:def}. Thus
$A$ is anti-self-dual on $D^-\times\Sigma$, $u$ is $J$-holomorphic on $D^+$,
and $\Ubar(s,\vartheta)=u(-s,\vartheta)$. Write $\phi(\vartheta)=u(0,\vartheta)$. In a
representative chart, Lemma~\ref{cmp:extension} gives an extension of the matching frame to
the whole surface. In this frame the tangential connection on the matching line is
\begin{equation}\label{loc:eq:seam}
 B(\phi)+\Phi\,d\vartheta,\qquad F_{B(\phi)}=\mu(\phi)d\rho,\qquad m(\Phi)=\int_D\Phi\,d\rho=0.
\end{equation}
Here $D$ is the fixed disc in $\Sigma$ and $B(\phi)|_D=\mu(\phi)\rho$. Put $T_\phi=d_\phi B$
and use the invariant pairing. We will use Theorem \ref{loc:quantization}, Proposition \hyperlink{equation.5.7}{5.7}
and the estimates in the proof of Proposition \hyperlink{equation.5.20}{5.20}.
The conclusion over interior base points allows exclusion of the entire fiber at a
point of $Z$. Ordinary interior compactness can be used to retain more of that fiber.
The proof near the diameter occupies the rest of this subsection. In \cite[Section 4.3]{DFL1}
the corresponding argument uses a regularity theorem for the flat matching
condition. We give the regularity argument for the framed condition directly.

\subsubsection{A derivative estimate}
Write $D^-_a$ for a relative half-disc centered on the diameter. Use Theorem \ref{loc:quantization}
on subdiscs of $D^-_{2a}$, with $2a$ below the radius bound. If
$E_{2a}=\int_{D^-_{2a}} e$ is sufficiently small, then on $D^-_{3a/2}$,
\begin{equation}\label{loc:eq:M}
 M=\sup e\le C_1a^{-2}E_{2a}.
\end{equation}
In particular the image lies in a single chart there, after decreasing the energy
threshold. Constants denoted by $C_j$ or by $c,C'$ can be chosen uniformly on a
finite collection of relatively compact charts.

\begin{lemma}\label{loc:lem:cacc}
Under these assumptions,
\begin{equation}\label{loc:eq:cacc}
 \int_{D^-_a\times\Sigma}|\nabla_A F_A|^2+
 \int_{D^-_a}|\nabla d\Ubar|^2\le C_2 a^{-2} E_{2a}.
\end{equation}
\end{lemma}
\begin{proof}
Set $p=F_{\vartheta\Sigma}$, $h=*F_\beta$, $\beta=A|_\Sigma$,
$v=\partial_\vartheta\Ubar$ and $U=(p,v)$. Here and below $*$ on surface forms
is the Hodge star on $\Sigma$. For the current $j$ of (\hyperlink{equation.5.19}{5.19}) put
$G^2=\|\nabla_A F_A\|_{L^2(\Sigma)}^2+|\nabla d\Ubar|^2$.
Keeping the positive squares in (\hyperlink{equation.5.26}{5.26})--(\hyperlink{equation.5.27}{5.27}) gives
\[
 \operatorname{div}j\ge cG^2-C_3(1+M)e,\qquad
 |j|\le C_3\sqrt e\,G,\qquad |j_s|_{s=0}\le C_3(e+e^{3/2}).
\]
Indeed the first line of (\hyperlink{equation.5.26}{5.26}) controls both base derivatives of $U,h$,
and the surface integration by parts gives $\|\nabla_{\beta,\Sigma}(p,h)\|_2^2$.
Young's inequality absorbs the commutators and the cubic term using fractions
of these squares. The other first derivatives of the map are recovered by
$\partial_s\Ubar=Jv$, at cost $O(e^2)$ in the squared estimate.
Multiply by $\chi^2$ with $\chi=1$ on $D^-_a$, supported away from the circular
arc of $D^-_{3a/2}$ and $|d\chi|\le C_4/a$. Integration by parts and absorption give
\[
 \int\chi^2 G^2\le C_5\{(a^{-2}+1+M)E_{2a}+a(M+M^{3/2})\}.
\]
Now use \eqref{loc:eq:M} and $a\le1$. The same interior estimate holds on discs away
from the diameter, using the ordinary metric and omitting the boundary term.
\end{proof}

\subsubsection{Three first-order equations and a scalar equation}
Use the extended frame at $s=0$ and parallel transport along the $s$-segments
to trivialize the bundle. On a smaller rectangle $Q=(-a',0]\times I$ this gives
\begin{equation}\label{loc:eq:transport}
 A=\beta+\psi\,d\vartheta,\quad
 (\beta,\psi)|_{s=0}=(B(\phi),\Phi),\qquad \partial_s\beta=-*p,\quad
 \partial_s\psi=-h .
\end{equation}
The estimates below are local on successively smaller rectangles. Constants can
depend on their sizes and the bound for $e$. In an arbitrary gauge Bianchi and anti-self-duality give
\begin{equation}\label{loc:eq:first}
 \nabla_s h=d_\beta^*p,\qquad \nabla_\vartheta h=*d_\beta p,\qquad
 \nabla_s p+*\nabla_\vartheta p=d_\beta h .
\end{equation}
Here $\nabla$ includes the connection in the base directions. In the fixed product trivialization, write $d=d_\Sigma$ and denote the
three equations after moving the connection terms to the right by
\[
 \partial_s h=d^*p+C_1',\qquad
 \partial_\vartheta h=*dp+C_2',\qquad
 \partial_s p+*\partial_\vartheta p=dh+C_3'.
\]
The $C_i'$ are bilinear contractions of $A$ and $(p,h)$. In particular
$|C_i'|\le c|A||F_A|$. Since $d^*(-*q)=-*dq$ on one-forms, we obtain
\begin{equation}\label{loc:eq:h}
 (\partial_s^2+\partial_\vartheta^2-d^*d)h
 =\partial_s C_1'+\partial_\vartheta C_2'+d^*C_3',\qquad
 h|_{s=0}=\mu(\phi)*d\rho
\end{equation}
in the frame of \eqref{loc:eq:transport}. In another gauge the Dirichlet value is
conjugated by the extended matching frame. In particular, estimating one
derivative of $h$ requires only the products $A F_A$.

\subsubsection{The boundary condition for the curvature}
Use a smooth unitary frame of $T\cN$ with model fiber $V$ on the chart.
In this frame $\cJ=(*,-J_0)$ is constant. If $1<q<\infty$, put
\[
 X_q=L^q(\Sigma;\Lambda^1\otimes\gs)\oplus V,\qquad
 Y_q=V\oplus\{\xi\in W^{1,q}(\Sigma;\gs):m(\xi)=0\}.
\]
For $y$ in the chart let $R_y(w,\xi)=(T_yw-d_{B(y)}\xi,w)$ and
\begin{equation}\label{loc:eq:Dy}
 \Dcal_y:Y_q\oplus Y_q\longrightarrow X_q,\qquad
 \Dcal_y(a,b)=R_ya+\cJ R_yb .
\end{equation}
Proposition \hyperlink{equation.5.7}{5.7} gives an isomorphism for $q=2$. It also gives an isomorphism
for every $q$ above and for the pair of spaces obtained by replacing
$L^q,W^{1,q}$ by $C^\delta,C^{1,\delta}$, $0<\delta<1$. Indeed the differential
part is the elliptic operator $d\oplus *d$ on a pair of functions, with smooth
terms of order zero. The mean conditions and the remaining finite-dimensional
variables are finite-dimensional modifications. Elliptic regularity identifies
the kernels and cokernels in all these spaces with the smooth ones. The inverse
depends smoothly on $y$ by inversion of bounded isomorphisms.

Fix $y_*$ in the chart. The operator $S_y=\Dcal_{y_*}\Dcal_y^{-1}$ commutes
with $\cJ$, since $\cJ$ acts by $(a,b)\mapsto(-b,a)$ in \eqref{loc:eq:Dy}.
It takes $\cL_y=\operatorname{im}R_y$ onto $\cL_{y_*}$. By \eqref{loc:eq:seam},
\begin{equation}\label{loc:eq:real}
 U|_{s=0}=R_\phi(\dot\phi,\Phi),\qquad m(\Phi)=0 .
\end{equation}
Thus $W=S_{\Ubar}U$ takes boundary values in one fixed real subspace. Its equation
in the normal gauge has the form
\begin{equation}\label{loc:eq:cr}
 (\partial_s+\cJ\partial_\vartheta)W
 =S_{\Ubar}(d_\Sigma h+C'_3,0)+L\,U,\qquad
 \|L\|_{\mathcal B(X_q)}\le c|d\Ubar|.
\end{equation}
The last term includes the connection matrices of the unitary frame and the
derivative of $S$. This follows from \eqref{loc:eq:first} and differentiating
$\partial_s\Ubar=J(\Ubar)\partial_\vartheta\Ubar$.

For clarity, the $W^{1,q}$ estimate for \eqref{loc:eq:cr} is the usual scalar
estimate. Let $\tau$ be the bounded involution equal to $1$ on $\cL_{y_*}$
and $-1$ on $\cJ\cL_{y_*}$. Reflect $W$ by $\tau W(-s,\vartheta)$.
The traces agree and the right side reflects by $-\tau$ since
$\tau\cJ=-\cJ\tau$. Apply the interior Cauchy--Riemann estimate in the base
at each surface point, then integrate over $\Sigma$. This last step uses the
same exponent $q$ in both variables.

\subsubsection{Closing the estimates}\label{loc:sec:boost}
Kato's inequality, Lemma~\ref{loc:lem:cacc} and four-dimensional Sobolev embedding
give $|F_A|\in W^{1,2}$ and $F_A\in L^4$ with uniform bounds. In the normal
gauge, Lemma \ref{loc:boundparam} and \eqref{loc:eq:real} give
\[
 \|\Phi\|_{L^\infty(I;W^{1,2}(\Sigma))}\le c\sqrt M .
\]
Consequently $A(0)$ belongs to every finite $L^b(I\times\Sigma)$ uniformly.
By \eqref{loc:eq:transport}, $|A|\le |A(0)|+c\int_{-a'}^0 |F_A|\,ds$.
The integral belongs to $W^{1,2}(I\times\Sigma)$ by Kato and Minkowski.
The three-dimensional embedding gives $A\in L^6$. In particular the ordinary
first derivatives of $F_A$ belong to $L^2$.

We record the improvement step explicitly. Suppose $F_A\in W^{1,b}$, $A\in L^l$
and $F_A\in L^t$. If $1/q=1/l+1/t$ and $1<q<\infty$, then on a smaller rectangle
\begin{equation}\label{loc:eq:step}
            F_A\in W^{1,q}(Q\times\Sigma),\qquad v\in W^{1,q}(Q).
\end{equation}
Indeed $AF_A\in L^q$. The boundary value in \eqref{loc:eq:h} is uniformly Lipschitz
because $|d\Ubar|\le\sqrt M$. The local Dirichlet estimate for divergence data
gives $h\in W^{1,q}$. Here $h\in L^q$ already. Equation \eqref{loc:eq:cr} bounds
the base derivatives of $p,v$ in $L^q$, as $S^{\pm1}$ have bounded base derivatives.
Finally the first two equations of \eqref{loc:eq:first} and the usual estimate
\[
 \|p\|_{W^{1,q}(\Sigma)}\le c_q\big(\|dp\|_q+\|d^*p\|_q+\|p\|_q\big)
\]
bound the remaining surface derivatives after integration over the base.
The last summand retains the harmonic component.

After each step, \eqref{loc:eq:transport} improves the estimate on $A$ by
three-dimensional Sobolev embedding applied to $\int |F_A|\,ds$. Four-dimensional
embedding improves the estimate on $F_A$. The successive exponents are
\[
\begin{array}{c|c|c|c}
 b & l\ \text{for }A & t\ \text{for }F_A & q\ \text{in \eqref{loc:eq:step}}\\ \hline
 2 &6 &4 &12/5\\
 12/5&12&6&4\\
 4&12&12&6
\end{array}
\]
At $b=4$ the embeddings used here require only finite $t,l$.
We conclude that $p,h,v$ are uniformly $C^{0,\alpha}$ for $0<\alpha<1/3$.
In particular this gives a four-dimensional pointwise curvature bound.

\paragraph{Higher derivatives.}
Suppose $p,h,v$ are bounded in $C^{m,\alpha}$, jointly in their variables.
Then $\Ubar$ is bounded in $C^{m+1,\alpha}$. At the boundary recover $\Phi$
by applying $\Dcal_\phi^{-1}$ to $U$. For the top pure $\vartheta$ derivative use
the bounded map $L^q(\Sigma)\to W^{1,q}(\Sigma)\subset C^0(\Sigma)$ in the
function component, for any $q>2$, also on $\vartheta$-differences.
The equation $d_{B(\phi)}\Phi=T_\phi v-p$ gives the derivatives with a surface
direction. Thus $\Phi$ and, by \eqref{loc:eq:transport}, $A$ are $C^{m,\alpha}$.
The Dirichlet Schauder estimate in \eqref{loc:eq:h} now gives $h\in C^{m+1,\alpha}$.

For $0<\delta<\alpha/2$ the right side of \eqref{loc:eq:cr} is $C^{m,\delta}$ in
the base with values in $C^\delta(\Sigma)\oplus V$ with the indicated form
coefficients. This follows by taking differences in both sets of variables
and using \eqref{loc:eq:Dy}. To see the boundary Schauder estimate, write
$W=w_1+\cJ w_2$ with $w_i\in\cL_{y_*}$. Then $w_2=0$ on the diameter.
If the two components of the right side are $f_1,f_2$, then
$\Delta w_2=\partial_s f_2-\partial_\vartheta f_1$.
Apply scalar Dirichlet estimates after testing against any bounded real linear
functional, and use the first-order system for $w_1$. Taking the supremum over
unit functionals proves the required estimates for the smooth fields. This gives
the pure base derivatives of order $m+1$ of $p,v$. For $0\le i\le m$ apply
the surface Hodge estimate in H\"older spaces to $\partial_{\rm base}^i p$
using the first two equations of \eqref{loc:eq:first}. Their right sides are
$C^{0,\delta}$ in the base with values in $C^{m-i,\delta}(\Sigma)$.
Applying the same estimate to differences in the base gives all mixed
derivatives of order $m+1$. This proves the induction with exponent $\delta$.
Only finitely many steps are needed for each prescribed derivative.

\begin{proof}[Conclusion of the proof of Theorem~\ref{loc:thm:local}]
At a point outside $Z$, take a closed relative disc of limiting mass less than
$\hbar$. Theorem \ref{loc:quantization} bounds $e_n$ on a smaller disc. Shrink once more as needed
to use \eqref{loc:eq:M} and a single representative chart, passing to a subsequence
at the center. The preceding estimates and Arzel\`a--Ascoli give smooth
convergence on a smaller rectangle in the gauges \eqref{loc:eq:transport}.
Equation \eqref{loc:eq:seam} passes to the limit with frame $1$.
For two representative charts the gauge relating the representatives on the
surface is the identity on $D$. In the two normal gauges this transition
is independent of $s$ and is determined at $s=0$ by the representatives.
In other overlapping charts the transition equation $dg=gA'-Ag$ and compactness
of $\SU$ give subsequential smooth convergence of the transitions.
This defines the limit bundle and its matching frame. Ordinary interior
ASD and holomorphic compactness and a diagonal subsequence complete the proof.
\end{proof}

\subsection{Comparison of matching frames}\label{loc:sec:jump}
We use the pairing $\langle X,Y\rangle=-c\operatorname{tr}(XY)=2c(X,Y)_{\mathbb H}$
on imaginary quaternions and put $\mathfrak p=8\pi^2c$. In formulas
involving this normalization we use $C$ for an unspecified estimate constant.
We write $t$ for the coordinate $\vartheta$ on the matching line when using
polar coordinates in the base.
Consider a smooth solution on the punctured half-discs, with the entire surface
over the puncture omitted. Assume finite mixed energy and compact image as above.
Use the parallel transport $P_r(z)$ and frame comparison $H_r(z)$
of Theorem~\ref{intro:removal}. Identify $\SU$ with the unit
quaternions and take the mean in the ambient vector space,
\[
 \bar H_r=m(H_r)=\int_D H_r\,d\rho.
\]
Both $H_r$ and $\bar H_r$ are gauge invariant. Write
\[
 E(r)=\int_{D^-_r} e,\qquad
 a(r)^2=E(2r)-E(r/2),\qquad b(r)=E(2r)+r\sqrt{E(2r)} .
\]

\begin{proposition}\label{loc:prop:jump}
There is an element $H_0\in\SU$ with
\begin{equation}\label{loc:eq:jump}
 \|H_r-\bar H_r\|_{H^1(D)}\le C a(r),\qquad |\bar H_r-H_0|\le C b(r).
\end{equation}
For every cluster value $\phi_0$ of $u(0,r)$ as $r\downarrow0$, $H_0$ fixes $\phi_0$
under conjugation. Smooth extension of the triple modulo gauge requires $H_0=1$.
\end{proposition}
\begin{proof}
On the semicircle the mean value estimate on discs of radius $r/4$ gives
\begin{equation}\label{loc:eq:ann}
                 r\sup_{|w|=r}\sqrt{e(w)}\le C a(r)
\end{equation}
for small $r$. Write $\phi_\pm=u(0,\pm r)$, $\mu_\pm=\mu(\phi_\pm)$ and
$\Phi_{r,\pm}=\pm\Phi(\pm r)$. Angular parallel transport starting in the
extended positive frame gives
\begin{align}
 \|d_D H+\mu_-\rho H-H\mu_+\rho\|_2&\le C a(r),\label{loc:eq:Hd}\\
 \|\partial_r H+\Phi_{r,-}H-H\Phi_{r,+}\|_2&\le C a(r).\label{loc:eq:Hr}
\end{align}
In this gauge angular differentiation of the surface connection gives
$F_{\varphi\Sigma}$, and angular differentiation of the radial component gives
$-F_{r\varphi}$. Both are bounded in $L^2(\Sigma)$ by $Cr\sqrt e$.
The extended frames can be used in a common chart since
$\operatorname{dist}(\phi_-,\phi_+)\le Ca(r)$.

Writing $H=H_r$ and $w=H-\bar H_r$, the left hand side of \eqref{loc:eq:Hd} is the norm of
\[
 d_Dw+\rho(\mu_-w-w\mu_+)+\rho K,\qquad K=\mu_-\bar H_r-\bar H_r\mu_+ .
\]
This operator controls $\|w\|_{H^1(D)}+|K|$ uniformly when $m(w)=0$.
Indeed a normalized sequence with image tending to zero has a subsequence
converging in $L^2$ and in its constant component, hence in $H^1$ by the
equation. In the limiting kernel the radial derivative vanishes. A radially
constant $H^1$ function on the disc is constant, since a nonzero angular
derivative would have infinite energy at the center. The mean eliminates
that constant, and then $K=0$. This proves the first estimate.

Lemma \ref{loc:boundparam} gives $\|\Phi_{r,\pm}\|_{H^1(\Sigma)}\le Ca(r)/r$.
Averaging \eqref{loc:eq:Hr} cancels both terms involving $\bar H_r$ in place of $H$
because $m(\Phi_{r,\pm})=0$. Thus
\begin{equation}\label{loc:eq:Pprime}
             |\partial_r\bar H_r|\le C\big(a(r)+a(r)^2/r\big).
\end{equation}
The integral of $a(t)^2/t$ from $0$ to $r$ is at most
$(\log 4)E(2r)$ by Fubini. The other term costs at most $r\sqrt{E(2r)}$.
This proves the second estimate and the limit lies in $\SU$ by the first one.

Along a subsequence with $\phi_+\to \phi_0$ extend $H$ to $\Sigma$ using the two
extended matching frames. Then
\[
 \|d_\Sigma H+B(\phi_-)H-HB(\phi_+)\|_2\le Ca(r).
\]
Rellich compactness and this equation give subsequential strong $H^1(\Sigma)$
convergence to a $B(\phi_0)$-parallel gauge $H_*$ equal to $H_0$ on $D$.
Its value at $y$ centralizes the based holonomies. Finally a smooth connection
has transport tending to $1$ along shrinking semicircles in a smooth gauge,
and a smooth matching frame has a single limit.
\end{proof}

\begin{example}\label{loc:ex:jump}
In the zero-energy example following Theorem~\ref{intro:removal},
the jump at the trivial representation can be arbitrary. At an
irreducible flat point one can take $A=B(\phi)$, $u=\phi$ and
$k=1,-1$ on the two rays, giving $H_0=-1$. The sign matters for a single
$\SU$ frame continued through the puncture. These examples concern solutions
on a punctured domain. They do not exhibit a nontrivial jump as a limit of
smooth solutions on the full domain.
\end{example}

\subsubsection{An estimate independent of the distance to the divisor}
We turn to smooth solutions on a full patch. We also need estimates on
half-annuli in a punctured patch. No compact target subset enters the
constants in these estimates. Put $\ell=\log r_D$ on the surface disc,
$\varphi=2\pi\tau$, and write $f(\ell)$ for $f(e^\ell)$ in the definition of $\rho$ following \eqref{intro:matching-frame}.
Thus $\rho=f(\ell)d\varphi/(2\pi)$. The choice at the end of Subsection~\ref{cmp:quintuple} implies
\begin{equation}\label{loc:width}
 \int |v-\av_\nu v|^2\,d\nu\le\int_{-\infty}^0 |v'|^2\,d\ell,
 \qquad d\nu=f'(\ell)\,d\ell .
\end{equation}
It suffices that $\int f(1-f)\,d\ell\le 1$, for example if $f'$
is supported in a log-radius interval of length at most four.
Indeed write the variance as one half the average of
$|v(\ell)-v(\ell')|^2$ and use Cauchy--Schwarz and
$\frac12\iint|\ell-\ell'|\,d\nu(\ell)d\nu(\ell')=\int f(1-f)$.
For a gauge semicircle of radius $r$ centered at $z$ on the seam,
oriented from $+r$ to $-r$ relative to $z$, put
\[
 H_r=k_-\mathcal P_A(\gamma_r)k_+^{-1},\quad \bar H_r=m(H_r),\qquad
 q_r=r\int_{\gamma_r}\|F_{\mix}\|_{L^2(\Sigma)}^2\,d\ell_{\rm arc}.
\]
Here $F_{\mix}$ has one base and one surface leg. Write
$E_z(r)$ for the energy $E_r(z)$ of \eqref{cmp:localE}.
Let $M$ denote just the physical energy of $F_{\mix}$ on the
gauge half-disc times $D$.

\begin{theorem}[The frame estimate]\label{loc:main}
Assume \eqref{loc:width} and let the solution be smooth across the center. For every $\delta>0$, if $E_z(r)+q_r+r^2$
is sufficiently small, then
\begin{equation}\label{loc:mainest}
 |1-\bar H_r|_{\HH}\le
       \frac{M+\delta E_z(r)}{4\pi c}+C_\delta(q_r+r^2).
\end{equation}
In particular set $E=E_z(R)$, $Q=E_z(R)-E_z(R/4)$. For a selected
arc with $R/2<r<3R/4$ and $q_r\le C Q$, with $\phi_+$ the initial map value,
\begin{equation}\label{loc:sharp}
 2|\langle\mu(\phi_+),1-\bar H_r\rangle|
 \le (1+\delta)\frac{\lambda(\phi_+)}{\pi}E+C_\delta(Q+R^2).
\end{equation}
We pair with the imaginary part of a quaternion. The essential point is
that the coefficient of $E$ can be made strictly less than one on any
fixed compact subset of the open target.
\end{theorem}
\subsubsection{A Lipschitz map on the space of cap connections}
We work first with Euclidean quaternion norms. Let
$V=L^2(D,d\rho;\HH)$ be a right quaternionic Hilbert space,
$\langle v,w\rangle_V=\int\bar v w\,d\rho$. Take the usual
quaternionic Hilbert--Schmidt norm, in which a rank-one orthogonal
projection has norm one. The real Hilbert space $Y$ of self-adjoint
Hilbert--Schmidt operators has the kernel norm
$\|K\|^2=\iint|K(y,y')|^2d\rho(y)d\rho(y')$. Write $X$ for
$L^2(D;T^*D\otimes\operatorname{Im}\HH)$ in the surface metric.
For $\beta=k^*(\mu\rho)$, $|\mu|\le\pi$, define
\[
 w=k^{-1}\in V,\qquad T(\beta)=ww^*,\qquad
 (ww^*)v=w\langle w,v\rangle_V .
\]
A change of $k$ by a constant on the left does not change the
projection.

\begin{lemma}\label{loc:cap}
Assume \eqref{loc:width}. On these spatial traces $T$ is well defined and
$\Lip(T)\le1/\sqrt\pi$. It admits an extension $\widetilde T:X\to Y$
with the same bound, equivariant for all smooth cap gauges and
with kernel bounded by one almost everywhere.
\end{lemma}
\begin{proof}
For two traces let $H=k_1 k_2^{-1}$. Then
\begin{align*}
 \|T(\beta_1)-T(\beta_2)\|^2
 &=2(1-|m(H)|^2)=2\int_D|H-m(H)|^2\,d\rho,\\
 \|\beta_1-\beta_2\|_X^2
 &=\|dH+\rho(\mu_1 H-H\mu_2)\|_2^2.
\end{align*}
We claim the second line is at least $2\pi$ times the variance
of $H$. In conformal coordinates it is the integral against
$d\ell\,d\varphi$ of
\[
 |\partial_\ell H|^2+|\partial_\varphi H+f(\ell)S H|^2,
 \qquad S H=(\mu_1 H-H\mu_2)/(2\pi).
\]
The real skew operator $S$ has norm at most one. Complexify,
diagonalize it with eigenvalues $i\sigma$, and use Fourier modes
$e^{in\varphi}$. For $n\ne0$ a scalar coefficient $y$ satisfies
\[
 \int(|y'|^2+|n+\sigma f|^2|y|^2)\,d\ell
 \ge\int(|y'|^2+(1-f)^2|y|^2)\,d\ell
 \ge\int |y|^2f'\,d\ell .
\]
The last inequality follows by expanding
$|y'-(1-f)y|^2$ and integrating by parts. The endpoint terms
vanish since $f(0)=1$ and nonzero modes vanish at the center.
For $n=0$ use \eqref{loc:width} on the radial derivative alone.
Parseval gives the claim and the Lipschitz bound.

For clarity, equivariance of the extension matters here. On
the set $B\subset X$ of spatial traces, a gauge acts by an affine
isometry on $X$ and conjugation by multiplication on $V$ induces
a linear isometry on $Y$. The original map intertwines them.
Apply the explicit Hilbert space extension of
Azagra--Le Gruyer--Mudarra \cite[Theorem 2]{ALM} with $L=1/\sqrt\pi$.
Before imposing the kernel bound the extension is
$\nabla_Y(\operatorname{conv} g)(x,0)$, where
\[
 g(x,y)=\inf_{b\in B}\left\{(T(b),y)_Y+
       \tfrac L2(\|x-b\|^2+\|y\|^2)\right\}
       +\tfrac L2(\|x\|^2+\|y\|^2).
\]
For the two actions $x\mapsto Ux+a$, $y\mapsto Wy$, the function
$g(Ux+a,Wy)-g(x,y)$ is affine in $x$ and independent of $y$.
The convex envelope has the same transformation rule, so its
$Y$-gradient at $y=0$ is equivariant. Finally project pointwise
in the kernel onto the closed unit ball of $\HH$. This is
nonexpansive, commutes with the left and right unit multiplications,
preserves self-adjointness, and fixes the given projections.
\end{proof}

\begin{remark}
The numerical bound for the cap map is optimal on the closed model.
Take both moments equal to $\pi i$ and $H=\exp(\epsilon v)$ where
$v=y(\ell)(j\cos\varphi-k\sin\varphi)$ and $i,j,k$ are quaternion units.
Choose $y'= (1-f)y$, $y(0)=1$. Then $v$ is smooth at the center
and $\partial_\varphi v=-[i,v]/2$. At first order in $\epsilon$ this
is equality in the nonzero mode estimate. This observation concerns
the Lipschitz map, without asserting equality for a mixed solution.
\end{remark}

\subsubsection{A half-annulus estimate}\label{loc:sec:ann}
For $0<r_-<r_+$ with $\log(r_+/r_-)\ge 2$, use logarithmic polar
coordinates $(t,\varphi)$ on the gauge half-annulus, with
$e^t$ the radius and $0\le\varphi\le\pi$ from the positive to the
negative seam ray. In this half-annulus calculation $E$ denotes the full energy on
the pair of half-annuli alone and $M$ its mixed curvature part on
the cap. Put $q=q_{r_-}+q_{r_+}$ and
$U_r=\bar H_r/|\bar H_r|$ whenever defined.

\begin{proposition}\label{loc:ann}
Assume \eqref{loc:width}. If $E+q+r_+^2$ is sufficiently small,
the two $U_r$ are defined,
$1-|\bar H_r|\le C q_r$ at the endpoints, and
\begin{equation}\label{loc:annest}
 |U_{r_+}-U_{r_-}|
 \le \frac{M+\delta E}{4\pi c}+C_\delta(q+r_+^2).
\end{equation}
The constants are independent of the length of the rectangle.
\end{proposition}
\begin{proof}
\emph{Step 1. A gauge and a Hilbert space map.}
Arrange $A_\varphi=0$ and $A_t(t,0)=0$ by parallel transport
first along the positive ray, then on each semicircle. Write
$\beta$ for the spatial part on $D$. Since
$\partial_\varphi A_t=-F_{t\varphi}$, we have
\begin{equation}\label{loc:smallA}
 \|A_t\|_{L^2(dt\,d\varphi\,d\rho)}
    +\int\|A_t(t,\pi)\|_{L^2(d\rho)}\,dt
 \le C r_+\sqrt E .
\end{equation}
Indeed $\int e^{-2t}\|F_{t\varphi}\|_{L^2(D)}^2\,dt\,d\varphi$
is bounded by $C E$. Use Cauchy--Schwarz with
$\int e^{2t}dt\le r_+^2/2$ for the edge term. All constants
depending on the smooth density $d\rho$ occur in these errors.

Set $V_0=\widetilde T(\beta)$ on the rectangle. Denote by
$\mathcal E(V_0)$ the integral of $|\partial_t V_0|^2+
|\partial_\varphi V_0|^2$ with no factor of one half.
For $a=t,\varphi$,
\[
 \|\partial_a V_0+[A_a,V_0]\|_Y
                \le \pi^{-1/2}\|F_{aD}\|_X\quad\text{a.e.}
\]
Here $F_{aD}$ is the mixed component as a one-form on $D$.
To verify the inequality, compare neighboring slices after parallel
transport in the $a$ direction. The spatial derivative in this
comparison is $\partial_a\beta-d_\beta A_a=F_{aD}$. Equivariance
and Lipschitz continuity give the result by differentiation on lines.
Kernel clipping gives
$\|[A_a,V_0]\|_Y\le2\|A_a\|_{L^2(d\rho)}$.
Mixed energy is conformally invariant in the base, so
\begin{equation}\label{loc:V0}
 \sqrt{\mathcal E(V_0)}\le \sqrt{M/(2\pi c)}+C r_+\sqrt E .
\end{equation}
\emph{Step 2. Closing the two ends.}
Both long edges already consist of rank-one quaternionic projections
$ww^*$ with $w=k^{-1}$. On an end at radius $r$ the tangential
Dirichlet integral of $V_0$ is at most $Cq_r$ by the angular gauge.
The endpoint inner product is $\langle w_-,w_+\rangle_V=\bar H_r$.
Thus $2(1-|\bar H_r|^2)\le Cq_r$. Join the projections by the short
projective geodesic. Concretely take the great-circle segment from
$w_+$ to $w_-U_r$, whose inner product with $w_+$ is positive real.
This lift is horizontal and its squared length is $O(q_r)$.
The difference between the new and old end paths vanishes at the
two corners and has $H^1$ norm at most $C\sqrt{q_r}$. Add that
difference times a cutoff over a unit interval at the end. This
gives a map $V_1$ with boundary in the rank-one projections and
\begin{equation}\label{loc:V1}
 \sqrt{\mathcal E(V_1)}
        \le\sqrt{M/(2\pi c)}+C(r_+\sqrt E+\sqrt q).
\end{equation}

\emph{Step 3. A filling by rank-one projections.}
Let $V_2$ be the Hilbert-valued harmonic extension of the new
boundary loop. Its Dirichlet integral is at most $\mathcal E(V_1)$.
It is uniformly within $C\sqrt{\mathcal E(V_1)}$ of the rank-one
projections, independently of the aspect ratio. Indeed send any
interior point conformally to the center of the unit disc. The
harmonic value there is the mean of the boundary loop. By the
Fourier formula on the disc its boundary mean square distance from
this mean is at most the Dirichlet integral divided by $2\pi$.
At least one boundary value realizes this bound or better.

Project $V_2$ to its top quaternionic eigenline, writing $V_3$
for the resulting rank-one projector. Within distance $d<1/4$
of a rank-one projection the top eigenvalue is simple over
$\HH$ with gap at least $1-2d$. The differential of this
projection has operator norm, for the Hilbert--Schmidt norms on
source and target, at most
$(1-2d)^{-1}$. Indeed, in an eigenbasis it retains the two
off-diagonal blocks meeting the first line, dividing each entry
by the corresponding eigenvalue difference. This also follows
by differentiating the eigenprojection identity on that line
and its orthogonal complement. Thus
\begin{equation}\label{loc:V3}
 \mathcal E(V_3)\le(1+o(1))\mathcal E(V_1)
\end{equation}
as $E+q+r_+^2\to0$, without changing the boundary.

\emph{Step 4. Holonomy.}
On the tautological quaternionic line the connection form of a unit
lift $w$ is $w^*dw$. If $b_a=(1-ww^*)\partial_a w$,
its curvature and the projector derivative satisfy
\[
 |b_t^*b_\varphi-b_\varphi^*b_t|
 \le |b_t|^2+|b_\varphi|^2
 =\tfrac12\big(|\partial_t(ww^*)|_{\HS}^2+
                     |\partial_\varphi(ww^*)|_{\HS}^2\big).
\]
Consequently the distance of the boundary holonomy from $1$ is
at most $\mathcal E(V_3)/2$, by integrating curvature in a radial
gauge on the disc. This use of Stokes' estimate is valid for the
piecewise smooth boundary here. For example, transfer to the
disc and first take concentric circles of radius less than one.
The boundary loop on the disc is absolutely continuous, since the
map to the rectangle has integrable inverse-square-root derivative
at the four prevertices. Its Poisson averages converge uniformly
and in $W^{1,1}$ on circles to the loop. Smooth spectral projection
preserves this convergence, and parallel transport converges by
the ordinary differential equation in finitely many line charts.

On a long edge, the matching condition for $w=k^{-1}$ gives
$\langle w,\partial_t w+A_t w\rangle_V=0$, including the change
from seam coordinate to log radius. The displayed lifts are thus
horizontal on one edge and have total vertical speed at most
$C r_+\sqrt E$ on the other by \eqref{loc:smallA}. The horizontal
lifts on the ends give precisely the phases $U_r$ computed in
Step 2. Composing the four transports, or using bi-invariance of
the unit quaternion distance, gives
\[
 |U_{r_+}-U_{r_-}|\le \tfrac12\mathcal E(V_3)+C r_+\sqrt E .
\]
Combine \eqref{loc:V1} and \eqref{loc:V3}, use $M\le E$, and apply
Young's inequality. The terms proportional to energy are bounded by
$\delta E/(4\pi c)$ and the remaining terms are
bounded by $C_\delta(q+r_+^2)$, proving \eqref{loc:annest}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{loc:main}]
For a smooth solution let $r_-\downarrow0$.
Then $q_{r_-}\to0$ and $\bar H_{r_-}\to1$ by smoothness of $A,k$.
Use $|\bar H_r-U_r|=1-|\bar H_r|\le C q_r$ at $r=r_+$.
This gives \eqref{loc:mainest}. The indicated semicircle
encloses the half-disc of radius $R/4$ and is contained in
the one of radius $R$, with $q_r\le C Q$.
The factor from twice the physical pairing is $4c\lambda(\phi_+)$,
which gives \eqref{loc:sharp}.
\end{proof}

\subsection{Removal of singularities in the open extended moduli space}\label{loc:sec:period}
We continue to assume that the image of the punctured map lies in
a compact subset of $\cN(\Sigma)$. We distinguish extension of the
connection and map from extension of the original matching frame.
For the normalization of Subsection~\ref{loc:sec:jump} the Chern--Weil
period lattice is $\Lambda_{\rm CW}=\per\mathbb Z$.
We take $d\,\operatorname{cs}(A)=\langle F_A\wedge F_A\rangle$.
We use the full mixed energy \eqref{cmp:localE}, with no factor $1/2$.

\begin{proposition}\label{loc:prop:period}
Every atom at a matching point in Theorem~\ref{loc:thm:local} has mass in
$\Lambda_{\rm CW}$. For a punctured solution as in Proposition~\ref{loc:prop:jump}
with $H_0=1$ one has, for all sufficiently small $r$,
\begin{equation}\label{loc:eq:predecay}
 E(r)\le 2|\langle\mu_+,1-\bar H_r\rangle|+C'\big(a(r)^2+b(r)^2\big).
\end{equation}
In this formula the pairing with a quaternion uses its imaginary part.
\end{proposition}

\begin{proof}
We describe the Chern--Simons class of a small circle, following the
arc construction of \cite[Section 4.2.2]{DFL1}. Use the angular orientation
from $+r$ to $-r$ on the gauge side and return along the map side. The
connection on $S^1\times\Sigma$ is obtained by concatenating the following pieces.
\begin{enumerate}
\item the restriction of $A$ in angular temporal gauge starting in the
extended frame at $+r$, ending at the surface connection $H^*B(\phi_-)$,
\item $G^*B(\phi_-)$ on an inserted interval times $\Sigma$, where $G$ goes
from the extended $H$ to $1$ and the pullback includes the interval component,
\item $B(u)$ on the map arc, with zero angular component.
\end{enumerate}
Here $H$ denotes the extended comparison on $\Sigma$. Such an interpolation
exists since every map $\Sigma\to\SU$ is null-homotopic. Write $\mathcal C(r)$
for the Chern--Simons class modulo $\Lambda_{\rm CW}$. This description just
chooses a trivialization for the bundle glued using the matching frames. Changing
the interpolation changes the real representative by a period. Tangential
traces agree at the joins. One may make the circle parametrizations constant
near the joins by a degree-one reparametrization on each piece.

\paragraph{The filling identity.}
For a half-annulus on the map side choose smooth representatives of the family
over that half-annulus, standard on $D$. This is possible by trivializing the
pullback family over the contractible base relative to the fixed disc.
Give it a connection $B(u)+\Psi\,d\vartheta$, extending the seam value $\Phi$
with $m(\Psi)=0$. Such an extension is obtained by an ordinary collar
extension and a cutoff. If representatives change, their gauge is $1$ on
$D$. Thus their parameter derivatives contribute only $d_B$ of functions
vanishing on $D$. By \eqref{cmp:identities} and integration by parts,
\[
 \int_\Sigma\langle F\wedge F\rangle
  =2\{\langle\mu,\partial_s m(\Psi)\rangle
       -\Omega(\partial_s B,\partial_\vartheta B-d_B\Psi)\}\,ds\wedge d\vartheta
  =-2u^*\omega .
\]
On a circle, adding or removing an angular component of mean zero leaves
the class unchanged, by the variation formula $2\int\langle\delta A\wedge F\rangle$
and $F_B=\mu\,d\rho$. This observation also accounts for chart changes on
the map arc. The tangential connections on the seam agree in the extended
frames. Gluing the two sides and using anti-self-duality and holomorphicity
therefore gives
\begin{equation}\label{loc:eq:class}
 \mathcal C(r)-\mathcal C(\epsilon)
       \equiv -E(r)+E(\epsilon)\pmod{\Lambda_{\rm CW}}.
\end{equation}
Equivalently one can apply transgression on both sides in a common
trivialization, since the traces of the Chern--Simons forms on the seam
then cancel. For a smooth solution on the full disc the filling gives
$\mathcal C(r)\equiv-E(r)$ directly.

\paragraph{Small interpolations.}
We recall the elementary local extension used below. If $h:\Sigma\to\SU$
is smooth and $\|h-1\|_{H^1}$ is small, there is a path $G$ from $h$ to $1$
satisfying
\begin{equation}\label{loc:eq:extension}
              \|G-1\|_{W^{1,3}([0,1]\times\Sigma)}
                    \le c\|h-1\|_{H^1(\Sigma)} .
\end{equation}
For details, smooth $h$ in the surface variables at scale $t$ using
nonnegative local convolution kernels and a partition of unity, normalized
to preserve constants. Cut the extension of $h-1$ off at a fixed small
positive scale. This linear extension is bounded $H^1\to H^{3/2}$ on
the cylinder. In a flat chart the estimate for a smooth even mollifier
follows by extending to both signs of $t$ and taking the tangential Fourier
transform. For $|\xi|\ge1$ the profile is $\widehat\chi(t\xi)$, whose squared
$H^{3/2}$ contribution with weight $(1+|\xi|^2+|\tau|^2)^{3/2}$ after
Fourier transform in $t$ is $O(|\xi|^2)$ by scaling. Low frequencies and
the fixed cutoffs are bounded. One may localize the input by cutoffs equal
to one on the averaging balls. Sobolev embedding gives $W^{1,3}$.
Before the fixed cutoff the squared distance of an average from the unit
sphere is bounded by its variance, at most $c\|dh\|_2^2$ by the scaled
Poincar\'e inequality on each averaging ball. At the cutoff scale the
averages are uniformly close to $1$ by the $L^2$ bound. Radial projection
to the unit sphere is therefore uniformly Lipschitz on these values and
gives \eqref{loc:eq:extension}. This argument requires no uniform closeness of
the original trace to $1$.

\paragraph{Estimation of the class.}
Use the reference connection $B_+=B(\phi_+)$ pulled back to the circle product.
Its Chern--Simons integral vanishes. For the assembled connection $\mathcal B$
put $c=\mathcal B-B_+$. The relative integral is
\begin{equation}\label{loc:eq:relative}
 \int_{S^1\times\Sigma}\left\{
  \langle c\wedge(F_{\mathcal B}+F_{B_+})\rangle
                 -\tfrac13\langle c\wedge(c\wedge c)\rangle\right\}
\end{equation}
with $F_B=dB+B\wedge B$. On the two arcs $c$ has only surface components.
Its surface $L^2$ norm and that of its angular derivative are $O(a(r))$
by \eqref{loc:eq:ann}, starting from the common value $B_+$.
Thus both arc integrals are $O(a(r)^2)$.

If $H_0=1$, the extended $H$ satisfies
$\|H-1\|_{H^1(\Sigma)}\le C'(a+b)$. Indeed
$\|d_{B_+}(H-1)\|_2\le C'a$, and the missing constant is controlled by
$m(H-1)$ as in Lemma \ref{loc:boundparam}, applied also to the real component.
Use \eqref{loc:eq:extension} on the inserted interval. There
$\|c\|_3\le C'(a+b)$ and $F_{\mathcal B}=G^{-1}\mu_-G\,d\rho$.
Only $G^{-1}\partial_t G$ pairs with the surface curvatures.
Replacing this by $\partial_t G$ and replacing $G^{-1}\mu_-G$ by $\mu_+$
costs $O((a+b)^2)$ by H\"older's inequality. The integral on this piece is
therefore
\[
              2\langle\mu_+,1-\bar H_r\rangle+O((a+b)^2).
\]
This representative tends to zero. Taking $\epsilon\downarrow0$ in
\eqref{loc:eq:class} and using discreteness of the periods proves
\eqref{loc:eq:predecay}.

\paragraph{A general jump.}
It suffices to show that $\mathcal C(r_j)$ tends to zero modulo periods along
some $r_j\downarrow0$. Choose a cluster value $\phi_0$ and use the strong
$H^1$ convergence $H_{r_j}\to H_*$ in Proposition~\ref{loc:prop:jump}.
First connect $H_{r_j}$ to $H_*$ using \eqref{loc:eq:extension} on the quotient.
The integral on this segment tends to zero, since $H_*^*B(\phi_0)=B(\phi_0)$
and its interval derivative is zero. To finish, if $H_*$ is central it is
constant, and we use a surface-independent path to $1$. In the limit the
connection on this segment is a gauge transform of $B(\phi_0)$ by a path
depending on one variable. Its Chern--Simons integral is zero by the gauge
transformation formula, since the cubic gauge term and the tangential
endpoint terms vanish. The relative transgression gives the same result
because the endpoint connections agree with the reference in the limit.
If $H_*$ is noncentral, the based holonomies lie in a common torus, so
$\mu(\phi_0)=0$. The centralizer of these holonomies is connected, and a path
of parallel gauges joins $H_*$ to $1$. At the limit the surface component
is constant along this path and the surface curvature is zero. The relative
integral again vanishes. This proves $\mathcal C(r)\equiv-E(r)$ for the
punctured solution by \eqref{loc:eq:class}.

For an isolated concentration point take a fixed sufficiently small circle with no other
concentration in the closed disc. Smooth convergence on the circle gives
convergence of the classes. The limiting map arc and all sufficiently late map arcs lie in a common representative chart by \eqref{loc:eq:ann} for the limit and smooth convergence on the arc. The endpoint comparisons converge smoothly
and the interpolations can be chosen to converge by using a short exponential
path for the difference. The energy inside converges to the energy of the
punctured limit plus the atom, since the circle has no mass. Subtract the
two filling identities to get the asserted period.
\end{proof}

\subsubsection{Power decay at a central jump}
\begin{proposition}\label{loc:centralpower}
If $H_0=1$ or $-1$, then $E(r)\le C r^{2\beta}$ for some $\beta>0$.
\end{proposition}
\begin{proof}
We can change the frame on the negative ray by the constant central sign.
This leaves the equations and energy unchanged and reduces the calculation to
$H_0=1$. Apply Proposition~\ref{loc:ann} with outer radius $r$ and let the
inner radius tend to zero. By \eqref{loc:eq:ann} its angular energy tends to
zero and $q_r\le C a(r)^2$. Since $1-|\bar H_r|\le C q_r$ and $U_{r_-}\to1$ by
Proposition~\ref{loc:prop:jump}, the triangle inequality gives
\[
 |1-\bar H_r|\le\frac{1+\delta}{4\pi c}E(r)+C_\delta(a(r)^2+r^2).
\]
In \eqref{loc:eq:predecay} the coefficient of $E(r)$ on the right
is therefore at most $(1+\delta)\sup\lambda/\pi<1$ for a fixed
sufficiently small $\delta$. Absorb it. Since
$b(r)^2\le 2(E(2r)+r^2)E(2r)$, shrinking the disc gives
\[
 E(r/2)\le C(E(2r)-E(r/2))+\tfrac12 E(2r)+Cr^2 .
\]
Moving the term $CE(r/2)$ to the left gives a contraction from
$2r$ to $r/2$. Iteration proves the assertion.
\end{proof}

\subsubsection{Power decay at a noncentral jump}
\begin{proposition}\label{loc:prop:noncentral}
Suppose a smooth punctured local solution has finite mixed energy,
image in a compact subset of $\cN(\Sigma)$, and noncentral jump $g=H_0$.

Then for some $\beta>0$,
\[
 E(r)=O(r^{2\beta}).
\]
The map has a continuous limit $\phi_0$ fixed by $g$, with $\mu(\phi_0)=0$.
In a gauge on the complement of the punctured fiber $A$ extends as a $W^{1,p}$
connection for some $p>2$. In this gauge the two matching frames on
$D$ have continuous one-sided limits satisfying
\[
                         k_-(0,\cdot)=g\,k_+(0,\cdot) .
\]
\end{proposition}

\begin{proof}
Let $E(r)$ be the mixed energy inside base radius $r$, write
$\phi_\pm=u(0,\pm r)$ and let $H$ be the comparison on $\Sigma$ using
the extended frames of Lemma~\ref{cmp:extension}. Put
\[
 a^2=E(2r)-E(r/2),\qquad b=E(2r)+r\sqrt{E(2r)} .
\]

By Proposition~\ref{loc:prop:jump} and its proof we have, with
$B_\pm=B(\phi_\pm)$ in a common representative chart,
\begin{align}
 \dist(\phi_+,\phi_-)+\|dH+B_-H-HB_+\|_{L^2(\Sigma)}&\le Ca,
 \label{loc:eq:seamest}\\
                         |m(H)-g|&\le Cb .\label{loc:eq:avgest}
\end{align}
\paragraph{Distance to the fixed set.}
Let $F=\Fix(g)\subset\cN(\Sigma)$. In the holonomy coordinates of
(\ref{ext:coordinates}) it is the product of $2\operatorname{genus}(\Sigma)$
copies of the centralizer torus of $g$. Thus $\mu|_F=0$. Every cluster
value of $\phi_+$ lies in $F$ by \eqref{loc:eq:seamest}--\eqref{loc:eq:avgest}.
The limiting comparison is parallel on $\Sigma$ with value $g$ on $D$.
We claim
\begin{equation}\label{loc:eq:dist}
                   \delta=\dist(\phi_+,F)\le C_g(a+b).
\end{equation}
Take a nearest point $y\in F$ in an invariant tubular neighborhood.
For $B_y=B(y)$ let $G_y$ be the $B_y$-parallel gauge equal to $g$ on
$D$. It exists because $g$ commutes with the holonomies of $B_y$ and
varies smoothly in the representative chart. The estimate for
$d_{B_y}$ with an average added to control its kernel gives
\begin{equation}\label{loc:eq:W}
                  \|H-G_y\|_{H^1(\Sigma)}\le C(a+b+\delta).
\end{equation}
Indeed $\|d_{B_y}(H-G_y)\|_2\le C(a+\delta)$ by \eqref{loc:eq:seamest}
and the mean is $O(b)$. The estimate follows by compactness, since
a parallel section of mean zero vanishes on $D$ and hence everywhere.

If \eqref{loc:eq:dist} failed, along a sequence we would have $a+b=o(\delta)$.
Pass to a subsequence with $y\to y_0$ and
$\exp_y^{-1}(\phi_+)/\delta\to v$ a unit normal to $F$ at $y_0$.
The same limit holds with $\phi_-$ in place of $\phi_+$. Let
$\xi$ be a weak $H^1$ limit of $(H-G_y)G_y^{-1}/\delta$.
This limit is Lie algebra valued, by unitarity and the $L^4$ bound on
the rescaled differences. It has mean zero. Dividing
\eqref{loc:eq:seamest} by $\delta$ and passing to the limit gives
\begin{equation}\label{loc:eq:lin}
 d_{B(y_0)}\xi+T_{y_0}v-\Ad_{G_{y_0}}(T_{y_0}v)=0,\qquad T_y=d_y B.
\end{equation}
The equation implies smoothness of $\xi$. On $D$, $B(y_0)=0$ and
$T_{y_0}v=d\mu_{y_0}(v)\rho$, so $\xi$ is radially constant, hence zero
by its mean. Taking the derivative of the based holonomies in
\eqref{loc:eq:lin} now gives $v=g_*v$. Indeed the exact term is a based
infinitesimal gauge transformation and conjugating by a parallel gauge
acts on the based holonomies by conjugating at the basepoint. The
fixed tangent space is $T_{y_0}F$, contradicting normality. This proves
\eqref{loc:eq:dist}.

\paragraph{The term from the noncentral jump.}
Set $\eta=a+b$ and use $B_y$ as reference on the circle product.
We recall the transgression construction of Proposition~\ref{loc:prop:period}.
Concatenate the gauge arc in angular temporal gauge, an interval with
connection $G^*B_-$ for a path from $H$ to $I$, and the map arc with
surface connection $B(u)$ and zero angular component. For the assembled
connection $\mathcal B$ and $c_1=\mathcal B-B_y$, the relative integral is
\begin{equation}\label{loc:eq:trans}
 \mathcal T(r)=\int_{S^1\times\Sigma}
    \left\{\langle c_1\wedge F_{\mathcal B}\rangle
         -\tfrac13\langle c_1\wedge(c_1\wedge c_1)\rangle\right\}.
\end{equation}
Here $B_y$ is flat. The classes of these integrals at $r$ and $r'$ differ
by $-E(r)+E(r')$ modulo $\mathfrak p\mathbb Z$. This follows by filling
the annulus with the gauge connection and the family on the map side
$B(u)+\Psi\,d\vartheta$ matching the tangential traces, with $m(\Psi)=0$.
As in \eqref{cmp:identities}, integrating the Chern--Weil form on the surface
gives $-2u^*\omega$ on the map side. Changes of interpolation on the
circle contribute periods.

We show that $\mathcal T(r)$ admits a representative of size $O_g(\eta^2)$.
On the two arcs $c_1$ has only surface components, of $L^2(\Sigma)$
size $O_g(\eta)$ by \eqref{loc:eq:dist} and \eqref{loc:eq:seamest}. The angular
derivatives have size $O(a)$, which gives the bound on the arcs.
On the inserted interval first join $H$ to $G_y$. By \eqref{loc:eq:W}
and the small-extension estimate \eqref{loc:eq:extension} the path can be taken
$O_g(\eta)$ close to $G_y$ in $W^{1,3}$ on the cylinder. This estimate
uses an $H^1$-small trace for $G_y^{-1}H-I$, extension by mollification
at the normal scale, and projection back to the unit quaternions.
Here $\|c_1\|_3=O_g(\eta)$ and $F_{\mathcal B}=G^{-1}\mu_-G\,d\rho$
has size $O_g(\eta)$ since $\mu(y)=0$. Thus this part contributes
$O_g(\eta^2)$.

For the second part take $X\in\mathfrak{su}(2)$ in the Lie algebra of
the centralizer torus with $\exp X=g$, extend it $B_y$-parallel to $X_y$,
and use $G(t)=\exp((1-t)X_y)$ for $0\le t\le1$. The surface part of
$c_1$ is now $O_g(\eta)$, while its interval part is $-X_y\,dt$.
The cubic term is quadratic in the surface part. The other term is
$-\langle X,\mu_-\rangle$, since $X_y=X$ on $D$. The Hamiltonian
$\langle X,\mu\rangle$ vanishes on $F$ and its differential vanishes
there as well, since the entire torus fixes $F$. Consequently this term
is $O_g(\eta^2)$ too. This is the extra cancellation for a noncentral jump.

The representative tends to zero. Taking $r'\downarrow0$ in the annular
identity and using discreteness of the periods gives
\[
 E(r)\le C_g(a^2+b^2).
\]
Since $b^2\le 2(E(2r)+r^2)E(2r)$, for small $r$ we get
\[
 E(r/2)\le C_g(E(2r)-E(r/2))+\tfrac12 E(2r).
\]
Thus $E(r/2)\le q E(2r)$ for some $q<1$, proving power decay.

\paragraph{The two traces.}
The mean value inequality now gives
$\|F_A\|_{L^2(\Sigma)}+|du|\le Cr^{\beta-1}$ at base radius $r$, with
$0<\beta<1$ after decreasing the exponent. Integration gives a continuous
limit for $u$. At interior points on the gauge side at distance $d_0$ from
the diameter, the ordinary ASD interior estimate on the four-ball of
radius $d_0/2$ gives $|F_A|\le C d_0^{-2} r^\beta$.
These bounds give the weak extension of the connection by
\cite[Theorem~5.3(ii)]{W}, with $2<p<\min(5/2,4/(2-\beta))$.
The extended connection belongs to $C^0_{\rm base}L^p_\Sigma$ by
two-dimensional Morrey embedding. In this gauge the frame satisfies
on the punctured diameter
\[
  \partial_\vartheta k=kA_\vartheta-\Phi_D k,\qquad
  d_D k=k A|_D-\mu(\phi)\rho k .
\]
The first derivative is integrable in $\vartheta$ with values in $L^p(D)$
by $\|\Phi_D\|_{H^1(D)}\le C|\vartheta|^{\beta-1}$ and the trace of $A$.
The second equation bounds $k$ uniformly in $W^{1,p}(D)$. Thus the
one-sided limits exist in $C^0(D)$ by compact embedding. Since transport
on shrinking semicircles tends to $I$ in $L^p(D)$, their ratio is $g$
by \eqref{loc:eq:jump}.
\end{proof}

\subsubsection{Smooth removal and the central sign}\label{loc:sec:weak}
\begin{theorem}\label{loc:thm:removal}
A finite-energy punctured solution with image in a compact subset
of $\cN(\Sigma)$ extends smoothly as a framed triple modulo gauge
if and only if $H_0=1$. When $H_0=-1$, changing the sign of
one of the two frames gives a smoothly removable triple.
\end{theorem}

Proposition~\ref{loc:prop:jump} gives the convergence in
Theorem~\ref{intro:removal} and the necessity of $H_0=1$.
For the converse use Proposition~\ref{loc:centralpower}. We first
work in a weak gauge across the fiber.
\subsubsection{A weak gauge and a trace for the frame}
Decrease $\beta$ so that $0<\beta<1$. By \eqref{loc:eq:ann} we have
$\|F_A\|_{L^2(\Sigma)}+|d\Ubar|\le C'r^{\beta-1}$ at base radius $r$.
Hence $\Ubar$ extends continuously, as is seen by integration on radii and
semicircles. Work in a single representative chart. At a point of the gauge
arc whose distance to the diameter is $d_0>0$, apply the ordinary interior
small-energy estimate for ASD connections on a four-ball of radius $d_0/2$.
This gives $|F_A|\le C'd_0^{-2}r^\beta$, verifying the two hypotheses of
\cite[Theorem~5.3(ii)]{W} as in \cite[Corollary 4.47]{DFL1}.
The connection therefore extends in a gauge of class $W^{2,p_0}_{\rm loc}$
off the punctured fiber as a $W^{1,p_0}$ connection on the full product, where
\[
          2<p_0<\min\{5/2,\,4/(2-\beta)\}.
\]
We use only the assertion for connections in that theorem. In particular
the framed boundary condition still needs to be proved across the puncture.
We have $\Ubar\in W^{1,p_0}$ as well. Put
$\sigma=1-1/p_0$, $l=4p_0/(4-p_0)>4$. In this gauge $A\in L^l$ and
$A\in C^0_{\rm base}L^{p_0}_\Sigma$ by two-dimensional Morrey embedding.
The latter also follows by applying the scalar estimate on the base at
each surface point and integrating.

Write $k$ now for the extended frame on the two rays in this gauge. With
$\beta_\vartheta$ the surface connection on the diameter and $\psi=A_\vartheta$,
we have there
\begin{equation}\label{loc:eq:framesob}
 d_\Sigma k=k\beta_\vartheta-B(\phi)k,\qquad
 \partial_\vartheta k=k\psi-\Phi k .
\end{equation}
Since $\|\Phi\|_{H^1(\Sigma)}\le C'|\vartheta|^{\beta-1}$, the second equation
gives $\partial_\vartheta k\in L^{b_0}_\vartheta L^{p_0}_\Sigma$ on the rays for
some $p_0/2<b_0<\min\{p_0,1/(1-\beta)\}$. The two $L^{p_0}$ limits of $k$
agree on $D$. Indeed transport tends to $1$ in $L^{p_0}(D)$ since the arc
length is $\pi r$ and the $L^{p_0}_\Sigma$ norm of $A$ is bounded uniformly
in the base. Use $H_0=1$ and \eqref{loc:eq:jump}. On the whole surface the two
limits solve the same first equation in \eqref{loc:eq:framesob}. This follows by
boundedness of $k$, continuity of $\beta_\vartheta$ in $L^{p_0}$ and passage to
the limit in distributions. Their difference has constant norm by this equation,
so they agree everywhere.

We claim that
\begin{equation}\label{loc:eq:ktrace}
                 k\in W^{\sigma,p_0}(I;W^{1,p_0}(\Sigma)).
\end{equation}
First $k\in W^{1,b_0}(I;L^{p_0}(\Sigma))$, with no jump term.
It thus belongs to $W^{\sigma,p_0}(I;L^{p_0}(\Sigma))$. For example, the
$L^{p_0}_\vartheta$ norm of a difference over length $h$ is bounded by a
constant times $|h|^{1+1/p_0-1/b_0}$ by Young's inequality, and this exponent
is greater than $\sigma$. The traces $\beta_\vartheta,\phi$ have the corresponding
$W^{\sigma,p_0}$ bounds in $\vartheta$ by the trace theorem (or by taking
two-dimensional traces at each surface point). In the difference of the
first equations in \eqref{loc:eq:framesob} the only additional term to estimate
is bounded by $C'\|k(\vartheta)-k(\vartheta')\|_\infty$. Use
\[
 \|w\|_\infty\le\epsilon\|w\|_{W^{1,p_0}(\Sigma)}
                               +C_\epsilon\|w\|_{p_0}
\]
and absorb before taking the fractional seminorm. This proves \eqref{loc:eq:ktrace}.

Extend $k$ to $K\in W^{1,p_0}(Q;W^{1,p_0}(\Sigma))$ with values in $\SU$.
For example apply a scalar trace extension in the base variables, commuting
with surface derivatives. By Morrey embedding in the base with values in
$W^{1,p_0}(\Sigma)\subset C^0(\Sigma)$, the extension is uniformly close
to the group on a thinner collar. Normalize in the quaternions there.
The Sobolev algebra property on the surface justifies this composition.
We use $K$ only as a change of variables in the curvature equation.

\subsubsection{Improvement to bounded fiberwise energy}\label{loc:sec:weakboost}
In this subsection $p$ continues to denote the curvature component.
Suppose $F_A\in L^b(Q\times\Sigma)$ and $v\in L^b(Q)$ with $p_0\le b\le4$.
Initially take $b=p_0$. Define
\begin{equation}\label{loc:eq:weakexpo}
       \frac1q=\frac1l+\frac1b,\qquad 1<q\le p_0.
\end{equation}
We prove $F_A\in W^{1,q}$ and $v\in W^{1,q}$ on a smaller rectangle.

First $h$ satisfies \eqref{loc:eq:h} with Dirichlet value
$k^{-1}\mu(\phi)k*d\rho$, extended by $K^{-1}\mu(\Ubar)K*d\rho$ in $W^{1,p_0}$.
The product terms $C_i'$ are in $L^q$. To justify the equation at the
missing fiber, subtract the extension and test the Dirichlet equation
by smooth functions vanishing on $s=0$, putting both derivatives of the
Laplacian on the test function. Cut out a base disc of radius $\epsilon$.
On the annulus of the cutoff the test function is $O(\epsilon)$, so the
second-order cutoff error is bounded by $C'\epsilon^{-1}$ times the
$L^1$ norm of the unknown there. This tends to zero by $L^2$ integrability
and the $O(\epsilon^2)$ volume. The remaining divergence terms cost just
their $L^1$ mass there. This proves the Dirichlet identity across the fiber.
Odd reflection of the zero-boundary unknown and the interior divergence
estimate, or the Dirichlet estimate by transposition, give $h\in W^{1,q}$.
The first two equations in \eqref{loc:eq:first} now give $\nabla_\Sigma p\in L^q$
in the fixed trivialization by the surface Hodge estimate.

Set $W=S_{\Ubar}(\Ad_K p,v)$ in the unitary coordinates of Subsection~\ref{loc:sec:local}.
The boundary trace off the puncture is in the fixed real space, and the
equation has the form
\begin{equation}\label{loc:eq:weakcr}
 (\partial_s+\cJ\partial_\vartheta)W=f+L W,\qquad
 f\in L^q(Q;X_q),\qquad \|L\|_{\mathcal B(X_q)}\in L^{p_0}(Q).
\end{equation}
Here $d_\Sigma h$ and $AF_A$ enter $f$. The derivatives of $S$, of the
unitary frame and of $K$ give $L$, using $W^{1,p_0}(\Sigma)\subset L^\infty$.
The derivative of the map component contributes a coefficient bounded by
$C'|d\Ubar|$. This use of an operator on $X_q$ keeps the two-dimensional
integrability of the coefficient. Reflect as for \eqref{loc:eq:cr}.
Off the puncture the traces used in reflection follow from the original
smooth solution and the local $W^{2,p_0}$ gauge. The reflected equation
holds across the puncture by the same cutoff argument, now with a
first-order error bounded by $C'\|W\|_{L^2(\mathrm{annulus};X_2)}$.
The right side is locally integrable since $1/p_0+1/b<1$.

For precision, one cannot immediately assume $LW\in L^q$. Initially
$W\in L^b(Q;X_q)$. If $W\in L^t(Q;X_q)$, the localized right side is in
$L^d(Q;X_q)$ with
\[
                  \frac1d=\max\left\{\frac1q,\frac1t+\frac1{p_0}\right\}.
\]
The two-dimensional Cauchy kernel is bounded in operator norm by
$C'/|z|$. Convolution after a cutoff gives $W\in L^{t'}(Q';X_q)$ for
$1/t'>1/d-1/2$ with $t'\ge d$, and also $t'=\infty$ when $d>2$.
This follows by scalar Young's inequality on the norm, with no mixed-norm
singular integral estimate. While $1/t+1/p_0>1/q$ we can decrease $1/t$
by a fixed fraction of $1/2-1/p_0$, or reach $t=\infty$ in the last step
when $d>2$. Thus $LW\in L^q$ after finitely many steps, including for
$b=4$. The ordinary first-derivative estimate by Fubini gives $W^{1,q}$
in the base with values in $X_q$. The same integrability bounds the
derivatives of the inverse change of variables multiplied by $W$.
This proves the claimed improvement for $F_A,v$.

As long as $b<4$, four-dimensional embedding permits replacing $1/b$ by
\[
                   \max\{1/4,\ 1/b-(1/2-1/p_0)\}.
\]
The map component has at least this much improvement by two-dimensional
embedding. At $b=4$ one further step gives $q=p_0>2$. In particular
$F_A\in W^{1,p_0}(Q;L^{p_0}(\Sigma))$ and $v\in W^{1,p_0}(Q)$.
Morrey embedding in the base now bounds $e$.

\subsubsection{Return to the normal gauge}
The bound for $e$ gives $\Phi\in L^\infty_\vartheta H^1_\Sigma$ and
\eqref{loc:eq:framesob} gives $k\in W^{1,p_0}(I\times\Sigma)$.
Solve $\partial_s g=-A_sg$ with $g(0)=k^{-1}$.
Tangential differentiation of this transport gives $g\in W^{1,p_0}$.
Indeed the norm of a tangential derivative is bounded by its initial norm
plus $\int|\partial_{\rm tan}A_s|\,ds$ by unitarity, first for smooth
coefficients and then by approximation. The transformed connection $A'=g^*A$
satisfies \eqref{loc:eq:transport} weakly with boundary data $B(\phi),\Phi$.
This also follows by differentiating the transport formula for each
tangential component, whose normal derivative is $g^{-1}F_{s,\rm tan}g$.

Since $\int|F_A|\,ds\in W^{1,p_0}(I\times\Sigma)$, we have
$A'\in L^{3p_0/(3-p_0)}\subset L^l$. Consequently $dg=gA'-Ag\in L^l$.
As $F_A\in W^{1,p_0}\subset L^l$ and $l/2\ge p_0$, this gives
$F_{A'}\in W^{1,p_0}$. The bounds at the start of Subsection~\ref{loc:sec:boost}
therefore hold in the normal gauge. Its first-order equations hold weakly
and its trace condition holds almost everywhere. The $L^q$ and Schauder
steps there give smoothness. For the Banach-valued Schauder step the same
scalar estimates give uniform Taylor remainder bounds over all unit
functionals, so difference quotients converge in norm also for weak
solutions. The matching frame in this gauge is $1$. The gauge from the
original smooth solution is smooth off the puncture by the transition
equation between smooth connections. This finishes the proof of
Theorem~\ref{loc:thm:removal}.

\subsection{Compactness in the symplectic cut}\label{loc:sec:cut}

We now return to \eqref{cmp:specialeq}. The issue is that the metric used in
\eqref{cmp:localE} degenerates along the divisor. Throughout this subsection use
the choices at the end of Subsection~\ref{cmp:quintuple}.
Write $N=\cN(\Sigma)$, $N^c=\mathcal N^c(\Sigma)=N\cup R$ for the cut and $C_a=\{\phi\in N:\lambda(\phi)\le a\}$.
Here $\lambda=2\pi\nu$ in the notation following (\ref{ext:collar}). We use the forms $\omega_0,\omega_\epsilon$ of Subsection \ref{original:sec:2.1}, with
$\omega_0|_N=\omega$. We call a point of the matching line a
\emph{contact} if the continuous limiting scalar value there is $\pi$.

\begin{theorem}\label{loc:cutcompact}
Consider a sequence of smooth solutions of \eqref{cmp:specialeq}, with maps into $N$,
and a common upper bound for
\[
 E_{\rm tot}=\int_X|F_A+p(A)|^2+2\int_{U_+}u^*\omega_0 .
\]
Then the areas $\int_{U_+}u^*\omega_\epsilon$ are uniformly bounded.
After passage to a subsequence the matching values of $\lambda$ converge
in $L^2_{\rm loc}$ to a continuous function. There are only finitely
many contacts. Each carries a uniformly positive atom of the sum of
the measure in \eqref{cmp:localE} and the reflected $\omega_\epsilon$-area.

Outside a finite set on the matching line we have smooth local
convergence of triples modulo gauge on a neighborhood of each point.
The limiting map takes values in $N$ there. At each exceptional point
there is a smooth punctured limit of finite energy and finite cut area.
If the point is not a contact, this limit is confined to some $C_a$,
$a<\pi$, and the atom of \eqref{cmp:localE} belongs to $\per\mathbb Z_{>0}$.
\end{theorem}
This is a statement about convergence on fixed patches. Translations on the
noncompact ends and compactification by broken solutions are separate issues.
We first study the scalar trace, then prove a global area bound and a local
estimate uniform near $R$.

For the next result take a sequence of smooth solutions, with fixed
data on each compact patch as in \eqref{cmp:specialeq}, uniformly bounded local
energy, and weakly convergent reflected energy measures $\gamma_n\to
\gamma$ on the base, including the seam. The measure includes the
gauge energy integrated over $\Sigma$. Take a subsequence giving strong local
$L^2$ convergence, justified by \eqref{loc:holp} below, for the functions
$\lambda_n(t)=\lambda(u_n(0,t))$.

\begin{theorem}[The scalar limit]\label{loc:lim}
Under \eqref{loc:width}, the $L^2_{\rm loc}$ limit of $\lambda_n$ has a
continuous representative $\lambda_\infty$ with values in $[0,\pi]$.
Convergence is uniform on each compact set containing no seam atom.
At a point with $0<\lambda_\infty<\pi$ any atom has mass in
$\per\mathbb Z_{>0}$ and the limiting comparison on good shrinking
semicircles is central.
\end{theorem}
\subsubsection{Oscillation of the scalar trace}\label{loc:sec:scalar}
For use at atoms we give a proof that works with annular averages.
Write $z=(0,t_0)$ and
\[
 B_z(R)=\{t:R/4<|t-t_0|<R\},\qquad
 b_z(R)=\av_{B_z(R)}\lambda(u(0,t)).
\]
The base annulus $R/4<|w-z|<R$ will be denoted by $A_z(R)$.
We first establish the estimates for smooth solutions.

\paragraph{Estimates for averages.}
There is a scalar extension $p$ of $\lambda(u(0,\cdot))$ into the
gauge half-disc satisfying
\begin{equation}\label{loc:holp}
 |p(w)|\le C\|F_{\Sigma\Sigma}(w)\|_{L^2(D)},\qquad
 |dp(w)|\le C\|F_{\mix}(w)\|_{L^2(D)} .
\end{equation}
Indeed average the distance from $1$ of the surface holonomy around
concentric circles in a fixed annulus in $D$ where $f=1$, with
unit quaternion geodesic distance. On the seam this is precisely
$\lambda$. Fill the circles for the first estimate and differentiate
holonomy with the initial frame transported in the base for the second.
Averaging over surface radii converts both bounds to the stated
$L^2$ estimates. In particular traces are locally bounded in
$H^{1/2}$ and subconverge strongly in $L^2_{\rm loc}$.

For $Q=E_z(R)-E_z(R/4)$, the rescaled trace Poincar\'e inequality on
the connected gauge half-annulus gives
\begin{equation}\label{loc:mean}
 \av_{B_z(R)}|\lambda-b_z(R)|^2\le C Q,\qquad
 |b_z(R)-b_z(R/4)|\le C\sqrt{E_z(R)-E_z(R/16)}.
\end{equation}
The second estimate uses the larger half-annulus. Fix any
$a<a'<a''<\pi$. If $b_z(R)\le a$ and $Q$ is sufficiently small,
there is a \emph{centered} radius $R/2<r<3R/4$ with
\begin{equation}\label{loc:good}
 q_r+r\int_{\gamma_r^+}|du|^2\,d\ell_{\rm arc}\le C Q,\quad
 |\lambda(\phi_+)-b_z(R)|+|\lambda(\phi_-)-b_z(R)|\le C\sqrt Q.
\end{equation}
This follows by averaging all terms in $r$, using \eqref{loc:mean}.
The map arc has length $O(\sqrt Q)$ and lies in $C_{a'}=\{\lambda\le
a'\}$ since crossing a fixed compact target annulus has positive
length cost. We can choose such radii even without $b_z(R)\le a$,
but then the compact chart conclusion is unavailable.

\paragraph{The circle action.}
Here are the precise consequences of the calculation of
Proposition~\ref{loc:prop:period} that we use.
For a good radius with $b_z(R)\le a$, if $|1-\sigma \bar H_r|$ is small
for a sign $\sigma\in\{1,-1\}$, then
\begin{equation}\label{loc:cs}
 \dist(E_z(r),\per\mathbb Z)\le
  2|\langle\mu(\phi_+),1-\sigma \bar H_r\rangle|
                  +C_a(Q+|1-\sigma \bar H_r|^2).
\end{equation}
The energy inside the circle need not be small. To recall the
calculation, extend the comparison $H_r$ over $\Sigma$ in a fixed
chart containing the map arc. Angular temporal gauge gives
\begin{equation}\label{loc:spatialH}
 \|dH_r+B(\phi_-)H_r-H_r B(\phi_+)\|_2\le C\sqrt Q.
\end{equation}
Thus $\|\sigma H_r-1\|_{H^1}\le C_a(\sqrt Q+|1-\sigma \bar H_r|)$
by the covariant Poincar\'e inequality with mean on $D$.
Close the transported gauge arc and reversed map arc by inserting
a path of gauges from $\sigma H_r$ to $1$ acting on $B(\phi_-)$.
For $\sigma=-1$ first join $H_r$ to $-H_r$ by multiplying on
the left by a spatially constant path from $1$ to $-1$.
This last piece has zero Chern--Simons integral. Indeed its
connection is the gauge transform of the constant spatial family
$H_r^*B(\phi_-)$ by a loop up to sign, $H_r^{-1}g(t)H_r$.
The exact boundary term vanishes since the end gauges are constant.
The cubic integral vanishes by deforming $H_r$ to $1$ with endpoints
of the path fixed, using $[\Sigma,\SU]=0$. Equivalently, the
connection variation along the spatial family pairs trivially
with the purely spatial curvature.

The short path has $W^{1,3}$ distance from $1$ bounded by
$C\|\sigma H_r-1\|_{H^1}$, by the smoothing and radial projection
extension in \eqref{loc:eq:extension}. Relative to $B(\phi_+)$, the two
arcs contribute $O_a(Q)$ by their length bounds. On the short path
the linear term is twice the pairing of $\mu(\phi_+)d\rho$ with the
integrated time derivative of the interpolating gauge. All other
terms are bounded by $C_a(Q+|1-\sigma \bar H_r|^2)$ by H\"older.
The assembled circle represents the full energy up to sign modulo
$\per$. Indeed, fill the map side with surface representatives and zero-mean
time component, and use \eqref{cmp:identities} to obtain $-2u^*\omega$
by fiber integration. This proves \eqref{loc:cs}. All uniform estimates
are on the outer arcs.

\begin{lemma}[Small energy and oscillation]\label{loc:osc}
For every $\epsilon>0$ there is $d_\epsilon>0$ such that
\[
 E_z(R)+R^2<d_\epsilon
 \quad\Longrightarrow\quad
 |\lambda(u(z))-b_z(R)|<\epsilon .
\]
The threshold is independent of the image of the half-disc.
\end{lemma}
\begin{proof}
First fix $a<\pi$. For $b_z(R)\le a$ use \eqref{loc:good},
\eqref{loc:cs} with $\sigma=1$, and \eqref{loc:mainest}.
Here $E_z(r)<\per/2$, so the left side of \eqref{loc:cs} is $E_z(r)$.
Choose $\delta$ with $(1+\delta)a'/\pi<1$. Since
$|1-\bar H_r|^2\le C_\delta(E_z(R)+R^2)^2$, decreasing the threshold
gives
\[
 E_z(R/4)\le C_a Q+\kappa E_z(R)+C_aR^2,\qquad \kappa<1.
\]
Substitute $Q=E_z(R)-E_z(R/4)$ to obtain
\begin{equation}\label{loc:contract}
 E_z(R/4)\le\vartheta E_z(R)+C_a R^2,\qquad \vartheta<1.
\end{equation}
Here we use the strict bound on the coefficient of $E$ in \eqref{loc:sharp}.

For any fixed $b<a$, start with $b_z(R)\le b$.
Sum square roots of \eqref{loc:contract} at $R_j=4^{-j}R$ while
$b_z(R_j)\le a$. By \eqref{loc:mean} the total change in the
averages, including the first potential exit, is bounded by
$C_a(\sqrt{E_z(R)}+R)$. Make it smaller than $a-b$.
Induction and continuity for the given solution give
\begin{equation}\label{loc:interior}
 |\lambda(u(z))-b_z(R)|\le C_a(\sqrt{E_z(R)}+R).
\end{equation}

Finally take $0<\epsilon<\pi$, $b=\pi-\epsilon/3$ and
$a=\pi-\epsilon/6$. Make the last bound and each single step
in \eqref{loc:mean} less than $\epsilon/4$. If the starting average
exceeds $b$, either every subsequent average exceeds $b$ or the
first one at most $b$ is at least $b-\epsilon/4$. In the latter
case restart \eqref{loc:interior} there. In both cases the limiting
value lies in $[b-\epsilon/2,\pi]$, which proves the assertion.
\end{proof}

A useful consequence is that for each tolerance $\epsilon$, on
any compact seam interval one need discard only finitely many
atoms to obtain oscillation at most $O(\epsilon)$ locally,
uniformly for large $n$. Indeed, away from atoms of mass
$\ge d_\epsilon/2$, take a small fixed disc whose double has
limiting mass less than $d_\epsilon$ with room for the radius term.
The lemma holds at all nearby centers. For fixed radius the
averages converge uniformly by strong $L^2$ convergence.
Taking smaller tolerances shows that on compact sets without any
atom the sequence is uniformly Cauchy. This also gives continuity
at each nonatom relative to the set of nonatoms. To include atoms
one must control what happens on arbitrarily long annuli.

\subsubsection{The scalar value at an atom}\label{loc:sec:atom}
\begin{proof}[Proof of Theorem~\ref{loc:lim}]
Fix a seam point $z$. Take $R_j=4^{-j}R_0$ with no mass of
$\gamma$ on any circular boundary, by choosing $R_0$ generically.
Write
\[
 m_0=\gamma(\{z\}),\qquad
 D_j=\gamma(D_{R_j}(z))-m_0,\qquad
 Q_j=D_j-D_{j+1},\qquad b_j=\lim_n b_{n,z}(R_j).
\]
The disc notation uses the reflected energy measure. We have
$D_j\to0$, $\sum Q_j<\infty$, and $b_{j+1}-b_j\to0$
by \eqref{loc:mean}. Select radii $r_{n,j}$ as in \eqref{loc:good},
including when the averages are close to $\pi$. For each fixed
$j$ pass diagonally to limits $P_j,U_j$ of the comparisons and
their phases and to a limit $e_j$ of the enclosed energies.
Only large $j$ are used. Then
\[
 m_0+D_{j+1}\le e_j\le m_0+D_j,\qquad
 |P_j-U_j|\le C Q_j .
\]
By Proposition~\ref{loc:ann}, applied before taking $n\to\infty$,
for $l\ge j+2$ we have
\begin{equation}\label{loc:two}
 |U_j-U_l|\le\frac{1+\delta}{4\pi c}D_j+
             C_\delta(Q_j+Q_l+R_j^2).
\end{equation}
Indeed the annulus between the selected arcs lies between $R_{l+1}$
and $R_j$ and has logarithmic length at least two. Its limiting
energy is at most $D_j$, however large the central atom may be.
The $U_j$ are Cauchy (use a common deeper index for consecutive
terms). Write $U_*$ for their limit. In particular
\begin{equation}\label{loc:atomP}
 |P_j-U_*|\le\frac{1+\delta}{4\pi c}D_j+
             C_\delta(Q_j+R_j^2).
\end{equation}

\paragraph{An interior cluster value.}
Suppose $b_{j_i}\to b\in(0,\pi)$. On this subsequence the map arcs
are short in a fixed compact subset of the open target. Passing
to a further diagonal subsequence their endpoints converge to
one point $\phi$ with $\lambda(\phi)=b$. By \eqref{loc:spatialH}, Rellich
compactness and the equation, the comparisons on $\Sigma$
subconverge strongly in $H^1$ to a $B(\phi)$-parallel gauge.
The value on $D$ is constant by radial transport and is $U_*$
by averaging. It centralizes all based holonomies. A noncentral
element would put every generator in the same torus, forcing
$\mu(\phi)=0$. Thus $U_*=\sigma\in\{1,-1\}$. Applying \eqref{loc:cs}
along the subsequence and using \eqref{loc:atomP} gives
$m_0\in\per\mathbb Z$. These limit statements can equivalently
be obtained by choosing $n(i)$ so large that all numerical
quantities for $j_i$ are within $1/i$ of their fixed-scale limits.

Now restrict $b_j$ to a small closed neighborhood of $b$ in
$(0,\pi)$. For large $j$ the closest period to $e_j$ is $m_0$.
Equation \eqref{loc:cs} on the approximants, followed by the limit,
gives
\[
 D_{j+1}\le e_j-m_0
 \le 4c a'|P_j-\sigma|+C(Q_j+|P_j-\sigma|^2)
\]
for some fixed $a'<\pi$ above the neighborhood. Insert
\eqref{loc:atomP}, choose $(1+\delta)a'/\pi<1$ and absorb the
quadratic error as before. Since $Q_j=D_j-D_{j+1}$, we get
\[
 D_{j+1}\le\vartheta D_j+C R_j^2,\qquad \vartheta<1 .
\]
While the averages stay in that neighborhood the sum of their
successive differences in absolute value is at most
$C(\sqrt{D_j}+R_j)$ starting at index $j$, by \eqref{loc:mean}.
Starting sufficiently far along the subsequence now prevents
exit and proves $b_j\to b$. The central limit is independent
of any other choice of shrinking arcs with $q_r\to0$ and
vanishing annular energy in the same iterated limit, by comparing
both choices to a common deeper arc in \eqref{loc:two}.

\paragraph{The endpoint alternatives.}
If there is no interior cluster value then $b_j$ tends to $0$
or to $\pi$, since its steps tend to zero. Thus in every case
$b_j$ has a limit $b(z)$. No assertion about the mass at
$b(z)=\pi$ follows from this argument.

\paragraph{Continuity.}
At nonatoms Lemma~\ref{loc:osc} identifies the pointwise limit
of $\lambda_n$ with $b(z)$. At almost every point this agrees
with the original $L^2$ limit. To see continuity at an arbitrary
$z$, consider a nonatom $y$ with $R_j/4\le |y-z|\le R_j$. At
radius $R_j/16$ about $y$ the disc lies in the enlarged punctured
annulus $R_j/16<|w-z|<4R_j$. By \eqref{loc:holp} and the trace
Poincar\'e inequality on this fixed-shape half-annulus,
\[
 \limsup_n |b_{n,y}(R_j/16)-b_{n,z}(R_j)|
                         \le C\sqrt{D_{j-1}} .
\]
The two sets of averaging intervals have lengths comparable to
$R_j$. Their positions do not affect the constant. The same
punctured annulus supplies the small energy for Lemma~\ref{loc:osc}.
For any $\epsilon>0$, all sufficiently large $j$ therefore give
$|b(y)-b_j|\le\epsilon+C\sqrt{D_{j-1}}$ for every such nonatom.
This proves that $b(y)\to b(z)$ through nonatoms. The nonatoms
are dense and each atom value is its limit through nonatoms,
so $b$ is continuous on the whole interval. This also proves
independence of the original choice of $R_0$.
\end{proof}

\subsubsection{Confinement from the diameter}
Write $E_u=2\int u^*\omega$. We give the argument for variable
$J_{s,\vartheta}$ as well, using uniform equivalence of metrics on compact
subsets of $N$.
\begin{lemma}[Interior crossing]\label{loc:lem:cross}
Fix $0<a<b<\pi$. If a connected compact map patch has boundary
in $C_a$ and reaches $\lambda=b$, it costs at least $c(a,b)>0$
in $E_u$. Only the ordinary map equation on the patch is used.
\end{lemma}
\begin{proof}
Choose $d$ strictly between $a$ and $b$. At a point of the image
on $\{\lambda=d\}$ take a coordinate ball of fixed small radius
$r_0$ whose closure lies in $\{a<\lambda<b\}$. Uniform choices
are possible by compactness. The boundary of the domain misses
the ball. We recall the local monotonicity argument.

Let $A(r)$ be the $\omega$-area of the inverse image of the ball
of radius $r$ and let $l(r)$ be the length of the image of its
level curves counted with multiplicity. For regular $r<r_0$ these
curves are closed. Stokes and the local quadratic isoperimetric
bound give $A(r)\le C l(r)^2$. To see this, cone each boundary loop to one
of its points in the chart, at area cost at most a constant times
the square of its length. The closed form has a primitive in the
ball. The coarea formula gives $A'(r)\ge c\,l(r)$ since the area
density bounds $|du|^2$ from below in the chosen coordinates
and the radial derivative is bounded by $C|du|$. These estimates
are uniform for the allowed domain-dependent structures.
The area is positive for $r>0$ since a path leaving the ball
from its center has nonzero derivative somewhere inside.
Thus $(\sqrt{A})'\ge c'>0$ almost everywhere, and monotonicity
of $A$ gives $A(r_0)\ge (c'r_0)^2$.
\end{proof}

\begin{proposition}[Local compact image from the diameter]\label{loc:prop:half}
Let $D^+_{2r}$ be a half-disc centered on the seam. Assume only that
the diameter maps to $C_a$. For every $a<b<\pi$ there is a number
$\hbar_{a,b}>0$, independent of the radius and center, such that
\[
 E_u(D^+_{2r})<\hbar_{a,b}
 \quad\Longrightarrow\quad u(D^+_r)\subset C_b .
\]
\end{proposition}
\begin{proof}
Choose $a<d<b$. For some $\rho\in(r,2r)$ the image of the
semicircle of radius $\rho$ has length $l_\rho$ satisfying
\[
 l_\rho^2\le\pi\rho\int_{\partial^+D_\rho}|du|^2\,d\ell
                      \le 2\pi E_u(D^+_{2r}) .
\]
Lengths are taken in the compatible metric, or integrated using
the metric at each domain point. The endpoints are in $C_a$.
There is a uniform positive cost in length to cross from $\lambda=a$
to $\lambda=d$, measured entirely in the intervening compact
annulus. Thus the entire semicircle lies in $C_d$ for small energy.
The whole boundary of $D_\rho^+$ now lies in $C_d$.
Lemma~\ref{loc:lem:cross} with $d,b$ excludes reaching $b$ in its interior.
\end{proof}

\subsubsection{The collar before collapse}
Write $\widehat N$ for the manifold with boundary obtained by allowing
$\lambda=\pi$ in the holonomy description (\ref{ext:coordinates}), retaining $\mu$.
Write $\kappa$ for the product of commutators. On $\kappa^{-1}(-1)$
the tuples are irreducible and $d\kappa$ is onto. Indeed the orthogonal
complement to the translated image consists of simultaneous infinitesimal
stabilizers, by differentiating the product one factor at a time.
Thus the local representative construction of Subsection 3.1 continues
smoothly a little beyond the boundary, with the same cap model.
One may use the flat bundles on the exterior defined by the representations,
fix their trivialization on the collar by radial transport, and extend
the trivialization in a contractible parameter chart. On collapsing
the boundary circle, use a complex normal coordinate $w$ with
$|w|^2=\pi-\lambda$. We use the invariant collar supplied by the cut.
\subsubsection{An angular form adapted to the ruling}
Write $n=\mu/\lambda$. At the boundary of $\widehat N$ we have
$(a,n)\in\kappa^{-1}(-1)\times S^2$, where here $a$ denotes
the tuple of holonomies. For $q\perp n$ let $v_q$ conjugate $a$
by $\exp(tq)$ with $n$ fixed. These vectors project to the
ruling directions. Indeed the corresponding derivative of the
exterior representative can be taken to be $-d_B\psi_q$ where
on the collar
\[
           \psi_q=\Ad_{\exp(-\pi n\tau)}q .
\]
Extend it arbitrarily as a Lie algebra section over the exterior.
The derivative is zero in the collar and gives the prescribed
conjugation at the base point. Pairing with any other tangent
to the boundary in the surface integral for $\omega$ gives zero
by integration by parts, since the angular average of $\psi_q$
vanishes. These two independent directions thus span the
kernel of the restriction on the divisor.

Take an invariant connection $K$ on the principal $\mathrm{SO}(3)$
bundle $\kappa^{-1}(-1)$ over its quotient, with the left action
convention $K(q^\#)=q$. On the circle bundle before collapse set
\[
                 \alpha=2(n,K)_{\HH}.
\]
It is invariant under simultaneous conjugation, is a circle
connection for the action $a\mapsto\exp(tn)a\exp(-tn)$ of
period $\pi$, and integrates to $2\pi$ on that orbit. In fact
differentiating a variable $n$ in this action adds a component
orthogonal to $n$ in the Maurer--Cartan form. On a fixed group
orbit $K$ is the right Maurer--Cartan form. Hence
\begin{equation}\label{loc:alphasign}
 \alpha(q^\#)=2(n,q)_{\HH},\qquad
 d\alpha(v_q,v_{nq})=2(n,[q,nq])_{\HH}=4|q|^2 .
\end{equation}
In the first formula the action is simultaneous. Continue
$\alpha$ in an equivariant cut collar and cut it off radially to zero outside a small collar. Its differential is smooth on the cut.
The circle orientation agrees with the positive normal orientation.
Indeed for the simultaneous action generated by $n$, the variation
is $-d_B n$ in a constant frame, so
$\omega(\partial_\lambda,n^\#)=-2c$ by \eqref{cmp:identities}.
The outward radial parameter from the divisor is proportional
to $\sqrt{\pi-\lambda}$. Equivalently $\omega$ has the positive
radial-angular sign in this chart. Since the normal degree is
$-2$, $\int_{\text{ruling}} d\alpha=4\pi$ in the complex
orientation (for a circle form $d\theta+A$ the Chern form is
$-dA/(2\pi)$). The second formula in \eqref{loc:alphasign} therefore
has the positive complex orientation on the entire ruling.
Fix the cap profile, the metrics and almost complex structures,
and the angular form with its radial cutoff. We first choose
$b>0$ so that
\begin{equation}\label{loc:tame}
  u^*\omega_\epsilon\le C u^*(\omega_0+b\,d\alpha)
\end{equation}
on all holomorphic patches. Indeed, on unit complex directions
$\omega_0$ is nonnegative and vanishes precisely on the ruling
directions along $R$. By \eqref{loc:alphasign}, $d\alpha$ is
uniformly positive in a neighborhood of this compact zero set.
On the complement $\omega_0$ has a positive lower bound and
$d\alpha$ is bounded. Choose $b$ small enough that on this
complement $b\,d\alpha$ has absolute value at most half the
value of $\omega_0$ on each such direction. This fixes $b$
independently of the solution. In a local circle chart
$\alpha=d\arg w+\alpha_R$ near $R$, with $\alpha_R$ pulled
back from the divisor.

\paragraph{Extension to the gauge side.}
We need to estimate a seam integral of this singular angular form
without a bound on its norm in the cut metric. Denote by $K$ the
extended matching frame in a representative chart. In the following
calculation $w_D$ denotes a unit vector in $L^2(D,d\rho;\mathbb H)$,
independent of the choice of normal coordinate $w$.
To each surface connection sufficiently close in $L^2$ to the traces near $\lambda=\pi$ the construction below assigns a tuple and a quaternionic
unit lift $w_D$ on the cap, up to simultaneous rotation of the
tuple and inverse right rotation of the lift. On a matching trace
the lift is $K^{-1}|_D$. Put
\[
 \Pi=w_Dw_D^*,\quad
 \Theta_D=w_D^*(d+A)w_D,\quad
 \Upsilon=\alpha_\phi(d\phi+(\Theta_D)^\#_\phi).
\]
The inner product uses $d\rho$. A cutoff in the surface $L^2$
distance to the trace family extends $\Pi,\Upsilon$ by zero.
The cutoff is one on a fixed smaller neighborhood. The kernel
of $\Pi$ is uniformly bounded. On the seam $\Upsilon$ equals
the map trace of $\alpha$ by the mean equation. In oriented
orthonormal base coordinates write
\[
 p_i=F_{i\Sigma},\quad p_2=*_\Sigma p_1,\quad
 P=\sum_i\|p_i\|^2_{L^2_\Sigma},\quad T=\pi\sum_i |D_i\Pi|_{\rm HS}^2 .
\]
Here $P$ uses Euclidean quaternion units, so $2c\int P\le E_g$
where $E_g$ is the gauge part of $E$. The quadratic quantities
and their integrals can equivalently be computed in positive
conformal coordinates.

\subsubsection{The surface projection in the critical norm}\label{loc:app:surface}
We construct the projection and prove the continuity of its
derivative that will be needed in Lemma~\ref{loc:strict}.
The input connections are smooth, but we control their distance
to the matching family only in the surface $L^2$ norm.

Use coordinates $\zeta$ on a local section $\phi(\zeta)$ of the
tuple space modulo rotation and take smooth representatives
$B(\zeta)$. Continue the logarithmic parameter slightly past
$\pi$, using the submersion of the product of commutators at
irreducible tuples. In this collar continue the angular form by
pullback from the boundary before collapse. On overlaps the
representatives differ by a surface gauge constant on the cap.
For a surface connection $\beta$ put
\[
 D h=dh+\beta h-hB(\zeta),\qquad
 \ell(\zeta,\beta)=
 \min_{\|h\|_2^2=\operatorname{vol}(\Sigma)}\|Dh\|_2^2 ,
\]
using the real inner product on quaternionic sections. At
$\beta=B(\zeta)$ the kernel consists of real constants by
irreducibility. Choose a normalized bottom eigensection $h$
and minimize $\ell$ locally in $\zeta$. At the minimizing
parameter $\zeta(\beta)$ put
\[
 \phi=\phi(\zeta(\beta)),\qquad
 w_D=\frac{h|_D}{\|h\|_{L^2(D,d\rho)}} .
\]
An input gauge acts by inverse left multiplication on $h$.
A change of representative acts on $w_D$ by right multiplication
by the cap value of the gauge. The sign of $h$ affects neither
$\Pi$ nor $\Upsilon$.

\begin{proposition}[The surface projection and its derivative]\label{loc:spectral}
The construction above is well defined up to the stated changes
of representatives in a fixed $L^2$ neighborhood of the matching
family near the cut. It is smooth on smooth families of inputs,
locally with a choice of sign.

Suppose that, after gauge transformations, $\beta_j\to B(\zeta_0)$
in $L^2(\Sigma)$. Use a common chart and choose the signs near
$h=1$. The differentials of $\beta\mapsto(\zeta(\beta),w_D,\Pi)$
at $\beta_j$ extend to bounded operators on
$L^2(\Sigma;\Lambda^1\otimes\g)$ and converge in operator norm
to the differential at $B(\zeta_0)$. The target norms are the
Euclidean norm, the $L^2(D,d\rho)$ norm and the Hilbert--Schmidt
norm, respectively. The limiting operators are compact. The
gauges used for the comparison are held fixed when taking
differentials.

For the cutoff extensions on the gauge side we have, almost
everywhere,
\[
 |\Upsilon|^2+T\le CP,\qquad
 d\Upsilon_{12}=B+O(\|F_{12}\|_{L^2_\Sigma}),\qquad |B|\le CP .
\]
Here $B$ denotes the quadratic term in the curvature formula
below, including the contribution from differentiating the
cutoff. For a sequence as above in the region where the cutoff
is identically one, $T$ and $B$ converge to their values at
the limiting trace if both $p_i$ converge weakly in $L^2$ in
the same gauges.
\end{proposition}

\begin{proof}
\emph{The eigensection and the spectral gap.}
First regard $\zeta$ and $\beta$ as independent. Let
$\zeta_j\to\zeta_0$, $\beta_j\to B_0=B(\zeta_0)$ in the indicated
norms, and write $D_j$ for the resulting operator. The constant
trial section shows that the lowest eigenvalue $\nu_j$ of
$D_j^*D_j$ tends to zero. If
$(D_j^*D_j-\nu)u=g$ with $\nu\ge0$, Kato's inequality gives
\[
 (1+\Delta_\Sigma)|u|\le |g|+(1+\nu)|u|,\qquad
 \|u\|_\infty\le C\big(\|g\|_2+(1+\nu)\|u\|_2\big).
\]
Indeed the scalar resolvent for the nonnegative Laplacian
preserves positivity and maps $L^2$ to $L^\infty$ on the
surface. Thus normalized eigensections with bounded eigenvalues
are bounded in $L^\infty$ and in ordinary $H^1$, the latter by
$du=D_ju-\beta_j u+uB(\zeta_j)$.

Two orthogonal normalized eigensections with eigenvalues
tending to zero would have, by Rellich compactness, orthogonal
nonzero limits in $\ker D_0$. To see the kernel assertion,
use the sup bound to obtain $\|(D_j-D_0)u_j\|_2=o(1)$.
This proves simplicity and a uniform positive gap above the
bottom eigenvalue near the trace. Choosing the sign by the
pairing with $1$ gives $h_j\to1$ in $L^2$, and then in $H^1$
since $D_0h_j\to0$. For smooth families, the normalized
eigenvector and eigenvalue equations have invertible
linearization in these two unknowns by the gap and the
normalization. The implicit function theorem and elliptic
regularity give smooth dependence along such families.

\emph{The inverse on the orthogonal complement.}
Let $R_j$ invert $D_j^*D_j-\nu_j$ on $h_j^\perp$ and vanish
on the line spanned by $h_j$. For $g_j\rightharpoonup g$ in
$L^2$ set $z_j=R_jg_j$. We claim that
\[
      z_j\longrightarrow R_0g,\qquad
      D_jz_j\longrightarrow D_0R_0g
                \quad\text{strongly in }L^2 .
\]
The gap bounds $\|z_j\|_2$. Pairing the equation with $z_j$
gives
\[
     \|D_jz_j\|_2^2=(g_j,z_j)+\nu_j\|z_j\|_2^2 .
\]
The preceding scalar estimate with source $g_j^\perp$ bounds
$\|z_j\|_\infty$, hence also $\|z_j\|_{H^1}$ by the formula for
$du$. On a subsequence $z_j\to z$ in $L^2$ and
$D_jz_j\rightharpoonup D_0z$, since $(D_j-D_0)z_j\to0$ in $L^2$.
For each fixed smooth test section $\eta$, $D_j\eta\to D_0\eta$
in $L^2$. Testing the equation and using $h_j\to1$ therefore
gives $D_0^*D_0 z=g^\perp$ and $z\perp1$. Uniqueness identifies
the limit for the whole sequence. The displayed energy identity
now gives convergence of the norms of $D_jz_j$, proving the claim.

\emph{Operator-norm convergence.}
Let $(p_j,t_j)$ be variations of $(\beta_j,\zeta_j)$ and put
$\dot B_j=dB_{\zeta_j}t_j$, so $\dot D_j u=p_j u-u\dot B_j$.
For smooth variations differentiate the eigenvalue equation
and pair with $z_j$. Since $\dot h_j\perp h_j$ and $z_j\perp h_j$,
\[
 (\dot h_j,g_j)=-(p_jh_j-h_j\dot B_j,D_jz_j)
                         -(D_jh_j,p_jz_j-z_j\dot B_j).
\]
The estimates for $h_j$ and $z_j$ bound the right side by
$C(\|p_j\|_2+|t_j|)\|g_j\|_2$. Thus the derivative extends by
density to $L^2$ variations.

Suppose $(p_j,t_j)\rightharpoonup(p,t)$ and $g_j\rightharpoonup g$.
The last term tends to zero by the sup bound for $z_j$ and
$D_jh_j\to0$. In the first term the coefficient paired with
$p_j$ converges strongly in $L^2$. Indeed $D_jz_j$ converges
strongly, while $h_j$ is uniformly bounded and tends to $1$ in
measure. Multiplication by $h_j-1$ therefore tends to zero on
each fixed $L^2$ section by truncation. The term with $\dot B_j$
has the same limit property. Consequently
\[
              (\dot h_j,g_j)\longrightarrow
              \big(dh_{(B_0,\zeta_0)}(p,t),g\big),
\]
where $dh$ here denotes differentiation in the input variables.
It follows that $\dot h_j$ converges strongly in $L^2$ to the
indicated derivative. Otherwise take $g_j$ to be the normalized
difference on a subsequence where its norm is bounded below,
and pass to a weakly convergent subsequence of these tests.

Taking a constant background shows that the limiting derivative
is compact. If operator-norm convergence failed, one could take
unit variations on which the difference of the two derivatives
stays bounded away from zero. A weakly convergent subsequence
would have the same strong image limit under the varying and the
limiting operators, a contradiction.

\emph{Minimization in the tuple variables.}
Write $B_k=\partial_{\zeta^k}B$. The critical equation is
$G_k=-\frac12\partial_{\zeta^k}\ell=(Dh,hB_k)=0$, by the
normalization and the eigenvalue equation. Integrating the term
with $D\dot h$ by parts gives
\[
 \dot G_k=(\dot D h,hB_k)+(\dot h,D^*(hB_k))
                    +(Dh,\dot h B_k+h\dot B_k).
\]
In an orthonormal frame the product rule reads
\[
 D^*(hB_k)=h\,d_{B(\zeta)}^*B_k-\sum_i(D_i h)(B_k)_i .
\]
This converges strongly in $L^2$ to $d_{B_0}^*B_k(\zeta_0)$.
The last pairing in $\dot G_k$ tends to zero uniformly on
bounded variations, and the first has strongly convergent
coefficients by the sup bound and convergence of $h_j$.
Together with the preceding result this gives operator-norm
convergence of the full differential of $G$.

At the trace the quadratic term in the minimization is
\[
 \min_{t,\dot h}\|p+d_{B_0}\dot h-dB_{\zeta_0}t\|_2^2,\qquad
                  \int_\Sigma\operatorname{Re}\dot h=0 .
\]
Indeed the first variation of $Dh$ at $h=1$ is the expression
inside the norm and $D_0 1=0$. Differentiating the minimizing
equation in $h$ gives the normal equation for this least squares
problem at fixed $t$. The real part of the minimizing $\dot h$
vanishes. The range of $d_{B_0}$ is closed. If $dB_{\zeta_0}t$
is a gauge derivative, radial transport on the cap and
differentiation of based holonomies identify the tuple variation
with an infinitesimal simultaneous rotation. The section is
transverse to these rotations, so $t=0$. Thus the Hessian of
$\ell$ in $\zeta$ is positive definite at the trace.

By the convergence just proved, on a small product of a coordinate
ball of radius $r_0$ about $\zeta_0$ and an $L^2$ neighborhood of
$B_0$ this Hessian is bounded below by $\kappa\,{\rm id}$ for
some $\kappa>0$. Fix the ball and shrink the input neighborhood
until $|\ell_\zeta(\zeta_0,\beta)|<\kappa r_0/2$. The gradient
points outward on the boundary of the ball, giving a unique
interior minimum. This minimum tends to $\zeta_0$ as
$\beta\to B_0$. The implicit function theorem gives
\[
             d_\beta\zeta=-(\ell_{\zeta\zeta})^{-1}\ell_{\zeta\beta}
\]
at the minimum, and therefore convergence in operator norm.

These local minima agree under changes of section after shrinking
the neighborhoods. Indeed, if two families of representatives
approach each other in $L^2$ modulo gauges, pass to convergent
parameters in compact coordinate patches. The intertwining
equation with $L^2$ error tending to zero bounds the gauges in
$H^1$, since they are unitary. Rellich compactness gives a limiting
intertwiner, smooth by its equation. Radial transport and based
holonomy then identify the limiting quotient parameters. Thus
the two nearby minima lie in a common convexity chart, where
gauge invariance of $\ell$ and uniqueness identify them.
Compactness of the trace quotient makes the neighborhood uniform.

\emph{The cap lift and the curvature formula.}
Restriction to the cap is bounded from $L^2(\Sigma)$ to
$L^2(D,d\rho)$ since $d\rho$ has bounded density. The denominator
in $w_D$ tends to one. Hilbert space normalization, the chain
rule and the formula $\Pi=w_Dw_D^*$ give the asserted convergence
and compactness for the lift and projector. In particular the
kernel of $\Pi$ is uniformly bounded by the sup estimate for $h$.

At a base point choose a gauge with $A_i=0$ there, so that
$\partial_i\beta=p_i$. For a variation $p$ write
\[
 a_p=w_D^*\dot w_D,\qquad v(p)=\dot\phi+(a_p)^\#,\qquad
 e(p)=(1-\Pi)\dot w_D .
\]
These are the tuple and lift derivatives in a section horizontal
at the point. At a trace, $h=1$ and $t=d_\beta\zeta(p)$, so $a_p=m(\dot h)$.
Take equivariant representatives in the rotation directions,
so $T_\phi(a_p^\#)=-d_{B_0}a_p$, where $T_\phi$ differentiates the
spatial representative. With $\xi=a_p-\dot h$ this gives
\[
 m(\xi)=0,\qquad e(p)=-\xi|_D,\qquad
 T_\phi v(p)+d_{B_0}\xi=dB_{\zeta_0}t-d_{B_0}\dot h .
\]
Conversely the mean condition fixes the constant rotation in
this decomposition. The last expression is the orthogonal
projection of $p$ from the least squares problem above. The
identity extends to $L^2$ inputs by density. Only the tuple
and cap derivatives need to be compact.

In this horizontal section, before applying the cutoff, let
$v_i=v(p_i)$ and $e_i=e(p_i)$. Differentiating $\Theta_D$ gives
\[
 \begin{split}
 T&=2\pi\sum_i\|e_i\|_{L^2(d\rho)}^2,\\
 B&=d\alpha(v_1,v_2)+
          \alpha\big((e_1^*e_2-e_2^*e_1)^\#\big),\\
 d\Upsilon_{12}&=B+\alpha\big((w_D^*F_{12}w_D)^\#\big).
 \end{split}
\]
At a trace $e_1^*e_2-e_2^*e_1=-m([\xi_1,\xi_2])$.
The bounded kernel gives the stated curvature error. The other
bounds follow from the uniform operator bounds. For weakly
convergent $p_i$ the horizontal outputs converge strongly,
by operator-norm convergence and compactness at the limit.
This proves the assertion about $T$ and $B$.

Finally the gauge invariant distance to the trace family is
Lipschitz, with base derivative bounded by $\|p_i\|_2$ in each
direction by parallel transport. A fixed Lipschitz cutoff in
this distance adds a term bounded by $CP$ to $B$, and preserves
the estimate for $T$. The weak product rule gives Stokes'
formula on compact annuli. By Cauchy--Schwarz the integrated
base curvature error on a half-disc is at most $Cr\sqrt{E(r)}$.
\end{proof}

\subsubsection{An area estimate on the special quintuple}
We make the following refinement of the cutoff. Multiply $\Upsilon$
also by a smooth function of $p$ from \eqref{loc:holp}, zero below $b_0>0$
and one above $b_1$, where $b_0<b_1<\pi$. Take the trace family
large enough to include $\lambda\ge b_0$ and the angular support
small enough to have $\lambda>b_1$. Thus the seam identity holds
everywhere. On a smaller neighborhood of the traces sufficiently
close to the cut both cutoffs are one, by the surface $L^2$
Lipschitz bound for $p$ obtained by the same holonomy calculation.
The added derivative contributes $O(P)$ to the term $B$ in Proposition~\ref{loc:spectral}.
On the support, $1\le C\|F_{\Sigma\Sigma}\|_{L^2(D)}$. Consequently
\[
 |\Upsilon|+|\Upsilon|^2+|d\Upsilon|\le C\|F_A\|_{L^2(\Sigma)}^2 .
\]
Here the estimate for the first power uses the support condition.
Reflect a compactly supported test $v$ on $U_+$ into a fixed product
collar and multiply by a fixed normal cutoff equal to one near the
matching line. Stokes and Cauchy--Schwarz give, with $E=E_{\rm tot}$,
\begin{equation}\label{loc:seamintbound}
 \left|\int_{U_\partial}v\,u^*\alpha\right|
 \le C\big(E\|v\|_\infty+\sqrt E\|dv\|_2\big).
\end{equation}
The derivative of the normal cutoff costs the first term.

\begin{theorem}\label{loc:globalarea}
For the special quintuple, $\int_{U_+}u^*\omega_\epsilon\le CE$.
\end{theorem}
\begin{proof}
Exhaust each strip end by transverse segments whose image lengths
in the original metric tend to zero, using finite energy and
Cauchy--Schwarz. Each segment has an endpoint on a Lagrangian
at $\lambda=0$. The fixed cost of crossing an intermediate
annulus keeps these images away from the support of $\alpha$.
The outer boundary contributes zero for the same reason. Integrate
\eqref{loc:tame} and use Stokes on the truncated surface. The integral
of $\Upsilon$ on the seam is bounded by $CE$ by the preceding
argument with constant test. More precisely, on the two mixed ends
choose the same segments so that the integral of $\|F_A\|_2^2$
on each transverse gauge collar also tends to zero. The end integrals
of $\Upsilon$ then tend to zero. This proves the bound by exhaustion.
\end{proof}

Use the normal norm $r$ of the preceding section to define a
nonnegative smooth function $f_0$ on $N$ equal to $-\log r$
near $R$ and zero off the collar, taking the collar small.
With the base star $*ds=dt$, holomorphicity gives
\begin{equation}\label{loc:logid}
 *d(f_0\circ u)=-u^*\alpha+e,\qquad
                    |e|\le C|du|_{\omega_\epsilon,J}.
\end{equation}
In fact on the normal complex line this is the polar identity
$*d(-\log r)=-d\theta$. In smooth local normal frames the
connection adds a bounded one-form. The normal component of
$J$ differs from the prescribed complex action on the normal
quotient by $O(r)$, since $TR$ is invariant. Its product with
the singular radial derivative is bounded. Away from $R$
all coefficients are bounded. This argument only needs the
normal quotient of $J$ to be fixed along the divisor.

\begin{proposition}[Truncation estimate]\label{loc:trunc}
For every $L\ge1$, set $v_L=\min(f_0\circ u,L)$. Then
\[
                        \int_{U_+}|dv_L|^2\le C E(1+L).
\]
\end{proposition}
\begin{proof}
Write $X=\int|dv_L|^2=\int dv_L\wedge *d(f_0\circ u)$.
By \eqref{loc:logid} and Theorem~\ref{loc:globalarea} the error integral
is at most $C\sqrt{X E}$. Integrate the angular term by parts.
The interior contribution is at most $CL E$ since $d\alpha$ is
smooth in the cut. The boundary contribution is at most
$C(LE+\sqrt{XE})$ by \eqref{loc:seamintbound} applied to $v_L$.
Use the preceding exhaustion, on which $v_L$ vanishes on each
transverse edge, and approximate the truncation by smooth ones.
Absorb the square-root terms to obtain the result.
\end{proof}

In particular $f_0\circ u$ is uniformly bounded in $L^1$ on
each fixed compact patch. Enlarge the patch to a connected bounded
Lipschitz domain meeting a Lagrangian edge in an interval. Since
$v_L$ vanishes there, Poincar\'e and the two-dimensional Sobolev
inequality give $\int v_L^4\le C L^2$. The area of
$\{f_0\circ u\ge L\}$ in the patch is at most $C/L^2$. Integrating
this distribution bound proves the assertion.

\subsubsection{Angular and energy limits at a point of the divisor}
Consider either a smooth disc with the whole diameter sufficiently
near $\lambda=\pi$, or a punctured solution in $N$ with
$\lambda(u(0,t))\to\pi$ on both rays. In both cases assume
\[
 H(r)=E(r)+\int_{D_r^+}u^*\omega_\epsilon<\infty,\qquad
 E(r)=\int_{D_r^-\times\Sigma}|F_A|^2+2\int_{D_r^+}u^*\omega_0 .
\]
For a punctured disc these integrals omit the central fiber and the
point on the map side. The notation $H(r)$ in this calculation denotes
energy, and $H_r$ denotes the comparison of frames. Set $z=s+it$.
The oriented gauge arc runs from $+ir$ to $-ir$ and the map arc
returns from $-ir$ to $+ir$. Write $q_r=rH'(r)$. The two squared arc lengths,
in surface $L^2$ in angular gauge and in the cut metric respectively,
are at most $Cq_r$. We call a sequence of radii good if it tends to
zero and $q_r\to0$. Such sequences exist since $\int q_r\,dr/r$
is finite. As in Subsection~\ref{loc:sec:jump}, use
$U_r=\bar H_r/|\bar H_r|$ whenever the mean is nonzero.

\begin{lemma}\label{loc:limits}
The sum of the two oriented arc integrals
\[
  \mathcal S(r)=\int_{\gamma_r^+}u^*\alpha+\int_{\gamma_r^-}\Upsilon
\]
has a real limit $S$. There is an $h\in\SU$ with, for small $q_r,r$,
\begin{equation}\label{loc:phases}
 1-|\bar H_r|\le Cq_r,\qquad
 |U_r-h|\le C(E(r)+q_r+r^2).
\end{equation}
On good radii $\int_{\gamma_r^+}u^*\alpha\to S$.
\end{lemma}
\begin{proof}
Stokes on the annulus cancels the straight edges. Both derivatives
are integrable by Proposition~\ref{loc:spectral} and smoothness of $d\alpha$ on
the cut. This gives convergence in $\R$ and the identity
\begin{equation}\label{loc:stokes}
 \mathcal S(r)-S
 =\int_{D_r^+}u^*d\alpha+\int_{D_r^-}d\Upsilon .
\end{equation}
The gauge integral on the arc is $O(\sqrt{q_r})$.

For the second assertion take a log half-annulus with radii
$\rho'<r$ having small angular energies. On it impose angular
gauge and zero radial component on the positive ray. With
$x=\log |z|$, the $L^2(dx\,d\vphi\,d\rho)$ norm of $A_x$ and
its $L^1_x L^2(d\rho)$ norm on the negative ray are bounded by
$Cr\sqrt{E(r)}$. This follows by integrating $-\partial_\vphi A_x=
F_{x\vphi}$ and using $\int e^{2x}dx\le r^2/2$.
On both ends the connection stays in the projection neighborhood,
by the angular length bound from the seam. The two endpoint lifts
have inner product $\bar H_r$ in the order $w_-^*w_+$. The squared
distance of their projectors is $2(1-|\bar H_r|^2)$, proving the first
estimate. Let $V$ be the harmonic extension of the boundary values
of $\Pi$ to the rectangle. If $D_V=\int |dV|^2$, then
\[
               D_V\le\int|d\Pi|^2\le C E(r)
\]
by Proposition~\ref{loc:spectral} and the angular gauge bound.

After conformal transfer to a disc, each value of $V$ lies within
$C\sqrt{D_V}$ of a rank-one projector. Send the point to the
center and bound the variance of the boundary loop by its
$H^{1/2}$ seminorm using Fourier series. Projection onto the top
eigenline multiplies the energy by at most $1+C\sqrt{D_V}$ by
the eigenvalue gap. For a unit lift $w$ the curvature norm of
$w^*dw$ is bounded by half the projector energy density, since
for $b_i=(1-ww^*)\partial_i w$,
\[
  |b_1^*b_2-b_2^*b_1|\le |b_1|^2+|b_2|^2
                  =\tfrac12\sum_i|\partial_i(ww^*)|^2 .
\]
Integrate in radial gauge. The two end paths differ in holonomy
from their short geodesics by $O(q_r+q_{\rho'})$, by coning each
short loop. The geodesic lifts end at $w_-U$ starting from
$w_+$. On the straight edges the mean condition gives total
vertical error at most $Cr\sqrt E$ in this gauge. Thus
\begin{equation}\label{loc:hol}
 2|U_r-U_{\rho'}|\le (1+C\sqrt E)D_V+
                   C(q_r+q_{\rho'}+r\sqrt E).
\end{equation}
These estimates are independent of the modulus. For the
boundary passage one can first integrate on smaller concentric
discs as in Proposition~\ref{loc:ann}. The Cauchy criterion on
good radii and then $\rho'\to0$ give \eqref{loc:phases}.
\end{proof}

\subsubsection{Subtracting the real angle}

Let $\cC(r)$ be the Chern--Simons class on the circle product
obtained from $A$ on the left and the spatial representatives of
$u$ on the right, glued in the matching frames. Its period is $\per$.
The fiber integral on the right is $-2u^*\omega_0$ by
\eqref{cmp:identities}. The mean-zero temporal part pairs trivially with
$\mu\,d\rho$. Hence
\begin{equation}\label{loc:anncs}
        \cC(r)-\cC(\rho')\equiv-E(r)+E(\rho')\pmod{\per}.
\end{equation}
For a small radius abbreviate $E=E(r)$ and set
\[
          b_r=1-h^{-1}\bar H_r,\qquad l=\sqrt{q_r}+E+r^2 .
\]

\begin{lemma}\label{loc:signs}
For $r$ and $q_r$ sufficiently small, with $n_+=n(u(ir))$,
$\lambda_+=\lambda(u(ir))$, one has
\begin{align}
 -E&=4c\lambda_+(n_+,\operatorname{Im}b_r)+O(l^2),\label{loc:fccs}\\
 \mathcal S(r)-S
    &=2(n_+,\operatorname{Im}b_r)+O(l^2)
      =-\frac{E}{2c\lambda_+}+O(l^2).\label{loc:signed}
\end{align}
These formulas also hold with uniform constants on small smooth
discs of small energy whose seam is sufficiently near the cut.
There $S=0$ and $h=1$.
\end{lemma}
\begin{proof}
Write $\phi_\pm$ for the pre-collapse endpoints. The spatial path
in angular gauge has length $O(\sqrt{q_r})$. Thus
\[
 \dist_{\wN}(\phi_-,h\cdot \phi_+)=O(l),\qquad
              |n_--n_+|=O(\sqrt{q_r}).
\]
Indeed in the projection coordinates the endpoint lifts differ
after the constant rotation by $O(l)$ in $L^2(d\rho)$ by
\eqref{loc:phases} and variance. In a fixed local section the
parameters and lifts change by $O(\sqrt{q_r})$ along the path.
This controls the remaining rotation. The second estimate uses
the cut length. Choose representatives equivariant under
simultaneous rotations near the free pre-collapse orbit. Its
stabilizer in $\SU$ is central since the product of commutators
at the cut is $-1$.

In a circle chart the real change in argument on the map arc is
$S+O(\sqrt{q_r}+H(r)+r\sqrt E)$ by \eqref{loc:stokes}. Set
$g_r=\exp(Sn_-/2)$. As $r,q_r\to0$ the map arc has vanishing cut length. Its
endpoints approach the same divisor point after passage to a
subsequence, and the rotation $g_r$ accounts for the change
of angular coordinate up to $o(1)$. In the space before collapse,
$\phi_+$ and $g_r\cdot\phi_-$ therefore have the same limit.
Since $\phi_-$ and $h\cdot\phi_+$ also have the same limit,
every cluster value of $g_r h$ fixes the limiting pre-collapse
tuple. Its stabilizer is the center. We claim that for $r,q_r$
small one may choose $e_r=\pm1$ so that
\begin{equation}\label{loc:axis}
 |e_rg_rh-1|\le Cl,\qquad
       |(n_+,\operatorname{Im}(e_rg_rh))|\le Cl^2.
\end{equation}
For central $h$ we have $S\in2\pi\Z$, so the signed
product is one. Otherwise put $\nu_h=\operatorname{Im} h\ne0$.
The endpoint estimates give
$2|\nu_h\times n_-|=|(\Ad_h-1)n_-|\le Cl$. Hence $n_-$
is within $Cl$ of one of the poles $n_*=\pm \nu_h/|\nu_h|$.
For every pole that
occurs along a sequence with $r,q_r\to0$,
$\exp(Sn_*/2)h$ is central by the preceding argument.
Choose $e_r$ accordingly. Then
\[
 e_rg_rh-1=e_r\sin(S/2)(n_--n_*)h .
\]
Right multiplication by $h$ preserves the plane perpendicular
to $n_*$ in the imaginary quaternions. Since
$(n_--n_*,n_*)=-|n_--n_*|^2/2$ and $|n_+-n_*|\le Cl$,
the axial component is $O(l^2)$. This proves \eqref{loc:axis}.

Replace the map arc by rotation through $S$ to
$\phi'_-=g_r\cdot \phi_-$ and a short join to $\phi_+$. The latter has
length $O(l)$ in both metrics by interpolating the circle
coordinates and the positive square root of the radial variable.
The two paths have the same relative winding, since their
lifted changes differ by a multiple of $2\pi$ tending to zero.
When $S\ne0$, the arc has normal radius $O_S(\sqrt{q_r})$.
Indeed its minimum radius times the absolute change of argument
is bounded by its cut length up to a uniform factor, and its
radial oscillation is similarly bounded. Thus the rotation
has cut length $O_S(\sqrt{q_r})$. A local primitive of $\omega_0$
vanishing at one endpoint bounds the change of class by
$O(l^2)$, using the homotopy in the open collar.

On the rotation piece use the full gauge
$\exp(t'S n_-/2)g_r^{-1}$, $0\le t'\le1$, on the conjugated
representatives. The spatial result is constant at $B(\phi'_-)$,
the time component is $Sn_-/2$, and the contribution relative to
the path with zero time component is $2c\lambda_- S$. This equals
$2c\pi S+O_S(q_r)$, also for $S=0$. The remaining short
comparison has gauge $H'_r=e_rg_rH_r$. The sign can be inserted
by a surface-constant gauge path of zero relative class.
The spatial intertwining equation and the cap mean estimate
give $\|H'_r-1\|_{H^1_\Sigma}=O(l)$. The covariant Poincar\'e
inequality here follows by compactness, since a parallel section
with zero cap mean vanishes in this model.

The short comparison contributes
$2\langle\mu_+, \operatorname{Im}(1-e_rg_r\bar H_r)\rangle+O(l^2)$.
Indeed insert the full gauge interpolation from $H'_r$ to $1$
on the constant representative, of distance $O(l)$ to $1$ in
$W^{1,3}([0,1]\times\Sigma)$ by \eqref{loc:eq:extension}.
In the transgression relative to $B(\phi_+)$ the spatial paths
contribute quadratically by their $L^2$ lengths. On the gauge
interpolation the linear term is twice the integral of the time
derivative against $\mu_+\,d\rho$. Replacing the Maurer--Cartan
form by the derivative and the conjugated curvature by
$\mu_+\,d\rho$ costs $O(l^2)$ by H\"older. By \eqref{loc:axis} we can
replace $1-e_rg_r\bar H_r$ by $b_r$ in the pairing.
Thus $\cC(\rho')\to 2c\pi S$ modulo $\per$ along good inner radii.
Equation \eqref{loc:anncs} now proves \eqref{loc:fccs}, since all
remaining terms are small.

For the flux lift the projected gauge arc from $\phi_+$ to $\phi'_-$,
with endpoint cap lifts $1,(H'_r)^{-1}$. Both paths have length
$O(l)$ in the parameter metric and cap $L^2$ respectively, using
a local section and then a short rotation. The angular integrals
of the parameter and map paths sum to $S+O(l^2)$ modulo $2\pi$,
by the short projected loop and $\alpha=d\theta+\alpha_R$. The
lift contributes
\[
 2\left(n_+,\operatorname{Im}\int w_D^*dw_D\right)+O(l^2)
       =2(n_+,\operatorname{Im}(1-e_rg_r\bar H_r))+O(l^2).
\]
Here the star uses the cap average and angular gauge removes
the base component. Indeed, if $w_0=1$ is the initial lift,
\[
 \left|\int(w_D-w_0)^*\,dw_D\right|
 \le\sup\|w_D-w_0\|_{L^2(d\rho)}
              \int\|dw_D\|_{L^2(d\rho)}=O(l^2).
\]
The linear term is $m((H'_r)^{-1})-1$, whose imaginary part
equals that of $1-e_rg_r\bar H_r$ by quaternionic conjugation. Equation \eqref{loc:stokes} removes the multiple
of $2\pi$, proving \eqref{loc:signed}. On smooth discs both limits
are fixed at the smooth center, $S=0,h=1$. Only the central
case of \eqref{loc:axis} occurs, so the estimates are uniform for
$H(r)+q_r+r^2$ small and the whole diameter in the collar.
\end{proof}

\subsubsection{A direct estimate for the residual energy}\label{loc:sec:decay}

The reason for retaining the second signed equation is the
following inequality. The constants are independent of the
angular sector.

\begin{lemma}\label{loc:strict}
For sufficiently small $\gamma>0$ there are $\theta>0$ and a
fixed surface $L^2$ neighborhood $G$ of the matching family
near $\lambda=\pi$ such that
\begin{equation}\label{loc:strictest}
            {\bf 1}_G\,T\le (1-\theta)P+\gamma B .
\end{equation}
\end{lemma}
\begin{proof}
Consider a trace where both cutoffs are identically one.
Proposition~\ref{loc:spectral} identifies the projected
variation with $T_\phi v+d_B\xi$, $m(\xi)=0$, and the
horizontal cap derivative with $-\xi|_D$. Here $B$ in $d_B$
denotes the surface representative. On the cap $T_\phi v=b'\rho$
with $b'=d\mu_\phi(v)$. The relevant form of Lemma~\ref{loc:cap} is
\begin{equation}\label{loc:fccap}
 2\pi m(|\xi|^2)\le \|d_B\xi+b'\rho\|^2_{L^2(D)},\qquad b'\in\g .
\end{equation}
For the zero Fourier mode the mean vanishes. Its variance is
bounded by its radial energy times $\int f(1-f)\,d\ell<1$.
Thus equality forces that mode to vanish and then $b'=0$.
For a nonzero Fourier mode $k$ diagonalize
$\operatorname{ad}_\mu/(2\pi)$, with eigenvalue $i\sigma$,
$|\sigma|\le\lambda/\pi$. For its scalar coefficient $Y$ the
difference in \eqref{loc:fccap}, divided by $2\pi$, is
\[
 \int_{-\infty}^0\!\left(
  |Y'-(1-f)Y|^2+
  \big((k+\sigma f)^2-(1-f)^2\big)|Y|^2\right)d\ell .
\]
The endpoint term vanishes since $f(0)=1$ in logarithmic
coordinates and every nonzero mode has finite $H^1$ norm
on the tail in $\ell$, hence tends to zero there. Both terms
are nonnegative. A nonzero equality mode has $|k|=1$ and
$\sigma=-k$ on comparing the angular factors where $0<f<1$.
Thus $\lambda=\pi$ and the real equality fields have the form
\[
 \xi=Y(\ell)\Ad_{\exp(-n\vphi/2)}q,\quad q\perp n,\qquad
 Y'=(1-f)Y,\quad Y(0)=1 .
\]
Here $\ell$ is the logarithmic radius and $\vphi$ the angle on
the surface disc.

\emph{The equality case.}
Since $|D\Pi(p)|_{\rm HS}^2=2m(|\xi|^2)$, the cap inequality
and orthogonal projection give $T\le P$ at a trace. If
$T=P>0$, both inputs equal their projections and vanish off the
cap. On the cap the first input is
\[
 Y(1-f)\Ad_{\exp(-n\vphi/2)}
                  (q\,d\ell-nq\,d\vphi).
\]
Thus $p_2=*_\Sigma p_1$ corresponds to $nq$. The zero exterior
variations give the based conjugations $v_q,v_{nq}$, up to a
common sign. Put
\[
 I_f=\int_{-\infty}^0 Y^2 f'\,d\ell .
\]
We have $0<I_f<1$ since $\int f'\,d\ell=1$ and $Y<1$ on the
increasing part of $f$ below one. By \eqref{loc:alphasign}
the tuple term in $B$ is $4|q|^2$. The cap term is
$-2(n,m([\xi_1,\xi_2]))_{\HH}=-4|q|^2 I_f$.
Indeed $*_\Sigma d\ell=d\vphi$ and $[q,nq]=2|q|^2 n$.
The minus sign comes from the adjoint in $e_1^*e_2-e_2^*e_1$.
Consequently
\[
        T=P=4\pi |q|^2 I_f,\qquad
        \frac{B}{P}=\frac{1-I_f}{\pi I_f}=:\kappa_f>0 .
\]

\emph{Uniformity near the traces.}
Keep $b$ from \eqref{loc:tame}, the projection and all cutoff
functions fixed. Let $C_B\ge1$ bound $|B|/P$ wherever $P>0$,
including the cutoff regions. Let $\mathcal T_\pi$ be the family
of traces at $\lambda=\pi$ with all their gauge translates.
Work first in a tube about $\mathcal T_\pi$ where both cutoffs
are identically one. Set $c_0=\kappa_f/2$. We claim that for
some $0<\eta<1/2$ and a smaller tube $G_0$,
\[
             T\ge(1-\eta)P\quad\Longrightarrow\quad B\ge c_0P .
\]
Otherwise take a sequence at distance tending to zero from
$\mathcal T_\pi$ with $P_j=1$, $T_j\ge1-o(1)$ and $B_j<c_0$.
After gauge and passage to a subsequence the connections
converge in $L^2$ to a trace by compactness of the quotient
family. The input pairs converge weakly in $L^2$ to a pair
still satisfying $p_2=*_\Sigma p_1$. Proposition~\ref{loc:spectral}
gives $T_j\to T$ and $B_j\to B$. Hence
\[
             1\le T\le P\le\liminf P_j=1 .
\]
Equality gives $B=\kappa_f$, a contradiction. The same argument
using only $T\le P$ at the limit shows that for every $\nu>0$
we have $T\le(1+\nu)P$ in a sufficiently small tube.

\emph{Choice of constants.}
The constants $C_B,c_0,\eta$ and $G_0$ depend only on the
fixed geometric data, cap profile and cutoffs. Choose in order
\[
 0<\gamma<\min\left\{\frac{b}{2c},\frac{\eta}{4C_B},
                                  \frac{1}{4C_B}\right\},
 \qquad
 0<\theta<\min\left\{\frac{\eta}{2},\frac{\gamma c_0}{2},
                                  \frac14\right\}.
\]
Finally choose $w_0>0$ so that
$G=\{\dist_{L^2}(\,\cdot\,,\mathcal T_\pi)<w_0\}\subset G_0$
and $T\le(1+\gamma c_0/2)P$ on $G$. Shrinking this tube
does not change the cutoffs or $C_B$. On $G$ where
$T\ge(1-\eta)P$ the right side of \eqref{loc:strictest} is
at least $(1-\theta+\gamma c_0)P$, which dominates $T$.
Elsewhere on $G$ it is at least $(1-\theta-\gamma C_B)P$,
which dominates $(1-\eta)P$. The latter lower bound for the
right side is positive for $P>0$ also off $G$, proving the
assertion.
\end{proof}

\begin{proposition}\label{loc:power}
For some $C$ and almost every sufficiently small $r$,
\begin{equation}\label{loc:diff}
                 H(r)\le C\{rH'(r)+r^2\}.
\end{equation}
The constants are uniform for smooth discs of sufficiently small
combined energy with all seam values sufficiently close to $\pi$. On the reflected patch the
measure of $H$ satisfies $H(B_\rho(x))\le C\rho^\tau$ at all
nearby centers, with a possibly smaller $\tau>0$.
\end{proposition}
\begin{proof}
Fix the tube $G$ of Lemma~\ref{loc:strict} before choosing the
seam collar and the angular energy threshold. Take the collar
so small that its matching traces have distance less than
$w_0/4$ from $\mathcal T_\pi$. In the rectangle of
Lemma~\ref{loc:limits} choose $q_r,q_{\rho'}$ small enough that
the surface lengths of the two end arcs are at most $w_0/4$.
The entire boundary then lies in the tube of radius $w_0/2$.
We write $G$ also for its preimage in the rectangle and claim
\begin{equation}\label{loc:fcsharp}
 \pi D_V\le\int_G T+C(E^{3/2}+rE).
\end{equation}
On the conformal disc the function
$(\dist_{L^2}(\,\cdot\,,\mathcal T_\pi)-w_0/2)_+$ has zero
boundary trace and Dirichlet energy at most $CE$, by gauge
invariance and the derivative bound $\|p_i\|_2$ for the distance.
It is at least $w_0/2$ off $G$. Hardy's inequality gives
\[
            \int_{G^c}(1-|z|)^{-2}\le Cw_0^{-2}E .
\]
The interior harmonic estimate
$|dV|^2\le CE(1-|z|)^{-2}$ gives
$\int_{G^c}|dV|^2\le CE^2$, with $C$ now depending on $w_0$.
In
$D_V=\int(dV,d\Pi)$ the part off $G$ therefore costs
$O(E^{3/2})$. On $G$ replacing $d\Pi$ by its covariant
derivative costs $O(rE)$ by angular gauge. Use
$2(dV,D\Pi)\le |dV|^2+|D\Pi|^2$ and absorb. This proves
\eqref{loc:fcsharp} without taking a limit of neighborhoods.

By \eqref{loc:fccs}, $2\pi|b_r|\ge E/(2c)-Cl^2$. The difference
between $|b_r|$ and $|h-U_r|$ is at most $Cq_r$. Combine
\eqref{loc:hol}, \eqref{loc:fcsharp} and \eqref{loc:strictest}, letting
$\rho'$ go to zero through good radii. Write $E=E_g+E_m$,
where $E_m=2\int u^*\omega_0$, and put $A_\alpha=\int u^*d\alpha$
on the right. We obtain
\begin{align*}
 \frac{E}{2c}
 &\le (1-\theta)\frac{E_g}{2c}
             +\gamma\int_{D_r^-}B+\mathcal E_r\\
 &\le (1-\theta)\frac{E_g}{2c}
       -\gamma\frac{E}{2c\lambda_+}-\gamma A_\alpha+\mathcal E'_r,\\
 |\mathcal E_r|+|\mathcal E'_r|
 &\le C(q_r+E^{3/2}+r^2+r\sqrt E).
\end{align*}
The second line uses \eqref{loc:stokes} and \eqref{loc:signed}.
We retain the angular term to estimate the two energies at once.
Set $\Omega=\omega_0+b\,d\alpha$. Since
$E_m/2=\int_{D_r^+}u^*\omega_0$, moving terms to the left gives
\[
 \frac{\theta}{2c}E_g+
 \left(\frac1{2c}-\frac{\gamma}{2b}\right)E_m
 +\frac{\gamma E}{2c\lambda_+}
 +\frac{\gamma}{b}\int_{D_r^+}u^*\Omega
 \le C(q_r+E^{3/2}+r^2+r\sqrt E).
\]
The choice $\gamma<b/(2c)$ leaves a coefficient at least
$1/(4c)$ on $E_m$. By \eqref{loc:tame} the last integral
controls the cut area. Thus the left side is at least
$\mu_*H(r)$ for a fixed $\mu_*>0$. Since $E\le H$, choose
the small energy threshold so that $C\sqrt E\le\mu_*/4$
and use $Cr\sqrt E\le\mu_*E/4+C^2r^2/\mu_*$. We obtain
$H(r)\le C'(q_r+r^2)$.
If $q_r$ exceeds the fixed angular threshold, the same estimate
follows by increasing $C'$ using the bound on the total energy.

Thus $H+r^2\le C r(H+r^2)'$. Integration gives power decay.
The proof with $h=1,S=0$ is uniform on smooth discs in the
collar. At a seam center $it\ne0$ start with radius $|t|/2$,
using the central estimate for its initial energy and for
larger radii. Decrease the exponent below both decay exponents
and two. For interior centers at distance $a'$ from the seam
use the interior estimates at scale $a'/4$. For the gauge
density integrate the four-dimensional curvature estimate
over surface centers. The multiplicity contributes at most
$C(a')^2$, giving a fiber density bound $C(a')^{\tau-2}$.
The ordinary map estimate gives the same bound. This proves
the claim for radii smaller than $a'/8$, and larger balls are
covered by seam balls of comparable size.
\end{proof}

In the smooth case, for all seam centers on the middle half of a fixed
disc one can start the decay estimate at a common radius. Thus the
ball estimate there has a common constant, which can depend on this radius.

\subsubsection{A potential on the double}\label{loc:potential}
On a half-disc mapped into the region where $f_0=-\log|w|$,
write $F=f_0\circ u$ and reflect $F$ evenly. Under the ball estimate
of Proposition~\ref{loc:power}, there is a function $b_1$ on a smaller
double disc with
\begin{equation}\label{loc:potentialest}
 F-b_1\ \text{harmonic},\qquad
 \|b_1\|_{C^{0,\beta}}\le C,\qquad
 \int_{B_\rho}|db_1|^2\le C\rho^{2\beta}
\end{equation}
for $0<\beta<\tau/2$, decreasing $\tau$ to be less than two.
For a punctured disc, harmonicity is asserted only away from zero,
while the two estimates hold across zero. The constants depend on
the patch and the ball bound, independently of the minimum normal radius.

\begin{proof}
In the punctured case take tests supported off zero. Stokes in \eqref{loc:logid}
with a test function $v$ up to the straight boundary gives
\[
 \int_{D^+}dF\cdot dv
 =\int_{D^+}v\,u^*d\alpha+\int_{D^-}v^r\,d\Upsilon
     +\int_{D^+}dv\wedge e+\int_{D^-}dv^r\wedge\Upsilon ,
\]
where $v^r$ is the reflected test function. The seam terms cancel. For a test function on the double take
$v$ to be the sum of its restriction to $D^+$ and its reflected
restriction from $D^-$. Even reflection of $F$ now gives
$-\Delta F=\zeta-\operatorname{div}V_0$
with $|\zeta|(B_\rho)+\int_{B_\rho}|V_0|^2\le C\rho^\tau$
by Proposition~\ref{loc:spectral} and Proposition~\ref{loc:power}. We used
$\rho^{1+\tau/2}\le\rho^\tau$ for the base curvature. In the punctured case extend
these right hand terms without mass at zero.

Solve for this right hand side on the whole smaller disc by
convolution with $(2\pi)^{-1}\log(1/|z|)$ after cutoff, calling
the solution $b_1$. To compare values distance $h'$ apart, the
near contributions are bounded by
$C((h')^\tau(1+|\log h'|)+(h')^{\tau/2})$.
On dyadic annuli of radius $r>2h'$ the two kernel differences
are bounded by $Ch'/r$ and $Ch'/r^2$, against masses $Cr^\tau$
and $Cr^{1+\tau/2}$ respectively. This gives every exponent
$0<\beta<\tau/2$. Mollifying and testing against the oscillation
of $b_1$ times a squared cutoff on $B_{2\rho}$ gives
$\int_{B_\rho}|db_1|^2\le C(\rho^{2\beta}+\rho^\tau)$.
Indeed the measure term costs at most $C\rho^{\beta+\tau}$,
and the field term is absorbed by Cauchy--Schwarz.

\end{proof}

\subsubsection{Extraction of the punctured limits}
\begin{proof}[Proof of Theorem~\ref{loc:cutcompact}]
In this proof $\nu$ denotes a measure, while the radial variable
on the target is always denoted by $\lambda$.
On the product collar let $\gamma$ be the weak local limit of the
reflected measures of \eqref{cmp:localE}, and $\nu$ that of the combined measures
defining $H$. These exist after extraction by Theorem~\ref{loc:globalarea}.
Use Theorem~\ref{loc:lim} on a countable exhaustion of the matching line.

Suppose $\lambda_\infty(z)=\pi$ and $\nu(\{z\})$ is below a small
fixed threshold. Choose the threshold smaller than half the smooth
energy threshold in Proposition~\ref{loc:power} and half the threshold
of Lemma~\ref{loc:osc} for a tolerance much smaller than the width of
the collar used in that proposition. Fix a small continuity disc at
$z$ on which both thresholds still hold for the sequence and the
limiting seam values are within this tolerance of $\pi$. At all
nearby centers use the same smaller radius in Lemma~\ref{loc:osc}.
The annular means converge uniformly at that radius by strong local
$L^2$ convergence. Thus the actual seam values are uniformly high
on a smaller disc, including its center.

Proposition~\ref{loc:power} now gives a common ball estimate. Morrey's
inequality in the cut gives a uniform H\"older bound for the maps up
to the diameter. On passing to a subsequence the central images tend
to a point of $R$, since the scalar trace of the uniform limit equals
$\lambda_\infty$. A smaller fixed patch therefore lies in one normal
chart. By \eqref{loc:potentialest} the even functions $F_n-b_{1,n}$ are
harmonic on the full double and uniformly bounded in $L^1$ by
Proposition~\ref{loc:trunc} and its consequence. The mean value property
bounds $F_n(z)$ from above, a contradiction. The threshold was
independent of $z$. This proves finiteness of the contact set.

On a compact interval away from the contacts bound the limiting
values on a slightly larger interval by $a<\pi$. Choose
$a<a'<b<b'<\pi$. Discard the finitely many atoms above a threshold
small enough for Lemma~\ref{loc:osc}, Proposition~\ref{loc:prop:half} and
Theorem~\ref{loc:thm:local} with compact image $C_b$. At each remaining
point, first work at a fixed small continuity radius as above.
The seam values are eventually below $a'$ on a neighborhood.
Proposition~\ref{loc:prop:half} confines a smaller half-disc to $C_b$.
Theorem~\ref{loc:thm:local} gives smooth local convergence there, so in
particular no positive seam atom remains there.

At a discarded point use punctured half-annuli at fixed dyadic
scales. The limiting mass on the annuli enlarged by a factor of
four on both sides tends to zero. Their seam portions are eventually
confined by the preceding argument on each fixed scale. By averaging
on the two flanking annuli choose inner and outer semicircles of
arbitrarily small map length as the scale shrinks, taking the sequence
limit first. Lemma~\ref{loc:lem:cross} confines the intervening map
annulus to $C_{b'}$. Applying Theorem~\ref{loc:thm:local} on smaller
patches gives a confined punctured limit. In the proof of
Proposition~\ref{loc:prop:period} the approximants are needed inside
a fixed circle only to compute the class modulo $\per$. This uses
their open representatives, with no uniform bound on the interior
image. All estimates of the limiting class are on the confined
arcs. Hence every such positive atom is at least $\per$, including
at scalar value zero. The total bound makes this exceptional set
finite even on exhausting the complement of the contacts.

Finally take a disc about each contact avoiding all other exceptional
seam points. In the two interiors apply ordinary local compactness
for ASD connections and for maps into the compact cut. Here one
uses the interior small-energy estimates on four-balls and on
map discs with the uniformly taming form $\omega_\epsilon$,
respectively. They exclude only finitely many additional concentration
points by the integral bounds. Shrink the disc to avoid their projections
other than the center. The limiting map misses $R$ in its punctured
interior. Indeed locally the normal component satisfies
$\bar\partial w=a w+b\bar w$ with bounded coefficients, by smoothness
and invariance of $TR$. Absorb the second term into the first by the
bounded quotient $\bar w/w$, set to zero at zeros. A local Cauchy
integral gives an integrating factor, so a zero is isolated with
positive winding unless the map lies in $R$. An isolated zero would
persist on the approximants by winding on a small circle. The other
case contradicts convergence on the adjacent open seam. On overlaps
the transition equation for the gauges gives smooth subsequential
limits of the transitions, which satisfy the cocycle condition.
Thus the local limits glue with their matching frames. A diagonal
subsequence and lower semicontinuity give the assertion.
\end{proof}

\subsection{Removal at a point of the divisor}\label{loc:sec:frac}
The preceding argument leaves a punctured triple. Its natural
extension uses the real change of argument, including its integral
turns. We write $K$ for the extended frame and use the branch of
$\log z$ on the right half-disc whose argument lies in $[-\pi/2,\pi/2]$.
\begin{theorem}[Punctured removal]\label{loc:rem}
Let $(A,u,k)$ solve the mixed equation smoothly off the central fiber, with a smooth matching
frame on each open ray. Assume $u$ takes values in the open target
there, $\lambda(u(it))\to\pi$ at both ends of the punctured diameter,
and that
\[
 E(r)=\int_{D_r^-\times\Sigma}|F_A|^2+2\int_{D_r^+}u^*\omega_0,\qquad
 H(r)=E(r)+\int_{D_r^+}u^*\omega_\epsilon
\]
are finite, with all integrations taken off the puncture.
By Proposition~\ref{loc:power} the differential inequality
\eqref{loc:diff} holds.
In particular $H(r)=O(r^\tau)$ for some $\tau>0$. There is a
single limiting point of $u$ on $R$. In a circle chart there is a
unique $d>0$ such that
\begin{equation}\label{loc:model}
      u=(y,z^d e^L),\qquad |\arg z|\le\pi/2,\qquad
      (y,L)\in W^{1,p_0}(D^+),\quad A\in W^{1,p_0}(D^-\times\Sigma)
\end{equation}
in a weak gauge for some $p_0>2$ on a smaller patch.
In equivariant representatives the endpoint frames satisfy
\[
    K_-(0)=hK_+(0),\qquad h=\pm\exp(-\pi d n_0/2),\quad n_0=n(y(0)).
\]
The frame equal to $K_+$ on the positive ray and $h^{-1}K_-$ on
the negative ray belongs to the single trace space in \eqref{loc:trace}.
\end{theorem}
\subsubsection{Recovering the order without a measure at zero}\label{loc:sec:lift}

Morrey's lemma applied to the cut map gives a unique H\"older
limit in $R$ by Proposition~\ref{loc:power}. Here one can first
embed the compact cut in Euclidean space and extend the bounded
$W^{1,2}$ map across zero by a logarithmic cutoff. Use one circle
chart and let $F=-\log|w|$. Away from zero the normal equation gives
\begin{equation}\label{loc:polar}
        *dF=-u^*\alpha+e,\qquad |e|\le C|du|_{\rm cut}.
\end{equation}
In fact the normal quotient complex structure at $R$ is $i$,
and the error in the normal row is $O(|w|)$ before division.
In the equivariant collar the stabilizer rotates the normal line,
which fixes this complex structure with the positive orientation.

\begin{lemma}\label{loc:bocher}
There are $d>0$ and a H\"older function $b_0$ on a smaller double
disc such that, on even reflection,
\[
 F=d\log(1/|z|)+b_0,\qquad S=\pi d,\qquad
            \int_{B_\rho(x)}|db_0|^2\le C\rho^{2\beta}
\]
for some $\beta>0$ and all nearby balls.
\end{lemma}
\begin{proof}

Apply \eqref{loc:potentialest}, extending just the source terms in its
proof across zero. In particular the harmonic remainder on the
punctured disc is allowed to have a logarithmic singularity.
The harmonic function $F-b_1$ on the punctured double is bounded
below. Its mean is affine in $\log r$. After adding a constant
to make the function positive, every angular Fourier coefficient
is bounded in modulus by this mean. No negative power of $r$
can occur in any nonconstant mode. Subtracting the logarithmic
mean leaves a removable harmonic function, as one sees by the
Poisson series from any smaller fixed circle. The coefficient
$d$ of $\log(1/r)$ is nonnegative and must be positive since
$w\to0$. This proves the asserted form and estimate for $b_0$.

Finally choose good circles on which
$r\int_{\gamma_r^+}|db_0|^2\to0$ as well. Integrating
\eqref{loc:polar} on the right semicircle, the error tends to zero
and $-d\int_{\gamma_r^+} *\dd\log(1/|z|)=\pi d$. Lemma~\ref{loc:limits} identifies this with $S$.
\end{proof}

On the punctured right half-disc choose a branch of $\log w$ and
put $L=\log w-d\log z$. Its real part is $-b_0$ and
\eqref{loc:polar} controls $|d\operatorname{Im} L|$ by
$|db_0|+C|du|_{\rm cut}$. The ball estimates in Proposition~\ref{loc:power} and
Lemma~\ref{loc:bocher} therefore give
$\int_{B_\rho(x)\cap D^+}|dL|^2\le C\rho^{2\beta}$ on balls
away from zero, decreasing $\beta$ if necessary. On each
half-annulus of radii $r/2$ and $2r$, apply Poincar\'e on smaller
balls and half-balls, and sum the estimates for the differences
of consecutive dyadic averages. This gives oscillation
$O(r^\beta)$ on the middle half-annulus. Overlapping annuli
give a summable bound down to the puncture. Thus the two rays have the same $L(0)$. Decreasing
$\beta$ if needed, we obtain
\begin{equation}\label{loc:ren}
 \int_{D_r^+}|d(y,L)|^2+\int_{D_r^-\times\Sigma}|F_A|^2
                    \le Cr^{2\beta}.
\end{equation}
\subsubsection{Small orders and the graph estimate}\label{loc:graph-estimate}

We give a version requiring only the simultaneous rotation
symmetry for the first normal jet. In the graph
$(z,y,L)\mapsto(z,y,z^d e^L)$ write the blocks of $J$ as
$A_1,B_1,C_1,D_1$ in that order, with normal output in the
second row. The pulled-back structure on $(a',v,l')$ is
\begin{equation}\label{loc:graph}
 \left(ia',\,A_1v+B_1(wH'),\,
 il'+w^{-1}C_1v+w^{-1}(D_1-i)(wH')\right),
                \qquad H'=l'+d a'/z .
\end{equation}
At a divisor point the stabilizer $\exp(tn)$ acts by angle $2t$
on the normal line, trivially on the fiber of $n:R\to S^2$, and
by the ordinary rotation on the orbit plane. In an equivariant
unitary circle frame a $\bar w$ term in $C_1v$ would require
weight two on the complexified tangent of $R$. There is none.
Changing the frame by $e^{i\phi(y)}$ adds only complex-linear
terms in $w$ at this order, since $D_1(y,0)=i$. Thus throughout
the chart
\[
 C_1(y,w)v=w C_*(y)v+O(|w|^2)|v|,\qquad
                  D_1(y,w)-i=O(|w|).
\]
This gives a
vertical limit $J_{\log}(v,l')=(J_Rv,il'+C_*v)$. All errors in
the vertical columns of \eqref{loc:graph} are $O(r^d)$ and those
in the base column are $O(r^{d-1})$, where $r=|z|$. These bounds
survive derivatives in $(y,L)$ on bounded sets. Each base
derivative costs a factor $r^{-1}$ on comparable annuli. With
the additional cutting-circle symmetry one can replace $d$ by
$2d$ in these error estimates.

For $|z_*|=r$ on a disc of radius $\kappa r$ about $z_*$ put
\[
   \xi=(z-z_*)/r^{1-\eta},\qquad
              0<\eta<\min(1,\beta,d/3).
\]
Near the seam take $z_*$ on the seam and use a half-disc.
This changes the graph coordinate only. The ASD metric is kept
fixed. The base column error and its $j$th $\xi$ derivatives
are $O(r^{d-(j+1)\eta})$, $0\le j\le2$.
The boundary representative depends on the phase
$\operatorname{Im}L\pm S/2$ and the radial variable
$|t|^{2d}e^{2\operatorname{Re}L}$, with scaled radial derivatives
$O(r^{2d-j\eta})$ at fixed $L$. Thus the two coefficient
derivatives needed in the graph estimate are uniformly bounded.
The boundary sum inverse is uniform by the vertical total
reality in the next paragraph and the triangular base
column. The graph coordinate has boundary tangent $i\R$.

\paragraph{Total reality of the limiting boundary condition.}\label{loc:sec:mixed}
Fold the map to the left. At the limiting positive representative
let $P_*$ send $(v,l')$ to the pre-collapse tangent with divisor
part $v$, angle velocity $\operatorname{Im}l'$ and zero radial
velocity. Write $T_*=dB$, and
\[
 \J=(*_\Sigma,-J_{\log}),\qquad
 \mathcal L=\{(T_*P_*V+d_{B_*}\xi,V): m(\xi)=0\}.
\]
We first use the Euclidean quaternion norm on surface $L^2$ one-forms,
with gauge parameters in $H^1$. Put $V=(v,l')$. We show that
the sum map from $\mathcal L\oplus\mathcal L$ given by
$(a,b)\mapsto a+\J b$ is an isomorphism.

If $(p_1,V),(*p_1,-J_{\log}V)$ both lie in $\mathcal L$ with
gauge functions $\xi_1,\xi_2$, integration by parts using
\eqref{cmp:identities} gives
\[
 \|p_1\|^2+\frac{\omega_0(v,J_Rv)}{2c}
                 =\int_D([\mu,\xi_1],\xi_2)_{\HH}\,d\rho .
\]
The cross terms vanish by the two means. The right hand side is
at most $\|p_1\|^2$ by \eqref{loc:fccap} on both inputs. Equality with
$p_1\ne0$ forces zero exterior forms and the two cap modes
$q,nq$. The based holonomies on the exterior then give divisor
entries $v_q,v_{nq}$, up to the same convention of sign on both.
They are positively oriented in the ruling by $d\alpha$, in
contradiction with the pair $(v,-J_Rv)$. If $p_1=0$ then both
gauge functions vanish by \eqref{loc:fccap} and the zero exterior
equation. Since the representative recovers the moment and
based holonomies, $V,J_{\log}V$ both belong to $\ker P_*$,
a real line. Thus $V=0$.

The sum map into the full ambient space has Fredholm index zero.
The two surface functions give index $3(2-2g)$ by $d\oplus *d$,
the two means subtract six and the net finite dimensional
contribution is $6g$. This proves invertibility. The same
inverse acts at surface orders $W^{j+1,p}\to W^{j,p}$ for
$j=-1,0,1$ by surface ellipticity, including the smooth finite
rows. In the graph problem the base projects to the real sum
$i\R+(-i)i\R$ with invertible diagonal, so the graph sum is
invertible too. This verifies the inverse used in \eqref{loc:curv}
on either ray and uniformly over the orbit.
\subsubsection{Uniformity of the graph estimate}\label{loc:app:graph}

We check the use of Subsection \ref{original:sec:5.1} in the scaled charts
of Subsection~\ref{loc:sec:lift}. All norms on the graph are for a
positive Hermitian metric, obtained by adding a fixed metric to
its pullback under the graph complex structure. Its first two
derivatives and equivalence constants are bounded by
\eqref{loc:graph} and the choice of $\eta$. On the straight edge
use the whole graph boundary, with the base along $i\R$.
Write $X$ for the folded graph, $B_X$ for the resulting
representative and $T_X$ for its full derivative, including
the base. In the normal gauge obtained by parallel extension
of the matching frame write
\[
 A=\beta+\psi\,dt,\quad p=F_{t\Sigma},\quad h=*_\Sigma F_\beta,
 \quad v=\partial_t X,\quad U=(p,v),\quad
                   e=\|F_A\|_2^2+|dX|^2 .
\]
In this appendix $h$ denotes the curvature component. At the edge
\[
    U=(T_Xv-d_{B_X}\Phi,v),\qquad  m(\Phi)=0,\qquad
                    h=\mu(X)*_\Sigma d\rho .
\]
Thus $\|\Phi\|_{H^1}\le C\sqrt e$ by the uniform boundary
inverse. The base component of $v$ is included in its norm.

Let $R_X$ be this real parametrization on all allowed tangents
and mean-zero functions. Write $P_1,P_2$ for the orthogonal
projections onto its range and the complex translate and let
$Q=(P_1+P_2)^{-1}$. By the sum isomorphism, $Q$ is uniformly
positive, commutes with the folded complex structure $\J_X$,
and makes the two spaces orthogonal. In addition $Q-1$ maps
surface $L^2$ to $H^2$ with the same bound for one parameter
derivative. To see this use
$P_1=R_X(R_X^*R_X)^{-1}R_X^*$. In $R_X^*\J_X R_X$ the
function-function pairing is multiplication by
$\pm\operatorname{ad}_\mu *d\rho$ by integration by parts.
The other terms are smooth finite rows or columns. The first
projected function is in $H^1$. For the next projection the
function source is consequently in $H^1$ and the constrained
normal equation gives $H^3$. Applying $R_X$ gives $H^2$.
This proves the gain for $P_1\J_X P_1$ and hence for
$P_1P_2,P_2P_1$. Use
\[
       Q-1=-(P_1P_2+P_2P_1)Q^2 .
\]
Differentiating the constrained inverses gives the stated
bound since the representative and graph coefficients have
two bounded derivatives. An arbitrary finite graph-graph
pairing makes no difference in this argument.

On a patch of radius $a_0$ put $M=\sup e$ and assume
$a_0\sqrt M$ is small. Extend $Q$ constantly in $s$ in unitary
coordinates. Define
\[
 b_Q=(QU,U)+\|h\|_2^2,\qquad
 j_i=(QU,\nabla_i U)+(h,\nabla_i h).
\]
The normal equations are $\partial_s\beta=-*p$,
$\partial_s\psi=-h$. Thus $\|\beta\|_2\le C+Ca_0\sqrt M$
and $\|\psi\|_2\le C\sqrt M$. The two-derivative gain, surface
$H^2\subset L^\infty$ and duality bound both orders of the
commutator with $\operatorname{ad}_\psi$. The ordinary
derivative of $Q$ is controlled by the edge velocity.
Consequently $b_Q\asymp e$ and $|db_Q-2j|\le C\sqrt M e$.

At the boundary (\hyperlink{equation.5.22}{5.22})--(\hyperlink{equation.5.24}{5.24}) give the leading
term $-(QU,\J_X\nabla_t U)$ in $j_s$. All other terms cost
$C(e+e^{3/2})$ by the cap formula for $d_B h$ and the bounded
first derivative of the graph structure. In differentiating
$U$ take the tangential part of $\nabla_t v$ in the graph
boundary together with $\partial_t\Phi$. Its contribution
vanishes by $Q$-orthogonality. The normal part costs $C|v|^2$
by the second fundamental form. The remaining surface error
is bounded by $Ce$ in $L^2$ except for $[\Phi,d_B\Phi]$.
Its $L^1$ norm is bounded by $Ce$, and the smooth part of
$(QU)_1$ has sup norm $C\sqrt e$ as an upper bound. The
pairing with $d_B\Phi$ is bounded by $C\|\Phi\|_{H^1}^3$
by (\hyperlink{equation.5.25}{5.25}), using Stokes on a $W^{1,3}$ extension.
Thus $|j_s|\le C(e+e^{3/2})$ at the edge.

In the interior differentiating $j$ gives positive derivative
squares and a commutator absorbed at cost $CMe$.
Twice differentiating the homogeneous graph equation gives
$|(\nabla_s^2+\nabla_t^2)v|\le C(|v||\nabla v|+|v|^3)$.
For the gauge entries use the ASD Weitzenb\"ock identity
(\hyperlink{equation.5.27}{5.27}). With $N=\|\nabla_{\beta,\Sigma}(p,h)\|_2$
the leading pairing gives $N^2$ up to $CN\sqrt e$ from
$Q-1$ by surface integration by parts. The cubic integral is
bounded by $Ce(N+\sqrt e)$ by Kato and surface interpolation.
Pairing the remainder with $Q-1$ adds at most
$C(e+e^{3/2})$. These inequalities give
$\operatorname{div}j\ge-C(1+M)e$.

Reflect the density evenly and the current as a vector,
incurring at most $C(M+M^{3/2})$ times line measure.
Integration against a disc Green function at a test center,
choosing the outer circle by averaging, gives the upper bound
\[
 C a_0^{-2}\int e+
          C M\{a_0^2(1+M)+a_0(1+\sqrt M)\}.
\]
The kernel, its gradient and its restriction to a chord
have integral bounds $Ca_0^2,Ca_0,Ca_0$. For a test center
near the boundary use a comparable patch centered on the
seam to define $Q$, and for an interior disc use $Q=1$.
Maximize $e$ times squared distance to the artificial edge.
At that point take a sufficiently small fixed fraction of
the lesser of the distance and $1/\sqrt e$. On the resulting
enlarged patch $M$ is at most four times the central value,
so the second term is absorbed. Small total energy excludes
the choice proportional to $1/\sqrt e$. This proves the
uniform mean value estimate used in \eqref{loc:curv}. The proof
only evaluates coefficients and their derivatives along
the chart image. In particular it does not require a fixed
radius disc in the scaled base coordinate around zero.
This bounds the supremum of the sum of the fiber curvature density
and the graph derivative squared on the half-radius patch by
$C(\kappa r)^{-2}$ times its integral, for small integral.
The extra graph energy is $O(r^{2\eta})$.
Consequently \eqref{loc:ren}, this estimate and the interior estimates
give, on their respective halves,
\begin{equation}\label{loc:curv}
 \|F_A(z)\|_{L^2_\Sigma},\ |d(y,L)(z)|\le Cr^{\eta-1},
       \qquad \|F_A(z)\|_{L^\infty_\Sigma}\le C|s|^{-2}r^\eta
          \quad(s<0).
\end{equation}
The last bound uses interior four-balls of radius $|s|/2$.

After rotation $|s|=r\sin\vphi$ on the gauge half-disc.
These are exactly the two bounds in \cite[Lemma~5.1(ii),(iv)]{W}.
The connection part of \cite[Theorem~5.3(ii)]{W} gives a
$W^{1,p_0}$ extension in a gauge of class $W^{2,p_0}_{\rm loc}$
off the fiber for
\begin{equation}\label{loc:pchoice}
          2<p_0<\min\{5/2,4/(2-\eta)\}.
\end{equation}
Only the connection assertion is used here. The same range gives $p_0(1-\eta)<2$, so the lifted
map is in $W^{1,p_0}$ too.

\subsubsection{The frame and the mean}

Put $\sigma_0=1-1/p_0$. In the weak gauge on each ray,
\[
  d_\Sigma K=KA_\Sigma-B(\phi)K,\qquad
  \partial_tK=KA_t-\Phi K,\qquad  m(\Phi)=0 .
\]
The spatial velocity equation
$F_{t\Sigma}=T_\phi\dot\phi-d_B\Phi$ in the representative and
\eqref{loc:curv} give $\|\Phi\|_{H^1_\Sigma}\le C|t|^{\eta-1}$.
The derivative of the radial coordinate satisfies this bound
because $2d>\eta$. Choose
$p_0/2<b'<\min(p_0,1/(1-\eta))$.
The bulk trace belongs to $W^{\sigma_0,p_0}(I\times\Sigma)$,
in particular to $C^0_t L^{p_0}_\Sigma$. The two frame equations
give a uniform $W^{1,p_0}_\Sigma$ bound and
$W^{1,b'}_t L^{p_0}_\Sigma$ on each ray. The one-sided limits
exist uniformly on $\Sigma$ by compact embedding and uniqueness
of the $L^{p_0}$ limit. The spatial equation now gives strong
$W^{1,p_0}_\Sigma$ convergence.

The two limiting representatives differ by conjugation by
$\exp(-Sn_0/2)$, and irreducibility makes the intertwiner unique
up to sign. This is $h$ of Lemma~\ref{loc:limits}, since transport on
a shrinking arc tends to one in $L^{p_0}_\Sigma$ by the base
$C^0 L^{p_0}_\Sigma$ bound on $A$. Normalize the negative ray
by $h^{-1}$, writing the resulting frame as $\widetilde K$.
Then
\begin{equation}\label{loc:trace}
 \widetilde K\in\cT_{p_0}:=
 W^{\sigma_0,p_0}(I;W^{1,p_0}_\Sigma)
       \cap L^{p_0}(I;W^{1+\sigma_0,p_0}_\Sigma).
\end{equation}
Indeed the time derivative bound glues and gives the
$W^{\sigma_0,p_0}_tL^{p_0}_\Sigma$ estimate since $b'>p_0/2$.
In the difference of the spatial equations absorb the term
$(\Delta\widetilde K)A_\Sigma$ by
$\|v\|_\infty\le\eps\|v\|_{W^{1,p_0}_\Sigma}+C_\eps\|v\|_{p_0}$.
The normalized representatives have the same endpoint and glue
in the fractional time norm by the zero-trace Hardy inequality.
This gives the first norm of \eqref{loc:trace}. The second follows
by the spatial equation and multiplication by $W^{1,p_0}_\Sigma$
on $W^{\sigma_0,p_0}_\Sigma$. The time derivative is taken on
the continuous frame, so the mean equation holds on the full
interval with no point source. This proves Theorem~\ref{loc:rem}.

\begin{corollary}\label{loc:joint}
At a contact in Theorem~\ref{loc:cutcompact}, let $m_z$ be the atom
of the original measure \eqref{cmp:localE}, and $d$ the order in \eqref{loc:model}.
Then
\begin{equation}\label{loc:periodsum}
                    \frac{m_z}{\per}+\frac d4\in\mathbb Z_{>0}.
\end{equation}
In particular a contact of zero original mass has order in
$4\mathbb Z_{>0}$. In the normal coordinate,
$\pi-\lambda(u(it))=|t|^{2d}(e^{2\operatorname{Re} L(0)}+o(1))$.
\end{corollary}
\begin{proof}
At a fixed small continuity radius the circle class of the smooth
approximants is the negative of their original disc energy modulo
$\per$. Smooth convergence on the two arcs therefore gives
$\cC(r)\equiv-m_z-E(r)$ modulo $\per$. On good radii the rotation
calculation in Lemma~\ref{loc:signs} gives
$\cC(r)\to2c\pi S$ modulo $\per$. Since $S=\pi d$ and
$\per=8\pi^2 c$, the assertion follows. Positivity uses $d>0$.
The last formula follows from \eqref{loc:model} and continuity of $L$.
\end{proof}

\subsection{Exponential decay on the mixed ends}\label{loc:ends}

Keep $t=\vartheta$ on both ends of the matching line. As in
Subsection~\ref{sec:slice}, write $P=H$ at the positive end and $P=-H'$ at
the negative end, so that the four-dimensional orientation is
$dt\wedge\operatorname{vol}_P$ and $\partial P=-\Sigma$.
In this convention put $h_P=h,-h'$, respectively, so that
$*_P\nabla h_P$ is the prescribed spatial two-form. Denote the
corresponding Lagrangian by $\Lambda_P$. On a band with time
interval $I$ set
\[
 B_t=A|_{\{t\}\times P},\qquad q_t(s)=u(s,t),\qquad
 \zeta=\iota_{\partial_t}F_A,\qquad \nu=\partial_t u .
\]
For this subsection we use half the full energy. Thus
\begin{equation}\label{loc:halfe}
 e_P(t)=\|F_{B_t}+*_P\nabla h_P(B_t)\|_2^2
          +\|\partial_s q_t\|_2^2
       =\|\zeta\|_2^2+\|\nu\|_2^2,\qquad
 E_P(I)=\int_I e_P(t)\,dt .
\end{equation}
The second equality follows from \eqref{cmp:specialeq}. In particular, energy
controls the unperturbed curvature on the product collar.
On the support of the perturbation it is the corrected curvature
which is small.

In temporal gauge a translation-invariant triple on this end
consists of an $h_P$-flat connection $B_*$ on $P$, the constant map
with value $\phi_*\in\Lambda_P$ given by its framed restriction, and
a time-independent matching frame $k_*$. Write $\mathcal S_P$
for the space of such triples modulo gauge. End data specify one
handlebody only. A constant mixed solution on the special quintuple
requires agreement of the two framed restrictions.

\begin{theorem}\label{loc:enddecay}
Use the handlebody data of Propositions \ref{handle:regular} and \ref{gauge:regular} and the choices
at the end of Subsection 3.2. A smooth finite-energy solution on
either mixed half-cylinder converges in temporal gauge on a tail
to a single translation-invariant triple $(B_*,\phi_*,k_*)$.
For some $\delta>0$ depending only on the data, and for each $j\ge0$,
\begin{equation}\label{loc:endrate}
 \|B_t-B_*\|_{C^j(P)}+\|q_t-\phi_*\|_{C^j([0,2])}
      +\|k_t-k_*\|_{C^j(D)}
 \le C_j e^{-\delta |t-T|}
\end{equation}
for $t$ at distance at least one beyond the initial tail slice $T$.
The analogous bounds hold with time derivatives on smaller bands.
The map difference is taken in a chart at $\phi_*$. No a priori compact
image assumption is needed.
\end{theorem}

\subsubsection{Small energy on a band}
\begin{lemma}\label{loc:smallband}
On fixed bands of width six with $E_P\to0$, a subsequence converges
smoothly modulo gauge on the middle band of width two to a
translation-invariant triple.
\end{lemma}
\begin{proof}
Translate the bands to $[-3,3]$. By \eqref{loc:holp} the scalar
extensions tend to zero in $H^1$ on the fixed gauge collar, so their
traces tend to zero in $L^2$. For any tolerance choose a fixed radius
$R$ inside the collar with $R^2<d_\epsilon/2$ in
Lemma~\ref{loc:osc}. For all centers in $[-5/2,5/2]$ the annular
averages at this radius tend uniformly to zero. The energy term in
that lemma is bounded by $2E_P$. Hence $\lambda(u(0,t))\to0$
uniformly on this interval.

Choose one transverse path $s\mapsto q_t(s)$ in each of
$[-5/2,-2]$ and $[2,5/2]$ whose length tends to zero, by averaging
\eqref{loc:halfe}. Each path ends on $\Lambda_P\subset\mu^{-1}(0)$.
For any $0<a<b<\pi$ the two paths are therefore eventually in
$C_a$, by the positive length cost in a compact intermediate annulus.
The two remaining edges of the rectangle they bound also lie in $C_a$.
Lemma~\ref{loc:lem:cross} confines the entire rectangle to $C_b$.

We can now apply Theorem~\ref{loc:thm:local} at the matching edge.
On the opposite edge use the ordinary boundary estimate for a
holomorphic map with smooth totally real boundary, and use interior
estimates on the rest of the strip. On the gauge side (\hyperlink{equation.2.50}{2.50}) gives
$\int_{B_\rho}|F_A|^2\le 4E_P+C\rho^4$ on an interior four-ball.
Take the radius small first. The proof of Lemma \hyperlink{equation.2.49}{2.49} applies on
the remaining interior with all the perturbing cylinders included.
In particular the convergence on full smaller bands is smooth.
All cylinders are separated from the boundary, and the convergence
on their overlaps with the unperturbed region follows from the
gauge transition equation.

The limit has $\zeta=0$ and $\nu=0$. In temporal gauge $B$ is
independent of $t$ and $q$ is constant in both coordinates. In a
fixed representative at $\phi=q(0)$ the remaining equation is
$d_{B(\phi)}\Phi=0$, $m(\Phi)=0$. Hence $\Phi=0$ by Lemma \ref{loc:boundparam} and
$\partial_t k=0$. This proves the lemma.
\end{proof}

\subsubsection{The local action}
A spatial configuration is a triple $(B,q,k)$ with
$q(2)\in\Lambda_P$ and $B|_\Sigma=\widetilde k^*B(q(0))$ in a local
representative chart. Here $\widetilde k$ is the extension of $k$
in Lemma~\ref{cmp:extension}. Write $(b,v,\xi)$ for a variation, expressing the
frame variation by $\xi=\delta\widetilde k\,\widetilde k^{-1}$.
On this space consider the one-form
\begin{equation}\label{loc:endaction}
 \alpha_P(b,v,\xi)=
 \int_P\langle b\wedge F_B\rangle+dh_P(b)
 -\int_0^2\omega(\partial_s q,v)\,ds+
                         \langle\mu(q(0)),m(\xi)\rangle .
\end{equation}
Only the restriction of $\xi$ to $D$ occurs in this formula.

\begin{lemma}\label{loc:primitive}
The form $\alpha_P$ descends to the framed quotient. In a
neighborhood of $\mathcal S_P$ it has a real primitive $\mathcal A_P$
vanishing on $\mathcal S_P$. Along any solution in this neighborhood,
\begin{equation}\label{loc:actionder}
                 \frac{d}{dt}\mathcal A_P=-e_P(t).
\end{equation}
\end{lemma}
\begin{proof}
The formula is gauge invariant. On a gauge vector with
$b=d_B\eta$, the integral over $P$ equals
$-\langle\mu,m(\widetilde k\eta\widetilde k^{-1})\rangle$ by
Stokes and Bianchi, canceling the frame term. To check closedness
take the frame equal to one at the point of calculation. With
$\phi=q(0)$ the tangential variations are
$b_i^\top=T_\phi v_i(0)+d_{B(\phi)}\xi_i$. By \eqref{cmp:identities},
\begin{align*}
 \Omega(b_1^\top,b_2^\top)-\omega(v_1(0),v_2(0))
 &=\langle d\mu_\phi v_1(0),m(\xi_2)\rangle
    -\langle d\mu_\phi v_2(0),m(\xi_1)\rangle\\
 &\quad+\langle\mu(\phi),m([\xi_1,\xi_2])\rangle .
\end{align*}
This is the differential of the last term by the right
Maurer--Cartan equation. The gauge integral contributes $-\Omega$
since $\partial P=-\Sigma$. The path integral with its displayed
sign contributes $+\omega$ at zero, since the other endpoint
lies in $\Lambda_P$. This proves closedness. In particular one
cannot simply drop the bracket of two mean-zero functions.

The form vanishes at each translation-invariant configuration.
A small tubular neighborhood of the smooth family described below
retracts onto it. Integration along the normal segments gives the
normalized primitive. In temporal gauge \eqref{cmp:specialeq} gives
$\partial_t B=-*_P(F_B+*_P\nabla h_P)$ and
$\partial_t q=J_s\partial_s q$. Moreover
$\partial_t k\,k^{-1}=-\Phi|_D$, so the last term in
\eqref{loc:endaction} vanishes on the velocity. This proves
\eqref{loc:actionder}.
\end{proof}

\subsubsection{The normal estimate at the handlebody family}
\begin{lemma}\label{loc:endnormal}
There is a neighborhood of $\mathcal S_P$ in the spatial quotient
on which
\begin{equation}\label{loc:quad}
 |\mathcal A_P(B,q,k)|\le c_A
 \big(\|F_B+*_P\nabla h_P(B)\|_2^2+\|\partial_s q\|_2^2\big).
\end{equation}
\end{lemma}
\begin{proof}
Fix the extended frame to one. This can be done locally in families
by extending a boundary gauge over a collar after a fixed initial
extension, which exists since $\pi_1(\SU)=\pi_2(\SU)=0$.
The residual gauges equal one on $\Sigma$. The relative Coulomb
slice at $B_*$ is defined by $d_{B_*}^*(B-B_*)=0$. Its Dirichlet
gauge Laplacian is invertible, including at the trivial connection.
The boundary trace is prescribed by $q(0)$ in the representative chart.
A right inverse for tangential restriction, followed by Dirichlet
gauge fixing, gives smooth slice charts. These constructions can
be made in $W^{1,2}$ for $B,q$ and $W^{2,2}$ for spatial gauges.

We check the kernel in this slice. Its equations are
\begin{equation}\label{loc:endkernel}
 \begin{gathered}
 d_{B_*}^* b=0,\qquad
 d_{B_*}b+*_P\operatorname{Hess}_{B_*}h_P(b)=0,\qquad
 \partial_s v=0,\\
 b^\top=T_{\phi_*}v(0),\qquad v(2)\in T_{\phi_*}\Lambda_P .
 \end{gathered}
\end{equation}
For the data of Proposition \ref{handle:regular} the space of framed solutions on the
inner handlebody is the based representation space $\SU^g$. The
infinitesimal version follows by retracting onto a bouquet of $g$
circles relative to the vertex. Based cocycles are freely determined
by their $g$ values and restriction is injective because the surface
loops generate the handlebody group. This argument makes no quotient
by constant conjugation. In temporal gauge through a perturbing cylinder
of Subsection \ref{original:sec:2.2} the angular component is constant in the cylinder
coordinate. Its variation is therefore constant too, and determines
the forcing in the linearized radial equation by differentiation of
the cylinder formula. Thus each inner deformation extends uniquely
in this gauge and restriction changes by the differential of the
corresponding Hamiltonian diffeomorphism. Repeating this for the
successive cylinders identifies the image with $T_{\phi_*}\Lambda_P$.
The perturbations added in Proposition \ref{gauge:regular} vanish on a neighborhood
of these solutions.

For each boundary variation in this image, adjust the representative by
extending a based infinitesimal boundary gauge to realize $b^\top$
exactly, then solve the Dirichlet equation for the Coulomb condition.
Conversely a based gauge variation with zero tangential derivative
has boundary gauge parameter parallel and zero at the base point.
It vanishes on $\Sigma$ and the Coulomb condition kills it.
It follows that $\mathcal S_P$ is a smooth compact copy of the
framed handlebody family and \eqref{loc:endkernel} is its tangent
space. For other end data this identification and smooth compactness
are explicit hypotheses of the argument.

Set $\mathcal F(B,q)=(F_B+*_P\nabla h_P(B),\partial_s q)$.
The relative Hodge estimate gives
\[
 \|(b,v)\|_{W^{1,2}}\le C\big(
  \|D\mathcal F(b,v)\|_2+\|(b,v)\|_2\big)
\]
on the slice tangent space. Indeed the tangential trace norm is
bounded by $C|v(0)|\le C\|v\|_{W^{1,2}}$, and the Hessian is bounded
on $L^2$ by (\hyperlink{equation.2.50}{2.50}). On a closed normal complement to
$T\mathcal S_P$ the last $L^2$ term can be dropped by Rellich and the
kernel calculation. The constants are uniform by compactness.

For a normal coordinate $w$ the nonlinear remainder of $\mathcal F$
is $o(\|w\|_{W^{1,2}})$ in $L^2$. For the connection term use
$W^{1,2}(P)\subset L^4(P)$. For the cylinder functions the second
variation of the gradient is bounded in $L^2$ by a constant times
the product of the two $L^4$ norms, by differentiating transport
twice and integrating over the transverse disc as in (\hyperlink{equation.2.50}{2.50}).
In a small tube we obtain $\|w\|_{W^{1,2}}\le C\|\mathcal F\|_2$.
The primitive and its first derivative vanish on the family.
Taylor's formula now gives \eqref{loc:quad}.
\end{proof}

\subsubsection{Energy and convergence of the frame}
\begin{proof}[Proof of Theorem~\ref{loc:enddecay}]
Consider the positive end. By Lemma~\ref{loc:smallband} all sufficiently
late slices belong to the neighborhood of Lemma~\ref{loc:endnormal},
since otherwise translation would produce a contrary limit.
There are $t_i\to\infty$ with $e_P(t_i)\to0$. Integrating
\eqref{loc:actionder} to $t_i$ and applying \eqref{loc:quad} gives
\[
 E(t)=\int_t^\infty e_P(\vartheta)\,d\vartheta
     =\mathcal A_P(t)\le -c_A E'(t),\qquad
 E(t)\le E(T)e^{-(t-T)/c_A}.
\]
On the incoming end integrate from $-\infty$ to $t$, obtaining
$E(t)=-\mathcal A_P(t)$ and the same estimate in $T-t$.

Here is a way of obtaining a common rate in every derivative
without a second boundary estimate for the linearized equation.
On translated late bands the proof of Lemma~\ref{loc:smallband}
gives uniform smooth bounds in local gauges on smaller bands.
For each fixed derivative order this also follows by contradiction
from subsequential smooth convergence. In such charts the velocity
$Z=(\zeta,\nu)$ satisfies, by interpolation and Sobolev embedding,
\[
 \|Z\|_{C^j}\le C_j\|Z\|_{H^{j+3}}
 \le C'_j\|Z\|_{L^2}^{1/2}\|Z\|_{H^{2j+6}}^{1/2}
 \le C''_j e^{-|t-T|/(4c_A)} .
\]
Use a fixed slightly larger band for the norms on the right, and
the ordinary extension operators at the spatial boundaries. The same
bounds hold for covariant derivatives, hence in any gauge in covariant
norms. Take $\delta=1/(4c_A)$.

Choose one temporal gauge on the tail. Integration of
$\partial_t B=\zeta$ first bounds $B$ and gives convergence in $C^0$.
Inductively ordinary derivatives of order $j$ of $\zeta$ are
covariant derivatives plus terms involving derivatives of $B$ of
orders at most $j-1$. The bounds just proved and integration give
\eqref{loc:endrate} for $B$ in every order. Integrating $\nu$
gives the same assertion for the map, first in distance, then
in one chart around the limiting point.

Finally use a single representative chart at this point and write
$K=\widetilde k$. The identity
$d_\Sigma K=K B_t^\top-B(q_t(0))K$ gives uniform spatial derivative
bounds for $K$. In this frame
\[
 d_{B(q_t(0))}\Phi=T_{q_t(0)}\nu(0,t)-K\zeta^\top K^{-1},
 \qquad m(\Phi)=0,\qquad \partial_tK=-\Phi K .
\]
Lemma \ref{loc:boundparam} and differentiation of the spatial equation for $\Phi$
give exponential bounds in all spatial orders. The last equation
then gives convergence of $K$, in particular of $k$ on $D$.
Time derivatives follow recursively from these equations, using
the differentiated mean condition for $\Phi$. The limit is the
translation-invariant triple identified by Lemma~\ref{loc:smallband}.
\end{proof}

\begin{corollary}\label{loc:neck}
There are constants $\epsilon_0>0$ and $c_A>0$ such that if
$E_P([a,b])<\epsilon_0$ and $b-a>6$, then for
$0\le l<(b-a-6)/2$,
\[
 E_P([a+3+l,b-3-l])\le e^{-l/c_A}E_P([a,b]).
\]
\end{corollary}
\begin{proof}
Lemma~\ref{loc:smallband} puts every slice of $[a+3,b-3]$ in the
same tube of the family when $\epsilon_0$ is sufficiently small.
The energy $G(l)$ on the smaller interval is the difference of
the normalized primitive at its endpoints. Thus
$G(l)\le c_A(e_P(a+3+l)+e_P(b-3-l))=-c_A G'(l)$.
Integration proves the assertion.
\end{proof}

\paragraph{Oscillation on a long band.}
The same argument controls the frames even when the length tends to
infinity. Decrease $\epsilon_0$ if necessary. In temporal gauge let
$\operatorname{osc}_J(B,q,k)$ denote the supremum over pairs of slices
in $J$ of the sum of the uniform distances of the connections, maps
and disc frames. Use any fixed smooth metric on the cut. Then
\begin{equation}\label{loc:oscneck}
 \operatorname{osc}_{[a+6+l,b-6-l]}(B,q,k)
 \le C E_P([a,b])^{1/4} e^{-l/(4c_A)}
\end{equation}
whenever the interval is nonempty. Indeed the interpolation argument
with $j=0$ and Lemma~\ref{loc:smallband} bound the velocity at $t$
by $C E_P([t-3,t+3])^{1/4}$ in sup norm. The constants are uniform
for small energy by the same subsequence argument. To include $k$,
solve for $\Phi$ on the slice. Uniformly on the compact representative
charts one has $\|\Phi\|_{W^{1,p}(\Sigma)}\le C_p\|d_{B(\phi)}\Phi\|_p$
for $p>2$ and $m(\Phi)=0$, by the proof of Lemma \ref{loc:boundparam}. This bounds
$\|\partial_t k\|_\infty$ by the same quantity, independently of
the temporal gauge. Apply Corollary~\ref{loc:neck} with
$\min(t-a,b-t)-6$ and integrate from each end of the smaller interval
towards its midpoint. This gives \eqref{loc:oscneck} with a constant
independent of $b-a$.

\par
\endgroup


\subsection{Convergence on the special quintuple}\label{gc:extraction}

We return to the moduli spaces of Subsections~\ref{cmp:irred}
and~\ref{cmp:modules}. We first allow the distinguished mixed
component to have singularities on the matching line, and the
maps on this component and on the ordinary strips to take values
in the cut. We shall compare the index of this limit with the
index before taking the limit. For the spaces with two marked
points it is essential to keep track of the incidence conditions
in this comparison.

\paragraph{The perturbations.}
We specify the class of perturbations used in the compactness
argument. Regular choices are constructed in Section~\ref{tr:section}. Use
\eqref{cmp:pert} and the series in Lemma~\ref{cmp:work}, with
\[
 \work=2\|P_\eta\|_2^2+\|Y_\eta\|_{2,0}^2,\qquad
 \work\leq\epsilon_0 E,\qquad 0<\epsilon_0<1.
\]
We use the same notation on the cut with the smooth, possibly
degenerate, form $\omega_0$. The uniform test bounds are retained there
as well. The outputs are uniformly bounded in the ordinary
metrics. The vector fields giving $Y_\eta$, before evaluation at
$u$, have uniform bounds in every smooth norm on the cut and
vanish to all orders along $R$. Map observations are integrals
of smooth functions of the cut variable over compact sets.
In particular the functions used for the variances extend by zero.

Here is the convention for gauge observations. In the collar take a
ball $B$ of points $v=(-r,t,y)$ with $b<r<2b$ and $y\in D^\circ$.
Let $U(v)$ be the adjoint of transport from $(0,t,y)$ to $v$
composed with $k(t,y)^{-1}$ at the starting point. For $x$ in
a small interior ball take an isotopy $\phi_\tau$ of this ball
from an embedding in $B$ to the inclusion. Write $Q_A(x,v)$ for
adjoint transport on the straight segment from $v$ to $\phi_0(x)$
followed by $\tau\mapsto\phi_\tau(x)$. We use
\begin{equation}\label{gc:transfer}
       U_A(x)=\int_B Q_A(x,v)U(v)\chi(v)\,dv,
       \qquad \chi\geq0,\qquad\int_B\chi=1 .
\end{equation}
This has norm at most one. Use these averages, their iterates and adjoints
with smooth compactly supported tests, allowing the linear tests of
$\mathcal F_A$ in Subsection~\ref{cmp:energy}. All interior legs
after the first normal segment are in a fixed compact subset of the
interior. Use bounded smooth combinations, with summable bounds
for the series, its output estimates at each order and the
differentials on the completions in Section~\ref{lin:section}
and in Subsection~\ref{gc:index}. The differentials of
the secondary terms there are required to be compact.
In particular an observation of curvature in this argument is a
bounded linear pairing followed by a smooth function. The full
curvature norm on a ball would have a different limit.

Consider a sequence in $\mathbf{M}(\alpha,\beta)_K$.
We use $K=I-3$ for the total reduced index (denoted by $j$
in \eqref{cmp:reduced}) and assume that at least one exterior orbit
is free. Proposition~\ref{cmp:filtration}
fixes the action $\mQ_{\rm in}$. Since
$(1-\epsilon_0)E\leq\mQ_{\rm in}$, the following statement applies.

\begin{proposition}\label{gc:limit}
A sequence in this space has a subsequence with a distinguished
mixed component $C$ and finite chains of nonconstant ordinary
trajectories $C_i$ on the incoming and outgoing ends. Consecutive
limits agree in the critical orbits. The two mixed ends of $C$
converge as in Theorem \ref{loc:enddecay}. The map components take values
in the cut. On the matching line there are two finite sets.
\begin{enumerate}
\item At $x\in U$ the punctured limit is confined to the open
target. The atom of \eqref{cmp:localE} is $\per n_x$ with
$n_x\in\Z_{>0}$. The limit has the extension of Proposition \ref{loc:prop:noncentral}
or Theorem \ref{loc:thm:removal}.
\item At $z\in Z$ there is a contact of order $d_z>0$ as in
Theorem \ref{loc:rem}. If $m_z$ denotes the atom of \eqref{cmp:localE}, then
$k_z=m_z/\per+d_z/4$ is a positive integer.
\end{enumerate}
On the interiors we allow finitely many additional concentration
points, including points of the outer map boundary. The principal
fields extend over these points. Put $N_o=\sum_{x\in U}n_x$.
With the integrals on $C$ taken off the exceptional fibers,
\begin{equation}\label{gc:loss}
 \loss=\frac{\mQ_{\rm in}-\mQ(C)-\sum_i\mQ(C_i)}{\per}
                     -N_o-\sum_{z\in Z}\frac{m_z}{\per}\ \geq 0 .
\end{equation}
In particular $\per\loss$ bounds the unassigned original energy,
including any energy escaping on the two mixed ends.
\end{proposition}

\begin{proof}
We give the modifications to Theorem \ref{loc:cutcompact} first. The equations
are unchanged on the matching collar and outside a compact set.
In (\ref{loc:tame}) put $\Omega=\omega_0+b\,d\alpha$. Uniform taming and
$u_\vartheta=Ju_s-JY_\eta$ give
\[
 |du|_\eps^2\le C\Omega(u_s,u_\vartheta)+C|Y_\eta|_\eps^2 .
\]
Stokes' formula with (\ref{loc:seamintbound}), using the same exhaustion as in
Theorem \ref{loc:globalarea}, bounds the cut energy by $C(E+1)$. In (\ref{loc:logid})
the additional term is bounded by $C|Y_\eta|/|w|$ in a normal
coordinate $w$. It is uniformly bounded and has compact base
support. For $X_L=\|dv_L\|_2^2$ the proof of Proposition \ref{loc:trunc}
therefore gives $X_L\le C(1+L)+C\sqrt{X_L}$. For clarity, on any fixed bounded patch enlarged to meet
a Lagrangian edge, the interior and boundary Sobolev estimates
give $\|v_L\|_{L^6}\le C\sqrt L$ both in the patch and on
the seam, for $L\ge1$. Thus the measure of
$\{f_0\circ u\ge L\}$ in either case is at most $CL^{-3}$.
Integration of this tail bound gives uniform integrability
of both the logarithms and their squares. These are the
global estimates used in Theorem \ref{loc:cutcompact}. The remaining estimates
on shrinking matching discs use the original equation.
Thus we obtain the two finite sets and smooth convergence in
matching gauges off them. On the punctured contact discs the
principal map misses $R$ after shrinking. Indeed one can first
shrink past all other concentration points. The map is open-target
valued on the two rays, and an isolated interior intersection
would persist on approximating discs by positivity of the local
degree in the normal line. This proves the applicability of
Theorem \ref{loc:rem} and Corollary \ref{loc:joint}.

We supply the interior convergence argument, in particular the
justification for evaluating the perturbation on the principal
fields. On the map side first extract the coefficient fields on
the cut in smooth topology. Apply the interior and totally real
boundary estimates of Subsection \ref{original:sec:2.3} to the graph equation.
The horizontal part costs $O(r^2)$ on a disc of radius $r$.
Thus there are only finitely many exceptional points, by the
cut energy bound. The graph extends across each puncture with
unchanged base projection. On the gauge side
$\int_{B_r}|F_A|^2\le 2\int_{B_r}|\mathcal F_A|^2+Cr^4$,
so the fixed curvature threshold also gives only finitely many
points, even on an exhaustion approaching the matching collar.

On gauge balls of small curvature use Coulomb gauges. The local
$d^*\oplus d^+$ estimate at exponents two and three absorbs the
small $L^4$ connection as in Lemma \hyperlink{equation.2.49}{2.49}. The bounded
self-dual part then gives $W^{1,3}$, followed by $W^{1,6}$ and
$W^{1,q}$ for all finite $q$ on smaller balls. This part requires
no convergence of the sources. Use the transition equation
$da_{ij}=a_{ij}A_j-A_i a_{ij}$ for the changes of frame. On
overlaps with a matching patch these are the changes from the
ordinary gauges to the framed gauges there. Arzel\`a--Ascoli on
smaller patches now gives compatible locally uniform limits.

For the original cylinder functions omit the finitely many bad
times on a compact slab, pass to limits on the complete supports
of the loops, and then use the uniform bound. For the extra terms
the starting times of bad seam fibers have measure zero. On each
path leg the evaluation at fixed path time is a submersion in
the integration and output variables. In the first half of a
straight segment use its initial variable, in the second half
its terminal variable. Consequently the inverse image of an
interior bad point before projection along the path time has
codimension four, so its projection is null. On good paths
transport converges using finitely many local gauges. The
bounded transport tests converge strongly in every finite
$L^q$ by Fubini. The integral of a bounded test against
$\mathcal F_A$ over a set of volume $v$ is $O(\sqrt v)$ by
the energy bound. Off these sets use weak $L^2$ convergence of
curvature. The map tests converge by bounded convergence, also
at a contact of positive mass. The uniform bounds on the tails
of the series allow us to pass to the limit term by term.
In particular, for the distinguished limit $C$,
\begin{equation}\label{work}
       P_j\longrightarrow P(C),\qquad Y_j\longrightarrow Y(C)
       \quad\text{locally in finite }L^q,\qquad \work_j\longrightarrow \work(C).
\end{equation}
Here convergence of gauge fields is in the chosen local gauges
off the exceptional sets, with uniformly negligible output norms
on small sets. The already extracted map coefficient gives exactly
$Y(C)$ upon evaluation. The local difference estimate now gives
strong $W^{1,q}$ convergence for connections on smaller regular
balls. The transition equation gives the corresponding $W^{2,q}$
convergence, allowing patching on compact exhaustions.

At a deleted interior gauge point use the finite-curvature
$W^{1,2}$ extension on a ball as in the proof of
Lemma \hyperlink{equation.2.49}{2.49}. The equation with bounded self-dual part holds almost
everywhere, hence the same estimates give $W^{1,q}$ for every
finite $q$. Only the principal connection is extended. The extra
sources computed from it are unchanged almost everywhere by the
extension, by the preceding path argument.

There is a distinction between the smoothness of this extended
solution and smooth convergence before ruling out bubbling.
For the solution, all the paths after the initial normal segment
in \eqref{gc:transfer} lie in a fixed compact interior gauge region.
The possibly discontinuous initial factor depends only on the
integration variable $v$. Output derivatives never fall on it.
At $q>4$ the straight-segment and isotopy estimates give
$W^{j,q}$ outputs for $W^{j,q}$ connections on the interior
path region, for $j\ge1$. For the top derivative use the same
change of variables as above, and bound lower derivative factors
by Sobolev multiplication. Use full slabs over the supports of
the cylinder functions. Enlarging the interior region to include
the paths and the compact portions of those slabs gives a bootstrap
on nested neighborhoods, since all paths for the outputs stay
in a fixed smaller interior region after the initial factor.
This proves interior smoothness. After loss is excluded the
argument for differences on these regions gives smooth convergence
as well. No smooth convergence along paths through an unremoved
bubble was used.

On each mixed end take the limiting energy measure on the
time axis, integrating over the whole cross-section. Its mass
is finite. All sufficiently late fixed enlarged bands of
continuity have small limiting energy. On each such band
Lemma \ref{loc:smallband}, applied before passing to the limit, confines
the map on the middle band to a compact subset of the open
target. Here and below the small-energy assertion follows by
contradiction from the vanishing-energy statement. Theorem
\ref{loc:enddecay} gives exponential convergence of $C$. This argument
still permits energy to escape along a sequence of translated
bands.

On the two ordinary ends use the gauge energy and the
nondegenerate cut strip energy respectively. Choose a
fixed band size and a small threshold so that on a smaller
band below threshold there is closeness to one of the disjoint
critical orbit neighborhoods. This follows by vanishing-energy
compactness and cleanness. For the gauge problem the product
ends have fixed cylinder functions. For the strip, zero cut
energy gives a constant in the clean intersection. Select a
maximal disjoint collection of fixed-size bands of energy at
least the threshold. Their number is bounded. After a subsequence
group their centers at bounded relative distance, including the
core among the centers. Distances between successive groups
tend to infinity. Recenter on each escaping group and use the
interior and boundary arguments above on an exhaustion. The
added perturbations have disappeared. The ordinary limits
have finite energy and converge at their ends by the usual
one-sided estimates. On the long complementary intervals every
interior band is small. The two-sided small-energy estimates
of Subsections \ref{original:sec:2.3} and \ref{original:sec:2.4}
identify the orbits at adjacent ends. More precisely the
central energy decays exponentially with the distance to the
two ends of the interval. Summing the square roots of the
unit-band bounds controls drift in the clean family. This
also applies on the two outer rays. Constant levels can be
kept for convergence, and are suppressed in the index sums.

Use disjoint fixed compact subsets on the translated levels
and on the punctured core, together with disjoint small seam
discs on the core at continuity radii. First take the sequence
limit, next exhaust the regular regions and shrink the discs.
Nonnegativity gives
\[
 \lim E_j\ \ge\ E(C)+\sum_i E(C_i)
                    +\per\left(\sum_{x\in U}n_x+\sum_{z\in Z}m_z/\per\right).
\]
The limit on the left exists by \eqref{work} and fixed input
action. Subtract \eqref{work}. This proves \eqref{gc:loss}.
In particular $\per\loss$ bounds all unassigned
original energy, including gauge points, the two mixed ends,
ordinary bubbles and the connecting regions. A tree approaching
a deleted seam fiber is already in its atom.
\end{proof}

\subsection{Excision at a contact with the divisor}\label{gc:index}

Consider one point of $Z$ and write $d=d_z$, $S=\pi d$ and
$a=d/2$. In the coordinates of (\ref{loc:model}) write $w=z^d e^L$,
now using $z$ for the domain coordinate. Use the normalized
frame of (\ref{loc:trace}), with the multiplier $h^{-1}$ on the negative
ray. On the map side the variables are $(y,L)$. Use the
linearized equations in these variables, dividing the normal
map row by $w$, as in (\ref{loc:graph}). On the gauge side use
the relative normal boundary condition and the mean equation
of Subsection~\ref{lin:jump}. The bulk domain and target are
$W^{1,p}$ and $L^p$ on the patch. We retain a common Fredholm
problem on the exterior, including its end variables. As in
Subsection~\ref{lin:jump}, all indices in the local comparison
refer to the completed problems.

\begin{theorem}\label{gc:idx}
There is a smooth matched filling, unchanged on an outer
collar, with nonvanishing normal coordinate and local action
tending to $-\per d/4$. Denote the index with this filling by
$I_{\Fill}$. For $p>2$ sufficiently close to two the problem
at fixed location, order and multiplier is Fredholm of index
\begin{equation}\label{gc:fixed}
                 I_{\fix}=I_{\Fill}+2\lfloor d/2\rfloor .
\end{equation}
Allow the point to move. On the noncentral stratum also allow
the axis and order to vary. The resulting index is
\begin{equation}\label{gc:b}
 I_{\Aug}=I_{\Fill}+b(d),\qquad
 b(d)=2\lfloor d/2\rfloor+
 \begin{cases}
  4& d/2\notin\Z,\\
  1& d/2\in\Z .
 \end{cases}
\end{equation}
The index differences add for disjoint patches.
\end{theorem}

\paragraph{The comparison filling.}
Freeze $y,L$ to their endpoint values on a smaller half-disc,
retaining the given outer collar. On the right half replace
$z^d$ by
\[
            (z+\eps\chi(|z|/r))^d
\]
where $\eps$ is a small fixed fraction of $r$, and $\chi$ is
nonincreasing, one near zero and supported strictly inside the
frozen disc. Use the same branch. The argument of the power
never vanishes. On the diameter oriented from bottom to top let
\[
   \vartheta(t)=d\arg(it+\eps\chi(|t|/r)),\qquad
   k(t)=\exp((\vartheta(t)-S/2)n_0/2).
\]
The real angle increases from $-S/2$ to $S/2$. Use $k$ on
the left of the continuous matching frame, first with the
corresponding choice of sign of $h$.

\begin{lemma}\label{gc:real}
Along suitable radii this construction gives a smooth matched
filling with local action $-2c\pi S+o(1)$.
\end{lemma}
\begin{proof}
On a sequence of radii the arc integral of the
$W^{1,p_0}_\Sigma$ norm of the weak potential is bounded by
$Cr^{1-2/p_0}\|A\|_{W^{1,p_0}(\text{annulus}\times\Sigma)}=o(1)$
by averaging. The transport equation in the surface algebra
gives $H_r\to h$ in $W^{1,p_0}_\Sigma$, using (\ref{loc:trace}).
Here $H_r$ is the transport on the gauge arc from the positive
to the negative ray expressed in the two matching frames.
Use angular gauge starting in the positive representative on
the outer arc. The initial surface change extends constantly
over the patch and the residual transport extends by a small
logarithm. This specifies a trivialization with no extra degree.
Equivalently one may approximate these changes in the extension
chart relative to the smooth outer collar.

On the diameter join $H_r$ to $h$ by a short path in the
surface algebra and use exactly $k(t)$ on the rotating interval.
The physical spatial trace is the pullback of the representative
by the matching frame. Its temporal coefficient can be taken
to be the logarithmic derivative of the frame, up to a mean-zero
term in matching coordinates. Use the latter freedom near the
joins to match the given collars. All traces extend by collars
and affine interpolation of connections. The short paths after
division by $k(t)$ are homotopic to a cutoff of the normalized
frame in its small logarithm chart.

At radial variable zero the rotating spatial trace is constant
at $B_*$, the positive representative, by equivariance. Its
temporal coefficient is $\vartheta'n_0/2$. On the gauge half
the positive boundary orientation on the straight edge is
increasing $t$. The Chern--Simons integral relative to $B_*$
is therefore
\[
           2\int\langle\pi n_0,n_0/2\rangle\,d\vartheta=2c\pi S .
\]
To bound errors, the angular gauge arc has $o(1)$ spatial
$L^2$ length by (\ref{loc:curv}). The cutoff paths of $(y,L)$
have variation $o(1)$ by the same estimate, and the radial
variable on the rotating part has supremum and variation
$O(r^{2d})$. The rotation has bounded variation. Thus the
spatial path differs from $B_*$ by $o(1)$ with $o(1)$ total
$L^2$ variation. The temporal curvature pairing has error
$o(1)$ by $F_B=\mu\,d\rho$ and the short gauge paths.
The map action tends to zero by a local primitive and the
vanishing cut boundary length. The minus sign in $\mQ$ gives
the asserted real action.

For the other sign of $h$, insert at a frozen open tuple a
full spatially constant gauge path from one to minus one.
Its relative Chern--Simons integral is zero. Deform the
constant surface connection to zero in both paths. The
variation of their difference vanishes by zero mixed
curvature and fixed temporal part. At zero the claim is
immediate. The index change is additive under concatenation
by excision, and the doubled adjoint loop is contractible.
Hence its integer change is zero.

The logarithmic identification $l'\mapsto w_{\Fill}l'$ on
the filled disc is invertible. It contributes no further
normal index.
\end{proof}

\paragraph{The two real directions on the orbit.}
We use $P_*,T_*,\J$ and $\mathcal L$ at the limiting positive
representative as in Subsection~\ref{loc:sec:mixed}. There we proved that
$(a,b)\mapsto a+\J b$ on $\mathcal L\oplus\mathcal L$ is an
isomorphism at surface orders $-1,0,1$. We now determine the
orientation of a quotient of this map.

Let $N$ be the plane of simultaneous infinitesimal rotations
$q^\#$ for $q\perp n_0$. Since $dn$ identifies it with
$T_{n_0}S^2$, we have $TR=\ker dn\oplus N$. These summands
are complex by stabilizer invariance and orthogonal for
$\omega_0$ by the moment identity. In particular
\[
 \omega_N(q^\#,b^\#)=\langle[b,\pi n_0],q\rangle,
      \qquad J_R q^\#=(n_0q)^\#.
\]
The sign follows on taking $b=n_0q$. Choose the normal frame
whose first jet in the two orbit directions is given by
simultaneous translation of a chosen lift. One obtains it by
translating from the fiber at $n_0$ by $\exp(q)$, equivariantly
under the stabilizer. Then $C_*|_N=0$ by the weights, since the
logarithmic output has weight zero.

Put $V_0=\ker dn\oplus\C_{\log}$, and let $\HHH_0$ be the
surface one-forms plus $V_0$. In $\HHH_0$ let
\[
 K_0=\{(T_*P_*V'+d_{B_*}\xi,V'):V'\in V_0,\ \m(\xi)=0\},
            \qquad A_N v=(T_*P_*v,0),\quad v\in N .
\]
Omitting $N$ from both real copies in the invertible sum removes
four real parameters and two real target dimensions. Thus
$K_0+\J K_0$ is closed of complex codimension one in $\HHH_0$.
Let $\pi_0$ be a complex quotient coordinate, $F=\pi_0 A_N$.

\begin{lemma}\label{orient}
$F:N\to\C$ is an orientation preserving real isomorphism.
There is a complex-linear section $j$ of $\pi_0$ with
$jFv-A_Nv\in K_0$ for all $v$.
\end{lemma}
\begin{proof}
If $Fv_2=iFv_1$, add elements of $K_0$ to the two columns
so the resulting entries are related by $\J$. Indeed
$A_Nv_2-\J A_Nv_1$ is in $K_0+\J K_0$, and its two
summands give the two adjustments. For the surface
part $p_1,*p_1$ and the remaining divisor component $V_R$,
integration by parts as in Subsection \ref{loc:sec:mixed} gives
\[
 \|p_1\|^2+\frac{\omega_0(V_R,J_RV_R)}{2c}
 =\frac{\omega_N(v_1,v_2)}{2c}+
                     \int_D([\mu,\xi_1],\xi_2)_{\HH}\,d\rho .
\]
If $v_1\ne0$, the last term is strictly less than $\|p_1\|^2$.
Indeed, the first cap coefficient $\pi\,dn(v_1)$ is nonzero, contrary
to equality in (\ref{loc:fccap}). Hence $\omega_N(v_1,v_2)>0$.
First take $v_2=0$ to exclude a kernel, then $v_2=F^{-1}iFv_1$
to obtain the orientation. With $v_1=F^{-1}1,v_2=F^{-1}i$,
the adjusted columns give $j(1),j(i)$ as required.
The surface entries of $j$ and the row $\pi_0$ are smooth by
the surface equation and its adjoint.
\end{proof}

On the negative ray normalize by the \emph{fixed} $h^{-1}$,
and on the smoothing by the fixed $k(t)^{-1}$. The orbit
generator is conjugated by this inverse. On the fiber of $n$
the lift transforms by a constant circle translation, which
leaves the normalized derivative unchanged. Logarithmic variations
are unchanged as well. The frozen graphs are therefore
\[
 (X+A_Ne^{i\beta(t)}v,v),\quad X\in K_0,\quad
 \beta(t)=
 \begin{cases}
  0& t>0\text{ on the broken interval},\\
  S& t<0\text{ on the broken interval},\\
  S/2-\vartheta(t)&\text{on the smoothing}.
 \end{cases}
\]
The complex structure on the folded last factor is $-i$.
By Lemma~\ref{orient} the same splitting works at every
angle. Unfolding, the only differing block consists of two
ordinary Cauchy--Riemann operators with
\begin{equation}\label{trans}
                      u_-=F(e^{i\beta(t)}v_+).
\end{equation}
In particular the angle on the negative ray is $+S$.
Indeed $h^{-1}=\pm\exp(Sn_0/2)$ and on $n_0^\perp$
its adjoint action is $q\mapsto\cos S\,q+\sin S\,n_0q$.
This is positive rotation in the complex structure of $N$.
In this calculation the normalizing rotation is held fixed.
The variations of the axis enter only in the augmented index.

\paragraph{The domain of excision.}

Take $2<p<p_0$, $\sigma=1-1/p$, $\delta=1-2/p<d$, and
later decrease $p$ as in Lemma~\ref{scalar}. For the normalized
frame variation $\xi=\delta\widetilde K\widetilde K^{-1}$
use $\cT_p$ of (\ref{loc:trace}) with exponent $p$.
The normal gauge component vanishes at the edge. In the
representative the spatial variation is the derivative of
the representative plus $d_B\xi$. For a temporal variation
$c_t$ in this frame the mean equation has principal row
\[
 r' - \m(c_t-[\widetilde\Phi,\xi]),\qquad
 r=\m(\xi),\qquad Z=W^{-1/p,p}(I;\g).
\]
The second term is compact into $Z$ by compact trace into
$L^p$, the compact embedding of $\cT_p$ into $C^0$ and
$L^{b'}\Subset Z$ for $b'>p/2$. On the smoothing an extra
fixed smooth temporal commutator has the same property.

Write $\xi=\xi_0+r$, $\m(\xi_0)=0$. Subtract from $r$ its
affine endpoint interpolant. The zero-endpoint summand maps
by differentiation isomorphically onto the integral-zero
part of $Z$, with inverse the zero-initial-value primitive.
Lift its spatial contribution to the bulk by a bounded trace
extension. Subtract its bulk image composed with the primitive
from the bulk target. This is a bounded triangular row operation.
It eliminates the summand, leaving the common endpoint variables
and three integral equations. In particular one does not need
compactness of the trace lift. The full $W^{\sigma,p}$ primitive
has exactly the trace regularity in question. All other finite
rows and columns are retained in the comparison.

For the filled problem the same elimination identifies the
index with that of Section~\ref{lin:section}. Indeed one can
first use $r\in W^{1,p}$ with target $L^p$, or use
$r\in W^{\sigma,p}$ with target $Z$. In each case the
zero-endpoint derivative is an isomorphism onto its integral-zero
target, the lower-order mean term is compact, and the remaining
domain, bulk equations and finite rows agree. On the exterior
we use the weights of Proposition~\ref{prop:gain}. This also
allows open jumps on disjoint patches, with $p$ chosen in
the intersection of the finitely many permitted intervals.

We next localize the mean-zero block.
Conjugate all gauge components by an extension of the continuous
normalized frame in $W^{1,p_0}_{s,t}W^{1,p_0}_\Sigma$ after
factoring out its constant-in-time endpoint value. One may
work in a logarithm chart and extend the trace in the base.
Trivialize the vertical map complex structure by complex frames.
They have $W^{1,p_0}$ base regularity after decreasing $p_0$
if necessary, by (\ref{loc:graph}), (\ref{loc:curv}) and
$1-2/p_0<d$. For the mean-zero boundary parametrization $R_t$
write $\PP_t(e,f)=R_te+\J R_tf$ and use the superscript $0$
for the corresponding frozen one. Then
\[
 \PP_t(\PP_t^0)^{-1}-1=(\PP_t-\PP_t^0)(\PP_t^0)^{-1}
\]
commutes with $\J$ and gains one surface derivative, both
from order $-1$ to zero and zero to one. Indeed the derivative
on the gauge function cancels. On each ray this difference
vanishes at the endpoint in the fractional time trace space,
and extends by zero to the other ray by Hardy's inequality.
Extend its smooth surface coefficients in the base before
composing with the constant inverses on each ray. On the
smooth interpolation the difference is small in supremum
by shrinking the frozen patch, uniformly in the angle.
An extension by local averages retains smallness. These
changes are invertible in a small patch and can be chosen
identically on a common outer annulus. Equivalently compare
with reference coefficients frozen on a smaller patch and
identical outside, as in Lemma~\ref{lem:straight}.

These are isomorphisms of domains. In the frozen graph the
surface inverse recovers the zero-mean function on each ray.
The trace of the scalar input in $N$ vanishes at the tip
when $e^{iS}\ne1$, by \eqref{trans}. Thus its rotated trace
glues by Hardy's inequality and the recovered gauge functions
have identical endpoint values by injectivity. When $e^{iS}=1$
the ray graphs already agree. Time differences of the inverse
and surface regularity give precisely $\cT_p$. The same
conclusion holds before straightening by the preceding
isomorphisms.

Apply the same complex changes to the corresponding target
rows. Base commutators differentiate only the coefficients.
A derivative in $L^{p_0}_{\rm base}$ multiplies compactly
into $L^p$ by compactness into $C^0_{\rm base}L^p_\Sigma$
on smaller patches. This compactness follows from base
Morrey equicontinuity and full Rellich compactness.
Surface derivatives next to the order $-1$ difference give
order zero. For surface derivatives of the frame use
compactness into $L^p_{\rm base}C^0_\Sigma$ by the surface
Ehrling inequality and Rellich. Bulk connection coefficients
are in some $L^{q_0}$, $q_0>4$, so their multiplications are
compact by the four-dimensional embedding. The logarithmic
zero-order map coefficients are bounded by a multiple of
$1+|d(y,L)|+|z|^{d-1}$ in $L^{p_0}$, also giving compact
terms. These arguments apply to each fixed smoothing without
uniform derivative bounds as the smoothing shrinks.

Finally a surface derivative meeting a scalar row or column
in Lemma~\ref{orient} can be integrated by parts or applied
to its smooth basis, giving a compact term. There is no base
symbol commutator with the constant complex splitting.
Take the direct sum of the smooth mixed operator with a broken
sphere comparison for \eqref{trans}. Rotate the two scalar
copies on the common annulus from identity outside to signed
interchange inside, using the same rotation on targets. The
domains match and the new cutoff derivatives are compact by
Rellich. The resulting operators are the broken mixed operator
and the smooth sphere comparison, modulo compact errors.
Thus Fredholmness of the two sphere operators proves that of
the broken mixed operator, and
\begin{equation}\label{exchange}
 I_{\fix}-I_{\aux}=\ind_{\R}D_{\rm sphere,broken}
                                 -\ind_{\R}D_{\rm sphere,smooth}.
\end{equation}

\paragraph{The calculation on the sphere.}
On the sphere divided by the imaginary axis, complete the
transition angle through infinity along a smooth common return
from $0$ to $2\pi a$, constant near its ends. Use the two
$W^{1,p}$ half-sphere fields and $L^p$ targets of $(0,1)$-forms.
Write $Fv=b_1v+c_1\bar v$ with $|b_1|>|c_1|$ by
Lemma~\ref{orient}.

\begin{lemma}\label{scalar}
For $a\notin\Z$ choose
\begin{equation}\label{gap}
 0<\delta=1-2/p<
 \dist(a,\Z)-\frac1\pi\arcsin\big(|c_1/b_1|\,|\sin\pi a|\big).
\end{equation}
For integral $a$ allow the ordinary continuous tip value.
The broken sphere has real index $2+2\lfloor a\rfloor$ and
the smooth sphere has real index two.
\end{lemma}
\begin{proof}
We first determine the admissible exponents.
Rescale $F$ to determinant one. On the two angular intervals
$-i\partial_\vphi$ with the two real transmission conditions
is self-adjoint over $\R$. Its boundary form is the difference
of two oriented area forms at each join and the graphs are
maximal isotropic. The resolvent is compact by interval
compactness. Starting with $v$ on the right upper ray, a
mode of order $\lambda'$ must satisfy
\[
 e^{i\pi\lambda'}Fv=F(e^{i(2\pi a-\pi\lambda')}v).
\]
The difference of the two sides has complex-linear and
antilinear coefficients
\[
  2i b_1 e^{i\pi a}\sin\pi(\lambda'-a),\qquad
  2i c_1 e^{i\pi(\lambda'-a)}\sin\pi a ,
\]
respectively. A real-linear map $v\mapsto av+b\bar v$ on
$\C$ has determinant $|a|^2-|b|^2$. Hence a nonzero mode
exists precisely when
\[
 |b_1|^2\sin^2\pi(\lambda'-a)=|c_1|^2\sin^2\pi a.
\]
This gives the gap in \eqref{gap}. It is positive and cannot
decrease as $c_1$ is shrunk to zero. Then rotate and rescale
$b_1$ to one.

For nonintegral $a$ both continuous values vanish by the two
transmissions. In $\tau=-\log|z|$ the zero-value $W^{1,p}$
norm is equivalent near infinity to the cylinder norm with
weight $e^{\delta\tau}$. The extra undifferentiated term is
controlled by integrating the radial derivative from the tip,
using the kernel $e^{-\delta t}{\bf1}_{t>0}$. The target uses
the same weight after multiplication by the radius and an
angular unit. The shifted cylinder operator is
$\partial_\tau-i\partial_\vphi-\delta$. Its full-cylinder
inverse is bounded in $L^p_\tau L^2_\vphi$ by integrating
opposite spectral subspaces in opposite directions with
exponential kernels. The local $W^{1,2}$ estimate on nested
unit strips gives $L^p$ control by two-dimensional Sobolev,
then the $W^{1,p}$ estimate gives the derivatives. At a join
fold and reflect after taking the constant totally real plane
to the real plane by a complex basis change. Sum with bounded
overlap. Cutting off this inverse against the smooth local
parametrices gives compact errors on finite strips. At integral
$a$ the join itself is smooth at the tip. The domains along
the deformation identify by constant real-linear changes on
the left. We have thus obtained Fredholmness and index
invariance to $F=1$.

It remains to compute the index for $F=1$. The angle of the
smoothed transmission has a real lift around the whole seam.
Contracting this lift to zero gives the ordinary sphere operator,
of real index two.

Write $m_0=\lfloor a\rfloor$. We orient the boundary of the left
half-sphere by increasing $t$ on the imaginary axis. In this
orientation the return runs from the upper ray through infinity
to the lower ray. If $a$ is integral, the right frame has left
coordinate $e^{i\beta}$ of winding number $m_0$. Thus the two
halves define a complex line bundle of degree $m_0$. Indeed, a
constant nonzero section on the right extends across the left
disc with signed zero count equal to this winding number. For a
smooth transition the two Cauchy--Riemann operators, written in
bundle charts, differ from a smooth Cauchy--Riemann operator
only by bounded terms of order zero, which are compact from
$W^{1,p}$ to $L^p$. Riemann--Roch gives real index $2(m_0+1)$.

Suppose now that $a=m_0+\alpha'$ with $0<\alpha'<1$.
We deform the scalar problem to the next integral order, keeping
the condition that both fields vanish at zero \emph{also at the
endpoint of the deformation}. For $a\le a'\le m_0+1$ replace
the lower angle by $2\pi a'$ and multiply the angle on the
return by $a'/a$. The angular spectrum is $a'+\Z$. The two eigenvalues on
either side of the weight satisfy
\begin{equation}\label{scalar:shift}
        a'-m_0-1\le 0<\delta<\alpha'\le a'-m_0 .
\end{equation}
Thus the branch of exponents that reaches zero approaches it
from below and never crosses the positive weight $\delta$.
The cylinder argument applies throughout the deformation,
including at $a'=m_0+1$ with the tip value still fixed.

To identify the domains, choose a real function $\psi$ on the
punctured left half-sphere which is zero on the upper ray and
$2\pi$ on the lower ray near the puncture. On the return take
$\psi$ to be the derivative of the chosen angle with respect to
$a'$. Interpolate in the angular variable near zero and extend
smoothly elsewhere. Then $|d\psi|\le C/|z|$ near zero. Multiply
the left field and target by $e^{i(a'-a)\psi}$. The radial
estimate above gives
\[
       \|u/|z|\|_{L^p}\le C\|u\|_{W^{1,p}}
       \qquad\text{if }u(0)=0
\]
on a half-disc. It follows that the multiplier and its inverse
are bounded on the indicated domains. In the fixed domain the
additional term is $i(a'-a)(\bar\partial\psi)u$, so the operators
vary continuously in norm and their index is constant.

At the endpoint the bundle has degree $m_0+1$. The two zero
values now impose just one complex condition, since the fields
are the two representatives of a single section. Evaluation at
the point is onto, as is seen using sections supported in a
trivializing disc. The real index of the broken problem is
therefore
\begin{equation}\label{scalar:point}
              2\big((m_0+1)+1\big)-2=2(m_0+1).
\end{equation}
This is the same formula as in the integral case, where the
value at zero was free from the outset.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{gc:idx}]
Lemma~\ref{gc:real} gives the claimed real action since
$S=\pi d$ and $\per=8\pi^2c$. Substitution of
Lemma~\ref{scalar} in \eqref{exchange} gives \eqref{gc:fixed}.
For nonintegral $a$,
fixing $h$ fixes $n(0)$ locally. In the linearization this is
exactly $v_+(0)=0$ in the moment plane, already enforced by
\eqref{trans}. There is no second evaluation to subtract.
Restore two parameters by rotating the endpoint axis and
conjugating $h$, with a cutoff of the rotation away from the
center. Restore the exponent by varying $d$ and the real
angles together. The normalized representatives still have a
common endpoint, including after differentiation. On a small
positive interval of exponents with $\delta<\inf d$ the
coefficients of (\ref{loc:graph}) in the field equation and their
order derivatives are bounded by a constant times
$(1+|z|^{\inf d-1})(1+|\log|z||^j)$ for fixed derivative
order $j$, apart from bounded coefficients multiplying first
field derivatives. More precisely each differentiated vertical
error carries $|z|^{\inf d}$, so those coefficients are bounded
even after the logarithms. Thus the base terms lie in $L^p$.
The radial boundary power is the trace of a $W^{1,p}$ function
with the same parameter regularity. Moving the location by
pullback on both halves adds a fourth column.

When $a$ is integral the ratio is central, the axis values
are already free and the order is fixed on that stratum.
Only the location is added. This proves \eqref{gc:b}.
The proof requires no single $p>2$ uniform as $a$ approaches
an integer. Use countably many subcharts and exponents
decreasing to two, keeping the integral strata separate.
The exchanges on disjoint patches have disjoint supports,
which proves additivity.
\end{proof}

\subsection{The index of a limit}\label{gc:formula}

Write $N=\mN$ and $N^c=\mathcal N^c(\Sigma)$. We shall use both
the real value of the action and the following congruence.

\begin{lemma}\label{parity}
For every sphere class $B$ in the cut,
\begin{equation}\label{parityeq}
       \frac{2}{\per}\int_B\omega_0
           =\frac{c_1(B)}4\equiv\frac{B\cdot R}{2}\pmod{\Z}.
\end{equation}
In particular $c_1(B)$ is even, and a sphere of zero
$\omega_0$ area has even intersection with the divisor.
\end{lemma}
\begin{proof}
When $g=0$ the target is a point and the assertion is immediate.
Suppose $g\geq1$. The period calculation preceding \eqref{cs:strip}
gives $2\kappa_S=\per$ on the open target. In particular a sphere
of Chern number four from Lemma~\hyperlink{equation.2.4}{2.4}
has $\omega_0$-area $\per/2$. By monotonicity of $\omega_0$ in
Subsection~\ref{original:sec:2.1} this fixes the coefficient of $c_1$
on the whole cut, giving the equality in \eqref{parityeq}.

Consider a point on each component of $R$ with moment $\pi n$,
$|n|=1$ in quaternion units. The subgroup $\exp(tn)$ fixes the
point and rotates its normal line once for $0\le t\le\pi$,
by the pre-collapse model in Subsection \ref{loc:sec:cut}.
On the uncollapsed circle the
stabilizer in $\SU$ is the center since the tuple has product
of commutators $-1$. The orbit of this subgroup is the full
circle of lifts, with period $\pi$. Take an equivariant tubular
disc and a small nonzero normal point $\phi_\epsilon$.
Join the fixed point $\theta$ to $\phi_\epsilon$ by a path
$\phi(s)$ in $N$ constant at its ends. Sweeping by
$\exp(tn)$ gives a disc in $N$ bounded by the normal circle.
The parameter at the initial end collapses since $\theta$
is fixed. By the Hamiltonian identity its area, up to the
orientation sign, is
\[
       \int_0^\pi \langle\mu(\phi_\epsilon)-\mu(\theta),n\rangle\,dt
              \ \longrightarrow\ 2c\pi^2=\per/4 .
\]
This uses the pairing $-c\tr$. Close by the normal disc, whose
area tends to zero by smoothness of $\omega_0$. The paths may
be chosen by extending a fixed path radially, so the resulting
sphere class is fixed as $\epsilon$ decreases. Its intersection
with that component is $\pm1$, and it misses the other components.
Either orientation gives $1/2$ modulo one in the normalization
of \eqref{parityeq}.

Subtract these meridian spheres with the appropriate multiplicities
from $B$. The remainder has zero intersection with each component
and comes from $H_2(N;\Z)$ by the Thom isomorphism for
$(N^c,N)$. On this group the left hand side is integral by
simple connectivity, the open period and Lemma \hyperlink{equation.2.4}{2.4}.
This proves the congruence.
\end{proof}

\begin{lemma}\label{gc:cal}
For a smooth comparison from $\xi$ to $\zeta$ with map in the
cut, open boundary values and open limits, or for an ordinary
gauge trajectory or strip with the corresponding ends, one has
\begin{equation}\label{gc:calibration}
 I-d_\xi=8\big(\mQ/\per-\ell(\xi)+\ell(\zeta)\big),\qquad
 I-d_\xi\equiv|\xi|-|\zeta|\pmod4 .
\end{equation}
For a strip, $\mQ$ means twice the $\omega_0$-area. On the gauge
side it means twice the energy of the path class in (\ref{gauge:period}).
\end{lemma}
\begin{proof}
On open configurations this is Proposition~\ref{cmp:filtration}
with its proof by deformation in Subsection~\ref{sec:glue}.
For a strip first concatenate the constant mixed solution over
$\xi$. Its framed index cancels the $d_\xi$ subtracted at the
junction. This also works at $\theta$.
For a cut-valued map keep the boundary collars, truncating on
the ends in the open region. The remaining boundary loop bounds
in $N$ by simple connectivity. Changing this open filling back
to the given map changes the index by $2c_1(B)$ by interior
excision for the Cauchy--Riemann operator, where $B$ is the
difference sphere. Indeed one exchanges interior discs with
a sphere and subtracts the constant sphere index.
Lemma~\ref{parity} gives both the change in action and the
divisibility by four of the index change.
\end{proof}

Fill all exceptional points of the matching line and denote
the resulting framed index by $I_{\Fill}$. The augmented index
$I_{\Aug}$ is the index on the principal component with all
the parameters of Theorems~\ref{lin:jumpthm} and~\ref{gc:idx}.
At a central open jump we take the smooth projected extension
and forget the position. Put
\[
       r=I_{\Aug}-3,\qquad K_i=I_i-3 ,
\]
where the ordinary indices are taken before dividing by
translation. The convention for $r$ is formal when the action
is not free. Write $q$ for the number of junctions at $\theta$,
counted with repetition, and $m_o$ for the number of noncentral
jumps in $U$.

\begin{proposition}\label{gc:budget}
For the limit of Proposition~\ref{gc:limit} we have
\begin{align}
 K&=I_{\Fill}-3+\sum_iK_i+3q+
              8\Big(N_o+\sum_{z\in Z}k_z+\loss\Big),\label{gc:filled}\\
 K&=r+\sum_iK_i+3q+8N_o+(2g-4)m_o+
              \sum_{z\in Z}c_z+8\loss,\label{gc:identity}\\
 c_z&=8k_z-b(d_z)\ge2,\qquad 8\loss\in4\Z .\label{gc:lower}
\end{align}
In particular, when $k_z=1$, the four costs are
\[
\begin{array}{c|cccc}
 d_z &(0,2)&2&(2,4)&4\\ \midrule
 c_z &4&5&2&3 .
\end{array}
\]
\end{proposition}
\begin{proof}
First we verify the action of the smooth comparison. At an open
noncentral jump, use the parallel path of Subsection~\ref{lin:jump}.
In the representatives at the center this path keeps the surface
connection fixed and its temporal term pairs with $\mu=0$.
Its action tends to zero. More explicitly, on good radii the
arc transport converges in the surface algebra by
\eqref{eq:weak} and the averaging argument of Lemma~\ref{gc:real}.
The lengths of the spatial path in angular gauge and the map
arc tend to zero by finite energy and the choice of radii.
Freeze the map to its limiting value using the decaying
oscillation and the integrable derivative bound of Subsection \ref{loc:sec:period}.
The short changes of frame at the two joins have vanishing
variation. In the relative Chern--Simons integral the spatial
variation terms thus tend to zero, and the temporal term on the
parallel path vanishes as above. The same argument at a central
open jump uses the smooth projected extension, with the optional
central sign path of Lemma~\ref{gc:real}. There is no interior
change of degree in these comparisons.

It follows from Theorem~\ref{gc:idx} at the other punctures that
\begin{equation}\label{gc:fillaction}
 \frac{\mQ_{\Fill}}{\per}\longrightarrow
                  \frac{\mQ(C)}{\per}-\sum_{z\in Z}\frac{d_z}{4},
 \qquad I_{\Fill}=r+3+(2g-4)m_o-\sum_{z\in Z}b(d_z).
\end{equation}
The real action limit fixes the integer index for all sufficiently
small good radii by Lemma~\ref{gc:cal}. Sum \eqref{gc:calibration}
over the filled component and the ordinary levels and subtract
from the formula for the sequence. The $\ell$ terms telescope.
A free junction subtracts three from the framed sum and a trivial
one subtracts zero. In reduced indices this leaves $3q$.
Using \eqref{gc:loss} and (\ref{loc:periodsum}) gives \eqref{gc:filled}.
The congruences in \eqref{gc:calibration} for this same comparison
give $8\loss\in4\Z$, since $N_o$ and all $k_z$ are integral.
It is important to use the filled index here. The augmented
index need not have its residue.

Substitution of \eqref{gc:fillaction} gives \eqref{gc:identity}.
To see the lower bound, recall that $k_z$ is a positive integer
and $0<d_z\le4k_z$. If $d_z/2$ is integral, then
$b(d_z)=d_z+1\le4k_z+1$. Otherwise
$\lfloor d_z/2\rfloor\le2k_z-1$, so $b(d_z)\le4k_z+2$.
Subtracting from $8k_z$ gives respectively $4k_z-1$ and
$4k_z-2$ as lower bounds for $c_z$. For $k_z=1$ the four
values follow by substitution in \eqref{gc:b}.
\end{proof}

\subsection{Compactness for the unmarked spaces}\label{gc:unmarked}

Use the ordinary data of Lemma \hyperlink{equation.2.26}{2.26} and Proposition \ref{gauge:regular}.
We state here the two regularity results proved in
Subsection~\ref{tr:choice}. A free end means an end at a free
critical orbit. We have $g\ge2$ in the presence of a free
orbit in $\mu^{-1}(0)$. Indeed, in genus at most one every
representation of the surface group has abelian image and hence
a positive-dimensional stabilizer. In particular the coefficient
$2g-4$ in \eqref{gc:identity} is nonnegative whenever a free
orbit occurs.

\begin{proposition}[Unmarked regularity]\label{gc:reg}
For a residual set of the small perturbations constructed in
Section~\ref{tr:section}, every smooth mixed solution and
every punctured solution of the type in Proposition~\ref{gc:limit}
with a free end and $r\le4$ is regular in its stratum. This
includes cut-valued solutions and the augmented strata of
Theorems~\ref{lin:jumpthm} and~\ref{gc:idx}. With smooth matching the incidence of an
interior nontransverse intersection with $R$ at a varying point
is also regular.
\end{proposition}

The consequences used on a limiting component are $r\ge0$
and, in the second case, $r\ge2$. Indeed the normal value
and its complex first derivative impose four real equations
and the point supplies two parameters. The equation is complex
linear in the normal derivative at the divisor since $Y_\eta$
vanishes there. For $r>4$ the two inequalities already hold.
A solution on the cut has open boundary on a nonempty arc,
so it cannot be contained in $R$. The normal equation locally
has a bounded zeroth-order term times the normal variable
by invariance of $TR$ and vanishing of the source. The
similarity principle gives isolation and positive local degree.
We use a single choice throughout.

\begin{lemma}\label{gc:numeric}
Use the data of Proposition~\ref{gc:reg}. For two free exterior
orbits and $K\le4$ there is no exceptional point in $U$.
If there is a trivial junction, then $K=4$, there are no
contacts, $\loss=0$, and the underlying pair is one of
\eqref{cmp:exception}. Otherwise $\loss=0$ or $1/2$.
In the latter case $K=4$, $r=0$, $Z$ is empty and there
is no nonconstant ordinary level.

For one free and one trivial exterior orbit and $K\le1$,
or for two free exterior orbits and $K\le1$, one has
$U=Z=\varnothing$ and $\loss=0$. The only possibility with
a trivial junction is a single ordinary trajectory of reduced
index one and the constant mixed solution over $\theta$.
\end{lemma}
\begin{proof}
Read each ordinary chain towards the mixed component, regardless
of the direction of the equation. Assign to each level the
junction on its inner side. Its contribution is $K_i$ at a
free junction and $K_i+3$ at a trivial junction. Every nonconstant
level with a free end has $K_i\ge1$ by translation and ordinary
regularity. Translation is independent of rotation by finite
positive energy. A return at $\theta$ contributes $I_i$, which
is positive and divisible by four by Lemma~\ref{gc:cal}.
Indeed its action is positive, since zero energy would imply
constancy, first near the open boundary for a strip and then
everywhere. Thus all contributions are positive, and passage
from a free exterior orbit to the first trivial junction costs
at least four.

We first dispense with the case where both ends of $C$ are
trivial. By \eqref{gc:calibration} and \eqref{gc:fillaction},
using \eqref{gc:filled} before varying any contact data, we get
\begin{equation}\label{gc:both}
 K=-3+\sum_i K_i+3q+
       8\left(\frac{\mQ(C)}{\per}+N_o+
                    \sum_{z\in Z}\frac{m_z}{\per}+\loss\right).
\end{equation}
In this equation $\mQ(C)\ge0$. In fact
$E(C)-\mQ(C)=\work(C)\le\epsilon_0 E(C)$ also on the
punctured limit. The proof of Lemma~\ref{cmp:work} applies
word for word since the variance tests are supported off $R$,
the curvature pairings are bounded on $L^2$, and the deleted
seam fibers have measure zero. This gives $K\ge5$ for two free
exterior orbits. For just one free exterior orbit it gives
$K\ge1$ with equality only for a single passage of cost four
and vanishing of every term in parentheses. The map then has
zero derivative wherever it is open-target valued. Its open
constant region is closed by continuity, hence there can be
no contact, even one with $m_z=0$. The zero-energy description
of Subsection~\ref{cmp:energy} gives the constant mixed
solution over $\theta$. No regularity of a two-trivial-end
mixed problem has been used.

Otherwise $C$ has a free end. In \eqref{gc:identity} all
summands are nonnegative. An open atom costs at least eight,
a contact at least two, and a positive $\loss$ at least four
units of index. With two free exterior orbits a trivial
junction uses the entire allowance of four for the first
passage. Thus the mixed index is zero and the unique ordinary
level has $K_i=1$. If $8\loss=4$ all the other terms vanish.
With one trivial exterior orbit and $K\le1$ a trivial junction
could only be reached from that orbit by a return, also of
cost greater than one. These observations give the lemma.
\end{proof}

\begin{lemma}\label{gc:confine}
Suppose $U=Z=\varnothing$, $\loss=0$, and all interior
intersections of the principal maps with $R$ are transverse.
There is a compact subset of $N$ containing all map images
on a subsequence. There is smooth convergence modulo gauge
on compact sets on every component, convergence of the end
limits and no loss of energy in either metric.
\end{lemma}
\begin{proof}
By \eqref{gc:loss} and \eqref{work} we have
\begin{equation}\label{finalenergy}
                    \lim_j E_j=E(C)+\sum_i E(C_i).
\end{equation}
Suppose a principal map meets $R$. Choose a small disc $D_*$
about a single transverse intersection, in translated coordinates
if necessary. Choose the boundary in the open target and away
from every concentration point. Form a sphere $B_j$ from the
approximating disc, a short interpolating cylinder in $N$, and
the reversed principal disc. Then
\[
             B_j\cdot R=-1,\qquad
                    \lim_j\int_{B_j}\omega_0=0 .
\]
The first assertion uses the fact that the approximating disc
misses $R$. For the second, the cylinder area tends to zero by
smooth convergence on the boundary. The map energies on the
two discs have the same limit by \eqref{finalenergy} and lower
semicontinuity on the complementary regions and on the gauge
side. The map work converges on the disc by \eqref{work}.
Now apply \eqref{cmp:squares} on the map side. Since $B_j\cdot R=-1$,
\eqref{parityeq} gives $2\int_{B_j}\omega_0/\per\in\Z+\tfrac12$.
Thus $|\int_{B_j}\omega_0|\ge\per/4$, contradicting convergence
to zero even if the intersection carried no original energy.

There are no gauge atoms by \eqref{finalenergy}. To exclude
concentration of cut energy above a regular value in $N$, take
a sufficiently small disc, or outer half-disc, with boundary
images in $C_a=\{\lambda\le a\}$ on the sequence, $a<\pi$.
Use convergence on the arc and the Lagrangian condition on
the straight edge. If an interior value leaves $C_b$ for some
fixed $a<b<\pi$, choose a graph point over a compact intermediate
annulus. A product ball of fixed small radius about it misses
the boundary images. On this ball the graph structures are
uniformly tamed by the sum of $\omega_0$ and a large multiple
of the base area form. Monotonicity bounds
$\int(|du_j|_0^2+1)$ on the disc from below by a positive
constant independent of its radius. Shrinking the disc and
using \eqref{finalenergy} contradict this bound. The two metrics
are now uniformly equivalent, so the ordinary estimates give
smooth convergence. This also treats any constant ordinary
levels suppressed in the index sum.

Choose disjoint compact portions of the principal components
accounting for all but an arbitrarily small part of the right
side of \eqref{finalenergy}. The remaining original energy
on the sequence is uniformly small. In particular on each
mixed end a common sufficiently late tail has small energy.
Apply Lemma \ref{loc:smallband} and Corollary \ref{loc:neck} there. Letting the far
cut go to infinity in (\ref{loc:oscneck}) gives uniform exponential
control of the oscillation, hence convergence of the limiting
handlebody parameters. The estimates in the proof of Theorem
\ref{loc:enddecay} give the bounds in every derivative. On the ordinary
ends and connecting intervals use the small-band estimates in
Proposition~\ref{gc:limit}. These regions have images near the
compact clean intersection. The remaining finitely many
compact regions have limiting images disjoint from $R$.
This proves the uniform confinement and also convergence of
the cut energies.
\end{proof}

\begin{theorem}[Unmarked compactness]\label{gc:ordinary}
For the data of Proposition~\ref{gc:reg}, with at least one free exterior
orbit, $\mathbf{M}(\alpha,\beta)_0$ is compact. Every sequence in $\mathbf{M}(\alpha,\beta)_1$ has a
subsequence converging to a solution or to one of the pairs
in Theorem~\ref{intro:globalcompact}\textup{(v)} or in the table of
Proposition~\ref{cmp:trivial}, according to its exterior orbits.
The convergence is as in Lemma~\ref{gc:confine}.
\end{theorem}
\begin{proof}
Lemma~\ref{gc:numeric} gives the full energy identity and a
smooth matching line. The bounds $r\le1$, $K_i\le1$ exclude
tangency by Proposition~\ref{gc:reg} and Lemma \hyperlink{equation.2.26}{2.26}, with the
constant mixed solution handled separately. Apply
Lemma~\ref{gc:confine}. At a free junction each nonconstant
ordinary component uses at least one unit of index. Equality
forces a single such component and $r=0$. The two evaluations
determine a unique relative rotation at a free orbit.
At a trivial junction the constant mixed solution has no
rotation parameter. The stated products follow. This proves
the compactness assertion without determining the signs or
multiplicities of the ends.
\end{proof}

\subsection{Compactness for the marked spaces}\label{gc:marked}

From now on the two exterior orbits are free. The unmarked
space underlying $\mZ_3^1$ has $K=4$. Lemma~\ref{gc:numeric}
still allows a loss of $\per/2$. We first establish the
convergence needed for the incidence equations even in this case.

\begin{lemma}\label{gc:escape}
For a sequence as in Lemma~\ref{gc:numeric} with two free
exterior orbits and $K\le4$, there is no interior gauge
concentration, also in translated gauge bands. On either mixed end the energy is uniformly small
beyond a common sufficiently distant cut. More precisely,
$\lim_{T\to\infty}\limsup_j E_j(\{|t|>T\})=0$ on that end.
\end{lemma}
\begin{proof}
At an interior gauge point compare the connection on a ball
with the principal extension on the oppositely oriented ball.
On a regular boundary sphere interpolate in the gauges of
Proposition~\ref{gc:limit}. Strong $W^{1,s}$ convergence on
the annulus for $s>4$ allows one to choose a sphere with
vanishing interpolation error, by slicing. The resulting
closed Chern--Weil integral belongs to $\per\Z$. On shrinking
the ball the principal integral vanishes. The bounded cylinder
perturbation changes the integral by $o(1)$ by Cauchy--Schwarz,
and the uniformly bounded self-dual term contributes $o(1)$.
Thus every positive gauge atom away from the matching line
costs at least $\per$, also after recentering. The same argument
applies on any further sequence of translated bands by local
extraction. Such mass would be unassigned in \eqref{gc:loss}.

On a mixed end we claim that for every smooth open-target
solution segment with both slices in the tube of Lemma \ref{loc:primitive},
\begin{equation}\label{gc:period}
 \dist\big(2E_P([a,b]),\per\Z\big)
           \le 2\big(|\mathscr A_P(a)|+|\mathscr A_P(b)|\big).
\end{equation}
Here $\mathscr A_P$ is the normalized local primitive in
that lemma. The factor two converts (\ref{loc:halfe}) to the full energy.

Indeed close the spatial path by two short paths in the tube
and a path in the connected family $\mathscr S_P$ of
translation-invariant triples. It suffices to show that
$-2\int\alpha_P$ on a closed spatial path belongs to $\per\Z$.
Choose the time component with mean zero in the matching
representative, extending its boundary value by a collar.
By (\ref{loc:endaction}), integration by parts gives for this integral
\[
 -\int\langle(F_A+p_P)\wedge(F_A+p_P)\rangle
                          +2\int q^*\omega .
\]
Here $q$ denotes the map on the cylinder, with the orientation
from the map side. The boundary term from the time component
is precisely the frame term of (\ref{loc:endaction}). The square of $p_P$
vanishes and the cross term integrates to the difference of
the cylinder function, which is zero. Cap the outer boundary
in $\Lambda_P$ by simple connectivity. On the resulting map
disc take the surface representatives relative to $D$ as in
Subsection~\ref{cmp:matching}. Such a family exists over the
disc by triviality of the pullback bundle of representatives.
Extend the mean-zero time coefficient on its boundary by
mean-zero base components. The integral of the curvature
square over the fibers is $-2q^*\omega$ by
\eqref{cmp:identities} and the mean condition. Gluing the
disc times $\Sigma$ to the gauge mapping torus by the extended
matching frame therefore gives the asserted closed characteristic
number. This proves \eqref{gc:period} by (\ref{loc:actionder}).

To apply the estimate, choose the inner cuts tending to infinity
sufficiently slowly by diagonal convergence on the regular
limiting tail. The energy on enlarged bands there tends to
zero. More precisely use continuity cuts for the limiting
measure on the time axis and require convergence of the masses
up to each chosen cut before advancing it. This captures all
the mass escaping on that end. Choose the outer cuts on the
individual solutions with vanishing energy beyond their preceding
enlarged bands. By Lemma \ref{loc:smallband} both slices approach the
translation-invariant family. Hence any positive limiting
escaping energy is at least $\per$. This conclusion includes
any number of separated concentrations on that end. Such
energy, like an interior gauge atom, is bounded by
$\per\loss\le\per/2$. This proves the lemma.
\end{proof}

Use the columns of \eqref{cmp:columns}. Take $B_i$ to be
summable smooth variations formed from cut-valued map averages
on a fixed interior box of the outgoing strip, with smooth
time coefficients decaying uniformly at both infinities.
The ordinary columns are independent at the free critical
bands, as in Section 2. Use the ordinary angle data when the
center of a bounded pair escapes, and common limiting segments
and vertices at large separation as in Subsection~\ref{cmp:modules}.

\begin{lemma}\label{gc:marks}
If all junctions are free, the two columns at bounded convergent
marking times converge to the columns on $C$, also at a contact
and for coalescing marks. If a marking time tends to either infinity, the zero
condition passes to the corresponding ordinary band. Such an
escaping mark cannot limit to a constant free band.
\end{lemma}
\begin{proof}
For $h_j\to h$ all portions of the transport before the normal
segments are in a compact interior region. Lemma~\ref{gc:escape}
and Proposition~\ref{gc:limit} give convergence there. The
terminal normal segment and frame converge at all $t$ except
the finitely many exceptional times. Write the integral in
Subsection~\ref{cmp:modules} in the fixed variables $(t,y')$,
extending the translated density by zero. The integrand is
bounded and converges almost everywhere. This gives the same
limit for every approach to $h$, including two approaches to
the same exceptional time. The map integrals converge by
Lemma \hyperlink{equation.2.27}{2.27} and dominated convergence. A strip concentration
point does not affect this conclusion. The ordinary gauge
columns converge on the regular bands.

For $h_j\to-\infty$ translate the mixed band by $-h_j$.
Lemmas~\ref{gc:escape} and \ref{loc:smallband} give a translation-invariant
limit in gauges. The connection is flat in the small product
region and the moment is zero. In a parallel trivialization
the matching frame is spatially constant on $D$. Its logarithmic
time derivative is constant there and zero by the mean equation.
Thus all isometries in the limiting average agree. The distance
of the average to $\mSO$ tends to zero, independently of the
choice of oriented frames. The other factor $P_{\mathbf v,h_j}$
is an isometry for every $j$. Consequently one can apply
$T_{\mathbf v,h_j}^{-1}$ to the row with a uniform norm bound,
and the correction still tends to zero. No convergence of
the long transport itself is needed. At the positive end apply
Lemma \hyperlink{equation.2.27}{2.27} directly on translated bands. For moving centers
use almost everywhere convergence off the translated exceptional
points. The two independent limiting columns on a constant
free band have no vanishing real linear combination of unit
coefficients.
\end{proof}

\begin{proposition}[Regularity with marks]\label{gc:inc}
For a residual set of the common equation and column parameters
of Section~\ref{tr:section}, Proposition~\ref{gc:reg} holds and
the incidence problems in \eqref{gc:table} are transverse for
two free ends through index four. This includes the parameter
faces, the augmented contact strata with the limiting columns of
Lemma~\ref{gc:marks}, and, for smooth matching and ordinary
strips, the simultaneous test of an interior tangency to $R$.
At a collision use both columns at one time.
\end{proposition}
The proof is given in Subsection~\ref{tr:choice}.

For clarity we give the resulting lower bounds. The ordinary
column uses a nonconstant trajectory, and the time of a mark
varies in every row with marks.
\begin{equation}\label{gc:table}
\begin{array}{l|cc}
 \text{Incidence condition}& r & K_i\\ \midrule
 \text{None}&0&1\\
 S_\lambda=0\text{ with varying line}&1&2\\
 s_0=0&2&3\\
 \text{Two distinct marks at bounded separation}&3&4\\
 s_0=s_1=0\text{ at one time}&5&6
\end{array}
\end{equation}
Indeed a row of rank three with variable line has two parameters,
and fixing the line leaves one. Two marks supply three parameters
for six equations. At coincidence the common angle is immaterial
and only the time remains. On an ordinary level subtract one
dimension for translation of the level and all its marks
together. With an additional tangency increase both lower
bounds by two on the smooth problems. Only the exclusion of
negative expected dimension is needed on singular strata.

\begin{theorem}[Marked compactness]\label{gc:cutdown}
Use the data of Proposition~\ref{gc:inc}. The spaces
$\mZ_j^0$ of \eqref{cmp:marks} are compact for $1\le j\le3$.
A sequence in $\mZ_j^1$ has a subsequence with one of the
following limits.
\begin{enumerate}
\item An unbroken marked solution, including the two interval
faces $\mZ_2^0$ for $j=1$.
\item A single free break with two rigid factors. All marks
are on the mixed factor, all are on the ordinary factor, or
for $j=3$ one is on each factor, with one fixed and one
variable line on an open segment.
\item For $j=3$, a break over $\theta$ with underlying pair
in \eqref{cmp:exception}, retaining the relative rotation
before imposing the constraints.
\end{enumerate}
In the last case the assertion concerns convergence of the
underlying solutions only. In all cases the maps are uniformly
confined to the open target on the subsequence, with the
convergence of Lemma~\ref{gc:confine}.
\end{theorem}

\begin{proof}
The underlying reduced index is $K=j+e$. If there is a
trivial junction, Lemma~\ref{gc:numeric} gives the last
alternative, including $K=4$. Both principal components
have a free end. Their indices exclude any tangency, so
Lemma~\ref{gc:confine} applies. We do not evaluate a section
on a constant band at $\theta$.

Suppose all junctions are free. First consider $j=1,2$.
A bounded mark costs at least $j$ on $C$ by Lemma~\ref{gc:marks}
and \eqref{gc:table}. In particular a bounded mark excludes a
regular constant free mixed solution, for which $r=0$. An
escaping mark lies on a nonconstant
ordinary component and costs at least $j+1$ there. In fact
outside bounded neighborhoods of the chosen centers every
translated limiting band is constant, by the small-band
estimates and the extraction in Proposition~\ref{gc:limit}.
At either angle endpoint for $j=1$ the cost increases by one,
so only an unbroken solution in $\mZ_2^0$ is possible.

For $j=3$ and bounded $T$, both marks stay or both escape
together. At $T=0$ the limiting equations are an invertible
rotation of the two column equations, so the last row of
\eqref{gc:table} rules out collision. For positive limiting
separation we have either $r\ge3$ or $K_i\ge4$ on one
ordinary component. This uses convergence at both marks before
any exclusion of the half-period loss.

Finally let $T\to\infty$. The two marks must belong to distinct
components. In the interior of a large-separation segment
one line is fixed and the other variable. Two ordinary components
would require $3+2=5$ units. For one mixed and one ordinary
component the lower bound is $2+2=4$ or $1+3=4$. At a vertex
both lines are fixed, requiring at least $2+3=5$. Thus only
one ordinary component and an open segment are possible.

For a bounded pair escaping together, the translating
coordinate on the ordinary problem is fixed by placing the
midpoint at zero. Only $T$ and $\lambda$ remain as marking
parameters. This is also a direct way to see the lower
bound four in \eqref{gc:table}. At a split pair the two
time coordinates are $h-T$ and $h+T$. They are independent
for $T>0$, and the varying angle belongs to just one
component. Thus the factor dimensions used above are those
of the prescribed ordinary and mixed problems.

Thus $r+\sum_i K_i\ge j$. Since $K=j+e$ and $e\le1$,
\eqref{gc:identity} leaves at most one unit of index for all
other terms. A contact contributes at least two and a positive
$\loss$ at least four. This excludes both, including the
possible half-period of loss. Lemma~\ref{gc:marks} allowed us to pass to the limit in the
marking conditions before excluding this loss.
An interior tangency now costs two further units and is
excluded as well. Lemma~\ref{gc:confine} applies. Each ordinary
level requires one unit in addition to the incidence cost.
Thus a break needs $e=1$, and equality in the lower bounds
makes both factors rigid. This proves the theorem.
\end{proof}

\begin{remark}
The conclusion concerns the spaces used in the comparison.
For the whole unmarked space of index four, the numerical
alternatives of Lemma~\ref{gc:numeric} still allow a half-period
of loss and also allow contact strata. The proof of
Theorem~\ref{gc:cutdown} uses the incidences to exclude them.
At \eqref{cmp:exception} a relative rotation remains because
the matching orbit is a point. The deformation of the constraints
near this end, the construction of gluing collars and the
determination of their oriented multiplicities are given
in Section~\ref{gl:section}.
\end{remark}
\par


\section{Perturbations and transversality}\label{tr:section}

We prove Proposition~\ref{gc:reg}, which gives
Theorem~\ref{intro:globalcompact}\textup{(ii)} on the smooth
stratum, and Proposition~\ref{gc:inc} for the marked constraints.
The cylinder functions, the two Lagrangians and the equation on
each of the four ends are kept fixed. As in \cite[Subsection~6.2]{DFL2},
we perturb the mixed equation on compact subsets of the interiors
of its two domains. We have to make the choice simultaneously
for the original equation and for the equations obtained by
allowing singularities on the matching line.

Although the perturbations are supported away from the matching
line, their values involve transport from that line. When a
contact moves, the initial frame can have a moving discontinuity.
We fix the rays by a change of variables and use two successive
averages to separate the derivatives in the position of the
contact from the derivatives at the output point.

There is a second issue. Unless $d$ is an even integer, the
order of a contact varies in an interval, and the exponent
$p$ in Theorem~\ref{gc:idx} can depend on this interval. We
include $d$ in the Fredholm domain and use the same perturbation
parameters for all intervals. The two sections are varied
independently of the equation. Table~\ref{tab:choices} records
the order in which these choices are made.

\subsection{Secondary perturbations}\label{tr:params}

We use $G=\mSO$ and identify $\mg$ with the space of imaginary
quaternions. Use the ordinary data of Section 2. Take two open
sets $O_X\Subset X^\circ$ and $O_S\Subset U_+^\circ$ as follows.
In each of the two products with $H_0$ and $H'_0$ in
\eqref{cmp:domain} take a slab $(-a,a)$ times the whole
three-manifold, and enlarge it slightly past the attaching
surface in $U_-^\circ\times\Sigma$. Take their union for
$O_X$. Choose $O_S$ to be a disc. Leave an open product collar
of the matching line untouched on both sides. Choose one
observation disc in the interior of this collar on the map side,
a second on the outgoing strip and a slab on the incoming
cylinder beyond the supports. All three closures are compact.
The discs have positive distance from the matching line.

\paragraph{Transport to the gauge side.}
We will use \eqref{gc:transfer} twice. Choose a small ball $B$
as in that formula and a second ball $B_1$ in the same interior
collar chart. Write $w\in B_1$. Use the first average to define
$U_A(w)$, and set
\begin{equation}\label{tr:twice}
 T_A(x)=\int_{B_1}Q'_A(x,w)\,U_A(w)\,\chi_1(w)\,dw .
\end{equation}
Here $\chi_1$ is a smooth probability density with compact support
and $Q'_A$ uses the straight segment and isotopy of
Subsection~\ref{gc:extraction}, starting in $B_1$. The final
variable $x$ ranges over an interior ball. No part of this
second transport meets the matching line. We can use finitely
many output balls covering the closures of the slabs and the
supports of the observations. Fix these balls and interior path families before varying
the averaging densities. All paths after the initial normal
segment stay in a fixed compact interior region. In particular
their distance from the matching line has a positive lower
bound independent of the densities.

The norm of $T_A(x)$ is at most one. A gauge transformation $a$
multiplies it on the left by $\Ad_{a(x)^{-1}}$, and a rotation
$g$ multiplies it on the right by $g^{-1}$. For each of the
two densities use a countable collection approximating point
masses at a dense set of points. At a given solution with
finitely many exceptional fibers, some $T_A$ is invertible
near any prescribed output point. Indeed choose the first
center with its normal segment meeting a regular matching
fiber. As the two densities concentrate, the composition of
the transports and the inverse frame is an isometry in the
limit. This is a local assertion. The family need not contain
a single average invertible at all solutions.

\paragraph{Equivariant observations.}
We construct bounded vectors $V_i(\mathbf v)\in\mg$ invariant
under gauge transformations and equivariant under rotation.
On either map disc use the functions of Lemma \hyperlink{equation.2.27}{2.27}. For an
embedding $\iota$ of the cut in a Euclidean space, a reference
map $u_0$, a smooth weight $\zeta$ positive on the disc and
flat on its boundary, and $\xi\in\mg$, take
\begin{equation}\label{tr:mapobs}
 \int_G \chi\left(\int
       |\iota(g^{-1}u(z))-\iota(u_0(z))|^2\zeta(z)\,dz\right)
                   \Ad_g\xi\,dg ,
\end{equation}
where $\chi$ is a bump at zero. In the incoming slab include
also the vectors
\begin{equation}\label{tr:gaugeobs}
       \int f(x)T_A(x)^*\,\operatorname{Im}
                  \mHol_{\ell_x}(A)\,dx .
\end{equation}
The based loops lie in individual spatial slices. Choose smooth
families for which evaluation at any fixed loop parameter is a
local diffeomorphism of the basepoint ball onto its image. One
obtains such families by moving a small coordinate ball along
a loop using a periodic oriented frame, keeping the time
coordinate fixed. Use a smooth density $f$ supported in that
ball. The loop formula is read in the adjoint fiber at $x$.

\begin{lemma}\label{tr:span}
Countably many such vectors suffice to span $\mg$ at each
solution with a free ordinary end. At a solution with a
contact on the matching line the vectors from the collar
disc alone suffice.
\end{lemma}
\begin{proof}
A rotation fixing the restriction to the collar disc fixes
the map on the connected interior of the unperturbed collar
by unique continuation. Near a contact there is a regular
seam point with $0<\lambda<\pi$. The holonomies at this point
cannot commute since their product of commutators is different
from one. Their common stabilizer in $G$ is trivial.
Likewise an outgoing free limit gives trivial stabilizer on
the outgoing disc by unique continuation on the strip.
In either case take $u_0$ equal to the given restriction.
After division by the integral of the scalar weight, the
matrix in \eqref{tr:mapobs} approaches the identity as the
support of $\chi$ shrinks. This proves the assertion for
these two cases.

At a free incoming limit each slice of the autonomous slab
is irreducible. In temporal gauge a stabilizer on a slice
extends constantly, and equality of the two trajectories
on that slice implies equality up to the limiting connection
by temporal uniqueness, as in Subsection \ref{original:sec:2.4}. Two noncommuting
holonomies have independent imaginary parts. The imaginary
part of their product has a nonzero component in the cross
product direction. Choose an invertible $T_A$ at the base
point and localize the three integrals in \eqref{tr:gaugeobs}
there. Independence persists. In both constructions it suffices
to use countable dense families of the smooth data on smaller
balls, since spanning is open. The argument at a contact does
not require the map to be simple.
\end{proof}

\paragraph{Vanishing at constant mixed solutions.}
Use the scalars $\sigma=q/(1+q)$ of Subsection~\ref{cmp:energy}.
Use the collar disc for the variance tests, taking smooth
compactly supported functions separating points of $\mN$.
For curvature use the squares of the norms of
\begin{equation}\label{tr:curvobs}
 \int T_A(x)^* \langle \beta(x),\mathcal F_A(x)\rangle_{\Lambda^2}\,dx ,
 \qquad \|\beta\|_2\le1 ,
\end{equation}
with ordinary two-forms in the output balls in $O_X$.
Use both chiralities. These are tests of norm at most one.
The scalar and the output can be chosen independently.

For the gauge row take the following self-dual forms, where
$\gamma$ is a real self-dual form compactly supported in an
output chart,
\begin{equation}\label{tr:gauge}
                  \sigma(\mathbf v)\,\gamma(x)\otimes T_A(x)V_i(\mathbf v).
\end{equation}
For the map row write $V$ for a finite ordered list of the
vectors, take a bump $\chi$ on the product of their value
spaces, and use
\begin{equation}\label{tr:map}
 \sigma(\mathbf v) f(z)\int_G
        \chi(g^{-1}V(\mathbf v))\,g_*W(g^{-1}u(z))\,dg .
\end{equation}
Here $f\in C_c^\infty(O_S)$ and $W$ is a smooth vector field
compactly supported in $\mN$. For a fixed list with trivial
stabilizer, normalized bumps shrinking to that list give $W$
in the limit, with all derivatives on compact sets. This
permits an arbitrary output direction also at a point whose
image has nontrivial stabilizer.

\begin{lemma}\label{tr:positive}
At any solution with a contact some variance scalar is positive.
At any nonconstant solution with a free end some scalar is
positive, including in the presence of open jumps.
\end{lemma}
\begin{proof}
At a contact the map cannot be constant on the collar disc,
by the continuation argument just used. It has open-target
values there, since a map into $R$ on a disc would lie in
$R$ throughout the collar. The variance functions separate
two distinct open values and their average over rotations
is positive for a suitable test.

Suppose all scalars vanish. The secondary perturbation vanishes.
The map takes a constant open value on the disc and hence on
the whole interior. Localization in \eqref{tr:curvobs} gives
$\mathcal F_A=0$ throughout $O_X$. On $U_-^\circ\times\Sigma$
the equation is ASD, so the curvature vanishes throughout by
unique continuation applied to the Bianchi identity and its
adjoint. This also holds across the unperturbed attaching
collars. On each handle take temporal gauge. The time derivative
of the spatial connection vanishes on a full slab and near
the boundary for all times. It satisfies the differentiated
flow equation. The time uniqueness argument in
Lemma~\ref{tr:time} below, applied after extending by zero
through the collar, gives its vanishing on the whole product.
Thus $\mathcal F_A=0$ everywhere.

The two handlebody extensions are determined by their framed
restrictions by Proposition \ref{handle:regular}. On the connected product
the connection is flat, and the matching frame is constant
in a parallel cap frame on each regular interval by the mean
condition. A free end makes the common tuple irreducible.
The possible changes of lift are therefore central and
disappear in the projected extension. This gives precisely
the constant mixed solutions of Definition~\ref{cmp:constant}.
\end{proof}

Take independent $\ell^1$ coefficients on countable dense
families of the two kinds of outputs, including all the
choices of scalar. Rescale each output by a positive number,
as specified in Subsection~\ref{tr:transport}, so that its
factor $H_i$ has $\|H_i\|_*\le1$. Denote the small open ball
of coefficients by $\mathscr P$. In particular
Lemma~\ref{cmp:work} applies. The perturbation and its field
derivative vanish at every constant mixed solution for every
choice of coefficients.

\subsection{The domains at moving singularities}\label{tr:charts}

Fix an ordered list of exceptional points, their types and
the discrete choices of lifts. Central open jumps are removed
by Theorem \ref{loc:thm:removal}. All observations on the frame use its adjoint
action, so the position of a removed change of sign plays no
role. Use disjoint intervals on the matching line. On each
side of the line use a diffeomorphism taking each reference
point to the corresponding point of the list. On the gauge
collar, in the coordinate $r=-s$, it has the form
\begin{equation}\label{tr:pull}
 \Psi_\xi(r,t,y)=(r,\phi_{\xi,r}(t),y),\qquad
 \phi_{\xi,r}=\phi_\xi\ (r\le c),\qquad
 \phi_{\xi,r}=\mathrm{id}\ (r\ge 2c).
\end{equation}
Here $\xi$ is the list of positions, $\phi_\xi$ is a translation
in a smaller interval about each reference point and $2c$ is
smaller than the distances from the matching line to the two
balls used in \eqref{tr:twice} and all subsequent interior paths.
Also require $2c<b_0$ for the line of
Subsection~\ref{cmp:modules} and keep the fixed connector to
that line outside this collar. The width $c$ may be decreased
for a particular chart and then works for every summand.
Use the corresponding change on the map side, avoiding all
observation discs and output supports. The diffeomorphisms
are the identity outside compact sets. All the variables in
the charts below are pulled back. In particular the two rays
at each puncture are fixed.

We distinguish two numbers which were both denoted by $\delta$
in the local and global calculations. Put
\[
             \epsilon_p=1-2/p,\qquad \sigma_p=1-1/p .
\]
Thus $\epsilon_p$ is the shift called $\delta$ in \eqref{gap}.
In this section $\delta$ denotes the exponential weight on the
ends. The local shift tends to zero as $p$ decreases to two.

Choose $2<p<3$ sufficiently close to two for Lemma~\ref{lem:robin}
and smaller than the extension exponents at the finitely many
exceptional points. At each open noncentral jump require
\eqref{eq:p}, with the mean exponent $b$ and angular gap
$\lambda_*$ of Proposition~\ref{prop:gain}. At a contact take
a lower bound $d_*>0$ for the orders in the chart and require
$\epsilon_p<d_*$. Decrease the available extension exponent
$p_0$ first, if necessary, so that $1-2/p_0<d_*$, and then
take $p<p_0$. When $d/2\notin\Z$, impose also \eqref{gap}
with $\epsilon_p$ on the left, throughout a smaller neighborhood
of the order and limiting data. This is possible since the
right hand side is continuous and positive there. An even
order is fixed on its own stratum. We use one $p$ for the
whole finite list in the chart.

Independently take $\delta>0$ in the common small gap of the
end operators in Subsection~\ref{sec:global} and the scalar
problems of Lemma~\ref{lem:robin}. Take $\delta<1$ and
$2\delta<\nu$, where $\nu>0$ is a lower bound for the available
exponential decay rates on these ends. This leaves room for
the auxiliary weights $\delta'<\delta<\delta''$ in the proof
of Proposition~\ref{prop:gain}. Keep the limiting columns of
Subsection~\ref{sec:global}. First use the $W^{1,p}$ domain
and $L^p$ bulk targets with these weights. For the frame and
the mean row on a compact interval $I$ take
\begin{equation}\label{tr:trace}
 \cT_p=W^{\sigma_p,p}(I;W^{1,p}(\Sigma))
           \cap L^p(I;W^{1+\sigma_p,p}(\Sigma)),\qquad
 Z_p=W^{-1/p,p}(I;\mg).
\end{equation}

\begin{lemma}\label{tr:domains}
In these coordinates the unperturbed equations, including
the mean equation, are $C^1$ on each stratum.
The local equations in the matching collar are smooth in these charts.
The position, axis and order variables have the index
contributions of Theorems~\ref{lin:jumpthm} and~\ref{gc:idx}.
There is a local gauge slice at the solutions in
Proposition~\ref{gc:limit}.
\end{lemma}
\begin{proof}
At an open noncentral jump require the value of the map at
the puncture to be fixed by $h$. For a fixed axis these
tuples constitute the product of $2g$ copies of its circle
subgroup. This is a split incidence condition by continuity
and surjectivity of point evaluation on the map chart.
Trivialize the family by a local rotation of the axis. One
can choose the surface representatives along this product
in the fixed torus, using local lifts of the holonomy angles
and closed one-forms on $\Sigma$ with the required periods
vanishing on the cap. Extend this choice to a chart, by extending
the change of representative equal to one on the cap. In
these coordinates the parallel transformation of
Lemma~\ref{lem:frame} is the same torus element on the
whole surface at the endpoint. Equivalently use its parallel
extension in a general chart.

At a contact use $(y,L)$ of (\ref{loc:model}). For $d/2\notin\Z$
first prescribe $n(y(0))$, a split condition since $dn$ is
onto on the orbit plane. Then rotate this value and vary $d$.
At $d/2\in\Z$ keep $d$ fixed and leave the endpoint free.
In each case use a single continuous corrected frame $K$ in
$\cT_p$. The negative representative is transformed by the
fixed-ray multiplier of the corresponding chart. The two
corrected representatives have equal endpoint values for
all fields satisfying the indicated condition. Hence their
derivatives in the chart also have equal endpoint values.
Gluing the two traces with this equality is bounded in
$W^{\sigma_p,p}_t$ by the fractional Hardy inequality. The
surface equation in Lemma~\ref{lem:frame} also gives the second
norm of \eqref{tr:trace} on the open jump, by applying the
surface estimate at order $\sigma_p$ before integrating in $t$.
For a contact this is (\ref{loc:trace}).

In the contact chart choose a small closed interval of positive
orders with lower bound $d_*$ such that $1-2/p<d_*$. In
(\ref{loc:graph}) the vertical error is $O(|z|^{d_*})$ and the base
column is $O(|z|^{d_*-1})$. After $j$ derivatives in the
order multiply these bounds by $C_j(1+|\log|z||^j)$.
The assertions follow by differentiating the Taylor remainder
in the normal coordinate, using the complex linear first
term of $C_1$ in Subsection~\ref{loc:graph-estimate}. They persist after derivatives
in $y,L$ on bounded sets. The first bound gives bounded
multipliers of first derivatives, and the second belongs to
$L^p$. The radial trace $|t|^{2d}e^{2\operatorname{Re} L}$
has the required regularity by extension from the half-disc.
The same estimates apply at a fixed integral order. Thus all
these operations are smooth in the indicated Banach spaces.

In the corrected frame the remaining row is
\begin{equation}\label{tr:mean}
                m\big((\partial_t K)K^{-1}-K A_tK^{-1}\big)
                         \ \in Z_p.
\end{equation}
Indeed the multiplier on each open ray is constant in time
on $D$. There is no term supported at the puncture since
a point mass does not belong to $Z_p$ for $p>2$. The product
and trace estimates at the end of Subsection~\ref{sec:global}
apply to $K$. In particular we differentiate the continuous
frame in \eqref{tr:mean}. The spatial trace is lifted by a
right inverse of restriction, leaving the connection with zero
spatial trace as a free variable. Impose the outer Lagrangian
condition by adapted charts. At a fixed location and multiplier
we obtain precisely the fixed domains used in the two excisions.
For the open jump, the mean row with $W^{1,b}$ mean is equivalent
for the index to the weak row here. In both cases eliminate
the zero-endpoint primitive as in Lemma~\ref{lem:mean}.
In the weak row the lower terms are compact by
$L^b(I)\Subset Z_p$ for $b>p/2$ and compact embedding of
$\cT_p$ into continuous functions. The same three integral
equations and the same endpoint variables remain.

For the slice take a smooth nonnegative function $\chi$ zero on
the singular patches and one off slightly larger patches, and
use the normal correction of Subsection~\ref{sec:slice} multiplied
by $\chi$. The derivative along a gauge at the reference solution is
\[
      (d_A^*d_A,\ \nabla_N^A+\chi m^*m).
\]
This is still an isomorphism. In fact compare with a smooth
reference equal to $A$ outside the larger patches in regular
gauges. Locally $A\in W^{1,p_0}\subset L^{q_0}$ for some
$p_0>p$, $q_0>4$. The first order difference is compact
from $W^{2,p}$ to $L^p$ by compact embedding of the first
derivative into $L^q$, $1/q=1/p-1/q_0$. Terms with a derivative
of the connection use compact embedding of the gauge into $C^0$.
For the normal term approximate in $W^{1,p_0}$, using the
trace of $W^{1,p_0}\cdot W^{2,p}\subset W^{1,p}$. The change
of the mean correction has compact support and lower trace
order. Thus the index is zero by Lemma~\ref{lem:robin}.
Integration by parts makes a kernel vector parallel and of
zero cap mean on the distant mixed ends, hence zero. The
allowed stabilizer at the incoming limit gives no boundary
term. This proves the assertion by the implicit function theorem.
The separate gauges on the two rays used for the linear
calculation are never used as a discontinuous bulk gauge.
\end{proof}

\paragraph{Extra derivatives in the interior.}
To apply Sard--Smale through index four we will use five
derivatives. We describe a completion which does not increase
the regularity at any point of the matching line. Let $\rho_X$
be a smooth cutoff zero for $r<c/3$ and one for $r>2c/3$
and on the rest of $X$. On the map side choose $\rho_S$
supported in the interior away from the exceptional charts.
It can equal one on any prescribed compact subset of the
interior by shrinking those charts. Take it equal to one near the map output and observation
supports and near the closed disc of any interior jet evaluation.
Take cutoffs with bounded derivatives and denote either by
$\rho$. Fix $m_0=9$ throughout this section. For a bulk field $a$ and
a source $f$, after subtracting the cutoff limit columns, put
\begin{equation}\label{tr:norm}
 \|a\|_{\mathcal X}=\sum_{j=0}^{m_0}\|\rho^j a\|_{W^{j+1,p}_\delta},
 \qquad
 \|f\|_{\mathcal Y}=\sum_{j=0}^{m_0}\|\rho^j f\|_{W^{j,p}_\delta}.
\end{equation}
Use the same trace spaces as before. The gauge norm has one
further derivative in every summand. The lifts of the trace
rows can be supported where the cutoff is zero.

On compact subsets where $\rho=1$ the field norm controls
$W^{10,p}$. In dimension four, $10-4/p>8$ for $p>2$, so this
space embeds in $C^6$ and in $W^{6,q}$ for every finite $q>4$.
This allows five derivatives of a translated band in $W^{1,q}$
and five derivatives of a moving first jet on the map side.
In particular the choice of $m_0$ is uniform as $p$ decreases
to two.

Table~\ref{tab:choices} summarizes the choices. A chart here is a
chart for the fields before taking a gauge slice. The last two
steps are carried out in Subsections~\ref{tr:transport}
and~\ref{tr:choice}.

\begin{table}[htbp]
\centering
\caption{Choices for the universal moduli spaces.}\label{tab:choices}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}p{.225\linewidth}p{.405\linewidth}p{.325\linewidth}@{}}
\toprule
\textbf{Choice} & \raggedright \textbf{Determined by} & \raggedright \textbf{Range of the choice}\tabularnewline
\midrule
\raggedright Ordinary data and transport paths
 & \raggedright The ends, output and observation regions, and a common interior region for the later legs.
 & \raggedright Fixed for every stratum. The averaging densities may vary.\tabularnewline
\addlinespace
\raggedright Charts and pullbacks \eqref{tr:pull}
 & \raggedright Types, disjoint position intervals, axes, order intervals, and the supports above.
 & \raggedright A countable collection. Positions and noncentral orders vary within a chart.\tabularnewline
\addlinespace
\raggedright $p$ and $\epsilon_p=1-2/p$
 & \raggedright Extension exponents, \eqref{eq:p} at jumps, $\epsilon_p<d_*$ at contacts and \eqref{gap} at noncentral contacts.
 & \raggedright One $p$ per chart. It can approach two near a change of stratum.\tabularnewline
\addlinespace
\raggedright End weight $\delta$
 & \raggedright End gaps, decay and the weak mean equation.
 & \raggedright Independent of the local shift. Small rational weights suffice.\tabularnewline
\addlinespace
\raggedright $m_0$ and cutoffs in \eqref{tr:norm}
 & \raggedright Five derivatives of the moving transport, band restrictions and first jets.
 & \raggedright $m_0=9$ suffices throughout. Cutoff widths may depend on the chart.\tabularnewline
\addlinespace
\raggedright $\mathscr P$ and $\mathscr B$
 & \raggedright Estimates for the elementary terms on bounded sets in all the preceding models.
 & \raggedright One rescaling per term, shared by all charts. The two column variations are independent.\tabularnewline
\addlinespace
\raggedright Regular parameters
 & \raggedright The Fredholm projections for the equation, jets, marks and faces.
 & \raggedright One residual set in $\mathscr P\times\mathscr B$ for all the problems.\tabularnewline
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{tr:gain}
At an extracted solution, or a smooth solution with the
specified limits, the linearization without the secondary
terms on \eqref{tr:norm} is Fredholm with the same index
and kernel as on the first order spaces. The assertion
continues to hold after adding the linearizations of
\eqref{tr:gauge} and \eqref{tr:map} and their convergent
series. The cokernels are identified by inclusion of targets.
\end{lemma}
\begin{proof}
We use gauges smooth on the region where $\rho$ may be nonzero,
with the given estimates on the ends. These are available by
interior regularity in Proposition~\ref{gc:limit}, and the
changes to the weak extension gauges can be made on regular
annuli. In particular at each of the finitely many punctures
one may choose the region of weak regularity inside the strip
where $\rho_X=0$.

First omit the secondary terms and retain the scalar and
normal slice equations. Suppose a first order preimage has
a source in $\mathcal Y$. Apply the interior estimate to
$\rho^j a$ inductively. The commutator with a first order
row has the form $j\,d\rho$ acting by its symbol on
$\rho^{j-1}a$, already in $W^{j,p}$. The cutoff kills all
boundary traces of these differentiated fields. The cylinder
Hessians are supported where $\rho_X=1$ on the entire loop
family. At order $j$ use their $W^{j,p}$ bounds on full
slabs, applied to the preceding $W^{j,p}$ estimate. This
is the differentiated insertion formula on the fixed tubes.
The estimates on the ends are summed on enlarged bands with
bounded overlap as in Subsection~\ref{sec:global}. This gives
$\rho^j a\in W^{j+1,p}_\delta$. For the scalar gauge
isomorphism the second order commutator is controlled in
the same manner, with the term in $d\rho\otimes d\rho$
using the $(j-2)$nd norm when $j\ge2$. Thus the slice
also exists on these spaces.

For the secondary terms the gain used in this induction
is that $W^{j,p}$ variations in the compact interior path
region give $W^{j,p}$ variations of the output there at the
given solution. All derivatives in the output variable act
on the last interior leg in \eqref{tr:twice} or on smooth
coefficients. The integral along that leg of a derivative of
a variation has $L^p$ norm in the output and integration
variables bounded by its interior $L^p$ norm. This follows by
using the initial point on the first half of the straight
segment, the final point on the second half and the final point
throughout the isotopy. The earlier factors enter through
integrals independent of $x$. The map observations and the
curvature pairings have finite-dimensional values, and the
local derivative in the map variable has order zero.
The estimates below are summable in the family.
This proves the same induction with the secondary terms.

Consequently the stronger range is exactly the intersection
of the first order range with the stronger target, and every
kernel vector belongs to the stronger domain. Smooth interior
sources with cutoffs on the ends, together with the unchanged
mean target, are dense in the first order target. They therefore
map onto its finite-dimensional quotient by the range. This
proves the lemma.
\end{proof}

The local sections without the secondary terms are smooth
in the norms \eqref{tr:norm}. For example the field norm
controls $\rho^j\nabla^j a$ in $W^{1,p}$ by the product rule
and induction. Distribute the powers of $\rho$ according to
the derivatives in a product. On the gauge side use
$W^{1,p}\subset L^{2p}$ in dimension four for the two factors
of the quadratic term. On the map side use $W^{1,p}\subset
C^0$ in dimension two for all factors except the last derivative.
For the gauge action use the algebra $W^{2,p}$ in dimension
four. On the support of the ordinary cylinder functions we
have the full interior order and use the smooth holonomy
equations on the tubes. This also gives the corresponding
estimates for all decaying remainders on the ends, putting
the weight on one factor.

\subsection{Dependence on a moving contact}\label{tr:transport}

The first integration in \eqref{tr:twice} uses the following
estimate in the three variables on the matching hypersurface.
It applies also to the final segment of the marking transport.

\begin{lemma}\label{tr:normal}
Let $D_0$ be a bounded smooth three-dimensional coordinate
domain and let $A$ be a $W^{1,p}$ connection on
$[0,c]\times D_0$. Transport on the normal intervals defines
a $C^5$ map to $L^1(D_0)$ for $p>2$.
\end{lemma}
\begin{proof}
Write $N_A(v,u;z)$ for transport from $u$ to $v$ at $z\in D_0$.
The ordinary integral equation defines it for almost every
$z$. Put $M(a)(z)=\int_0^c|a(r,z)|\,dr$. By taking weak
derivatives in $z$,
\[
 \|M(a)\|_{W^{1,p}(D_0)}\le C\|a\|_{W^{1,p}([0,c]\times D_0)},
 \qquad
 \|M(a)\|_{L^6(D_0)}\le C'\|a\|_{W^{1,p}} .
\]
The exponent in the last estimate is available already at
$p=2$. The first variation is
\[
     -\int_0^c N_A(c,r;z)\,a_r(r,z)\,N_A(r,0;z)\,dr .
\]
For the adjoint transport use $\operatorname{ad}(a_r)$ in
the integral. Iteration gives the ordered insertions. By
unitarity the $j$th variation is bounded pointwise by
$C_j\prod_{\nu=1}^j M(a_\nu)$. Its change on replacing
$A$ by $A+e$ has the additional factor $C_jM(e)$, by the
difference formula on each subinterval. At $j=5$ the difference estimate uses six $L^6$ factors.
Thus H\"older's inequality bounds all these products in
$L^1(D_0)$ through order five.
The differentiated formulas on smooth coefficients extend
by density, with the integral remainder estimate on line
segments. This proves continuous Fr\'echet differentiability
through order five.
\end{proof}

\begin{proposition}\label{tr:reg}
The secondary terms can be chosen in the class of
Subsection~\ref{gc:extraction}. They are $C^1$ with compact
field derivative on the first order charts, and $C^5$ on
\eqref{tr:norm}, including the positions and orders in the
domain. For a bounded interval of marking times the same
$C^5$ assertion holds for the averaged transport of
Subsection~\ref{cmp:modules}.
\end{proposition}
\begin{proof}
\emph{The first average.}
Use product trivializations in the moving collar and pull back
the connection by \eqref{tr:pull}. Write $v=(-r,t_{\rm phys},y)$
in the first average of \eqref{gc:transfer}. Make the change
$t_{\rm phys}=\phi_\xi(t)$, extending the density by zero in a
fixed coordinate box containing the inverse images of its support.
The new density is
$\chi(-r,\phi_\xi(t),y)\phi_\xi'(t)$. The physical normal segment
in the pulled-back coordinates is
\begin{equation}\label{tr:bent}
          s\longmapsto(s,\phi_{\xi,s}^{-1}\phi_\xi(t),y),
                       \qquad 0\le s\le r ,
\end{equation}
where $s$ denotes distance from the matching line. We evaluate
the pulled-back connection on the full velocity, including its
time component.

On $0\le s\le c$ this is the fixed segment $(s,t,y)$. Write
$k_\xi(t,y)$ for the physical frame at $(\phi_\xi(t),y)$ expressed
using the chart variables. On each fixed ray it is the continuous
frame of \eqref{tr:trace} multiplied by the prescribed ray
multiplier. The latter is smooth in the finite parameters,
including the axis and order. Thus $k_\xi$ depends smoothly on
the chart variables in the uniform norm on the separate rays.
In particular the break points in $t$ do not move. With $A$
now denoting the pulled-back field, Lemma~\ref{tr:normal} gives
$C^5$ dependence of
\[
       R(t,y)=N_A(c,0;t,y)\,\Ad_{k_\xi(t,y)^{-1}}
                       \quad\text{in }L^1_{t,y}.
\]
Here we use adjoint transport. The value of the frame on an
exceptional fiber is immaterial. In particular, no position
derivative differentiates a jump of the frame.

The remaining part of \eqref{tr:bent} and all the legs ending
at $w$ lie where $\rho_X=1$. Include their transports and the
transformed density in a factor $H(w,r,t,y)$. On this compact
region $W^{m_0+1,p}$ embeds in $C^6$. The coefficients of the
transport equations depend $C^5$ on the fields and on the
moving paths in the uniform norm. Indeed each position
derivative differentiates the coefficient in space at most
once, or acts on a smooth path velocity. Differentiation of
the integral equation gives the same assertion for $H$.
If $I_r$ is the fixed interval of integration in $r$, then
\[
 U_A(w)=\int H(w,r,t,y)R(t,y)\,dr\,dt\,dy,\qquad
 \|U_A\|_{C^0_w}\le |I_r|\,\|H\|_\infty\|R\|_1 .
\]
This bounded bilinear operation gives joint $C^5$ dependence
into $C^0(\overline B_1)$. No derivatives in $w$ are needed.

\emph{The second average.}
The paths in $Q'_A(x,w)$ and their endpoints are fixed in
the pulled-back coordinates. Take a compact interior neighborhood
$K$ of these paths with $\rho_X=1$ there. For $0\le j\le6$,
on a bounded set of connections in $W^{m_0+1,p}(K)$ we have
\[
 \|D_A^j Q'_A[a_1,\ldots,a_j]\|_{L^p_wW^{m_0,p}_x}
            \le C\prod_{\ell=1}^j\|a_\ell\|_{W^{m_0,p}(K)} .
\]
To see this, differentiate the ordered insertion integrals
up to $m_0$ times in $x$. Derivatives of a transport between
insertions give further insertions. The total number of
spatial derivatives on coefficients is at most $m_0$. All
factors through order $m_0-2$ are bounded by Sobolev embedding
in dimension four since $p>2$. At most one factor is left.
For that factor use the change of variables of
Lemma~\ref{tr:gain} at its insertion time, using $w$ on the
first half of a straight segment and $x$ on the second half
and throughout the isotopy. Integrate over the time simplex.
The estimate with one further variation controls differences
through order five, so the smooth formulas extend by density.
Finally, with $p'=p/(p-1)$, \eqref{tr:twice} gives
\[
 \|T_A\|_{W^{m_0,p}_x}\le
 \|\chi_1\|_{L^{p'}_w}\|Q'_A\|_{L^p_wW^{m_0,p}_x}\|U_A\|_{C^0_w}.
\]
Thus the derivatives in the output variable fall entirely on
a fixed family of paths. The five parameter derivatives of
the first average do not raise the spatial order required
in the second average.

\emph{Moving marks.}
The paths along the line at $y_0$ in
Subsection~\ref{cmp:modules} compose even if a segment is
retraced. Factor the transport at the fixed point
$(-b_0,0,y_0)$. Write $C_A(h)$ for transport from the band
center to this point and $Q_A^0(t,y)$ for transport from
there along the line and the small disc to $(-b_0,t,y)$.
Let $N_A(t,y)$ be the final normal transport to $(0,t,y)$.
In physical coordinates we obtain
\begin{equation}\label{tr:marked}
 T_{\mathbf v,h}=
 \left(\int\rho_0(t+h,y)\,\Ad_{k(t,y)}
                   N_A(t,y)\,Q_A^0(t,y)\,dt\,dy\right)C_A(h).
\end{equation}
Take $2c<b_0$. After the same change of variables the density
is $\rho_0(\phi_\xi(t)+h,y)\phi_\xi'(t)$ and the interior
factor is $Q_A^0(\phi_\xi(t),y)$. The last part of $N_A$ is the
reverse of the fixed normal segment. The proof for the first
average applies with the order of the factors reversed.
Within the integral only the smooth density depends on $h$.
On each bounded marking interval in the support of the negative
cutoff, $C_A(h)$ uses a compact region of full interior
regularity. This proves joint $C^5$ dependence, including for
two marks whose densities meet the same exceptional fiber.

\emph{The first order problem.}
For the equation terms we also need compact derivatives on
the first order charts. On a path with
joint variables in $Z$, integration of an insertion gives
a bounded map from interior $L^p$ into $L^p(Z)$ by the same
change of variables. On the normal leg use Fubini in the
base of the normals and in their lengths. In the parametrization
$s=r\tau$ the length $r$ stays bounded away from zero and
$t\mapsto\phi_{\xi,s}^{-1}\phi_\xi(t)$ has uniformly bounded
Jacobian and inverse Jacobian on smaller position charts. On a straight
segment use the initial variable in the first half and
the final variable in the second half. Under motion of the
positions the pulled-back connection coefficient along these
paths is $C^1$ into $L^p([0,1]\times Z)$. A position derivative
costs one spatial derivative of the connection. For smooth
fields the estimate follows by the chain rule and the uniform
bounds on the changes of variables. Integration along a
parameter segment bounds the difference of the two pullbacks
as operators $W^{1,p}\to L^p$ by the distance between the
parameters times a uniform constant. Approximation of a fixed
field by smooth fields gives continuity of the position
derivative. The differential of this coefficient map is
compact, by interior Rellich compactness for field directions
and finite rank for position directions.

For precision, transport as a function of a coefficient $B$
in $L^p([0,1]\times Z)$ is Lipschitz into $L^p(Z)$ and
has a bounded directional derivative $D_B$ given by insertion.
These derivatives depend strongly continuously on $B$. For
a fixed direction $a$ the difference is bounded pointwise by
$C\min(1,M(B-B'))M(a)$, which tends to zero in $L^p$ by
truncation. If $K$ is compact, the convergence of
$(D_B-D_{B'})K$ is in operator norm by a finite net. Applying
this to the derivative of the coefficient map and integrating
along segments proves the $C^1$ assertion for the composite,
with compact derivative. The frame derivative is compact into
the uniform norm on each fixed ray by \eqref{tr:trace}. Products
of bounded transport factors can also be treated as one
concatenated path before integration.

The finite-dimensional observations have the claimed regularity.
For curvature the first order assertion uses the $L^p$ pairing
on compact sets, $p>2$, and the smooth curvature map into
$L^p$. For the loops in \eqref{tr:gaugeobs} use the bounded
Jacobians at fixed loop time. For \eqref{tr:mapobs} use
two-dimensional Sobolev embedding. On the first order spaces
the local derivative in the map output is compact by restriction
to the compact support. In the stronger norms the second average uses at most
$W^{m_0,p}$ of the interior variation. The first average
uses only $C^5$ of that variation on the interior legs and
the integrated insertion on the normal leg. The latter is
bounded by the $L^p$ norm of the variation there, by Fubini.
Thus compact restriction, compactness of the frame trace and
the same insertion estimates give compact field derivatives
also in the stronger targets. The local map term uses the
compact inclusion $W^{m_0+1,p}\hookrightarrow W^{m_0,p}$ on
its support.

\emph{One rescaling for all the charts.}
We now specify the positive factors in Subsection~\ref{tr:params}.
We give the countable choices first, since the order of a
contact can vary continuously.

Fix the end and relative classes, the finite ordered list of
types of exceptional points, and the discrete lift choices.
These data range over countable sets. For the positions use
disjoint intervals with rational endpoints, with fixed reference
points and fixed cutoff translations as in \eqref{tr:pull}.
Use a countable atlas for the axes and limiting tuples. For
each noncentral contact take the interiors of closed intervals
with rational endpoints contained in $2k<d<2k+2$. The order $d$
is a variable on the interval. Treat each even order separately.
Use analogous intervals for noncentral open jump angles.
Allow $p=2+1/n$ for integers $n\ge2$ and small positive rational
end weights. We can use countable choices of collar widths,
cutoffs, jet discs and bounded marking intervals.

To see that these choices suffice, consider a candidate with
the extensions of Proposition~\ref{gc:limit}. The strict
inequalities in Subsection~\ref{tr:charts} hold for some member
of the list by taking $n$ large and the weight small. They
persist after shrinking the parameter neighborhoods, by
continuity of the finite transmission matrices in \eqref{gap}
and the gap off the fixed modes at an open jump. For finitely
many points take the intersection of the allowed ranges.
The extension and decay rates of the particular candidate are
used only to place it in one of the models already listed.

In each model work with the fields before imposing a gauge
slice or the equation. Use bounded coordinate sets with bounds
on the Sobolev norms and the coordinate changes, compact ranges
of the finite parameters and positive lower bounds for the
strict margins. Integer upper bounds and reciprocal integer
lower bounds suffice. The field spaces are separable, since
the norms in \eqref{tr:trace} and \eqref{tr:norm} realize them
as subspaces of finite products of separable Sobolev spaces.
We may therefore use countable coordinate covers. Include
also the smooth fixed-path completions of
Subsection~\ref{gl:gauge} for integer orders $m\ge8$.
Enumerate the resulting bounded sets as $\mathcal U_i$.

For the $j$th elementary equation term let $M_{ij}$ bound
its $C^1$ estimates in the first order norms and its $C^5$
estimates in the stronger norms on $\mathcal U_i$, as applicable.
Include the interior estimates for the linearized terms in
Lemma~\ref{tr:gain}. In a smooth completion with fixed paths
include the field derivatives through order $j$ on $\mathcal U_i$.
Here the Sobolev order is fixed. Each further derivative of
parallel transport inserts a variation along the same path,
and products are continuous at this order. There are no derivatives
of moving evaluation points in these estimates. These numbers are finite by the
product and insertion estimates above. Let $G_j$ bound the
global output norms, including the norm of $H_j$ in
Lemma~\ref{cmp:work} before multiplication by $\sigma_j$.
Include the $C^j$ bounds for the target vector fields before
evaluation, and the constants in the interior estimates through
order $j$ on sets with norm bounds at most $j$. Multiply the
$j$th elementary term by
\[
            a_j=\frac{2^{-j}}{1+G_j+\max_{1\le i\le j}M_{ij}} .
\]
Only finitely many estimates enter each choice. On a fixed
$\mathcal U_i$ all terms with $j\ge i$ now have the indicated
bounds at most $2^{-j}$. The finitely many earlier terms have
finite bounds there. Hence the series and its required field
derivatives converge locally uniformly on bounded coefficient
sets in $\ell^1$. The same estimates give convergence in
operator norm for the derivative in the coefficients, and
higher derivatives in the coefficients vanish by linearity.
This proves the joint assertions and compactness of the field
derivative by norm closure. As each $a_j$ is positive, all
elementary parameter directions remain available. The map
coefficient is flat along $R$ by convergence in every smooth
norm and vanishing of each summand near $R$.

For the convergence assertion of Proposition~\ref{gc:limit}
apply the almost everywhere path argument there to each of
the two integrations in succession. A bad point on an interior
leg has inverse image of codimension four before projection
along path time, and the bad starting times on the seam form
a null set. The same reasoning applies to the loop families.
All matrices have bounded norm, and the curvature pairings
have uniformly small contributions on sets of small volume.
Dominated convergence and the uniform tails of the series
therefore give exactly \eqref{work}. This proves the proposition.
\end{proof}

\subsection{The universal moduli spaces}\label{tr:onto}

We include the time uniqueness argument needed on the handle
pieces. A local continuation argument on a four-ball, by
itself, would not account for the cylinder functions.

\begin{lemma}\label{tr:time}
Let $\psi$ be a spatial one-form in $W^{1,2}$ on compact
subintervals of a product with a closed three-manifold.
Suppose that on each such interval
\[
  \psi'+L\psi=f,\qquad L=\pm *d_{B_0},\qquad
                  \|f(t)\|_2\le C\|\psi(t)\|_2 ,
\]
where $B_0$ is a fixed smooth connection. If $\psi$ vanishes
at one time, it vanishes identically.
\end{lemma}
\begin{proof}
On an interval of nonvanishing put
$Q=(L\psi,\psi)/\|\psi\|^2$ and $v=\|(L-Q)\psi\|/\|\psi\|$,
using the spatial $L^2$ norm. Symmetry gives
\[
 Q'=-2v^2+2\frac{((L-Q)\psi,f)}{\|\psi\|^2}\le C^2/2,\qquad
                 (\log\|\psi\|)'\ge -Q-C.
\]
For the first differentiation one can mollify in time on
compact subintervals, using convergence of $L\psi$ and
$\psi'$ in $L^2$ to pass to the derivative of the quadratic
form in $L^1$. Starting at an interior time the first inequality
bounds $Q$ from above towards the right, and the second excludes
a zero at a finite right endpoint. Reverse time and the sign of
$L$ to treat the other endpoint.
\end{proof}

For a differentiated flow equation on a handle, or the
difference of two flows in temporal gauge, the difference
from the indicated spatial operator is bounded on $L^2$
on compact intervals by the cylinder estimates of
Subsection \ref{original:sec:2.4}. The difference of two gradients uses the
Hessian integrated over the joining affine segment.
When the field vanishes on an attaching collar we extend it
by zero to a closed double. This justifies the applications
in Lemmas~\ref{tr:span} and~\ref{tr:positive}.

\begin{proposition}\label{tr:univ}
At a solution with a free ordinary end, the universal derivative
in the fields and the parameters $\mathscr P$ is onto. This
holds for a smooth matching line, and on each of the augmented
strata with any finite number of contacts and open jumps.
At a contact the assertion about the equations holds even
without the free end condition.
\end{proposition}
\begin{proof}
Use first the low-order slice and the three targets of the
self-dual, map and mean equations. The scalar gauge equation
and the normal condition have been used to take the slice.
Tests can be made before projection to this slice. Indeed at
a zero the equation derivative vanishes on infinitesimal
gauge directions, and the scalar gauge problem is invertible.
The field operator is Fredholm by
Theorems~\ref{cmp:fred}, \ref{lin:jumpthm} and~\ref{gc:idx},
Lemmas~\ref{tr:domains} and~\ref{tr:gain}, and compactness
of the secondary derivatives. The constant mixed solutions
are regular by Proposition~\ref{cmp:index} and
Lemma~\ref{cmp:work}. We treat the other solutions.

Let $(\Psi,\eta,\lambda)$ annihilate the universal image.
The first two entries are locally in $L^{p'}$, $p'=p/(p-1)$.
Choose a positive scalar from Lemma~\ref{tr:positive} and
spanning vectors from Lemma~\ref{tr:span}. Variation of the
coefficients in \eqref{tr:gauge} gives $\Psi=0$ on $O_X$.
Indeed around each output point one of the transfers is
invertible, and its images of the spanning vectors form a
local frame after retaining three of them. Test against all
compactly supported self-dual forms there. The dense family
suffices by continuity. By the shrinking bumps in
\eqref{tr:map} the map functional vanishes on $O_S$ off
$u^{-1}(R)$. This exceptional set is discrete in the interior
by the normal equation, so $\eta=0$ almost everywhere in $O_S$.

It follows that the annihilator pairs to zero with every
field derivative of both secondary terms. In particular the
terms differentiating the observations on the opposite side
of the matching line disappear. Only at this stage do we
use the local adjoint equations.

Map variations supported away from the boundary give the
formal adjoint of the local Cauchy--Riemann operator.
Elliptic regularity and unique continuation give $\eta=0$
in the connected map interior. In a contact chart make this
argument away from the tip, where multiplication by $w$ is
invertible. On $U_-^\circ\times\Sigma$ the gauge equation
is $d_A^{+,*}\Psi=0$. There is an open intersection with
$O_X$. Apply $d_A^+$ to obtain a second order equation with
scalar principal symbol and smooth lower terms. Unique
continuation gives $\Psi=0$ throughout this region and
across the adjoining collars, where the cylinder gradients
and their differentials have no support.

On either handle in temporal gauge identify $\Psi$ with a
spatial one-form $\psi$. Testing with spatial variations gives
the equation of Lemma~\ref{tr:time}, after zero extension
on the collar. We justify its regularity. The adjoint of the
linearized cylinder term is bounded in $L^{p'}$ on full
slabs by the insertion formula and duality. The interior
estimate for the injectively elliptic $d_A^{+,*}$ gives
$W^{1,p'}$ on smaller slabs. Since $p<3$, in dimension four
this embeds in $L^2$. Repeating at exponent two gives
$W^{1,2}$. The difference of the smooth connection from a
fixed reference gives a bounded multiplication on each
compact time interval. The spatial Hessian is bounded on
$L^2$ at every time, uniformly on that interval. Since
$\psi$ vanishes on the slab in $O_X$, Lemma~\ref{tr:time}
gives its vanishing on the entire handle.

It remains to test the functional $\lambda$. On any regular
interval vary just the temporal trace of the connection in
the matching frame, by a smooth right inverse to the cap
average. Extend by a collar, leaving the spatial trace, map
and frame unchanged. By \eqref{tr:mean} we realize arbitrary
compactly supported smooth mean tests on the interval.
These tests on the complement of the exceptional points
are dense in the mean target. Indeed $L^p$ is dense in $Z_p$,
and cutting away finitely many points is possible in $L^p$.
Use also cutoff on the ends. Thus $\lambda=0$. The universal
range contains a closed subspace of finite codimension,
so this proves surjectivity.

Finally the parameter columns are in the stronger targets.
A finite list of them spans the first order cokernel, and
the same list spans the stronger cokernel by Lemma~\ref{tr:gain}.
This proves the assertion in both completions.
\end{proof}

\begin{lemma}\label{tr:jet}
On the smooth matching stratum with a free end, at an
interior point $z_*$ of the map domain the universal problem
remains transverse on adjoining
\begin{equation}\label{tr:tangent}
       n(u(z_*))=0,\qquad \partial_s(n\circ u)(z_*)=0 ,
\end{equation}
where $n$ is a complex normal coordinate for $R$. Allowing
$z_*$ to vary lowers the index by two.
\end{lemma}
\begin{proof}
There is no such incidence on a constant mixed solution.
Work first at the fixed point, in a small closed disc $D_*$
containing no other intersection. Strengthen the first order
map target by requiring $W^{1,p}$ on $D_*$. Give the field
domain the graph norm of this condition for the linearized
map row. Interior regularity gives $W^{2,p}$ on a smaller
disc, hence continuous first derivative evaluation. Every
parameter column belongs to the strengthened target, so
the universal operator is still onto before adding the jets.
The strengthened field range is closed of finite codimension
by intersecting its old range with this target, with the
same kernel. The graph norm can equally be imposed using
the local operator, since the nonlocal terms have smooth
output coefficients at this solution.

For an annihilator with both jet multipliers, the proof of
Proposition~\ref{tr:univ} gives vanishing on the output
regions off the intersections. Each individual map perturbation
and its derivative have support away from $u^{-1}(R)$ at
the given solution. Their sums converge also in the stronger
target. Hence the derivatives of the secondary terms again
pair to zero. The preceding gauge argument applies unchanged.
On the punctured map interior the remaining distribution
solves the local adjoint equation, also across the artificial
boundary of $D_*$. It vanishes by unique continuation.
Smooth sources are dense for the strengthened norm, by
extension from the disc and approximation on the complement.
Near the actual boundary the functional is in $L^{p'}$.
Consequently the only remaining map functional is a distribution
supported at $z_*$ and continuous on $W^{1,p}(D_*)$.
It is a multiple of evaluation. Derivatives of evaluation
are excluded, for example by dilating a cutoff linear function
supported near $z_*$.

Vary the map with value and $s$ derivative zero there and
arbitrary $\vartheta$ derivative. The jet rows do not change
and the value of the equation varies by $J$ times this
derivative. Thus the evaluation functional vanishes. Arbitrary
normal value and $s$ derivative kill the two jet multipliers.
The mean is tested as before. This proves surjectivity on
the graph domain. In particular the jets are onto on the
kernel of the universal equation. Each vector of this kernel
has the strong regularity of Lemma~\ref{tr:gain}, since its
source is a parameter variation. This proves the transversality
in \eqref{tr:norm}. In these charts the evaluation at a
moving point is $C^5$ by the choice of $m_0$. The normal
equation implies vanishing of the other normal derivative
in \eqref{tr:tangent}. The four real equations and the two
point variables give the assertion.
\end{proof}

\subsection{A common choice of regular data}\label{tr:choice}

We first explain two points about the use of the local
charts. Only neighborhoods of solutions with the regularity
of Proposition~\ref{gc:limit} are needed for the exclusion
of singular limits. On the smooth stratum we also need the
local zero sets to parametrize smooth solutions.

\begin{lemma}\label{tr:smooth}
Near a smooth solution with smooth matching line, the zeros
in the chart of Subsection~\ref{tr:charts} are smooth up to
the matching line in local gauges. They have the required
convergence on the ends.
\end{lemma}
\begin{proof}
Choose a smooth slice reference. The interior equations first
give the ordinary bootstrap. On the gauge side the $W^{1,p}$
bound and bounded self-dual source improve the exponent on
smaller balls to $2p/(4-p)>p$ by the Coulomb equation and
the four-dimensional embedding. Iterate up to exponent
four and then use $W^{1,4}\subset L^q$ for all finite $q$. For the subsequent derivatives use the insertion
estimates on the interior path regions in the proof of
Proposition~\ref{gc:limit}. The initial frame is integrated
and independent of the output point. The map equation has a
smooth coefficient field on the cut, giving regularity also
on the outer Lagrangian arcs.

For regularity at the matching line we detail a translation
argument in the spaces of \eqref{tr:norm}. Support the changes
of variables strictly inside the region where both cutoffs
vanish, retaining full interior order on the cylinder tubes.
At a nearby zero freeze
the values of the secondary outputs as prescribed sources.
For the map one can freeze the whole coefficient field before
evaluation. The derivative remains Fredholm, by openness at
the original solution and compactness of the derivatives
removed. Use the scalar equation and keep the spatial and
normal trace conditions as rows. This is equivalent to the
domain formulation by the independent lifts of the two
traces. Work before taking a rotation slice.

Take compactly supported time changes agreeing on the two
sides and independent of the normal variable near the matching
line. On the gauge side allow also surface diffeomorphisms
depending on the base. Use ordinary translations in smaller
charts. The changes are the identity on all output supports
and the cylinder tubes. Pull back the surface representative,
the cap density extended by zero, and the slice coefficients.
The resulting family of equations on the fixed spaces is
smooth jointly in the fields and translation parameters, by
Lemma~\ref{tr:domains} and the estimates following
Lemma~\ref{tr:gain}. For a time dependent
surface change the time row acquires a contraction with a
surface derivative of the frame or with a spatial connection
component. Both have the trace regularity needed in
\eqref{tr:mean}. The spatial trace uses the surface differential
on each slice. Pullback acts continuously on $\cT_p$ for
these changes. Indeed its norm is equivalent to the fractional
$W^{\sigma_p,p}$ norms on the product of the function and
its first surface derivatives, by the difference characterization
in the two sets of variables. Uniform boundedness under the
changes and approximation by smooth functions give strong
continuity.

Project onto the closed range of the derivative of the frozen
system at this zero and adjoin finitely many scalar tests
restricting to coordinates on its kernel. Use smooth integrals
of the fields and frame in local trivializations, and evaluations
of the end parameters. Such linear tests separate tangent vectors.
The resulting derivative is an isomorphism. Prescribe the values
of the tests on the translated zero. They are smooth in the
parameters by changing variables in the integrals. The implicit
function theorem therefore gives a smooth family of solutions
of the projected system with these test values. The pullbacks
of the original zero are continuous in the norms of \eqref{tr:norm}
and solve this same system. Local uniqueness identifies the
two families.

We obtain all tangential derivatives in the first order norms
on smaller patches. The coefficient of the normal derivative
in the scalar and self-dual equations is invertible, as is
the corresponding map coefficient. The equations recover the
normal derivatives successively. Finally the end norms give
finite energy and convergence on unit bands. Apply Theorem
\ref{loc:enddecay} and the ordinary end estimates to get smooth exponential
convergence in end gauges.
\end{proof}

\paragraph{The two sections.}
Choose the ordinary sections as in Subsections \ref{original:sec:2.3} and \ref{original:sec:2.4},
including the ordinary incidences on the faces and on broken
levels. Retain these sections at the two ends of the marking
parameter. Use the angle interpolations of
Subsection~\ref{cmp:modules}. For each of the two corrections
$B_i$ in \eqref{cmp:columns} take independent sums of
\begin{equation}\label{tr:column}
                  b(h)\,V_j^+(\mathbf v),
\end{equation}
where $V_j^+$ are the observations \eqref{tr:mapobs} on the
outgoing disc alone and $b$ ranges over a countable family
of smooth compactly supported time bumps on rational intervals.
Use the diagonal rescaling of Proposition~\ref{tr:reg}
separately for each column. In forming the bounds multiply
the norms of the value and of each derivative through order
$j$ by $e^{2|h|}$ on the first $j$ sets $\mathcal U_i$.
These bounds are finite since each time bump has compact
support and the observations use only the fixed outgoing disc.
Include also the global bound for the weighted value.
This gives the bound $2^{-j}e^{-2|h|}$ for the rescaled
quantities. Write $\mathscr B$ for the product of the two
coefficient spaces with the $\ell^1$ norm.

\begin{lemma}\label{tr:markedonto}
For a mixed component with two free ends the incidence rows
in \eqref{gc:table} are $C^5$ on the universal charts.
At distinct finite times the values of the two columns can
be varied independently at each time, without changing
the equation or any interior jet. At coincidence one can
vary the two columns independently at the common time.
\end{lemma}
\begin{proof}
The cylinder band at a finite negative mark is irreducible
by the argument of Lemma~\ref{tr:span}. On a neighborhood of
a finite mark use a slightly larger band containing all the
translated bands. With $m_0=9$ the estimate following
\eqref{tr:norm} gives $W^{6,q}$ there for the even exponent
$q>4$ in Subsection~\ref{original:sec:2.4}. Translation
and restriction to the smaller band are jointly $C^5$ into
$W^{1,q}$ by taking up to five time derivatives and using
strong continuity of translation. The corresponding maps of the ordinary sections are
smooth. The strip averages of Lemma \hyperlink{equation.2.27}{2.27} can alternatively be
written with a translated weight and center on a fixed larger
strip. The transport is covered by Proposition~\ref{tr:reg}.
Thus the assertion includes a mark whose density meets a
jump or contact, with joint dependence on both times.

The free outgoing limit implies that the $V_j^+$ span by
Lemma~\ref{tr:span}. At distinct times choose disjoint support
intervals for the variations in \eqref{tr:column}. At one time
the two coefficients are independent, and taking any prescribed
unit linear combination is onto. At coincidence the pair of
angles differs by $\pi/2$, so imposes exactly the two column
equations at one time. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Propositions~\ref{gc:reg} and~\ref{gc:inc}]
Work in the product of the small ball $\mathscr P$ with the
space $\mathscr B$. A local rotation slice is obtained by
orthonormalizing two independent observations of
Lemma~\ref{tr:span} and taking their oriented cross product.
At an augmented solution the rotation acts on the axes as
well. The resulting rotation coordinate restricts to an
isomorphism on the orbit directions in the kernel. We have
therefore subtracted exactly three dimensions. On a chart
centered at a zero use Proposition~\ref{tr:univ} and the
implicit function theorem. The derivative of the projection
of the universal zero set to the parameters has kernel the
fixed-parameter kernel and cokernel naturally identified
with the fixed-parameter cokernel. Indeed the parameter
derivative followed by passage to this cokernel is onto,
and its kernel is the image of the projection derivative.
This gives index $r$, with the singularity parameters already
included.

By Lemmas~\ref{tr:jet} and~\ref{tr:markedonto} the same
argument applies with jet and incidence rows. An interior
tangency lowers the index by two. The projection indices
for one variable line, one fixed line, and two distinct marks
are respectively
\[
         r+2-3=r-1,\qquad r+1-3=r-2,\qquad r+3-6=r-3 .
\]
At collision drop the redundant angle and use $r+1-6=r-5$.
On a parameter face use just the remaining parameters.
For the two open segments at infinite separation the mixed
incidence is either the fixed or the variable line on one
component. The ordinary incidence on the other component
is already regular by Section 2. The independent variations
in \eqref{tr:column} leave all ordinary data fixed.
In particular the two ends of the first angular interval
use the same transverse fixed column, up to sign.

In each case the universal derivative is a split surjection.
Indeed, choose parameter directions mapping to a basis of the
cokernel of the Fredholm field derivative. Their span, together
with a closed complement of the field kernel, maps isomorphically
onto the target. This justifies the implicit function theorem
above. The resulting projections are $C^5$ by
Proposition~\ref{tr:reg} and the marked and jet estimates.
Their indices $s$ are at most four, so $5>\max\{s,0\}$ as
required by Sard--Smale \cite[Theorem~1.3]{Sm}.

Each model in Subsection~\ref{tr:transport} is second countable,
including the perturbation parameters. Thus the slice
neighborhoods, saturated by gauge and rotation, admit a
countable subcover of the candidate zeros. At singular limits
we cover the candidates of Proposition~\ref{gc:limit} and apply
Sard--Smale to the full local zero sets, even if some nearby
zeros lack the specified asymptotics. This argument within
each model avoids differentiating changes of moving pullbacks
on rough fields.

Pull back the unmarked residual sets by the open projection
$\mathscr P\times\mathscr B\to\mathscr P$ and intersect with
those for the marked problems, faces and simultaneous jet tests.
The common rescaling gives a countable intersection in one
Baire space. Negative index fibers over regular values are
empty. By Lemma~\ref{tr:smooth} on the smooth stratum, this
proves both propositions and the bounds in \eqref{gc:table}
for one choice of data.
\end{proof}

\paragraph{Smoothness in Theorem~\ref{intro:globalcompact}\textup{(ii)}.}
The differentiability required for Sard--Smale concerns the
universal projections. For fixed regular parameters on the smooth
stratum, take the $H^m$ slices of Subsection~\ref{gl:gauge},
with $m\ge12$. Then $H^m$ controls the interior $W^{10,p}$
norm in \eqref{tr:norm} for the chosen $p$ near two, by Sobolev
embedding on unit bands and $\ell^2\subset\ell^p$ on the ends.
The paths are fixed, so the rescaling in
Subsection~\ref{tr:transport} gives smooth equations there.
Lemma~\ref{tr:gain} and the change of completion in
Subsection~\ref{gl:gauge} identify the kernels and indices,
hence preserve surjectivity. The implicit function theorem
gives a smooth finite-dimensional zero set. Its inclusion into
the zero set in \eqref{tr:norm} has invertible derivative and is
therefore a local $C^5$ diffeomorphism. These charts give the
claimed smooth structure. Changes of slice use the smooth
gauge action at this order and the free rotation action.
No smooth structure on the union of different contact strata
is needed.

\begin{remark}
At total index four a contact with $2<d<4$ and $k_z=1$
costs two by Proposition~\ref{gc:budget}. Two distinct bounded
marks therefore give index at most $2-3=-1$, excluding this
contact. Choosing regular data separately for each $d$ would
not suffice.
\end{remark}
\par


\section{Gluing}\label{gl:section}

Every broken limit in Theorems~\ref{gc:ordinary}
and~\ref{gc:cutdown} consists of a mixed solution and one ordinary
trajectory. At a free junction the intermediate orbit identifies
the frames. At $\theta$ the constant mixed solution carries no
rotation parameter. For the two nonconstant pieces in
\eqref{cmp:exception} we retain their relative rotation until we
impose the marked constraints. In particular, we only have to glue on a cylinder or
on a strip. We keep the domain of the mixed solution fixed and
translate the ordinary trajectory. We shall prove
Propositions~\ref{cmp:unmarked}, \ref{cmp:trivial} and~\ref{cmp:marked}
with the orientations induced by the mixed equation. We discuss
the dependence on this convention in Subsection~\ref{gl:period}.

\subsection{Gluing on the gauge theoretic end}\label{gl:gauge}

Use the data of Propositions~\ref{gc:reg} and~\ref{gc:inc}.
Write $P$ for the ordinary trajectory, $C$ for the mixed
solution and $\gamma$ for the intermediate critical point.
In the present subsection the order of the two factors is
$(P,C)$. For a strip it will be $(C,P)$. Choose a center
on $P$ by an invariant transverse slice to translation.
Use a crossing of the lifted perturbed Chern--Simons function
in the first case, and a compactly supported integral of the
energy density as in the proof of Proposition~\hyperlink{equation.2.32}{2.32} in the second case. For the
latter test integrate against a bump with nonzero pairing
with the derivative of the density integrated in the strip
direction. Such a bump exists by finite positive energy.
Write $\ell$ for the distance of the center from the origin
on the corresponding end. Positive translation of the field
is $P(s)\mapsto P(s+t)$. Thus its center moves to the left.

We keep the frames on both pieces. Denote the parametrized
framed kernels by $H_-$ and $H_+$ in trajectory order, and put
\begin{equation}\label{gl:kernel}
 W=T_\phi O_\gamma,\qquad
 H_\infty=\ker\big(de_+-de_-:H_-\oplus H_+\longrightarrow W\big).
\end{equation}
Here $\phi$ is the common limit, and $e_+,e_-$ are the evaluations
of the first and second pieces. The map to $W$ is onto by
equivariance. At $\theta$ it has zero target. The constant
mixed solution over $\theta$ has zero kernel and cokernel by
Proposition~\ref{cmp:index}.

\begin{proposition}\label{gl:collar}
In a neighborhood of a regular broken pair as above, match the
framed evaluations and take the translation slice on $P$.
Let $V$ be a small neighborhood in this space. There is an
equivariant gluing chart
\[
                       (\ell_0,\infty)\times V
                 \longrightarrow \widehat{\mathbf{M}}_\eta(\alpha,\beta),
\]
where one takes a saturation of the neighborhood if necessary.
It is $C^1$ with $C^1$ inverse for finite lengths. In the coordinates following the two centers the
restrictions to compact sets converge in $C^1$ in the $V$
variables. The chart exhausts convergence to the given pair
without further loss. It can be taken uniformly along a compact
family of such pairs. At the pairs of \eqref{cmp:exception}
one can use the actual exterior evaluations as the coordinates
on $V$.
\end{proposition}

\paragraph{Completions at a smooth pair.}
For the gauge cut we use $H^m$ on full slabs, $m\ge8$,
and weight $\delta$ smaller than the decay rates. We explain
the change of order since the transport of a frame uses a
fixed path. On the smooth mixed piece we can use $H^m$ for
the two bulk fields throughout. With $s=m-1/2$, use the norm
of the frame and of its first surface derivatives in $H^s$
on the matching hypersurface. The spatial and normal traces
have order $s$, and the mean equation has order $s-1$ on the
line. As usual subtract the limiting columns on all the ends.
The spatial constraint is solved by a trace lift. The frame
norm is the one given by the surface inverse in
Subsection~\ref{sec:global}, now at order $s$. Indeed the
$H^s$ norm on the product is equivalent to the sum of the
two separate norms. Commute the surface inverse with time
derivatives and differences, using the smooth reference
coefficients. For the mean use $(\partial_t+1)^{-1}$ as there.

We detail why regularity passes to this completion. The
operator without secondary terms is Fredholm at this order
with unchanged index, by Lemma~\ref{lem:local} and
Subsection~\ref{sec:global}. Use the estimates on enlarged
bands and subtract the limit columns before summing. For
the mean start with a source in $H^{s-1}\subset L^2$,
and solve for successive derivatives by \eqref{eq:mean}.
For a secondary term at a smooth field its linearization on a variation of
order $i$ has output of order $i$ on the interior supports,
$1\le i\le m-1$. Indeed the initial integral has no output
derivatives and the final paths have the insertion estimate
in Lemma~\ref{tr:gain}. At the first step use the first
order $p$ norm of Section~\ref{tr:section} on compact sets.
At order $m$ these extra terms are compact into order
$m-1$ by interior restriction, compactness of the integrated
frame trace and the summable bounds. Thus the index is still
the first order index. To compare kernels, a vector of
the first order kernel gains successive derivatives by
the preceding estimates. In the reverse direction the
higher norms imply the first order $p$ bounds by embedding
on unit bands and $\ell^2\subset\ell^p$. In passing from
$p$ to two one may first decrease the weight. On a tail, subtract the limit column and cut off the
remainder on an initial band. For the limiting operator its
source is the cutoff commutator and a coefficient error
decaying at the rate of the background, applied to the
field including the column. It lies in the original weighted
target in order zero. The two product inverses agree on
this source by the spectral formula in
Subsection~\ref{sec:global}, since there is no intervening
root. This recovers the original weight. Now apply the
higher estimates there. Equality of indices and
of kernel dimensions proves the required surjectivity.
Products of the traces are smooth
at this order. With no singularities, all paths in the equation
are fixed. The differentiated integrals in
Proposition~\ref{tr:reg} give estimates of every fixed order
in the fields by the summable fixed-path bounds. For derivatives
of translations we increase $m$ before applying these estimates.

Choose the point $(0,0,y_0)$ of the matching hypersurface to
define $e_-$, using the reverse of the fixed path in
Subsection~\ref{cmp:modules} and then the cylinder at the
basepoint. A frame transported to a cut is smooth in these
charts. On an infinite cylinder the temporal part of a
variation is integrable on the basepoint line by the spatial
trace estimate and Cauchy--Schwarz with the inverse weight.
The limiting spatial columns have zero temporal part. This
also gives the differentiated transport estimates.

\paragraph{Restriction on a fixed piece.}
Choose the cut on the incoming cylinder of $C$ beyond all the
supports and paths in the secondary perturbations, leaving a
fixed autonomous collar on either side. The constraints at the
marks are not imposed yet. Write $\mathcal C$ for the local
solution space on the retained piece, and $\mathcal H_-$ for
the solutions on the discarded negative half-cylinder limiting
to $O_\gamma$. On the half-cylinder keep a frame at the cut,
allowing limiting stabilizer gauges. On $\mathcal C$ transport
the frame from the matching line. The restrictions $r_C,r_-$
take values in
\[
 \mathcal B_Y^{\rm fr}=
       (\mathcal A^{m-1/2}(Y)\times\operatorname{Fr}_y)/
                        \mathcal G^{m+1/2}(Y).
\]
The ineffective center is understood throughout. In the
coordinates used in the proof of Lemma~\hyperlink{gauge.trace}{2.61a} identify $W$ with the orthogonal
complement of the parallel algebra at $y$ and set
$U=\ker d_\gamma^*$ on spatial one-forms of order $m-1/2$.
The trace tangent at $B$ close to $\gamma$ is $U\oplus W$ by
\begin{equation}\label{gl:split}
 (b,u)=(v,w)+(d_B\xi,\xi(y)),\qquad (v,w)\in U\oplus W .
\end{equation}
At $\gamma$ solve first for the nonparallel part by the scalar
Laplacian, then for the parallel part by the frame. Invertibility
persists at $B$. In particular at $\theta$ the trace target
is just $U$.

\begin{lemma}\label{gl:restriction}
The two local spaces are manifolds and there is a split exact sequence
\begin{equation}\label{gl:exact}
 0\longrightarrow H_C\longrightarrow
 T\mathcal C\oplus T\mathcal H_-
     \xrightarrow{\,Dr_C-Dr_-\,} U\oplus W\longrightarrow0 ,
\end{equation}
where $H_C$ is the complete framed mixed kernel. In particular
the right hand map is an isomorphism at the constant mixed
solution over $\theta$.
\end{lemma}
\begin{proof}
For the half-cylinder use the construction in the proof of Proposition~\hyperlink{gauge.collar}{2.45(iii)}.
On the retained piece take all gauge transformations at the
new boundary and impose the normal slice condition there.
The scalar operator of Lemma~\ref{lem:robin} with this extra
Neumann boundary is invertible. Its two remaining gauge ends
have the positive scalar gap, the dual solutions decay as well,
and integration by parts gives
\[
             \|d_A\xi\|^2+\|m_D\xi\|^2_{\text{matching line}}=0
\]
in the homogeneous problem. Here $m_D\xi$ denotes the cap
average. The inhomogeneous normal data have a lift with
zero value trace. On the gauge quotient extend a source from
the retained piece across the cut by Sobolev extension. Solve
on the regular complete solution and restrict, restoring the
slice. This is a bounded right inverse since the cylinder
functions act separately at each time and all additional
observations stay on the retained piece.

For a prescribed jump $(v,w)$ take spatial trace $-v$ and
frame variation $-w$ on the discarded half. In temporal gauge
use zero temporal variation near the cut. Determine the
spatial normal jets through order $m-1$ by the homogeneous
linearized flow equation. The $i$th jet has order $m-1/2-i$
since the cylinder Hessian acts on full slices at every order.
A bounded extension of these jets in a collar has source with
zero jets through order $m-2$, which extends by zero across
the cut. Subtract the restrictions of a complete solution of
this source. In this subtraction give the half the very same
frame variation as on the retained restriction, namely the
derivative of the transported frame. Thus neither component
of the jump changes. All operations are bounded. At $\theta$
no independent frame jump has to be realized.

Conversely equality in the framed trace quotient gives a
boundary gauge, unique up to the center. Extend it in a
collar and choose its normal jets so that the temporal jets
agree through order $m-1$. The flow equation gives equality
of the spatial jets through this order. Thus the connections
glue in $H^m$, and the gauges glue in $H^{m+1}$ by their
intertwining equation. The argument for variations gives
exactly the kernel in \eqref{gl:exact}. The half frame is
then the transported frame. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gl:collar} on the incoming end]
Make the second cut a fixed large distance after the crossing
on $P$. Between the cuts use the cylinder of length $2R$
in the proof of Proposition \ref{gauge:regular}(iii), so
$\ell=2R+\mathrm{const}$. The common parameter space for
the neck and its limit is
\begin{equation}\label{gl:neck}
          (B^+\times B^-\times\operatorname{Fr}_y)/G_\gamma .
\end{equation}
Here $B^\pm$ are the small balls of prescribed co-closed
spectral data. At infinity the limiting frames of the two
halves are aligned using equality in $O_\gamma$. The action
of $G_\gamma$ on frames is free. At $\theta$ fixing the
midpoint frame identifies \eqref{gl:neck} with $B^+\times B^-$.
The parallel temporal component and its redundant equation
are removed as in the proof of Proposition~\hyperlink{gauge.parallel}{2.45(iii)}. The complete mixed slice already
allows a limiting stabilizer. There is no additional scalar
column of the kind used in (\hyperlink{equation.2.77}{2.77}).

On the two cores and \eqref{gl:neck} take the two framed
restriction differences in local coordinates. At infinity
the derivative is onto. In fact before matching the two
limits use \eqref{gl:exact} and the corresponding reassembly sequence in
the proof of Proposition~\hyperlink{gauge.reassembly}{2.45(iii)}. On their kernels the remaining difference of limiting
evaluations is onto $W$ by \eqref{gl:kernel}. Solving for
this difference last also proves surjectivity on the domain
where the limits are matched first. The resulting kernel is
$H_\infty$. Add the crossing row and local coordinates on
$V$, extended to the cores and neck data by a splitting.
The derivative $A$ of this enlarged system at the broken
solution is an isomorphism.

Only the two neck restrictions change with $R$. In these
fixed spaces the resulting maps satisfy
\[
            \|\mathcal F_R-\mathcal F_\infty\|_{C^1}
                       \le C e^{-cR},\qquad c>0 .
\]
Indeed cut off the two half solutions constructed with weight
$\delta'>\delta$ below the gap. Their residual and its
derivatives in the data have the factor
$e^{-(\delta'-\delta)R}$ on the middle band. Use the uniform
inverse from the proof of Proposition~\hyperlink{gauge.inverse}{2.45(iii)} and the transport estimate
$\int_{-R}^R e^{-2\delta(R-|s|)}ds\le1/\delta$.
The same argument gives convergence of the length derivative
to zero in coordinates following the cuts. The time change
for this derivative is supported in the middle band.
On a smaller neighborhood $\|A^{-1}(D\mathcal F_R-A)\|<1/2$
for large $R$. The implicit function theorem gives a unique
normal graph with its first derivatives converging to those
of the broken graph. One may use invariant complements along
the orbits by averaging metrics.

For the first pair in \eqref{cmp:exception} take the free
exterior evaluations themselves as the coordinates on $V$.
On the ordinary kernel the crossing and incoming evaluation
are coordinates. On the mixed kernel the outgoing evaluation
is an isomorphism since the three rotations span it. Both
rows are read on the retained pieces. Matching the frames
at the two cuts and composing the transports shows that
these are exactly the exterior evaluations after gluing.
A central choice of lift at a cut is absorbed by changing
the lift on the ordinary piece.

For exhaustion use the crossing on the recentered ordinary
level. By Lemma~\ref{gc:confine} there is convergence on
fixed pieces and uniform exponential control on the two
mixed ends. On the trimmed cylinder use the small energy
estimate, gauge fixing and uniqueness modulo $G_\gamma$ from
the exhaustion argument in the proof of Proposition~\hyperlink{gauge.exhaustion}{2.45(iii)}. At depth at least $D$ from both cuts, a bound
$C e^{-\nu d}$ on unit bands at depth $d$ gives a remainder
of norm at most $C' e^{-(\nu-\delta)D}$ in the smaller
weight, by summing the squared norms. On a fixed depth use
ordinary convergence. Apply the one-sided argument on the
other ends after subtracting the actual limiting values.
The resulting data lie in the uniqueness neighborhood.
Restriction, locating the crossing and projection to $V$
give the inverse. Moving a cut at finite length is
differentiable on solutions by interior regularity.
\end{proof}

\subsection{The strip end and the orientations of the collars}\label{gl:strip}

\begin{proof}[Proof of Proposition~\ref{gl:collar} on the outgoing end]
Here the translated level is a strip. We adapt the proof of
Lemma~\AFstripglue\ on gluing at fixed separation. We give the operator
comparison to specify its application to a mixed solution.
Use the $H^m$ spaces of Subsection~\ref{gl:gauge}, with
bulk sources in $H^{m-1}$. On the broken domain match the two
asymptotic vectors at $\phi$. The direct sum $D_{01}$ on this
domain is onto by solving on both pieces and correcting the
middle evaluation on their kernels. Append a list $q$ of
linear tests giving coordinates on $H_\infty$, including the
translation test. For the mixed kernel one may take integrals
of all three fields on compact subsets and the limiting
columns. These tests separate the kernel, so a finite list
suffices. They can be extended to local nonlinear coordinates.
Write $A_{01}=(D_{01},q)$.

On the strip between the two centers use the weight
$e^{\delta d}$, where $d$ is distance from the nearer center.
In clean coordinates subtract a common middle vector $b\in W$
on the neck, turning this subtraction on at a fixed distance
from either center. Minimize over $b$ as in the proof of Lemma~\AFstripglue. Thus
$b$ is not an additional field on the finite strip. For
$W=0$ there is no subtraction. On all the other ends keep
the original norms and columns. Cut off to $\phi$ on a fixed
width band at the midpoint. Write $D_\ell$ for the derivative
at this approximate solution. For a matched pair of variations
use the splice
\[
       b+\chi_-(v_--b)+\chi_+(v_+-b)
\]
between the two quarter points. The left cutoff drops to zero
in a unit interval at the right quarter point, the right
cutoff is its reflection. Elsewhere take the original fields.
Let $S_\ell$ denote this map, $J_\ell$ the analogous source
sum with $b=0$, and $\Xi_\ell$ the source splitting. For
the latter multiply by a smooth partition of unity with its
transition in a unit band at the midpoint, then extend each
part by zero on its own level. Both splice cutoffs are one
in this band. All derivatives of the partition are uniformly
bounded, and the two translated weights are comparable
there. This gives bounded maps in the higher source norm.
Copy the test rows. With
$A_\ell=(D_\ell,q_\ell)$ one has
\begin{equation}\label{gl:splice}
 J_\ell\Xi_\ell=1,\qquad
 \|A_\ell S_\ell-J_\ell A_{01}\|\le C e^{-c\ell}.
\end{equation}
On the support of either cutoff derivative the ratio between
the glued weight and the weight of the field being cut off
is exponentially small. On the overlap the coefficients differ
from their common limit by $O(e^{-\nu d})$. The limiting
operator kills $b$, so its contribution is bounded by
$C|b|e^{-(\nu-\delta)\ell/4}$ in the weighted target.
All terms of the matching equations, the secondary outputs
and their observations agree exactly on the fixed piece.
In using tests on the mixed kernel one takes arbitrary
extensions from its local gauge slice, always reading them
on that piece.

It follows that $S_\ell A_{01}^{-1}\Xi_\ell$ is a uniformly
bounded right inverse up to an error tending to zero.
The index of $A_\ell$ is zero by Theorem~\ref{cmp:fred}.
The Neumann series therefore gives a uniform inverse.
The error of the approximate solution is
$O(e^{-(\nu-\delta)\ell/2})$. The nonlinear remainder has
derivative tending uniformly to zero with the radius.
On the mixed piece this is the fixed estimate of
Subsection~\ref{gl:gauge}. On the neck use the nonlinear estimate in
the proof of Lemma~\hyperlink{strip.nonlinear}{2.30a}. Indeed displacement by a constant tangential vector
still represents a constant solution. Each term in the
equation in clean coordinates contains a derivative of the
map, so it contains a decaying factor. For terms differentiated
through order $m-1$ put the weight on a differentiated
remainder and use the $H^{m-1}$ algebra estimate on enlarged
unit bands, summed with bounded overlap. These bounds give
the normal graph by contraction. One can vary the broken
pair before splicing. For its derivatives the same estimates
apply to the decaying remainders, since the limiting vector
is subtracted first. Equivalently apply the augmented inverse
to the derivatives of the coordinate rows and use
\eqref{gl:splice}. A length derivative is taken in coordinates
following the centers with the change supported at the
midpoint. On the solution its inhomogeneous term there is
exponentially small, by the interior estimates on that band.
Consequently the statements on first derivatives hold also
with a variable separation.

Here no differentiability of a zero extension with moving
support is required. At a fixed finite length use the implicit
function theorem at the corrected solution, with the moving
slice given by the integral against a translated test
function. For the comparison as $\ell$ increases one can
use a time change on a middle band of fixed width. The
coefficient derivative of this change multiplies the strip
derivative there. The weighted $H^{m-1}$ norm of the latter
is small by the approximate solution and the estimate for
its correction. This proves the assertion about length.
It also shows why the fixed path defining the gauge evaluation
causes no change to this argument.

For the second pair of \eqref{cmp:exception} fix the incoming
evaluation on $C$ and the outgoing evaluation on $P$ in
the construction. Each is submersive on its own kernel.
There is no matching variable at $\theta$. After imposing
these evaluations the only kernel direction is translation
on $P$, removed by its slice. This proves the assertion
about the exterior evaluations. For exhaustion use the
small energy estimate on the whole intervening strip as
in the proof of Lemma~\hyperlink{strip.exhaustion}{2.30a}. The middle value of a converging sequence is
allowed to move in the clean intersection. Subtract its
tangential projection at the midpoint. The remainders have
the two-sided exponential estimate. The higher estimates
follow on smaller bands from the strip equation with constant
value subtracted, including the totally real boundary estimates
on both edges. Sum them in the smaller weight as for the cylinder. Use
Lemma~\ref{gc:confine} on the mixed ends. The centers can
be chosen uniquely near the given representatives since
the nonconstant finite-energy level has no translation
period. The implicit function theorem now gives exhaustion
and the inverse chart.
\end{proof}

\begin{corollary}\label{gl:torsor}
At a free junction the quotient of the matching product by
simultaneous rotation is the product of the two rotation
quotients. At $\theta$ the collars in the unmarked problem
with one trivial exterior orbit and in \eqref{cmp:exception}
are respectively
\[
          (\ell_0,\infty),\qquad (\ell_0,\infty)\times G.
\]
In the second collar fix the incoming representative
$\phi_\alpha$. At every finite length the outgoing evaluation
is $g \phi_\beta$, where $g$ is the second coordinate.
\end{corollary}
\begin{proof}
At a free junction there is a unique relative rotation
matching the two limits. At a point junction the ordinary
framed kernel has dimension four. The complete mixed kernel
has dimension zero at the constant mixed solution and
dimension three in \eqref{cmp:exception}. The nonzero mixed
kernel is spanned by rotations. Removing the crossing leaves
one free exterior value in the first case, two in the second.
For the latter the quotient coordinate is
$g=g_-^{-1}g_+$ for evaluations $(g_-\phi_\alpha,g_+\phi_\beta)$.
Use Proposition~\ref{gl:collar} over these compact families.
Distinct rigid pairs have disjoint sufficiently late collars
by uniqueness of the limiting levels and of the centers.
\end{proof}

\paragraph{Coherent orientations.}
Fix the gauge orientations of Subsection \ref{original:sec:2.4}. Use the
ordering of \eqref{lin:det} and the restriction and projection
construction in the proofs of Lemmas~\AFstripglue\ and~\AFdetglue{} to realize the
determinant gluing maps. On a family of Fredholm operators
one first adds finite-dimensional source columns to make
the operators onto and cancels their top exterior powers
after gluing. The columns can be supported away from the
cuts, by density with the cut sufficiently far out. An
additional set of columns gives the kernel exact sequence
with that set as quotient, so the result is independent
of stabilization. At two disjoint cuts the trace rows can
be imposed simultaneously. Eliminating in either order
gives the same ordered line, since permutations of the rows
and their duals cancel. We use these conventions also on
the open configuration spaces.

The orientation construction of Lemma~\ref{lin:orient}
extends over a trivial exterior orbit. When the outgoing
orbit is trivial its limiting point is already fixed.
The contraction onto the two Lagrangian arcs in
Subsection~\ref{sec:glue} uses only the freedom to move
the two handlebody limits, which persists. The lift relative
to three edges in that proof still applies since a parallel
automorphism fixing the disc frame is the identity. At a
trivial incoming orbit the extra limiting transformations
form a connected stabilizer. They preserve the gauge
orientation, and the cutoff constants have the orientation
of $\mg$. Thus the path argument there compares any two
reductions to a gauge path followed by a constant mixed
solution also with these ends. At $\theta$ use the positive
line of the invertible mixed operator. Prepending a gauge
trajectory is compatible by construction. Appending a strip
to the constant mixed solution at its initial value defines
the strip orientation by cancellation. Applying the reduction
on the preceding mixed piece, disjoint from the strip cut,
proves right compatibility in general. We denote this
orientation system by $o_{\rm ind}$.

\begin{lemma}\label{gl:orientation}
Before dividing by rotation and before removing the crossing
coordinate, the framed orientation of the collar is the
orientation
\[
                \det H_-\otimes(\det W)^\vee\otimes\det H_+ .
\]
In the translation coordinate the outward direction is
positive for the incoming break and negative for the
outgoing break.
\end{lemma}
\begin{proof}
Use coordinates $q$ on $H_\infty$ including the negative
of the ordinary crossing time. For the strip, projection of
the splice to the kernel by the augmented inverse in
\eqref{gl:splice} induces the identity up to $o(1)$ in these
coordinates. In fact the error of the spliced kernel is
$o(1)$, and the correction at the nonlinear solution changes
the operator by $o(1)$. This is the strip determinant map
of Lemma~\hyperlink{strip.orientation}{2.30a}.

On the cylinder we check the change of the right piece in
the determinant comparison of Lemma~\AFdetglue. The cut has
the splitting \eqref{gl:split}. A gauge change of the right
piece acts on its transported frame by precisely the trace
$\xi(y)$ in that formula. Any infinitesimal gauge trace can
be extended in a collar. To keep a separate frame at the
cut add the equation identifying it with the transported
frame. Its derivative is $u-D\operatorname{Fr}(v)$, an
identity block after a shear. This works even for the
constant mixed solution, where one cannot assume an
irreducible band on the right.

For clarity, in the scalar block of the spectral homotopy
in the proof of Lemma~\hyperlink{gauge.scalar}{2.61a}, write $z_l,z_r$ for the two gauge traces,
$n_l,n_r$ for their outward derivatives, $J_0$ for interchange,
and $0\le t\le1$. At a positive frequency $\mu$ the row is
\[
             (1+tJ_0)n+\mu(1-tJ_0)z=0 .
\]
Here we use the scalar row $d_A^*$ and temporal
coordinate $-\varphi$ from the proof of Lemma~\hyperlink{gauge.scalar-row}{2.61a}, changing the scalar
trivialization on both problems together.
On the parallel space it is $n_r+t n_l=0$, $z_l-t z_r=0$.
The boundary pairing is nonpositive on the positive modes
and zero on the parallel space. At the matching line the
Robin condition adds the nonnegative square of the cap
average to the energy on the left. Thus both gauges are
parallel in the homogeneous problem, hence zero on the
ordinary side by irreducibility and on the mixed side by
Lemma~\ref{lem:robin}. The index is zero by deformation from
transmission. Indeed on the two eigenspaces of $J_0$ the
boundary conditions are positive Robin for $t<1$ and at
$t=1$ they are the Neumann and Dirichlet conditions for
transmission. The parallel changes have finite rank. The
final variation of the parallel left condition from Dirichlet
to Neumann through $(1-s)z_l+s n_l=0$ has the same pairing.
As in the proof of Lemma~\hyperlink{gauge.scalar-row}{2.61a}, the cap stabilization and the moving frame
row both use $-n_l$, so their signs cancel. There is no
second stabilization on the right.

For the remaining block let $a'$ be the core and outer
spectral data and $z'$ the complementary midpoint data in
the notation of the kernel projection in the proof of Lemma~\hyperlink{gauge.projection}{2.61a}. In the homotopy the reduced equations
take the form
\[
      y'=S_R a'+T_R z',\qquad z'=t y',\qquad
      M_R a'+N_R z'=0 .
\]
The two half-neck estimates there give
$S_R,T_R,N_R=o(1)$ and $M_R=M_\infty+o(1)$, with the middle
frame already matched in $W$. Indeed the limiting temporal
variation of a co-closed mode on the constant cap is zero,
so there is no frame derivative from that mode. The only
new restriction is the fixed bounded map $Dr_C$. At the
corrected solution it changes by $o(1)$. Thus elimination
gives $M_R+N_R(1-tT_R)^{-1}tS_R=M_\infty+o(1)$ uniformly.
By \eqref{gl:exact} the limit with $Dq$ appended is invertible.

To identify the split endpoint with the complete operators,
allow piecewise sources and a trace jump at depth $R$ with
norm multiplied by $e^{\delta R}$. The jet lift in the proof
of Lemma~\ref{gl:restriction}, now including the source
jump jets in the recursion, has bounded norm on a unit
collar with this weight. After subtraction use the complete
augmented inverse. Replacing the distant tails by constant
caps gives an $o(1)$ change in these operators, since
$\delta$ is below the decay rate and no secondary observation
meets the tails. Hence the augmented inverses persist to the
split endpoint. The eliminations are shears and cancellations
of identical rows. Applying the augmented inverses to zero
source and a basis of coordinate values implements determinant
transport on the unaugmented kernels. We may take $q$ on
the full fixed cores and the cut data. There is no need to
detect a mixed Jacobi field by its values on a single band.

The differential of the gluing chart in these coordinates
on the slice is the identity up to $o(1)$ by the first
derivative estimates. In the remaining direction the crossing
is at $-\ell$ or $\ell$, respectively. Thus its negative
has derivative $+1$ or $-1$. Off-diagonal entries in this
column do not affect the determinant.
\end{proof}

\subsection{The unmarked spaces and the free breaks}\label{gl:free}

\begin{proof}[Proof of Propositions~\ref{cmp:unmarked} and~\ref{cmp:trivial}]
By Theorem~\ref{gc:ordinary} the only limits to add are
the indicated products of rigid factors. Proposition~\ref{gl:collar}
and Corollary~\ref{gl:torsor} give exactly one end at each
pair. Attach its endpoint using $1/\ell$. The products are
finite and exhaustion gives a compact one-manifold.

Use Lemma~\ref{gl:orientation}. At a free junction cancel the
adjacent dual orbit and incoming orbit lines of the second
factor. Fixing a free incoming frame leaves the translation
of an incoming trajectory pointing outwards. An outgoing
translation crosses the reduced mixed directions and points
inwards. Thus for a mixed factor of reduced dimension $k$
the two signs are $+1$ and $(-1)^{k+1}$, as in (\hyperlink{equation.2.78}{2.78}).
For $k=0$ this gives \eqref{cmp:boundary}. Together with the
unique collars above it proves Theorem~\ref{intro:globalcompact}\textup{(v)}.
The same signs give the first two entries in the row from $\alpha$ to $\theta$. At the
point junction in that row the constant mixed solution
has positive determinant line and no orbit directions.
The order is $(G,t)$, giving $+\delta_1$.

For a mixed solution from $\theta$ put the outgoing rotation
last. In the row from $\theta$ to $\beta$ the free incoming
break has order $(t,G)$ after cancellation. The free
outgoing break has order $(G,t)$. Moving the three directions
of $G$ to the end in the latter case cancels the inward
translation sign. At the point junction the order is already
$(t,G)$ by the convention for $\delta_4^S$ in Subsection \ref{original:sec:2.3.7}.
The translation is inward. These are the three entries
$f_0\delta_4,d_1^S b,-\delta_4^S$ in the second row.
\end{proof}

\begin{lemma}\label{gl:freeinc}
At every free broken pair in Theorem~\ref{gc:cutdown} the
marked space has one end, oriented by (\hyperlink{equation.2.78}{2.78}) with the parameter
and constraint orders of \eqref{cmp:marks}.
\end{lemma}
\begin{proof}
First glue the unmarked spaces. Work in a fixed local section
of simultaneous rotation over the matching product. At fixed
large length keep every mark on $C$ in its original coordinate,
and subtract the crossing position from every mark on $P$.
For two marks on $P$ use the recentered midpoint, $T$ and
$\lambda$. For separated marks on different components use
$h-T,h+T$ and recenter just the ordinary mark. These are
independent coordinates since the change of the first two
variables has determinant two. By Theorem~\ref{gc:cutdown}
the limiting angle in the split case is in an open segment.
The varying angle has positive derivative there. In that
case $|h|$ tends to infinity, so the prescribed angle functions
on the corresponding end apply. The other line is fixed.

In these coordinates the limiting constraint derivative,
with respect to $V/G$ and the remaining parameters, is an
isomorphism. Indeed a free matching identifies the two
rotation quotients as in Corollary~\ref{gl:torsor}. At an
ordinary mark allowing the recentered mark to vary on the
translation slice is equivalent to keeping the mark fixed
and restoring positive translation on the ordinary level.
For two ordinary marks use their midpoint in the same way.
Thus the limiting derivative is the product of the derivatives
of the rigid incidence problems, with the ordinary and mixed
data of Sections 2 and~\ref{tr:section}. A change of frame
depending on the base point has no derivative term at a zero.

We verify $C^1$ convergence to this derivative in the variables
on a length slice. For a bounded mark choose the fixed cut
beyond its entire path neighborhood. Proposition~\ref{gl:collar}
and the fixed-piece estimates give the assertion. For an
escaping strip mark use the recentered ordinary band and
the smooth averages of Lemma \hyperlink{equation.2.27}{2.27}. The corrections
\eqref{tr:column} and their first derivatives tend to zero
on these charts, since the observation disc stays on the
mixed piece. For an escaping gauge mark with $h=-\ell+O(1)$
use the following additional argument.

In oriented trivializations $T_{\mathbf v,h}$ is the product
of a short average and an isometry. On the translated end
of the matching collar the first factor tends to the set
of isometries of positive determinant, uniformly on a small
closed coordinate ball. This is the argument of
Lemma~\ref{gc:marks} on the fixed mixed piece, using the
end norm with limiting columns. Thus the inverse has norm
at most two for large lengths. Multiply each such row by
$T_{\mathbf v,h}^{-1}$, an orientation preserving operation.
It becomes the ordinary section in the band fiber plus a
linear combination of $T_{\mathbf v,h}^{-1}B_i(\mathbf v,h)$.
On the indicated ball
\begin{equation}\label{gl:small}
        \|T_{\mathbf v,h}^{-1}B_i(\mathbf v,h)\|_{C^1}
                       \le C(1+\ell)e^{-2\ell}.
\end{equation}
Indeed the differentiated transport is one insertion in an
isometric product. Each of $O(1+\ell)$ unit segments contributes
a bounded amount by the fixed-core and neck estimates, including
the first variations in the broken data. Changes of the end
representatives contribute uniformly bounded terms on each
band. The moving endpoints have bounded velocities in the
recentered variables. The density is differentiated in fixed
offset coordinates. The inverse derivative follows from
$D(T^{-1})=-T^{-1}(DT)T^{-1}$. Together with the bounds
in \eqref{tr:column} this gives \eqref{gl:small}. In particular
convergence of a long transport itself need not be proved.

The inverse function theorem on a smaller ball now gives
one zero for every sufficiently large length, with
differentiable dependence at finite length. More explicitly,
after multiplication by the limiting inverse the derivative
is within $1/2$ of the identity and the value at the center
tends to zero. Subtracting this map from the identity gives
a contraction of a small closed ball into itself. The
exhaustion in Proposition~\ref{gl:collar} and convergence
of the recentered marks put every sequence with this limit
in the same ball. Orientations follow by the same homotopy
of invertible derivatives and Lemma~\ref{gl:orientation}.
This justifies the use of the parameter permutations in
the proof of Proposition~\ref{cmp:relations}.
\end{proof}

\subsection{Two marked points at a trivial junction}\label{gl:theta}

We prove the remaining assertion of Proposition~\ref{cmp:marked}.
Only $\mathcal Z_3^1$ is involved. We use the calculation
in Subsection \ref{original:sec:2.3.7}, after comparing two trivializations of
the bundle at the negative mark.

\begin{lemma}\label{gl:frames}
On a compact interval of lengths in the second collar of
Corollary~\ref{gl:torsor}, one can deform the pair of columns
in the incoming frame so that their limiting matrices at
negative and positive time are $j$ and $gj$, respectively,
where $j:\R^2\to\R^3$ includes the first two coordinates.
Throughout the deformation the least singular value of the
two-column matrix is bounded below by a positive constant
at both time ends, uniformly in the length, $g$ and the
deformation parameter.
\end{lemma}
\begin{proof}
Use the unique representative with incoming value $\phi_\alpha$.
At positive infinity the assertion follows from the prescribed
columns at $\phi_\beta$ and the exact outgoing evaluation
$g \phi_\beta$. At negative time write the integral in
Subsection~\ref{cmp:modules} using offsets $(t+h,y'-y_0)$
in a fixed disc chart, absorbing the Jacobian into the
probability measure. Multiply the offsets in the paths
and in the terminal frame by a parameter decreasing from
one to zero. At zero this is a single isometry. This formula
is smooth at zero aperture since we integrate with the
original measure. On the compact family under consideration
the translated matching patch converges uniformly to the
limiting product in end gauges. In a parallel cap frame all
the short transports followed by the terminal frame agree
in this limit. Hence all averages are uniformly close to
positive isometries at sufficiently negative time, also as
the aperture shrinks.

Now replace the time $-h$ of the last normal segment by
$-(1-s)h$, $0\le s\le1$, shortening the preceding line
segment accordingly. Every such transfer is an isometry.
At $s=1$ the resulting path is the reverse of the path
defining the incoming evaluation up to the band center.
Thus the limiting pair there is $j$. In both steps we have
left the corrections unchanged. They tend uniformly to zero.
The ordinary columns on the remote bands tend to an
orthonormal pair in the transported frame, which proves
the lower bound. All changes are made where the negative
cutoff is used. For finite lengths these are smooth solutions
with free exterior limits. No section on a band at the
trivial connection is needed.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{cmp:marked}]
Use disjoint late collars of the finitely many pairs in
\eqref{cmp:exception}. Write $m_\ell$ for the midpoint of
the ordinary crossing and a fixed time on the mixed piece.
In each collar first carry out Lemma~\ref{gl:frames}
with a cutoff in length. On a subsequent compact interval
of lengths interpolate the resulting matrix at time
$m_\ell+z$ to
\begin{equation}\label{gl:model}
 F_g(z)=\big((1-\tau(z))A_c+\tau(z)g\big)j,\qquad
               A_c=\operatorname{diag}(c,1,1),\quad c>1 .
\end{equation}
Here $\tau$ increases from zero to one with positive derivative
in the transition. Make that interval so short that half
its width lies in the common small-$T$ range of the angles.
Use this model at all greater lengths. On the compact
interpolation in length the limiting straight-line homotopy
at negative time goes from $j$ to $A_cj$ through injective
matrices, and at positive time it is constant at $gj$.
Thus throughout both compact transitions the two times
of any zero stay in a common bounded set. This is the
reason for first changing the transport in the negative
column.

Choose the first slice to be a regular value of length on
the original incidence space. Use cutoffs constant near
the edges. Perturb the columns on the compact transition
as functions of $(\ell,g,z)$ relative to its edges and the
remote time ends. At coincidence the two column values
would have to vanish. This has codimension six on the
five-dimensional space of $(\ell,g,z)$, before adjoining the
redundant angle. Variations by a bump times any matrix
exclude it by relative transversality. Compactness now
bounds the separation away from zero at zeros. At distinct
times use disjoint bumps in $z$ to obtain transversality
of the two equations. These perturbations can be made with
a finite family on the compact set, first for coincidence
and then for distinct times, preserving the first exclusion.
We are perturbing the columns, so the two equations still
change sign together under $\lambda\mapsto\lambda+\pi$.

We check the outer edge and its orientation. Put
\[
 h_0=h-m_\ell,\quad x=h_0-T,\quad y=h_0+T,\qquad
 P=(\cos\lambda,\sin\lambda,0),\quad Q=(-\sin\lambda,\cos\lambda,0).
\]
Both times must be strictly in the transition of $\tau$,
so the two angles are $\lambda,\lambda+\pi/2$. We have
\[
  gP=-A_cP/|A_cP|,\qquad \tau(x)=|A_cP|/(1+|A_cP|),
\]
with the same equations for $Q,y$. Orthogonality implies
$(1-c^2)\sin\lambda\cos\lambda=0$. Since $x\le y$ and $c>1$,
the unique solution modulo $\pi$ is
\begin{equation}\label{gl:ray}
    \lambda=\pi/2,\qquad g=\operatorname{diag}(-1,-1,1),
       \qquad \tau(x)=1/2,\qquad \tau(y)=c/(1+c).
\end{equation}
In particular $T>0$. This gives one ray for each broken pair.

For the sign, use $\dot g=\xi\times g$ with components
in $(P,Q,P\times Q)$ and this same positive basis in each
target. In the order $(h_0,\xi,T,\lambda)$ the derivative
at \eqref{gl:ray} is
\[
\begin{pmatrix}
 -X&0&0&0&X&0\\
 0&0&0&-a&0&A\\
 0&0&a&0&0&0\\
 0&0&0&b&0&B\\
 -Y&0&0&0&-Y&0\\
 0&-b&0&0&0&0
\end{pmatrix},
\qquad
\begin{gathered}
 X=2\tau'(x),\quad Y=(1+c)\tau'(y),\\
 a=1/2,\quad b=c/(1+c),\\
 A=(c-1)/2,\quad B=(c-1)/(1+c).
\end{gathered}
\]
Its determinant is $2XYab(Ab+Ba)=c(c-1)\tau'(x)\tau'(y)>0$. The change from $h$
to $h_0$ is a shear. In both cases the framed order before
taking the quotient is $(G_-,t,G_+)$ by
Lemma~\ref{gl:orientation}, with the point signs of the
factors understood. There is no intermediate orbit line.
Removing simultaneous rotation leaves $(t,g)$, since
$g=g_-^{-1}g_+$ has the outgoing orientation at fixed
incoming frame. In $(t,g,h_0,T,\lambda)$ moving $h_0$ past
$g$ gives a minus sign. Translation is outward on the gauge
end and inward on the strip end. In the order of
\eqref{cmp:exception} the two boundary contributions are
therefore
\begin{equation}\label{gl:signs}
                        -b\delta_1,\qquad +\delta_4^S a ,
\end{equation}
where $a,b$ again denote the mixed counts of \eqref{cmp:ab}.

This construction changes only the one-dimensional two-mark
problem. Its transition is compact and it leaves a neighborhood
of each free break unchanged. On the outer collars compactify
the rays by $1/\ell=0$. Elsewhere use Theorem~\ref{gc:cutdown},
Lemma~\ref{gl:freeinc} and the transverse interval faces of
Proposition~\ref{gc:inc}. In particular a sequence outside
the late collars cannot still converge to a pair in
\eqref{cmp:exception}, by unmarked exhaustion. These charts
give the asserted compact oriented one-manifolds. All the
zero-dimensional counts are unchanged.
\end{proof}

\subsection{The choice of coherent orientations}\label{gl:period}

The signs in \eqref{gl:signs} complete the last row of
\eqref{cmp:relationsdisplay} for the strip orientations induced
by the mixed problem. We now compare them with a coherent
system chosen independently on the strip side. For the
irreducible comparison of Theorem~\ref{intro:AF} either period
sign suffices. For the full dg-module in Theorem~\ref{intro:main}
we compute the sign in Subsection~\ref{gl:insertion}.
For the construction of orientations by a constant mixed
solution compare \cite[Remark~4.76]{DFL2}.

Represent each grading by an integer $j_\alpha$ between
zero and seven, with $j_\theta=0$. For a parametrized strip
class $v$ from $\alpha$ to $\beta$ put
\begin{equation}\label{gl:integer}
   i(v)=I(v)-\dim O_\alpha,\qquad
   n(v)=\frac{i(v)-j_\alpha+j_\beta}{8}.
\end{equation}
The grading formula of Subsection \ref{original:sec:2.3} gives integrality.
Both quantities are additive under gluing since the
intermediate orbit dimension is subtracted exactly once.

\begin{proposition}\label{gl:character}
Let $o$ be another coherent orientation system on the strip
operators, with the same conventions for the orbit and
translation directions. There are signs $\epsilon_\alpha$
on the generators, including $\theta$, and a sign $\epsilon$
such that
\begin{equation}\label{gl:ratio}
       o(v)=\epsilon_\alpha\epsilon_\beta
                     \epsilon^{n(v)}\,o_{\rm ind}(v).
\end{equation}
For genus at least one, $\epsilon$ is the ratio on a constant
strip with a positive generator of $\pi_2(\mN)$ inserted
(area one in the normalization of Lemma~\hyperlink{equation.2.4}{2.4}).
It is independent
of the orbit used in this test.
\end{proposition}

\begin{proof}
In genus zero there is only the constant class. Suppose
the genus is positive and fix representatives on the orbits. Let $\mathcal P$
be the space of paths in $\mN$ with one endpoint on each
handlebody Lagrangian. A strip is a path in $\mathcal P$
between the corresponding constant paths. By the endpoint
fibration the space $\mathcal P$ is connected and
$\pi_1(\mathcal P)=\pi_2(\mN)$. Indeed $\mN$ is simply
connected and the two Lagrangians have vanishing first and
second homotopy groups by Subsection \ref{original:sec:2.2}.

For completeness $\pi_2(\mN)=\Z$ for genus at least one.
Write $E=\SU^{2g}$. By (\ref{ext:coordinates}) and Lemma \hyperlink{equation.2.4}{2.4} we remove a
regular fiber $Z_-$ of codimension three with trivialized
normal bundle. This fiber is connected. In fact every
commutator fiber $[A,B]=q$ is connected and nonempty.
For $q\ne1$ the equation $ABA^{-1}=qB$ first imposes
$\operatorname{Re}B=\operatorname{Re}(qB)$, a great
two-sphere of unit quaternions containing no central $B$.
The choices of $A$ form a circle over each $B$. For $q=1$
the pairs are conjugate into a common maximal torus.
Now prescribe the first $g-1$ commutators arbitrarily.
The remaining one is determined and the fibers of this
map of $Z_-$ onto $\SU^{g-1}$ are connected products.
The map is closed by compactness, giving the assertion.

General position gives simple connectivity of the complement.
Excision and the Thom isomorphism give a surjection
\[
  \Z=H_0(Z_-)\simeq H_3(E,\mN)\longrightarrow H_2(\mN),
\]
since $H_2(E)=0$. The sphere of area one in Lemma \hyperlink{equation.2.4}{2.4} and
integrality of $[\omega]$ show that the last group is infinite
cyclic generated by this sphere. Apply Hurewicz. Insertion
of this generator changes $i$ by eight. Thus the integer
$n$ identifies the loops at a fixed constant path with $\Z$.

The ratio of orientations is constant on path components
and multiplicative by cancellation of the identical orbit
lines. Its restriction to loops is consequently a character,
determined by $\epsilon$ on the above generator. Conjugation
by a path preserves $n$ and this character. After removing
the factor $\epsilon^n$ the ratio is trivial on loops.
Evaluate it on paths from the trivial constant path to the
chosen representatives to obtain $\epsilon_\alpha$. This
gives \eqref{gl:ratio}. The orbits are connected and the
orientations are equivariant. The choice of paths in the orbits
introduces no additional character. Indeed an orbit is a point
or a copy of $\SO$, and every homomorphism from its fundamental
group to $\pi_1(\mathcal P)=\Z$ is zero. This proves the same
formula with moving representatives.
\end{proof}

\begin{corollary}\label{gl:irreducible}
Changing the coherent strip orientation system preserves the
isomorphism type of the integral irreducible chain complex.
In particular the conclusion about irreducible homology in
Theorem~\ref{cmp:ordinary} is independent of the sign
$\epsilon$.
\end{corollary}
\begin{proof}
Conjugate first by the diagonal signs $\epsilon_\alpha$.
For the differential $d_1^S$ the integer in
\eqref{gl:integer} is zero except from degree zero to
degree seven, where it is one. Multiplying that entire
block by $\epsilon$ leaves all kernels and images unchanged.
For the chain statement split
\[
      C'_0=\ker(d_1^S|_{C'_0})\oplus B .
\]
This is possible over $\Z$ since the image is free. Multiply
$B$ by $\epsilon$ and act by the identity on the kernel and
in every other degree. The differential into $C'_0$ lands
in the kernel, so this gives a chain isomorphism.
\end{proof}

\begin{remark}\label{gl:scope}
For the whole module, after the diagonal change of generators,
the possible discrepancy on $d_r^S:C'_j\to C'_{j-r}$,
$1\le r\le4$, is a factor $\epsilon$ exactly when $j<r$.
The factor on $\delta_1^S$ is one, and that on $\delta_4^S$
is $\epsilon$, since $I=4$ and the incoming orbit has
dimension zero for the latter. This follows from
\eqref{gl:integer} before imposing the section constraints.
Changing the generator at $\theta$ alone reverses both
augmentation maps and cannot account for this pattern in
general. The splitting in Corollary~\ref{gl:irreducible}
need not intertwine the higher operations.

The index calculation in Subsection~\ref{sec:glue}
identifies the sphere period with the gauge period. To
compare their orientations we shall move an insertion
through the matching line in Subsection~\ref{gl:insertion}.
\end{remark}

\subsection{The orientation of the period}\label{gl:insertion}

Suppose that $g\geq 1$. We compare the two operations
which increase the index by eight. Recall the orientation conventions for strips and instantons
in Subsections~\hyperlink{strip.period}{2.3.6} and~\hyperlink{gauge.period}{2.4},
respectively.

On the symplectic side use the complex orientation for the
insertion of an interior sphere in a cap. Thus, on pinching off
a sphere through $\phi$, the extra determinant factors are those
of the Cauchy--Riemann operator on the sphere and of
$(\det_{\R} T_\phi\mN)^\vee$, both with their complex orientations.
The domain is parametrized. This specifies the identification
for the shift by eight in \cite[proof of Lemma~8.12 and (8.11)]{Sch}. It is the interior node convention for spin orientations
of Cauchy--Riemann operators, cf.\ K.~Wehrheim and C.~Woodward,
\emph{Orientations for pseudoholomorphic quilts},
arXiv:1503.07803, Theorem~4.3.1(a).

On the instanton side use the identification by addition of
one instanton [\hyperlink{cite.Mil}{Mil}, Lemma 5.10], with the local orientation
normalized as in [\hyperlink{cite.Kro}{Kro}, p.~20]. Namely a modification of
charge one in a ball on a closed K\"ahler surface preserves
the complex orientations of the deformation operators.
Here the determinant bundle of the rank two bundle is trivial,
so the sign in \cite[Proposition~17]{Kro} is one. We use the full
operator with its scalar row, including at a reducible. These
conventions specify the two periods independently of the mixed
equation and leave the choices of generators of the orientation
lines at the critical orbits free.

\begin{proposition}\label{gl:positive-period}
With these conventions the sign $\epsilon$ of
Proposition~\ref{gl:character} is $+1$.
\end{proposition}

We first describe the excision used in the proof. For an
operator $D$ obtained by modifying $D^0$ in a compact set write
\[
       \mathfrak l(D,D^0)=\det D\otimes(\det D^0)^\vee .
\]
All relative lines used below have even degree. We specify
maps of their orientation sets, or equivalently isomorphisms
up to multiplication by a positive number.

\begin{lemma}\label{gl:locality}
Suppose the same modification is made in two Fredholm problems
on a common product patch, with data unchanged on a collar of
the edge of the patch. The patch may meet the matching line.
There is an identification of the relative lines, continuous
in families. If the modification is supported in a smaller
patch, one can use the smaller patch to compute the
identification. The identification commutes with determinant
gluing at a disjoint end.
\end{lemma}

\begin{proof}
Denote the problems by $X,Y$ and the modified operators by
$D_X,D_Y$. Start with $D_X\oplus D_Y^0$. Exchange the two
copies in the interior by the rotation
$(p,q)\mapsto(-q,p)$, decreasing the angle to zero on the
collar. Use the same rotation on the rows. On the matching
line take the angle to depend only on the base coordinates,
with common trace on the two sides, and rotate the variable
$r$ and its row as well. This identifies the domains including
\eqref{eq:space} and \eqref{eq:normal}. The new operator differs
from $D_X^0\oplus D_Y$ by compact operators, since the
commutators are of order zero on the collar. As in
Subsection~\ref{sec:glue}, compact perturbations can first be
removed. Interpolate the difference to zero and cancel the
unchanged lines using the graded rule. The choices of angles
with the specified end values and the interpolations through
compact differences are contractible. The construction on the
unchanged pair gives the identity, by decreasing the entire
angle to zero.

For the assertion about support, include a third problem $Z$
which agrees only on the smaller patch. Write $R_{XY}$ for
the outer rotation and choose the two inner rotations with
the same angle supported where $R_{XY}$ has angle $\pi/2$.
Then, on domains and rows,
\[
               R_{YZ}R_{XY}=R_{XY}R_{XZ}.
\]
Indeed, on the inner support $R_{XY}$ sends the positive
$X$-axis to the positive $Y$-axis and fixes the $Z$-axis.
Thus it conjugates the signed rotation in $XZ$ to that in $YZ$.
Off this support both inner rotations are the identity.
Start with the modification on $X$. On the right the last
rotation acts on two unchanged summands. The two paths of
compact errors after conjugation have the same endpoints and
are homotopic. This proves the assertion, taking $Z$ also to
be a copy of $Y$ if necessary. For a disjoint end use the
rotation at the cut in the proof of \eqref{lin:det}. The two
rotations commute, and one can impose all the finite-dimensional
rows in one stabilization as in Subsection~\ref{gl:strip}.
Moving the relative line past the end factors gives no sign
since its degree is even.
\end{proof}

\paragraph{Moving a sphere through the matching line.}
Start with the constant mixed solution at $\theta$. Write
$z=s+it$ on a small disc meeting the matching line, as in
Subsection~\ref{cmp:matching}. Represent the positive generator
of Proposition~\ref{gl:character} by a smooth map from a smaller
disc to $\mN$, equal to $\theta$ near its boundary. Translate
the smaller disc from $s>0$ to $s<0$ within the first disc,
extending the map by $\theta$. Write $f_\lambda$,
$0\leq\lambda\leq1$, for this family.

The representatives $B(\phi)$ in \eqref{cmp:representative}
give a bundle over $\mN\times\Sigma$ with a surface connection
and a specified frame over $\mN\times D$. Indeed the changes
of representative are unique in this frame by
Lemma~\ref{cmp:extension}, so they satisfy the cocycle
identity. Complete the surface connection to a connection
with zero base components in the frame on $D$, using a
partition of unity on $\mN$. Identify the fiber family at
$\theta$ with the trivial flat bundle on $\Sigma$.
Use $f_\lambda$ on the positive half and pull back this
connection by $f_\lambda\times 1_\Sigma$ on the negative half.
The prescribed frame gives \eqref{cmp:extended} with
$\Phi_D=0$. Glue to the unchanged data by the identification
at $\theta$ on the outer collar. This constructs a family of
matched configurations. We use the linearized operators on
configurations and impose neither interior equation on this
family.

At $\lambda=0$ the modification can be moved out the strip
end. At $\lambda=1$ it is supported in the interior of the
gauge piece. We verify its charge. Put the same product disc
in the flat torus $Z$ obtained by identifying the outer ends
of the two cylinders
\[
      Z_-=[-1,0]\times S^1,\qquad Z_+=[0,1]\times S^1 .
\]
Use the gauge operator on $Z_-\times\Sigma$ and the map
operator on $Z_+$, matching at both circles. Near the second
circle use $(-s,-t)$ up to translation as local coordinates.
The operators are Fredholm by Lemma~\ref{lem:local} and
interior ellipticity. The relative index is constant along
the family. By excision at the first endpoint it equals the
index difference for the map operator on the closed torus $Z$, which is
$2\langle c_1(T\mN),[f_0]\rangle=8$ by Lemma~\hyperlink{equation.2.4}{2.4}. At the
other endpoint excise into the closed product $Z\times\Sigma$.
The closed instanton index formula gives $8\Delta c_2$, so
$\Delta c_2=1$. Here and below $[f_\lambda]$ denotes the
sphere class with the complement of the small disc collapsed.

As in Subsection~\ref{sec:glue}, the relative bundle over the
disc times $\Sigma$ is classified by its relative second Chern
number. It can therefore be represented by a change in a
four-ball. Interpolate the connections relative to the outer
collar after making this identification. This modification can
be moved into the incoming cylinder. By Lemma~\ref{gl:locality}
and the cancellation at $\theta$ in Subsection~\ref{gl:strip},
it suffices to compare orientations along the family on
$Z_-\cup Z_+$. At the first endpoint the reference relative
orientation comes from the complex operators on $Z$, at the
last from the complex operators on $Z\times\Sigma$. Indeed
one can perform the interior sphere insertion on a closed
surface before excising it into the strip. For clarity, pinch at the center of a constant disc in each
of the two surfaces, using a constant sphere for the unchanged
operator. The rotation on the outer collar is constant near
the nodes. It extends to the sphere summands and to their
evaluation spaces by the same signed exchange. Hence it
intertwines the two evaluation differences and the cutoff
maps smoothing the nodes. Stabilizing the nodal operators
before smoothing gives the same exchange on their determinants.
On the spheres and their evaluation spaces the signed exchange
is complex linear. On the
gauge side one can use the four-ball before enlarging the
patch to the disc times $\Sigma$. The affine interpolation
above on the closed K\"ahler product preserves complex
orientations.

\paragraph{The surface operators.}
In what follows $\phi=f_\lambda(s,t)$ and $I=*_\Sigma$ on
surface one-forms. Use the time form in the proof of
Lemma~\ref{lem:local}. Write $z_0=b+ic$ for the coefficients
of $ds,dt$ in the gauge variation. In the variables $(a,z_0)$
the gauge operator is
\begin{equation}\label{gl:product}
 \nabla_t+
 \begin{pmatrix}-I&0\\0&i\end{pmatrix}\nabla_s+
 \begin{pmatrix}0&L\\ L^*&0\end{pmatrix},
 \qquad L(b+ic)=I d_B b-d_Bc .
\end{equation}
Here $\nabla$ uses the base components of the pullback
connection. In fact $L^*a=-*_\Sigma d_Ba-i d_B^*a$.
The complex structure on the source is $(I,i)$, as is seen
by taking the $(0,1)$ part of a real one-form on the product.
To check the target identification, take normal holomorphic
coordinates $z=s+it$ and $w$ on the two factors, and denote
the complex coefficient of $a$ in the same convention by $a_0$.
Up to connection terms the two rows are
\[
  -2i(\partial_{\bar z}a_0-\partial_{\bar w}z_0),\qquad
   2i(\partial_z z_0+\partial_w a_0).
\]
These are the $\bar\partial$ and $\bar\partial^*$ rows on
$(0,1)$-forms up to nonzero complex factors. This verifies
the complex orientation used on the closed K\"ahler product. Put the map operator in the
form $\nabla_t-J\nabla_s$ with a Hermitian connection by a
homotopy of terms of order zero. This also gives the usual
deformation to a complex operator on the closed map surface.

By the compact lifts in Subsection~\ref{sec:space} split off
the two rows $r\mapsto\partial_t r$ on the matching circles.
The remaining conditions on either circle are
\begin{equation}\label{gl:real-trace}
       a=d_B\zeta+T v,\qquad m\zeta=0,\qquad b=0 .
\end{equation}
One can use a global lift $T$ of the tangent vectors on
$\mN$ along this family. Indeed the local lifts in
Subsection~\ref{cmp:matching} differ, after identification,
by $d_B$ of a function vanishing on $D$. Take an affine
combination using a partition of unity.

Let $F$ be the real $L^2$ space of adjoint-valued surface
functions of mean zero with respect to $m$, and let
$E=F^\perp=\im m^*$. The latter is a fixed real
three-dimensional space in the disc frame. The connection
in the base directions preserves this splitting and is trivial
on $E$. Replace $L$ by $L_0=L|_{F_\C}$, extended by zero
on $E_\C$, and make the adjoint change. This changes
\eqref{gl:product} by a bounded operator on $L^2$, since the
omitted surface columns and their adjoints are smooth.
Use the same change on the closed product.

\begin{lemma}\label{gl:surface}
The complex operator $L_0:H^1\cap F_\C\to L^2(\Omega^1)$
is injective. The spaces $V_\phi=(\im L_0)^\perp$ form a smooth
complex bundle of rank $3g$. With $P_V$ the orthogonal
projection and $A=P_V T$, the maps
\begin{equation}\label{gl:finite}
           A^{\rm c}=\tfrac12(A-IAJ):
                (T_\phi\mN,J)\longrightarrow (V_\phi,I)
\end{equation}
are complex isomorphisms.
\end{lemma}
\begin{proof}
The surface part of the sum of the real form in
\eqref{gl:real-trace} and its image under $(I,-J)$,
with the two map variables zero, is
$d_B\zeta+I d_B\eta$ with $\zeta,\eta\in F$. Uniqueness in
Proposition~\hyperlink{equation.5.7}{5.7} gives injectivity. The range is closed by
ellipticity. Quotienting by this summand gives the real
isomorphism
\[
 (v,w)\longmapsto (Av+IAw,v-Jw)
       \quad\text{onto }V_\phi\oplus T_\phi\mN .
\]
This gives the rank and, on setting $v=Jw$, the invertibility
of $AJ+IA=2IA^{\rm c}$. Smooth dependence follows from the
inverse of $L_0^*L_0$ on $F_\C$. The projection removes the
ambiguity in $T$.
\end{proof}

\paragraph{A deformation of the matching condition.}
Use the polar decomposition on $F_\C$ and put
\[
   H=(L_0^*L_0)^{1/2},\qquad U=L_0H^{-1},\qquad
   S=\tfrac12(H+\overline H).
\]
The bar denotes conjugation by the real structure of $F_\C$.
Both $H$ and $S$ are positive, bounded below uniformly on
the compact family. They have order one on $\Sigma$ with
scalar principal symbol $|\xi|$. In particular $S-H$ has
order zero. For these assertions extend $L_0^*L_0$ by the
identity on $E_\C$ and apply the elliptic square root
construction of R.~Seeley, \emph{Complex powers of an elliptic
operator}, Proc.\ Sympos.\ Pure Math.~10 (1967), 288--307.
The resolvent construction is smooth in the parameters,
since the spectral gap is uniform. In particular $U$ has
order zero and its adjoint is the inverse on its image.

Write $a=U\alpha+h$, where $h\in V_\phi$. In these coordinates
\eqref{gl:real-trace} reads
\[
       \alpha=-iH\zeta+U^*T v,\qquad h=Av,\qquad b=0.
\]
Replace $H$ by $H_q=(1-q)H+qS$ for $0\leq q\leq1$ in both
the off-diagonal entries of the operator and the boundary
condition. In the boundary condition also replace $U^*T$ by
$(1-q)U^*T$ and $A$ by $A^{\rm c}+(1-q)(A-A^{\rm c})$.
The resulting spaces are real forms in the folded problem.
Indeed the sum map of Lemma~\ref{gl:surface} stays invertible
since the complex part is fixed. After solving this finite
system one solves for the two function variables using
$H_q^{-1}$.

Here the change of domain is important. Compare the sum map
at $q$ with that at zero by composing with the inverse of
the latter as in Subsection~\ref{sec:space}. The comparison
is complex linear for the folded structure. Its function
block differs from the identity by an operator of order
$-1$, since $H_qH^{-1}-1$ has this property. The remaining
differences have smooth finite-dimensional rows or columns
on the surface. Extend this comparison over a collar by
decreasing $q$ to zero, and apply it also to the corresponding
range variables. It commutes with the base principal symbol.
Surface differentiation on either side of the difference
from the identity is bounded on $L^2$, as are the derivatives
of the comparison in base directions. Thus on the fixed
domain the change is compact from $H^1$ to $L^2$. This
proves Fredholmness throughout, without requiring a gain in
the time direction from a surface operator.

In the coordinates given by $U$ use the direct sum connection
on $V$, $F_\C$ and $E_\C$, using the same real metric
connection on the two copies of $F$ and the projected
connection on $V$. This is another change by bounded terms
of order zero, since the base derivatives of $U$ and $P_V$
have order at most zero. Make all interior changes on the
closed comparison problems as well. On the closed gauge
problem these changes are complex linear. The collars for
the boundary changes can be taken disjoint from the smaller
excision patches at the endpoints.

We have obtained a direct sum of three problems.
The first consists of $h$ and $v$ with the complex linear
identification $h=A^{\rm c}v$ at both circles. The second
consists of the constant $E_\C$ problem with imaginary
boundary values and the two mean rows. The last is the
operator below on the two copies of $F_\C$.
Here we have used $SF=F$ with the indicated shift of one
surface derivative.

\begin{lemma}\label{gl:large}
On $Z_-$ let
\begin{equation}\label{gl:large-block}
 D_F=\nabla_t+K\nabla_s+
 \begin{pmatrix}0&S\\S&0\end{pmatrix},\qquad
 K=\begin{pmatrix}-i&0\\0&i\end{pmatrix},\qquad
 Q=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
Use the real $H^1$ domain with imaginary traces in both
components. The operator is invertible, uniformly in the parameter
$\lambda$. The same holds on the closed gauge comparison surface
$Z$ and for the unchanged problems.
\end{lemma}

\begin{proof}
The two copies of $F_\C$ have the same metric connection.
Thus $Q$ is parallel, self-adjoint and isometric. Also
$QK=-KQ$ is self-adjoint. Write $(\,\cdot\,,\,\cdot\,)_\R$
for the real inner product, integrating over the surface first.
For a smooth field the two base terms paired with $Qw$ are
\[
 \tfrac12\partial_t(w,Qw)_\R+
 \tfrac12\partial_s(w,QK w)_\R .
\]
The first integrates to zero by periodicity. The boundary term
of the second vanishes on both circles since $w$ is imaginary
and $QK w$ is real there. On the closed surface both integrals
vanish. Consequently
\begin{equation}\label{gl:square}
 (D_Fw,Qw)_{L^2_\R}
    =\sum_{j=1}^2(Sw_j,w_j)_{L^2_\R}
    \ge \sigma\|w\|_2^2 ,
\end{equation}
where $\sigma>0$ is a common lower bound for $S$ on the compact
family. The identity extends by density to the domain.
In particular $\|D_Fw\|_2\ge\sigma\|w\|_2$.

The cylinder retracts to a circle and $\mN$ is simply
connected. Contract its map to $\theta$ and trivialize by
parallel transport, preserving the real structure and the
frame over $D$. No end trivializations are prescribed.
Since $S$ has fixed scalar symbol $|\xi|$, $D_F$ differs
from the constant model by a bounded term on $L^2$, compact
from $H^1$. Double that model by reflection
$w(s,t)\mapsto-\overline{w(-s,t)}$ at both circles. It commutes
with reflection and the invariant fields restrict precisely to
the prescribed domain. In the Fourier basis and a real eigenbasis
of the constant $S$, the squared singular values on the double
are $\xi_s^2+\xi_t^2+\sigma_j^2$, $\sigma_j>0$. The inverse
preserves invariant fields. Thus $D_F$ has index zero on the
cylinder and is surjective.

On the closed product the splitting gives Fredholm summands.
An $L^2$ cokernel element of $D_F$ is in $H^1$. Extend it by
zero in the other summands and undo the unitary splitting.
The resulting field satisfies the weak adjoint equation for
\eqref{gl:product} with an $L^2$ right hand side, since the
changes after undoing the splitting are bounded on $L^2$.
Interior ellipticity and the order zero splitting give the
claim. The formal adjoint differs from $D_F$ only by the sign
of $\nabla_t$, so \eqref{gl:square} holds for it as well.
This proves surjectivity. The inverse bound on $L^2$ follows
from \eqref{gl:square}, and the $H^1$ bound follows by continuity
in local trivializations and compactness of the parameter interval.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{gl:positive-period}]
Deform the modified and unchanged problems together.
After splitting, use a base disc times all of $\Sigma$ for
gauge excision, so the cutoff commutes with the surface
operators. The collar data agree throughout, and
Lemma~\ref{gl:locality} transports the endpoint identifications.

Orient the first relative line by its complex orientation,
cancel the identical second summands, and use the canonical
orientations from Lemma~\ref{gl:large}. These choices are
continuous. At $\lambda=0$ the exchange with the closed map
problem acts only on the first summand and is complex linear
throughout the interpolation.

At $\lambda=1$ the gauge exchange is complex linear on $V$
and reduces to the identity on the unchanged $E_\C$ problem.
For the last summands let $D_{\rm in},D_{\rm out}$ denote
the direct sums before and after exchange. The rotations
$R_0,R_1$ of domains and targets are $L^2$ isometries acting
identically on both components. Hence the corresponding swaps
satisfy $Q_{\rm out}R_0=R_1Q_{\rm in}$.
By \eqref{gl:square}, for $0\le u\le1$,
\[
 \big(((1-u)R_1D_{\rm in}R_0^{-1}+uD_{\rm out})w,
                           Q_{\rm out}w\big)_{L^2_\R}
                 \ge \sigma\|w\|_2^2 .
\]
The two endpoints on this fixed domain differ by a compact
operator from $H^1$ to $L^2$. The entire segment has index
zero and is injective, hence invertible. The exchange therefore
preserves the canonical orientations of these factors.

These orientations agree with the complex ones on the closed
side. The complex factors are even. The identical real factors
and the constant mixed line at $\theta$ cancel in their original
order. Thus the positive sphere insertion gives the positive
charge-one insertion and $\epsilon=+1$.
\end{proof}

\begin{corollary}\label{gl:integral}
For the period conventions of this subsection the integral
comparison in Theorem~\ref{cmp:comparison} holds for any
choices of the generators of the orientation lines in
Section~2.
\end{corollary}
\begin{proof}
By \eqref{gl:ratio} the change on every strip from $\alpha$
to $\beta$ is $\epsilon_\alpha\epsilon_\beta$. The same
formula holds after imposing the ordered constraints since
their orientations are fixed. Thus the diagonal change
$x_\alpha\mapsto\epsilon_\alpha x_\alpha$, extended by
$\mA$-linearity and including the generator at $\theta$,
intertwines all four operations and both maps involving
the trivial connection. Choose the overall sign so that
$\epsilon_\theta=1$. Composing $F$ with this diagonal map
preserves the coefficient of $\theta$ in $F(\theta)$ and
every filtration level, as required in Theorems~\ref{intro:main}
and~\ref{intro:CS}.
\end{proof}

\begin{remark}\label{gl:otherperiod}
If the two local period identifications are prescribed with
signs $\eta_S,\eta_G$ relative to the conventions above,
the comparison sign is $\eta_S\eta_G$. Indeed each local
identification occurs once in the test at $\theta$. Thus
reversing both has no effect, whereas reversing just one
gives the pattern of Remark~\ref{gl:scope}.
\end{remark}
\par


\section*{References}
\addcontentsline{toc}{section}{References}\label{af:refs}
\begingroup
\fontsize{10}{11.85}\selectfont
\raggedright
\interlinepenalty=10000
\makeatletter
\newcommand{\refentry}[2]{%
  \par\noindent\hangindent=39bp\hangafter=1%
  \hypertarget{cite.#1}{}\protected@write\@auxout{}{\string\bibcite{#1}{#1}}%
  \makebox[39bp][l]{[#1]}#2\par\vspace{1pt}}
\makeatother
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\refentry{AM}{M. Abouzaid and C. Manolescu, \emph{A sheaf-theoretic model for $\mathrm{SL}(2,\mathbb C)$ Floer homology}, \arxivref{1708.00289}.}
\refentry{AB}{D. M. Austin and P. J. Braam, \emph{Equivariant Floer theory and gluing Donaldson polynomials}, Topology \textbf{35} (1996), 167--200.}
\refentry{At}{M. F. Atiyah, \emph{New invariants of $3$- and $4$-dimensional manifolds}, The Mathematical Heritage of Hermann Weyl, Proc.\ Sympos.\ Pure Math.\ \textbf{48} (1988), 285--299.}
\refentry{ALM}{D. Azagra, E. Le Gruyer and C. Mudarra, \emph{Kirszbraun's theorem via an explicit formula}, \arxivref{1810.10288}.}
\refentry{Bo}{P. Bousseau, \emph{Holomorphic Floer theory and Donaldson--Thomas invariants}, \arxivref{2210.17001}.}
\refentry{Caz}{G. Cazassus, \emph{Equivariant Lagrangian Floer homology via cotangent bundles of $EG_N$}, J.\ Topol.\ \textbf{17} (2024), \href{https://doi.org/10.1112/topo.12328}{e12328}.}
\refentry{CGH}{V. Colin, P. Ghiggini and K. Honda, \emph{The equivalence of Heegaard Floer homology and embedded contact homology III: from hat to plus}, \arxivref{1208.1526}.}
\refentry{Dae}{A. Daemi, \emph{Chern--Simons functional and the homology cobordism group}, Duke Math. J. \textbf{169} (2020), \href{https://doi.org/10.1215/00127094-2020-0017}{2827--2886}.}
\refentry{DF}{A. Daemi and K. Fukaya, \emph{Atiyah--Floer conjecture: a formulation, a strategy to prove and generalizations}, \arxivref{1707.03924}.}
\refentry{DFL1}{A. Daemi, K. Fukaya and M. Lipyanskiy, \emph{Lagrangians, $\SO$-instantons and mixed equation}, \arxivref{2109.07038}.}
\refentry{DFL2}{A. Daemi, K. Fukaya and M. Lipyanskiy, \emph{Lagrangians, $\SO$-instantons and the Atiyah--Floer conjecture}, \arxivref{2109.07032}.}
\refentry{DLME}{A. Daemi, T. Lidman and M. Miller Eismeier, \emph{Filtered instanton homology and cosmetic surgery}, \arxivref{2410.21248}.}
\refentry{DLM}{A. Daemi, X. Liu and M. Miller Eismeier, \emph{Instantons, indefinite $4$-manifolds, and Dehn surgery}, \arxivref{2608.27904}.}
\refentry{DME}{A. Daemi and M. Miller Eismeier, \emph{Instantons and rational homology spheres}, \arxivref{2210.14071}.}
\refentry{DMES}{A. Daemi, M. Miller Eismeier and C. Scaduto, \emph{Equivariant instanton Floer theory: small dg-modules and connected sums}, book in preparation.}
\refentry{DS}{A. Daemi and C. Scaduto, \emph{On symplectic aspects of $\mathrm{SU}(2)$ character varieties for punctured surfaces}, \arxivref{2609.28907}.}
\refentry{DS1}{A. Daemi and C. Scaduto, \emph{Equivariant aspects of singular instanton Floer homology}, Geom. Topol. \textbf{28} (2024), \href{https://doi.org/10.2140/gt.2024.28.4057}{4057--4190}.}
\refentry{Don}{S. K. Donaldson, \href{https://doi.org/10.1017/CBO9780511543098}{\emph{Floer homology groups in Yang--Mills theory}}, with the assistance of M. Furuta and D. Kotschick, Cambridge Tracts in Mathematics \textbf{147}, Cambridge University Press, Cambridge, 2002.}
\refentry{DoS}{S. Dostoglou and D. A. Salamon, \emph{Self-dual instantons and holomorphic curves}, Ann. of Math. \textbf{139} (1994), \href{https://doi.org/10.2307/2118573}{581--640}.}
\refentry{Du}{D. L. Duncan, \emph{Higher-rank instanton cohomology and the quilted Atiyah--Floer conjecture}, \arxivref{1311.5609}.}
\refentry{FS}{R. Fintushel and R. J. Stern, \emph{Instanton homology of Seifert fibred homology three spheres}, Proc. London Math. Soc. (3) \textbf{61} (1990), \href{https://doi.org/10.1112/plms/s3-61.1.109}{109--137}.}
\refentry{Fl}{A. Floer, \emph{An instanton-invariant for $3$-manifolds}, Comm.\ Math.\ Phys.\ \textbf{118} (1988), 215--240.}
\refentry{Fl1}{A. Floer, \emph{Morse theory for Lagrangian intersections}, J.\ Differential Geom.\ \textbf{28} (1988), 513--547.}
\refentry{Fr}{K. A. Fr{\o}yshov, \emph{Mod $2$ instanton homology and $4$-manifolds with boundary}, \arxivref{2307.03950}.}
\refentry{Fr1}{K. A. Fr{\o}yshov, \emph{Equivariant aspects of Yang--Mills Floer theory}, \arxivref{math/9903083}.}
\refentry{FZ}{U. Frauenfelder and K. Zehmisch, \emph{Gromov compactness for holomorphic discs with totally real boundary conditions}, \arxivref{1403.6139}.}
\refentry{Fu}{K. Fukaya, \emph{Floer homology of connected sum of homology $3$-spheres}, Topology \textbf{35} (1996), 89--136.}
\refentry{Fu1}{K. Fukaya, \emph{Floer homology for $3$-manifolds with boundary I}, \href{https://www.math.kyoto-u.ac.jp/~fukaya/bdrt1.pdf}{preprint}.}
\refentry{Fur}{M. Furuta, \emph{Homology cobordism group of homology $3$-spheres}, Invent. Math. \textbf{100} (1990), \href{https://doi.org/10.1007/BF01231190}{339--355}.}
\refentry{HHK}{M. Hedden, C. M. Herald and P. Kirk, \emph{The pillowcase and traceless representations of knot groups II: a Lagrangian-Floer theory in the pillowcase}, \arxivref{1501.00028}.}
\refentry{Her}{C. M. Herald, \emph{Legendrian cobordism and Chern--Simons theory on $3$-manifolds with boundary}, Comm. Anal. Geom. \textbf{2} (1994), 337--413.}
\refentry{Hu}{J. Huebschmann, \emph{Symplectic and Poisson structures of certain moduli spaces. I}, Duke Math.\ J.\ \textbf{80} (1995), 737--756.}
\refentry{Je}{L. C. Jeffrey, \emph{Extended moduli spaces of flat connections on Riemann surfaces}, Math.\ Ann.\ \textbf{298} (1994), 667--692.}
\refentry{Kro}{P. B. Kronheimer, \emph{Four-manifold invariants from higher-rank bundles}, \arxivref{math/0407518}.}
\refentry{KM}{P. B. Kronheimer and T. S. Mrowka, \emph{Knot homology groups from instantons}, \arxivref{0806.1053}.}
\refentry{KLT}{\c C. Kutluhan, Y.-J. Lee and C. H. Taubes, \emph{HF=HM I: Heegaard Floer homology and Seiberg--Witten Floer homology}, \arxivref{1007.1979}.}
\refentry{Lee}{Y.-J. Lee, \emph{Heegaard splittings and Seiberg--Witten monopoles}, \arxivref{math/0409536}.}
\refentry{LL}{R. Lee and W. Li, \emph{Floer homologies for Lagrangian intersections and instantons}, \arxivref{math/9506221}.}
\refentry{Lip}{M. Lipyanskiy, \emph{Gromov--Uhlenbeck compactness}, \arxivref{1409.1129}.}
\refentry{MW}{C. Manolescu and C. Woodward, \emph{Floer homology on the extended moduli space}, \arxivref{0811.0805}.}
\refentry{Mil}{M. Miller Eismeier, \emph{Equivariant instanton homology}, \arxivref{1907.01091}.}
\refentry{Mor}{C. B. Morrey, Jr., \emph{On the analyticity of the solutions of analytic non-linear elliptic systems of partial differential equations. I. Analyticity in the interior}, Amer. J. Math. \textbf{80} (1958), 198--218.}
\refentry{NST}{Y. Nozaki, K. Sato and M. Taniguchi, \emph{Filtered instanton Floer homology and the homology cobordism group}, J. Eur. Math. Soc. \textbf{26} (2024), \href{https://doi.org/10.4171/JEMS/1371}{4699--4761}.}
\refentry{OS}{P. Ozsv\'ath and Z. Szab\'o, \emph{Holomorphic disks and topological invariants for closed three-manifolds}, Ann. of Math. \textbf{159} (2004), \href{https://doi.org/10.4007/annals.2004.159.1027}{1027--1158}.}
\refentry{Pe}{T. Perutz, \emph{Lagrangian matching invariants for fibred four-manifolds I, II}, \arxivref{math/0606061}, \arxivref{math/0606062}.}
\refentry{SW}{D. Salamon and K. Wehrheim, \emph{Instanton Floer homology with Lagrangian boundary conditions}, Geom. Topol. \textbf{12} (2008), \href{https://doi.org/10.2140/gt.2008.12.747}{747--918}.}
\refentry{Sch}{F. Schm\"aschke, \emph{Floer homology of Lagrangians in clean intersection}, \arxivref{1606.05327}.}
\refentry{Sei}{P. Seidel, \emph{Graded Lagrangian submanifolds}, \arxivref{math/9903049}.}
\refentry{SEW}{H. N. S\'a Earp and T. Walpuski, \emph{$G_2$-instantons over twisted connected sums}, \arxivref{1310.7933}.}
\refentry{Sm}{S. Smale, \emph{An infinite dimensional version of Sard's theorem}, Amer.\ J.\ Math.\ \textbf{87} (1965), 861--866.}
\refentry{Ta1}{C. H. Taubes, \emph{Casson's invariant and gauge theory}, J. Differential Geom. \textbf{31} (1990), \href{https://doi.org/10.4310/jdg/1214444327}{547--599}.}
\refentry{Ta}{C. H. Taubes, \emph{Embedded contact homology and Seiberg--Witten Floer cohomology I}, \arxivref{0811.3985}.}
\refentry{We}{K. Wehrheim, \emph{Lagrangian boundary conditions for anti-self-dual instantons and the Atiyah--Floer conjecture}, \arxivref{math/0607316}.}
\refentry{W}{K. Wehrheim, \emph{Anti-self-dual instantons with Lagrangian boundary conditions II. Bubbling}, \arxivref{math/0401377}.}
\refentry{WW}{K. Wehrheim and C. Woodward, \emph{Floer field theory for coprime rank and degree}, \arxivref{1601.04924}.}
\refentry{Yo}{T. Yoshida, \emph{Floer homology and holomorphic curves---Atiyah conjecture}, preprint, 1992.}
\endgroup
\end{document}